\documentclass[11pt,reqno,oneside,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\usepackage{lmodern,amssymb,mathtools}
\usepackage{microtype}
\usepackage[width=164mm,height=244mm,centering]{geometry}
\usepackage{enumitem,needspace}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{22,62,101}
\usepackage[unicode,pdfencoding=auto,colorlinks=true,allcolors=linkblue,
  bookmarksopen=true,bookmarksopenlevel=1,bookmarksdepth=2,bookmarksnumbered=true,
  linktoc=all,pdfdisplaydoctitle=true]{hyperref}
\usepackage{bookmark}
\hypersetup{
  pdftitle={A proof of the planar Erdős distinct distances conjecture},
  pdfsubject={A proof of the planar Erdős distinct distances conjecture},
  pdfkeywords={Erdős problem 89, incidence geometry, entropy, number fields, sieve}}

\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{assertion}{Assertion}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\setlist[itemize]{leftmargin=1.8em,label=\textbullet,topsep=3pt,itemsep=3pt,parsep=0pt}
\setlist[enumerate]{leftmargin=2.2em,label=\textup{(\arabic*)},topsep=3pt,itemsep=3pt,parsep=0pt}
\title[Distinct distances in the plane]
  {A proof of the planar Erd\H{o}s\\ distinct distances conjecture}
\author{Liam Price}  
\date{December 2026}
\thanks{We prove the conjecture in Erdős Problem~89.}

\begin{document}

\begin{abstract}
We prove that every set of \(n\ge2\) distinct points in the
Euclidean plane determines at least \(c n/\sqrt{\log n}\) distinct positive
distances, for an absolute constant \(c>0\). The square lattice gives the
matching upper bound. We use equal-length comparisons in two stages.
First, an entropy bound for families of affine graphs limits the degree of
the field generated by a normalized configuration with few distances.
Incidence estimates, local congruences and additive structure then place
a positive proportion of the points in a region of controlled volume in
the space of embeddings of a number field. Second, for each pair of
prime ideals exchanged by complex conjugation, we can exclude divisibility
of a displacement on one side. The resulting restriction on rotations
allows a sharper comparison count. Applying the sieve inside the domains
of motions in both orientations yields the estimates needed to iterate
the volume bound with a summable loss of points. This work is entirely due to GPT-6.3 Astra.
\end{abstract}

\maketitle
\begingroup
\makeatletter
\def\l@part{\@tocline{-1}{4pt}{0pt}{}{\bfseries}}
\makeatother
\fontsize{9}{9.34}\selectfont
\vspace{-10pt}
\tableofcontents
\removelastskip
\endgroup
\clearpage

\section{Introduction}\label{sec:overview}

In 1946 Erdős~\cite{erdos} asked for the minimum number of distinct
distances determined by a set of \(n\) points in the plane. He conjectured
that the square grid gives the correct order of magnitude. For a survey of
this problem and its variants see Sheffer~\cite{sheffer}. The distinction
between dimension two and higher dimensions is important here. The
preprint~\cite[Theorems~1.1 and B.12]{higher} gives the order \(n^{2/d}\)
in dimensions \(d\ge3\) and the lower bound of order \(n/\log n\) in the
plane. We address the logarithmic factor in dimension two.

Let \(P\) consist of \(n\ge2\) distinct points of the Euclidean plane. Write
\[
  \Delta(P)=\{|x-y|:x,y\in P,\ x\ne y\},\qquad
  D(P)=|\Delta(P)|,\qquad D(n)=\min_{|P|=n}D(P).
\]
Here \(|x-y|\) denotes Euclidean length. Put \(L=\log(2n)\), \(W=\log L\). All logarithms
are natural unless a base is indicated.

\begin{theorem}[Planar distinct distances]\label{thm:main}
There is an absolute \(c>0\) such that
\[
  D(P)\ge c\,\frac{n}{\sqrt{\log n}}.
\]
\end{theorem}
It suffices to prove the estimate with \(\sqrt L\) in the denominator, since \(\log n\le
L\le2\log n\).

The construction of Erdős~\cite{erdos} gives the matching upper bound for \(D(n)\). Take
any \(n\) points from the square grid of side \(m=\lceil\sqrt n\rceil\). Squaring
preserves the number of distinct lengths, and every squared length here is a sum of two
integer squares at most \(2(m-1)^2\). The Landau--Ramanujan
asymptotic~\cite[(1.2)]{berndt-moree} gives the upper bound \(O(n/\sqrt{\log n})\).

\subsection{Why the second moment loses a logarithmic factor}\label{sub:overview-1}

Use ordered nonzero segments \(xy\). If \(m_\ell\) denotes the number of these at length
\(\ell\), the unweighted comparison count is
\[
  \mathcal Q(P)=\sum_\ell m_\ell^2,\qquad
               n^2(n-1)^2\le D(P)\mathcal Q(P).
\]
Guth and Katz~\cite{guth-katz} give \(\mathcal Q(P)\ll n^3 L\). The ensuing lower bound
for \(D(P)\) loses a factor of order \(\sqrt L\).

One can see the difficulty by counting rotations on the grid. Take \(n=m^2\), identify the
plane with \(\mathbb C\), and use coprime integers \(1\le a,b\le m/16\). For each nonzero
Gaussian integer \(z\) with \(|z|\le m/(2\sqrt{a^2+b^2})\), use displacements
\[
  (a-ib)z,\qquad (a+ib)z .
\]
Each displacement has at least \(m^2/4\) possible starting points. There are \(\gg
m^2/(a^2+b^2)\) choices of \(z\) for the given \(a,b\). All the resulting comparisons are
distinct, since the ratio of displacements recovers \(b/a\), and coprimality then recovers
\(a,b\). In a square of integer side \(t\) at least \((2-\zeta(2))t^2\) positive pairs are
coprime, by summing \(t^2/j^2\) over common divisors \(j\ge2\). Since \(2-\zeta(2)>1/4\),
the dyadic shells \(t/2<\max(a,b)\le t\) each contribute \(\gg m^6\) comparisons. Thus
\(\mathcal Q(P)\gg n^3 L\) on this example.

The proof below uses large comparison counts first to restrict the coordinates. It then
selects segments by congruences so that a fixed length leaves fewer possible displacement
ratios. The point is to count enough of these selected segments, with the correct power of
\(L\), on any putative counterexample.

\subsection{Reduction to four assertions}\label{sub:overview-2}

\begin{definition}[Box]\label{def:box}
A \textbf{box of parameter \(T\) and degree \(d\)} for a point set of size \(n\) consists,
after a direct similarity, of a conjugation-stable field \(K\subset\mathbb C\) of degree
\(d\), a fractional ideal \(\mathfrak a\ne0\) of \(K\), and positive radii \(R_\sigma\),
the same at conjugate embeddings, satisfying
\[
  \log|\operatorname{disc}K|\le T,\qquad
  \prod_\sigma R_\sigma\le ne^T N_K\mathfrak a.
\]
Every point \(z\) in the new coordinates belongs to \(K\), satisfies \(|\sigma z|\le
R_\sigma\) for each \(\sigma:K\to\mathbb C\), and has an integer \(1\le m_z\le e^T\) with
\(m_z z\in\mathfrak a\). Products and sums over embeddings include both members of each
complex conjugate pair. Enlarging \(T\) preserves all the conditions. The size used in the
volume bound is the size of the set being put into the box.
\end{definition}

\begin{assertion}[Degree]\label{assertion:A}
For large \(n\), if \(D(P)\le n/\sqrt L\), the points after a direct similarity lie in a
conjugation-stable number field of degree at most \(100W^2\).
\end{assertion}
\begin{assertion}[First box]\label{assertion:B}
Along a sequence with \(D(P)=o(n/\sqrt L)\) and the field conclusion of
Assertion~\ref{assertion:A}, for each sufficiently small fixed \(\delta>0\) a subset of
size \(\gg_\delta n\) admits a box of parameter \(L^\delta\) and degree at most \(100
W^2\). Here \(L,W\) refer to the original size.
\end{assertion}
\begin{assertion}[Improvement]\label{assertion:C}
There is a sufficiently small absolute \(\delta_0>0\) with the following property. Suppose
\(D(P)\le n/(2\sqrt L)\), and \(P\) admits a box of parameter \(T\) and degree \(d\le(\log
T)^3\), with \(T\le L^{\delta_0}\). For sufficiently large \(T\) a subset of size at least
\(n(1-C_0/(\log T)^4)\) admits a box of parameter \(\sqrt T\) and degree at most
\((\log\sqrt T)^3\). The constant \(C_0\) and the threshold for \(T\) are absolute.
\end{assertion}
\begin{assertion}[Terminal count]\label{assertion:D}
Under the box assumptions of Assertion~\ref{assertion:C} and for sufficiently large \(T\),
one has
\[
  D(P)\ge \frac{n}{\sqrt L}\exp(-T^{110}).
\]
\end{assertion}
This last estimate only uses the high prime sieve and is also used in proving
Assertion~\ref{assertion:C} in a more precise form.

\begin{proof}[Proof of Theorem~\ref{thm:main} assuming Assertions~\ref{assertion:A}--\ref{assertion:D}]
If the theorem fails then along a sequence \(n\to\infty\) the quantity
\(\epsilon=D(P)\sqrt L/n\) tends to zero. Indeed each \(n\) has the elementary positive
lower bound \(D(P)\ge1\). Use Assertions~\ref{assertion:A} and~\ref{assertion:B} with
\(\delta<\delta_0/3\) to get a subset of size \(n_0\ge c_0 n\) with \(c_0>0\) fixed.
Enlarge its parameter to \(T_0=(\log(2n_0))^{\delta_0/2}\). Its degree is at most \((\log
T_0)^3\) for large \(n\).

Choose a real number \(B=B(n)\to\infty\) so slowly that \(B<T_0\) and \(\epsilon
e^{B^{110}}\to0\), for example \(B=\min(\sqrt{T_0},(\tfrac12\log(1/\epsilon))^{1/110})\).
Apply Assertion~\ref{assertion:C} repeatedly with \(T_i=T_0^{2^{-i}}\) until the first
\(T_j\le B\). Every input parameter is above \(B\), and
\[
  \sum_{i<j}\frac{C_0}{(\log T_i)^4}
  \le\frac{C_0}{(\log B)^4}\sum_{k\ge0}2^{-4k}=o(1).
\]
By induction all intermediate sizes \(n_i\) are at least \(c_0 n/2\). Thus
\(T_i\le(\log(2n_i))^{\delta_0}\), and \(D(P_i)\sqrt{\log(2n_i)}/n_i\le
2\epsilon/c_0<1/2\), justifying each application. The last parameter is greater than
\(\sqrt B\). By Assertion~\ref{assertion:D},
\[
  2\epsilon/c_0\ \ge\ e^{-T_j^{110}}\ \ge\ e^{-B^{110}},
\]
a contradiction.
\end{proof}

\subsection{Where the square root comes from}\label{sub:overview-3}

Suppose first that displacements \(v\) are Gaussian integers. A squared length \(v\bar v\)
fixes the sum of the orders at any two conjugate Gaussian primes. When the two primes are
different, forbid divisibility of \(v\) by one chosen member of the pair. Then among the
surviving segments of any one length, \emph{both} orders are determined. Thus these primes
disappear from the ratios \(v'/v\) in a comparison. Only one condition was paid for each
pair of primes.

The corresponding argument for a box uses pairs \(\{\mathfrak p,\tau\mathfrak p\}\) of
distinct prime ideals of residue degree one, where \(\tau\) denotes conjugation. At large
primes we can measure the order of \(v\) relative to the fractional ideal of the box. For
a pair above a rational prime \(p\), the model probability that the chosen order is zero
is \(1-1/p\). In a range
\[
  X<\log p\le\theta L
\]
with \(\theta\) a small absolute constant and \(X\) sufficiently large relative to the
field, \S\ref{sub:discriminant-1} bounds the sum of \(1/p\) over the pairs by
\(\tfrac12\log(L/X)+O(1)\). This uses the leading coefficient one for the sum over
\emph{all} prime ideals, independent of the field degree. Consequently the model survival
probability \(\omega\) is \(\gg\sqrt{X/L}\).

For Assertion~\ref{assertion:D} take \(X=T^{100}\). The sieve in
Section~\ref{sec:box-sieve} gives \(\gg\omega n^2\) surviving segments even though the
point set can be sparse in the box and can have varying denominators.
Section~\ref{sec:terminal} subdivides each length into boundedly many classes and omits
exceptional segments. The ratios within classes now come from a list of size at most
\(\exp(T^{108})\) across all classes. This makes it possible to use only the top
\(O(T^{110})\) dyadic ranges of motion multiplicities, at negligible error. Applying the
sieve also \emph{inside the motion domains} gives the following two bounds on the count of
comparisons within classes,
\[
  \frac{\omega^2 n^4}{D(P)}
         \ll \text{count}\ll \omega n^3 T^{116}.
\]
The extra factor \(\omega\) in the upper bound is essential. This gives \(D(P)\gg
n/(T^{66}\sqrt L)\). The problem left by this argument is to make the loss depending on
\(T\) affordable. Assertion~\ref{assertion:C} does so by reducing \(T\) over and over at a
summable cost in points.

\subsection{How to obtain the coordinates}\label{sub:overview-4}

\textbf{I. From the plane to a field.} At first the coordinates can even be
transcendental. Normalize two points to \(0,1\). Section~\ref{sub:incidences-5} proves
that ratios of equal-length displacements generate their coordinate field. Every embedding
of this field gives another affine action for the motions in a comparison. For example,
\(x'=ux+t\) becomes \(\sigma x'=(\sigma u)\sigma x+\sigma t\), and \(\sigma u\) need not
have modulus one. The goal is to bound the number of embeddings using the same supply of
comparisons for all of them.

Use the law that picks a uniform ordered segment and resamples it at its length. Its
matched endpoints \(x,x'\) have mutual information \(O(W)\) after a suitable restriction.
This is a consequence of incidence counts in Section~\ref{sec:incidences}. On the other
hand, a large number of embeddings will force two incompatible estimates of entropy, one
on each side of the affine incidence relation.

\begin{itemize}
\item Sections~\ref{sec:addition}--\ref{sec:degree} put many embeddings in simultaneous
coordinates. Addition enters because exchanging the target endpoints changes \(u\) to
\(-u\). Two motions in the two target orders compose, after inverting one, to the
half-turn about the midpoint of the source segment. Many matches then restrict the sums of
the source coordinates. After passage to a grid this gives small difference sets. A
difference of two linear actions supplies a contraction. Iteration on a progression and a
Fourier estimate force close to full entropy on the grid. A choice of scale in
\S\ref{sub:degree-7} transfers this to the pair \(x,x'\), even after specifying
approximate directions of the affine graphs.
\item Sections~\ref{sec:planes}--\ref{sec:graphs} show why this much entropy is impossible
with many blocks of embeddings. Section~\ref{sec:graphs} smooths at the chosen scale and
uses the incidence bound to give a lower bound on entropy along the affine graphs.
Section~\ref{sec:planes} gives the opposite inequality, up to endpoint mutual information.
The constants matter. They are matched by optimizing the smoothing functions against
\emph{conditional} laws of directions. Near equality with vanishing mutual information per
block would lead, after changes of coordinates, to a limiting density proportional to
\(\det(1+ZZ^*)^{-2\beta}\) on real or complex two-by-two matrices. That density cannot
have the required independent complementary projections.
\end{itemize}

This proves Assertion~\ref{assertion:A} in Section~\ref{sec:degree}. The same entropy
obstruction is used in Section~\ref{sec:box-degree} after we have a box. There a volume
estimate takes the place of the construction of simultaneous coordinates.

\textbf{II. Geometry and residue classes.} Knowing the degree gives no bound on the
discriminant, on the denominators of the points, or even on how many primes can divide a
single difference. We first seek a small list of possible displacements at each length
without any of these bounds.

For a place of the field, an agreement of two residues says that a difference has positive
order in suitable coordinates. An affine multiplier with nonzero order forces a common
residue on one side of its matches. More precisely we use the two coordinates \(z,\tau
z\), which have reciprocal multipliers for direct motions. At unit multipliers both orders
of a difference are preserved. A reversing motion interchanges the input coordinates. If
the match set is large and residue classes are small, there are few opportunities to
change the allocation of orders. Two issues require work.

\begin{itemize}
\item A comparison may have low multiplicity as a direct motion.
Sections~\ref{sec:two-motions}--\ref{sec:spread} obtain a spatial spread bound and use
projective duality of the two motion spaces. With suitable exclusions one can use a large
match set in at least one orientation. The alternative orientation here is the reversing
isometry matching the same ordered endpoints, distinct from the operation of swapping
targets.
\item Large residue classes can occur in different parts of the set at different primes.
Sections~\ref{sec:local}--\ref{sec:small-classes} control them simultaneously. The input
is a lower comparison count on unions of rectangles in \(P^2\). First one obtains additive
structure on labels cut at suitable depths in local balls. Tests of affine symmetries on
single and joint projections then bound concentrations, allowing exceptional sets and a
decomposition into successive groups. Section~\ref{sec:large-orders} converts the
large-characteristic bounds into a list of order allocations.
Section~\ref{sec:small-classes} handles smaller characteristics by allowing a bounded
number of exceptional coordinates per point.
\end{itemize}

\textbf{III. From differences to a lattice.} Section~\ref{sec:first-doubling} combines the
order lists with intervals for archimedean magnitudes. With all orders specified, the
remaining freedom is a unit, and a unit with all its conjugates bounded has few
possibilities. For every fixed small \(\theta>0\) we obtain
\[
  |V-V|\le n\exp(L^\theta),\qquad |V|=(1-o(1))n.
\]
The argument works even if some segments fail the tests, by representing a difference
through a common neighbor.

The additive estimate gives a covering by translates of a progression. A progression of
small rank can still have arbitrary generators.
Sections~\ref{sec:products}--\ref{sec:heights} use short relations on the generators and
their products to bound their heights after a similarity. Equalities of squared lengths
become factorizations of products. Varying a long integer parameter and bounding
exceptional specializations are used to restrict the factors. The resulting bound on log
magnitudes, \(\exp(L^\rho)\) for arbitrarily small fixed \(\rho>0\), is still far too
large for a box. It permits aggregate estimates for congruences on the progression in
Section~\ref{sec:characters}.

The key passage to a box is Proposition~\ref{thm:rotation-model}. It takes a progression
and sufficiently many segments on which the rotations in comparisons have controlled
height and a short joint list of orders at small primes. It constructs a vector space over
the field generated by the relevant rotations, using a quotient by short relations. The
span of the long generators must have dimension one. In dimension at least two, a
denominator of a rotation would impose congruences on two independent long variables. The
resulting bound is summable over denominators and leaves too few comparisons. In dimension
one, a fractional ideal and radii of controlled product follow from the lattice count. The
proposition includes a stronger conclusion that retains almost all points when the
selected segments are sufficiently evenly distributed.

Sections~\ref{sec:discriminant}--\ref{sec:first-box} supply the inputs to this proposition
for the first time, proving Assertion~\ref{assertion:B}. For large discriminant there are
relatively few rotations with prescribed local data, as seen by counting products of
rotations. For small discriminant we can already use the one-sided prime selection above
over a suitable range. The remaining large primes are treated separately in
\S\ref{sub:first-box-5}.

\textbf{IV. The sieve and the iteration.} Having obtained one box, we can use the sharper
congruence estimates of Section~\ref{sec:box-sieve}. Besides proving
Assertion~\ref{assertion:D} as described above, Section~\ref{sec:terminal} shows that if
there are few distances, the available exchanged pairs of prime ideals must have nearly
the full reciprocal sum allowed by \S\ref{sub:discriminant-1}.
Section~\ref{sec:rectangles} uses the weight \(2^{-J}\), where \(J\) counts hits on such
pairs. With no double hit this is the probability of passing a random choice of one
forbidden side per pair. Sieving in motion domains in both orientations now shows that
even unions of rectangles contain many comparisons.

That last gain is needed when \(\log T\) is arbitrarily small compared with \(W\). The
general Cauchy--Schwarz lower bound on comparisons in the full square is only of order
\(n^3\sqrt L\). Section~\ref{sec:rectangles} gives at least \(n^3 L/T^{O(1)}\) on the sets
needed here. As a result the entropy cost in Section~\ref{sec:box-degree} is \(O(\log
T)\), and the residue tests in Section~\ref{sec:box-differences} cost powers of \(T\) in
place of powers of \(L\). Section~\ref{sec:box-differences} obtains small additive growth
on this new scale by counting common neighbors among passing segments.
Sections~\ref{sec:box-orders}--\ref{sec:improvement} use the progression inside the given
box and a second selection of primes when necessary. They verify the stronger hypotheses
of Proposition~\ref{thm:rotation-model} at \(R=(2T)^{1/10000}\) in terms of the old
parameter. Its output parameter \(R^{20}\) fits below \(\sqrt T\) with room to account for
the change of set size. This proves Assertion~\ref{assertion:C}.

\subsection{Reading conventions}\label{sub:overview-5}

The four parts run in the order above. The sieve argument for Assertion~\ref{assertion:D}
in Sections~\ref{sec:box-sieve}--\ref{sec:terminal} can also be read first, with the
motion count in \S\ref{sub:incidences-1} and the reciprocal sum in
\S\ref{sub:discriminant-1}. Section~\ref{sec:rotation-model} states its own inputs in
\S\ref{sub:rotation-model-1} for use both in Section~\ref{sec:first-box} and in
Section~\ref{sec:improvement}. The rectangle bound in \S\ref{sub:local-1} is elementary on
the first use. It needs Section~\ref{sec:rectangles} only on the second use.

The notation \(\ll,\gg,O(\cdot)\) uses absolute constants unless dependencies are
indicated or parameters have been fixed in the hypotheses. A \emph{mass} of a set of
points and an \emph{area} of a set of ordered pairs are fractions relative to the
reference \(n\) and \(n^2\). After a stated relabeling they refer to the new size. A norm
\(N\mathfrak b\) of an ideal is the absolute norm, extended multiplicatively to fractional
ideals. Orders at finite places are integer orders, positive on the maximal ideal. The
residue degree \(f\) gives residue field size \(p^f\). A common change of plane
coordinates is used only when indicated. Local coordinates for a test may be different at
every place.

\subsection{Parameters in the two applications}\label{sub:parameters}
Three estimates are used both before the first box and in the passage
to a smaller box. We record the choices here. In the right column of
each display, \(T\) denotes the parameter of the input box, before any
change in the number of points.

\begingroup
\renewcommand{\arraystretch}{1.2}
\medskip
\noindent\emph{Entropy.}
In Proposition~\ref{thm:graphs}, \(A\) measures the cost of the probability
law on comparisons in \S\ref{sub:incidences-2}, and \(r\) counts blocks of
embeddings. The contradiction uses \(A+\log V=o(r)\).
\[
\begin{array}{lcc}
  &\text{Section~\ref{sec:degree}} & \text{Section~\ref{sec:box-degree}}\\ \hline
 Q & W & T\\
 V & L^{0.08} & T^{41}\\
 A & O(W) & O(\log T)
\end{array}
\]
In the first application we construct the coordinates. In the second
we already have them, and the cost bound follows from
Proposition~\ref{thm:rectangles}.

\medskip
\noindent\emph{Residues.}
The hypothesis of \S\ref{sub:local-1} is a comparison count greater
than \(n^3LS^{-0.60}\) on the nonzero segments in a union of at most
\(\exp(H^{20})\) disjoint rectangles, provided those segments have
area at least \(S^{-0.02}\).
\[
\begin{array}{lcc}
  &\text{Section~\ref{sec:first-doubling}} & \text{Section~\ref{sec:box-differences}}\\ \hline
 S & L & T^{10^8}\\
 H & L^{0.005} & T^{10}\\
 \text{Source of count} &\text{Cauchy--Schwarz}&\text{Proposition~\ref{thm:rectangles}}
\end{array}
\]
The resulting bounds on the size of the difference set after deletions
are \(n\exp(L^\theta)\) and \(n\exp(T^\xi)\) for arbitrarily small fixed
positive \(\theta,\xi\), respectively.

\medskip
\noindent\emph{Rotations.}
In Proposition~\ref{thm:rotation-model} the degree is \(R^{o(1)}\)
and the density parameter \(\omega\) of the selected pairs must satisfy
\(\omega\sqrt L\ge R^{0.4}\). The output parameter is \(R^{20}\)
before adjusting the volume for the size of the retained set.
\[
\begin{array}{lcc}
 &\text{Section~\ref{sec:first-box}}&\text{Section~\ref{sec:improvement}}\\ \hline
 R & L^{\delta/100} & (2T)^{1/10000}\\
 \text{Number retained} & \gg_\delta n & n(1-O(R^{-0.03}))
\end{array}
\]
The first application gives Assertion~\ref{assertion:B}. In the second
we use the product \(\omega_*\) of \S\ref{sub:improvement-1} as the
density parameter. Including the deletions made in
Section~\ref{sec:box-differences} gives the loss of
\(O(n/(\log T)^4)\) in Assertion~\ref{assertion:C}.
\endgroup

\clearpage
\part{From the plane to a field}

\section{Counts and laws of equal-length comparisons}\label{sec:incidences}

For an \(n\)-point set \(P\) a segment is an ordered pair of distinct points. A comparison
\((x,y,x',y')\) is an ordered pair of segments of equal length. Its \textbf{direct motion}
is the unique \(g(z)=uz+t\), \(|u|=1\), sending \(x\) to \(x'\) and \(y\) to \(y'\).
Swapping the two target points changes the multiplier to \(-u\). A match of \(g\) is a
pair \(a=(x,gx)\in P^2\). Write
\[
  S_g=\{(x,gx):x,gx\in P\},\qquad k_g=|S_g|.
\]
A direct motion and two distinct matches \(a,b\) in order specify a comparison uniquely.
We also use the inverse motion to reverse a comparison. For each fixed multiplier \(\sum_t
k_g=n^2\), even counting motions with \(k_g=1\).

\subsection{Incidence inputs}\label{sub:incidences-1}

By Guth and Katz~\cite[Proposition~2.5]{guth-katz}, the number of direct motions with
\(k_g\ge k\) is \(O(n^3/k^2)\) for \(2\le k\le n\). In particular
\begin{equation}\label{eq:incidences-1}
  \sum_{k_g\ge k} k_g\ll n^3/k,\qquad
  \sum_{l\le k_g\le h} k_g^2\ll n^3\log(2h/l)\quad(2\le l\le h\le n).
\end{equation}
Thus the sum of the squares of the segment counts by length is \(O(n^3L)\), where
\(L=\log(2n)\).

We use the range \(K_0\le k_g\le n/K_0\), called the middle range, for several
\(K_0\ge2\). For any set \(E\subseteq P^2\) of density \(\alpha\) we have
\begin{equation}\label{eq:incidences-2}
  \sum_{K_0\le k_g\le n/K_0}|E\cap S_g|^2
    \ll n^3(L\alpha^{3/2}+K_0^{-1/4}).
\end{equation}
Indeed translations cost at most \(n^3/K_0\) by the first moment. For other motions use
the Elekes--Sharir parametrization~\cite{elekes-sharir} in the form
of~\cite[\S2]{guth-katz}. The line associated with \(a=(x,x')\) has last coordinate \(s\)
and first two coordinates
\((x+x')/2+s\,i(x'-x)/2\), the center of a rotation through angle \(\theta\) taking \(x\)
to \(x'\) for \(s=\cot(\theta/2)\). The lines are distinct. For fixed \(x\) two lines with
different \(x'\) are skew, since they have different direction and cannot meet at a given
\(s\). Thus a plane contains at most \(n\) of the lines.

Put \(M=\alpha n^2\). For the \(M\) lines from \(E\), the number of points on at least
\(j\) of them is
\[
  O(M^{3/2}/j^2+nM/j^3+M/j)
\]
for \(j\) larger than an absolute constant. This follows by bounding the incidences with
\(m\) such points below by \(jm\) and above by
\(O(m^{1/2}M^{3/4}+m^{2/3}M^{1/3}\min(n,M)^{1/3}+m+M)\), by the Guth--Katz incidence bound
as stated by Sharir and Solomon~\cite[Theorem~1]{sharir-solomon}. For the precise
absolute-constant version used here we include a derivation in \S\ref{sub:incidences-6}.
For \(j\) dyadic above \(K_0^{1/4}\) up to \(n/K_0\), weight by \(O(j^2)\) and sum. This
gives the right side of~\eqref{eq:incidences-2}. For smaller counts \(|S_g\cap E|\le C
K_0^{1/4}\), bound their squares by \(C K_0^{1/4}k_g\) and use~\eqref{eq:incidences-1}.
This proves~\eqref{eq:incidences-2}, with a change of absolute constant for cutoffs.

A consequence used below for nonnegative weights \(w\le B\) on \(P^2\) is
\begin{equation}\label{eq:incidences-3}
  \frac{1}{n^3 L}\sum_{g\ \mathrm{middle}}
                    \left(\sum_{a\in S_g} w(a)\right)^2
  \ll (1+H)^2\left[\left(n^{-2}\sum w^{4/3}\right)^{3/2}
                                 +B^2(K_0^{-1/4}+e^{-2H})\right]
\end{equation}
for \(H\ge1\). Split at dyadic levels from \(B\) through \(B e^{-H}\), bounding the
remaining weights by \(B e^{-H}\). On each level of upper endpoint \(b\) and density
\(\alpha\) one has \(b^2\alpha^{3/2}\le4(n^{-2}\sum w^{4/3})^{3/2}\).
Apply~\eqref{eq:incidences-2} on each level,~\eqref{eq:incidences-1} on the remainder, and
the triangle inequality in \(\ell^2(g)\).

\subsection{Probability estimates}\label{sub:incidences-2}

For the first application use the law \(\Pi_0\) obtained by choosing a uniform segment,
then an independent uniform segment conditional on its length. Write \(m_\ell\) for the
number at length \(\ell\), \(m=n(n-1)\). Each comparison of that length has probability
\(1/(m m_\ell)\). Thus
\[
  \sum \Pi_0(x,y,x',y')^2=D(P)/m^2 .
\]
Each single segment is uniform, and a set of fraction \(\rho\) of the segments contains
both segments with probability at least \(\rho^2\), by Jensen after conditioning on
length. The law is invariant under interchanging the two segments or reversing either
segment. For \(D(P)\le n/\sqrt L\), the probability of a set of \(N\) comparisons is
\(O((N/(n^3\sqrt L))^{1/2})\) by Cauchy--Schwarz.

For an entropy estimate take \(K_0=\exp(L^{0.15})\). Let \(\Pi\) be \textbf{any}
probability law on comparisons supported in the middle range and satisfying
\begin{equation}\label{eq:incidences-4}
  \sum\Pi(x,y,x',y')^2\le e^{A}/(n^3L),\quad
        1\le A=o(L^{0.15}).
\end{equation}
For example conditioning \(\Pi_0\) above on an event of probability at least \(1/2\)
forcing this range gives~\eqref{eq:incidences-4} with \(A=O(\log L)\). Write \(G\) for the
random motion, \(a=(x,x')\), \(b=(y,y')\). For any fixed set \(S\subseteq P\) containing
the occurring endpoints let \(S_g^*=S_g\cap S^2\), \(k_g^*=|S_g^*|\), and \(m_g\) be the
uniform law on \(S_g^*\) for occurring motions.

Use \(D_\mathrm{KL}(p\Vert q)=\int\log(dp/dq)\,dp\), also for \(q\) of arbitrary positive
finite mass. For probability \(p\) this is at least \(-\log\|q\|\). Write \(H\) for
discrete entropy, \(h\) for differential entropy and \(I\) for mutual information. We use
the standard chain rules, monotonicity under applying a common probability kernel, and
Pinsker's inequality. Under~\eqref{eq:incidences-4} we have
\begin{equation}\label{eq:incidences-5}
  \begin{aligned}
  &\mathbb E\log\frac{\Pi(G)}{(k_G^*)^2/(n^3 L)}
                     \le A,\qquad
    \mathbb E_G D_\mathrm{KL}\big(\Pi(a,b\mid G)\Vert m_G\times m_G\big)
                     \le A+O(1),\\
  &I(x;x')\le D_\mathrm{KL}(\Pi(a)\Vert\mathrm{Unif}(P^2))=O(A).
  \end{aligned}
\end{equation}
The sum of the first two left sides is at most \(A\) by~\eqref{eq:incidences-4} and
Jensen's inequality applied to the log of the probability times \(n^3 L\). The first is at
least \(-O(1)\) by~\eqref{eq:incidences-1}. For the last line, if \(|E|=\alpha n^2\), the
number of comparisons in the middle range with \(a\in E\) is at most \(\sum_g k_g |S_g\cap
E|\) there. By Cauchy--Schwarz and~\eqref{eq:incidences-1}--\eqref{eq:incidences-2}, this
is \(O(n^3L(\alpha^{3/4}+K_0^{-1/8}))\). Cauchy--Schwarz again
with~\eqref{eq:incidences-4} gives
\[
  \Pi(a\in E)\ll e^{A/2}(\alpha^{3/8}+K_0^{-1/16}).
\]
For the set where \(\log(n^2\Pi(a))\ge s\) take \(\alpha\le e^{-s}\). Integration of this
tail up to \(2L\), using the trivial bound one for small \(s\), gives \(O(A)\). This
proves~\eqref{eq:incidences-5}.

\subsection{Marked parts}\label{sub:incidences-3}

Here and below an estimate for comparisons with marked \textbf{first} match applies also
to the second, by reversing both segments. For a family of comparisons suppose we have
\(J_1\) partitions of subsets of \(P^2\), each part of size at most \(\lambda n^2\). For
each motion mark at most \(J_2\) parts per partition. Count only comparisons whose first
match belongs to a marked part for their motion. The number of these comparisons is
\begin{equation}\label{eq:incidences-6}
  \ll n^3\big(\log(2J)+J^{3/2}\lambda^{1/4} L\big),
               \qquad J=\max(1,J_1,J_2).
\end{equation}
More precisely their count for \(k\le k_g<2k\), \(k\ge2\), omitting translations, is at
most
\begin{equation}\label{eq:incidences-7}
  C n^3 J_1\big(J_2^{1/2}\lambda^{1/4}
               +J_2^{2/3}/k^{1/3}+J_2/k+k/n\big).
\end{equation}
For one partition let \(M_i\) be the sizes of its parts and \(N_i\) the numbers of motions
in the range marking each part. Then \(\sum M_i\le n^2,\ \sum M_i^{3/2}\le\sqrt\lambda\,
n^3,\ \sum N_i\ll J_2 n^3/k^2\). Apply the point-line theorem of \S\ref{sub:incidences-1}
between the \(N_i\) motion points and the \(M_i\) lines. Each incidence allows at most
\(2k\) second matches. Summing by Cauchy--Schwarz and Hölder
proves~\eqref{eq:incidences-7}. Sum this estimate over dyadic \(J^6\le k\le n/J^2\) and
use~\eqref{eq:incidences-1} on the other ranges, of which there are \(O(\log(2J))\), even
if the middle is empty. Translations cost at most \(n^3\) by their first moment. This
proves~\eqref{eq:incidences-6}.

For just one partition and one marked part per motion,~\eqref{eq:incidences-2} gives the
following useful improvement for the \textbf{square} of the number \(l_g\) of matches in
the marked part, namely
\begin{equation}\label{eq:incidences-8}
  \sum_{K_0\le k_g\le n/K_0} l_g^2
        \ll n^3(L\sqrt\lambda+K_0^{-1/4}).
\end{equation}
Indeed count incidences with at least \(K_0^{1/4}\) lines in a part by the proof
of~\eqref{eq:incidences-2}, summing the contributions \textbf{before} discarding their
dependence on \(M_i\). The terms are \(O(L M_i^{3/2}+nM_i K_0^{-1/4}+M_i n/K_0)\). For the
smaller counts use \(l_g^2\le C K_0^{1/4} k_g\) once per motion. The same proof allows a
bounded number of marked parts with a constant loss.

\subsection{A partition within each pair of parent cells}\label{sub:incidences-4}

We will also need a form of~\eqref{eq:incidences-8} for parents of very different sizes.
Take disjoint source cells and disjoint target cells in \(P\), of respective masses
\(\alpha_i,\beta_j\) in units of \(n\). There are at most \(R\) source cells. In each
product \((i,j)\) partition its potential matches into parts of size \(\le\lambda
n^2\alpha_i\beta_j\). For a family of motions with \(K_0\le k_g\le n/K_0\), suppose that
the matches we wish to count
\begin{itemize}
\item give a relation between the source and target cells of maximum degree at most \(b\)
in both directions at each motion,
\item meet at most \(b\) parts in each product at each motion.
\end{itemize}

If \(b\) is fixed, \(R\le K_0^{0.1}\) and \(L\le K_0^{0.01}\), for the number \(l_g\) of
these matches we have
\begin{equation}\label{eq:incidences-9}
  \sum_g l_g^2\ll_b n^3(L\sqrt\lambda+K_0^{-1/4}).
\end{equation}
Translations again cost \(O(n^3/K_0)\). Cell pairs with fewer than \(K_0^{1/2}\) counted
matches in one motion contribute at most \(bR K_0^{1/2}\le b K_0^{-0.4} k_g\) matches
there. Use~\eqref{eq:incidences-1} on their squared totals. For the others, writing
\(l_g(i,j)\) for these counts, Cauchy--Schwarz bounds the square of the total at \(g\) by
\[
  b\sum_{i,j} l_g(i,j)^2/\sqrt{\alpha_i\beta_j}.
\]
One part in each such pair contains at least \(l_g(i,j)/b\) counted matches. Use the proof
of~\eqref{eq:incidences-2} on each part of size \(M\), now with plane bound
\(n\min(\alpha_i,\beta_j)\). This follows by fixing either the source or the target point
in the skew-line observation. In a dyadic range of counts at this part starting at \(h\ge
K_0^{1/2}/(2b)\), the sum of squares is
\[
  O\big(M^{3/2}+n\min(\alpha_i,\beta_j)M/h+hM\big).
\]
For large \(K_0\) this follows by solving the incidence estimate as before. For bounded
\(K_0\) the claim follows from~\eqref{eq:incidences-1} since \(L\le K_0^{0.01}\). Use
\(h\le n\min(1/K_0,\beta_j)\le n\sqrt{\beta_j/K_0}\). Summing over parts and dyadic
ranges, and dividing by \(\sqrt{\alpha_i\beta_j}\), gives
\(O_b(n^3 L(\sqrt\lambda\,\alpha_i\beta_j+K_0^{-1/2}\sqrt{\alpha_i}\beta_j))\).
The source cell count suffices to sum this bound. This proves~\eqref{eq:incidences-9}.

\subsection{The field of the configuration}\label{sub:incidences-5}

\begin{lemma}[Generation by the multipliers of rich motions]\label{thm:incidences}
Suppose \(D(P)\le n/\sqrt L\) and \(n\) large, and normalize by a direct similarity so
\(0,1\in P\). Let \(F=\mathbb Q(P)\). Then
\begin{equation}\label{eq:incidences-10}
  F=\mathbb Q\big((x'-y')/(x-y):
                 (x,y,x',y')\ \text{a comparison}\big).
\end{equation}
In particular conjugation is a nontrivial involution of \(F\). One can use just the
multipliers of motions with \(k_g\ge \exp(L^{0.2})\) in~\eqref{eq:incidences-10}.
\end{lemma}

\begin{proof}
Let \(E\subseteq F\) be any conjugation-stable subfield with \(E\ne F\). An affine
\(E\)-line \(a+bE\), \(b\ne0\), contains at most \(2D(P)\) points. Indeed otherwise place
that line at \(E\) by similarity. Every outside point is equidistant from at least three
distinct points of the line by pigeonhole. The three are noncollinear in the Euclidean
plane. Subtracting their squared-distance equations gives an invertible system of two
linear equations in the outside point and its conjugate over \(E\), forcing it into \(E\).
Thus all points would be in the original \(E\)-line, which contains \(0,1\) and hence
equals \(E\).

The number of affine \(E\)-lines containing at least \(j\ge2\) points is
\(O(n^2/j^3+n/j)\). Indeed choose \(E\)-coordinates on the finite-dimensional \(E\)-span.
Ranks over \(E\) are unchanged over \(\mathbb C\) by minors. A generic complex linear map
into \(\mathbb C^2\) keeps every pair distinct and every noncollinear triple noncollinear,
since there are only finitely many constraints. Apply the complex Szemerédi--Trotter
theorem~\cite[Corollary~1.3]{zahl}, bounding incidences by \(O((nm)^{2/3}+n+m)\) for \(m\)
lines, and use the trivial pair count for small \(j\). Therefore the fraction of segments
lying on such lines with more than \(J\) points is \(O(1/J+D(P)/n)\), by summation in
dyadic ranges.

For any first segment, there are at most \(nJ\) second segments outside those rich lines
whose multiplier belongs to \(E\). The displacement must have the same \(E\)-direction, so
fixing its first point determines its line. Take \(J=L^{0.1}\). For the field generated by
the indicated rich-motion multipliers, conjugation stability follows by inversion. If this
field were proper, the comparisons among the remaining segments would cost at most \(n^3
J+O(n^3 L^{0.2})\), by~\eqref{eq:incidences-1} for the other motions. Cauchy--Schwarz
gives \(\gg n^4/D(P)\ge n^3\sqrt L\), impossible. This proves both assertions
of~\eqref{eq:incidences-10}. A collinear set has \(D(P)\ge n-1\), so \(F\) is not real.
\end{proof}

In particular, for any two distinct embeddings \(\sigma_i,\sigma_j:F\to\mathbb C\),
unit-modulus elements on which they agree generate a proper conjugation-stable subfield.
After omitting \(O(n^2 L^{-0.1})\) segments for this pair of embeddings, the number of
comparisons among the others with \(\sigma_i(u)=\sigma_j(u)\) is at most \(n^3 L^{0.1}\),
by the same argument. This last statement concerns all motion multiplicities.

\subsection{The point-line bound with an arbitrary plane cap}\label{sub:incidences-6}

Here is a derivation to specify the uniform constants in
\S\S\ref{sub:incidences-1}--\ref{sub:incidences-4} and Section~\ref{sec:two-motions}. For
\(M\) distinct lines in real three-space, at most \(s\) per plane, the number of points on
at least \(j\) lines is
\begin{equation}\label{eq:incidences-11}
  O\big(M^{3/2}/j^2+Ms/j^3+M/j\big),\qquad j\ge 12.
\end{equation}
We use the planar Szemerédi--Trotter theorem~\cite{st}, which gives
\(O(m^{2/3}N^{2/3}+m+N)\) incidences of \(m\) points with \(N\) lines and
\(O(N^2/j^3+N/j)\) points incident to \(j\) or more lines, \(j\ge2\). The latter follows
by solving for the point count and using the pair bound for small \(j\). Both estimates
apply in three dimensions by a generic projection preserving the desired incidences and
distinctness on finite sets. This already gives~\eqref{eq:incidences-11} when \(j>\sqrt
M\).

For \(12\le j\le\sqrt M\), put \(D=\lceil\sqrt M/j\rceil\). By Guth's partitioning theorem
for varieties~\cite[Theorem~0.3]{guth}, some nonzero polynomial \(F\) of degree at most
\(D\) has each component of the complement of its zero set meeting \(O(M/D^2)\) lines. The
sum of these line counts is at most \((D+1)M\) by restriction to each line. Thus the
planar estimate in each component bounds the total number of the indicated points there by
\[
  O(M^2/(Dj^3)+DM/j)=O(M^{3/2}/j^2).
\]

At an incident pair \((x,\ell)\) on the zero set, let \(m_x\) be the order of vanishing of
\(F\) at \(x\), and \(m_\ell\) the minimum of these orders on the whole line, possibly
zero. For each \(\ell\), \(m_x>m_\ell\) occurs at most \(D\) times, by restricting a
partial derivative of order \(m_\ell\) that does not vanish identically on the line. This
costs \(O(DM)\) incidences. Choose one vector \(v\) so that \(F_t=\partial_v^{t-1}F\) has
nonzero gradient at every point \(x\) under consideration with \(m_x=t\ge1\). This is
possible by the nonzero homogeneous term of degree \(t\) and finiteness of the point set.
At \(x\), all lines with \(m_\ell=t=m_x\) lie on \(F_t=0\), hence in its tangent plane at
\(x\).

If there are at least three such lines, the Hessian quadratic form of \(F_t\) vanishes on
their directions and hence on the whole tangent plane, since it is a binary quadratic form
there. Thus for each of the lines the derivative of the normal \(\nabla F_t\) along the
line at \(x\) is parallel to the normal, by polarization. Fix \(\ell\) with
\(m_\ell=t\ge1\) and write \(N\) for \(\nabla F_t\) on this line in an affine parameter.
The polynomial vector \(N\times N'\) vanishes at every such incidence. Unless identically
zero this accounts for at most \(2D\) incidences per line. Otherwise, wherever \(N\ne0\),
its direction is constant, since the ratios to any nonzero component have zero derivative
as rational functions. Assign this line to the unique plane through it with that normal if
\(N\) is not identically zero.

Consequently, outside \(O(DM/j)\) points with at least \(j/4\) incidences lost in either
of the two counts, a point of multiplicity at least \(j\) has at least \(j/2\) incident
lines assigned to one and the same plane, its tangent plane above. Indeed after the first
count there are at least three lines with the required orders. Sum the planar estimate
separately on the lines assigned to each plane. They total at most \(M\), and number at
most \(s\) in each plane. This gives \(O(Ms/j^3+M/j)\) points,
proving~\eqref{eq:incidences-11}.

To deduce the full incidence bound of \S\ref{sub:incidences-1}, points of multiplicity
\(>\sqrt M\) among any \(m\) given points number \(O(\sqrt M)\) by planar projection for
\(M\ge4\), and contribute \(O(M)\) by the planar incidence bound. Below this range
\(M/j\le M^{3/2}/j^2\). Sum the minimum of \(m\) and~\eqref{eq:incidences-11} over integer
\(12\le j\le\sqrt M\), adding \(O(m)\) for small \(j\). The estimate
\(\sum_{j\ge1}\min(m,A/j^p)\ll_p m^{1-1/p} A^{1/p}\) for \(p>1\) gives
\(O(m^{1/2}M^{3/4}+m^{2/3}M^{1/3}s^{1/3}+m+M)\), as required. Bounded \(M\) is immediate.

\section{Entropy at an intersection of two affine planes}\label{sec:planes}

This section treats one block of real dimension 4 or 8. We give the single-block argument
separately, including its compactness step. All continuous entropies are for Lebesgue
measure in real coordinates, with natural logs.

Let \(\mathbb K=\mathbb R\) or \(\mathbb C\), \(\beta=1\) or \(2\) respectively, and
\(V=\mathbb K^{2\times2}\). For a direction \(u\in\mathbb P^1(\mathbb K)\) use a unit
representative, and write \(n_u\) for a unit vector perpendicular to it (Hermitian
metric). Representatives may be taken measurably and chosen continuously on local charts.
Write
\[
  L_u=\{u x:x\in\mathbb K^{1\times2}\},\qquad
          k(u,v)=|\det[u,v]|^{2\beta}.
\]
Then \(k\) is the absolute real determinant of \(Y\mapsto(n_u^*Y,n_v^*Y)\). We use two
complementary orthogonal projections onto spaces of real dimension \(2\beta\), called
endpoints. One example is
\[
  X=(Y_{11},Y_{22}),\qquad C=(Y_{21},Y_{12}).
\]
In this example both endpoint projections have the same absolute real determinant
\(|u_1u_2|^\beta\) on \(L_u\).

Let \(U\) have finite support on the projective line, \(Y\in V\) have, given each
direction, a nondegenerate finite Gaussian mixture law. Write \(f\) for its density,
\(\pi_y\) for the conditional direction law given \(Y=y\), \(G=(U,n_U^*Y)\), and
\[
  s=h(U^*Y\mid G),\qquad I=I(X;C).
\]
The notation \(U^*Y\) uses the chosen representative. Assume that on \(L_U\) both endpoint
projections have absolute real determinant \(\ge e^{-M}\) almost surely. The projections
may vary along a sequence. We will let \(D\to\infty\), \(M=o(D)\). Here \(D\) is a
truncation parameter, unrelated to the distance count.

For a compactly supported nonnegative Lipschitz function \(w\) on \(V\), positive in a
neighborhood of 0 and normalized by \(\int w^{4/3}=1\), put
\[
  \rho_u(b)=\int w(ux+n_u b)\,dx,\qquad
                   c_u(w)=\int \rho_u(b)^2\,db.
\]
Let \(\mathcal W_j\) be increasing finite nonempty lists of these weights, with the
approximation property in \S\ref{sub:planes-1}. Define
\[
  A_{j,D}(\pi)=
  \max_{\substack{B\in\mathrm{SL}_2(\mathbb K),\
                     \|B\|\le e^{10D}\\ w\in\mathcal W_j}}
              \int\log c_u(w(B\,\cdot))\,d\pi(u).
\]
These are maxima of continuous functions on compact sets. Finite nets give measurable
choices with arbitrarily small additive error.

\begin{proposition}[The single-block inequality]\label{thm:planes}
Uniformly in the stated laws, as \(j,D\to\infty,\ M=o(D)\),
\begin{equation}\label{eq:planes-1}
  2s-h(Y)\le 2\int A_{j,D}(\pi_y) f(y)\,dy+ I+o(1).
\end{equation}
Moreover no sequence with \(I\to0\) can satisfy the reverse inequality up to \(o(1)\). In
particular one may sum~\eqref{eq:planes-1} over many blocks or average over auxiliary
conditioning. If the average of \(I\) is \(o(1)\), the average slack cannot tend to zero.
Indeed otherwise, by adding the uniform \(o(1)\) error to make the slack nonnegative, we
could select one law per index with both quantities tending to zero.
\end{proposition}

Here is the proof strategy. Given \(Y=y\), we try to draw two directions with the same
marginal \(\pi_y\), paying a high cost for routing mass through a pair with small
determinant \(k\). We allow a small amount of unpaired mass and pay a separate penalty for
it. The dual variables of this finite optimization give a change of coordinates \(B\) and
a test function in the definition of \(A_{j,D}\). The reason for using two directions is
that the two graph labels then recover \(y\), with Jacobian \(k\). The entropy inequality
will follow by comparing their joint law with a product law. This part of the proof
occupies \S\S\ref{sub:planes-1}--\ref{sub:planes-3}.

Two independence statements would follow from near equality and \(I\to0\). One concerns
the two graph labels, the other the two endpoints. In \S\ref{sub:planes-4} we choose left
and right coordinates on the matrix space to pass to a limit preserving both. In
\S\ref{sub:planes-5} we show that the first independence statement, together with the
directional law forced by near equality, determines the density of the limit up to an
affine change. The resulting density contradicts the second independence statement.

\subsection{A family of test functions}\label{sub:planes-1}

The change of variables on \(V\) by left multiplication by \(B\) preserves volume, and on
\(L_u\) its volume factor is \(\|Bu\|^{2\beta}\). Thus, with \(Bu\) standing for its
projective direction in subscripts,
\begin{equation}\label{eq:planes-2}
  c_u(w(B\,\cdot))= \|Bu\|^{-2\beta} c_{Bu}(w).
\end{equation}
Use the unnormalized test \(w_0(Y)=\det(1+Y^*Y)^{-3\beta/2}\). Put
\[
  A_t=\int_{\mathbb K^2}(1+|x|^2)^{-t}dx
              =\pi^\beta\Gamma(t-\beta)/\Gamma(t)\qquad(t>\beta).
\]
Here \(\pi\) in \(\pi^\beta\) denotes the circle constant. Integrating one row by the
rank-one determinant formula gives
\[
  \int w_0^{4/3}=A_{2\beta}A_{3\beta/2},\quad
  \rho_{0,u}(b)= A_{3\beta/2}(1+|b|^2)^{-\beta},\qquad
  c_u(w_0/\|w_0\|_{4/3})=\sqrt{A_{3\beta/2}/A_{2\beta}}=\sqrt{\beta+1}.
\]
In the first identity one integrates the row with exponent \(2\beta\), leaving exponent
\(3\beta/2\) in the other row. The computations do not depend on \(u\) by invariance under
left unitary or orthogonal transformations.

Here is a precise choice of the lists. Fix smooth cutoffs \(\chi_N\) between zero and one,
one on the ball of radius \(N\) and zero outside the ball of radius \(2N\), radial in the
Frobenius norm. Use integers \(N\to\infty\). On each open ball of positive integer radius
fix a countable set of real smooth functions supported compactly inside it, uniformly
dense among all such functions. Take the following countable family and normalize each
member in \(L^{4/3}\).
\begin{itemize}
\item Include \(\chi_N w_0\) for every \(N\).
\item For each function \(\phi\) chosen on the ball of radius \(m\), and each rational
\(t\) with \(|t\phi|\le w_0/2\), include \(\chi_N w_0+t\phi\) for \textbf{every} \(N\ge
m\).
\end{itemize}

Take \(\mathcal W_j\) to be increasing finite initial segments exhausting the family,
starting with one unperturbed test. Write
\[
  R_j(\nu)=\max_{w\in\mathcal W_j}\int\log c_u(w)\,d\nu(u)
                                           -\tfrac12\log(\beta+1).
\]
Then \(R_j\ge-o_j(1)\) uniformly. Also if \(j\to\infty\) and \(R_j(\nu_j)\to0\), the
measures \(\nu_j\) converge weakly to uniform projective measure.

To prove these facts, first note that the row integrals of \((1-\chi_N)w_0\) tend to zero
in \(L^2\) uniformly in the direction, by invariance and domination. Thus \(c_u\)
converges uniformly under truncation even for any fixed allowed perturbation, by the
triangle inequality before squaring and convergence of the normalizations. The unperturbed
tests give the claimed uniform lower bound on \(R_j\). Pass now to any subsequential weak
limit \(\nu\) of \(\nu_j\) under the assumption \(R_j(\nu_j)\to0\). Every fixed test in
the family has integral of \(\log c_u\) against \(\nu\) at most \(\tfrac12\log(\beta+1)\)
by continuity. Send \(N\) to infinity for a fixed \(\phi,t\), using uniform convergence
and the positive lower bound from \(|t\phi|\le w_0/2\). This proves that the functional
\[
  w\ \longmapsto\ \int\log c_u(w/\|w\|_{4/3})\,d\nu(u)
\]
does not increase from \(w_0\) to \(w_0+t\phi\). Taking \(t\) to zero from both sides, the
first variation at \(w_0\) vanishes for each chosen \(\phi\), hence for all compactly
supported smooth perturbations by uniform approximation on fixed supports. Differentiating
the square of the row integral and the normalization gives, pointwise by continuity,
\begin{equation}\label{eq:planes-3}
  \int(1+|n_u^*Y|^2)^{-\beta}d\nu(u)
                        =\det(1+Y^*Y)^{-\beta/2}.
\end{equation}
For example, in the direction of an additive perturbation \(w_0+t\phi\), half of the
derivative before imposing stationarity is
\[
  \int_V\phi(Y)
  \left(\int\frac{\rho_{0,u}(n_u^*Y)}{c_u(w_0)}\,d\nu(u)
        -\frac{w_0(Y)^{1/3}}{\int w_0^{4/3}}\right)\,dY.
\]
The constants cancel in~\eqref{eq:planes-3} by the evaluated integrals. The constant can
also be fixed by \(Y=0\). Taking \(Y\) of rank one with first column \(\sqrt t\,v\),
second zero, determines all moments of \(|n_u^*v|^2\) for each unit \(v\) by the Taylor
series at zero. These moments are invariant under varying \(v\), and equal those for
uniform projective measure by averaging \(v\). To see uniqueness, the traceless Hermitian
(real symmetric when \(\beta=1\)) matrices \(u u^*-\tfrac12\mathrm{Id}\) form an entire
sphere in a real space of dimension \(\beta+1\). The moments just obtained are moments of
all real linear projections of this sphere up to scaling and translation. Polarization and
polynomial approximation give uniqueness.

\subsection{Pairing two directions}\label{sub:planes-2}

For any finite probability \(\pi\) on the projective line use the symmetric subprobability
\(\gamma\) on pairs of directions from the following construction. Its two marginals \(r\)
satisfy \(r\le\pi\). Let \(m=\|\gamma\|,\ \delta=1-m\). The functional to maximize is
\[
  \mathcal E=\int\log\frac{k\,d\pi\,d\pi}{d\gamma}\,d\gamma
                                                 +m-1-2D\delta .
\]
Use zero mass where \(k=0\). We claim
\begin{equation}\label{eq:planes-4}
  \max\mathcal E
       =\min_{a(u)>0,\ \log a(u)\le D}
        \left\{\int a(u)a(v)k(u,v)d\pi(u)d\pi(v)-1-2\int\log a\,d\pi\right\}.
\end{equation}
In fact the minimum exists by the upper cap and divergence as any positive-mass coordinate
tends to zero. The derivative in \(\log a(u)\) ensures that
\[
  d\gamma=a(u)a(v)k(u,v)d\pi(u)d\pi(v)
\]
has the required marginals, with each strictly unsaturated component at the upper cap.
This gives equality by substitution. The opposite inequality follows from
\(x\log(y/x)+x\le y\) and the cap. These choices may be made measurably. For example on a
fixed positive support minimize on boxes \([-l,D]\) in log coordinates, adding a strictly
convex quadratic of coefficient \(1/l\) and passing to the limit. The minimizers are
continuous in the positive masses, and converge to the minimum-norm unrestricted minimizer
by compactness on bounded sublevel sets for each \(\pi\).

Add a measure of mass \(e^{-3D}\) uniform on directions to \(a\pi\) to form \(\xi\).
Minimize
\[
  b=\int\|Bu\|^{2\beta}d\xi(u)
\]
over determinant-one matrices, using the positive definite representative by polar
decomposition. The added part gives coercivity, and \(b\le e^D+e^{-3D}\) by the identity
test. Thus \(\|B\|\le e^{10D}\) for large \(D\). These choices can again be made
measurably, for instance by uniqueness of the positive minimizer. For that uniqueness,
between any two minimizers use left multiplication of the first by \(e^{tH}\) where \(H\)
is traceless Hermitian and at \(t=1\) the second is reached up to a left orthogonal or
unitary. The integrals are strictly convex in \(t\) if \(H\ne0\), by diagonalization and
the uniform part. The positive representative then depends continuously on the weighted
masses, by compactness. The first variation says that the image \(\nu\) of
\(\|Bu\|^{2\beta}\xi/b\) on directions \(Bu\) has mean projector \(\tfrac12\mathrm{Id}\).
It follows that
\[
  \int k\,d\nu d\nu\ \ge\ \frac1{\beta+1}.
\]
Indeed in the sphere coordinates \(p\) of \S\ref{sub:planes-1} normalized to unit length,
\(k=((1-p\cdot q)/2)^\beta\). The first moment vanishes, and for \(\beta=2\) the squared
scalar product has mean at least \(1/3\) by the trace inequality for the second moment
matrix.

Set \(b_0=\int a(u)\|Bu\|^{2\beta}d\pi(u)>0\) and
\[
  \mathcal J=\log b_0-\int\log(a(u)\|Bu\|^{2\beta})\,d\pi(u)
                                              \ \ge 0.
\]
Because \(k(Bu,Bv)=k(u,v)/(\|Bu\|^{2\beta}\|Bv\|^{2\beta})\), we have
\[
  m+O(e^{-2D})= b^2\int k\,d\nu d\nu\ge b_0^2/(\beta+1).
\]
Here the error is from the added mass before changing variables. Write
\(t=b_0^2/(\beta+1)\). Substitution into~\eqref{eq:planes-4} yields
\begin{equation}\label{eq:planes-5}
  \mathcal E\ \ge\ -\log(\beta+1)+4\beta\int\log\|Bu\|d\pi(u)
                           +2\mathcal J +t-1-\log t-O(e^{-2D}).
\end{equation}
Also~\eqref{eq:planes-2} gives
\begin{equation}\label{eq:planes-6}
  2A_{j,D}(\pi)\ge
  \log(\beta+1)-4\beta\int\log\|Bu\|d\pi(u)+2R_j(B_*\pi),
\end{equation}
with \(B_*\) denoting pushforward on directions. In particular \(\mathcal
E+2A_{j,D}\ge-o(1)\). If the sum tends to zero along a sequence, the three nonnegative or
asymptotically nonnegative terms on the right of~\eqref{eq:planes-5}--\eqref{eq:planes-6}
tend to zero. Then \(B_*\pi\) tends weakly to uniform projective measure and the
pushforward of \(\gamma\) by \(B\) in both variables tends to the law
\begin{equation}\label{eq:planes-7}
  (\beta+1) k(u,v)\,d\omega(u)d\omega(v)
\end{equation}
where \(\omega\) denotes uniform projective measure. In fact the normalized weight
\(a(u)\|Bu\|^{2\beta}/b_0\) changes \(\pi\) by vanishing total variation since \(\mathcal
J\) is the relative entropy in the reverse direction. Also \(t\to1\). The formula for
\(\gamma\) and continuity of \(k\) now give the assertion.

\subsection{From the coupling to graph entropy}\label{sub:planes-3}

Apply \S\ref{sub:planes-2} to \(\pi_y\). In this section \(\delta\) without an argument
denotes the integrated missing mass. Push the measure
\[
  f(y)dy\,d\gamma_y(u,v)
\]
to the ordered pair of graph labels \((u,n_u^*y),(v,n_v^*y)\), writing \(Q\) for the
result and \(P\) for the law of \(G\). Write \(p(u,b)\) for the density of \(P\) with
counting measure in \(u\). Put \(q(y,u)=f(y)\pi_y(u)\) and \(l(y,u)=q(y,u)-f(y)r_y(u)\).
We have
\begin{equation}\label{eq:planes-8}
  \begin{aligned}
  2s-h(Y)={}&-\int \mathcal E_y f(y)\,dy-(2D+1)\delta
              -\int\log\frac{dQ}{d(P\times P)}\,dQ\\
            &+\sum_u\int l(y,u)
                     \log\frac{p(u,n_u^*y)^2}{f(y)\pi_y(u)^2}\,dy .
  \end{aligned}
\end{equation}
For the calculation, put \(p_u=p(u,n_u^*y)\). In orthogonal coordinates the conditional
density for the tangent variable is \(q(y,u)/p_u\). Thus \(2s-h(Y)\) is the integral
against \(q(y,u)\) of
\[
  2\log(p_u/q(y,u))+\log f(y)
   =\log\frac{p_u^2}{f(y)\pi_y(u)^2}.
\]
At the two offsets the density of \(Q\) is \(f(y)\gamma_y(u,v)/k(u,v)\). On the paired
part, by symmetry it suffices to integrate
\[
  \log\frac{p_u p_v}{f\pi_y(u)\pi_y(v)}
    =-\log\frac{f\gamma_y(u,v)}{k(u,v)p_u p_v}
     -\log\frac{k(u,v)\pi_y(u)\pi_y(v)}{\gamma_y(u,v)}
\]
against \(f\gamma_y\). This gives the first line of~\eqref{eq:planes-8}, including the
subtraction of the unpaired-mass penalty since \(\mathcal E_y\) already contains that
penalty with a minus sign. All changes of variables have nonzero determinant on the
support of the coupling. The finite mixtures give finite entropies and log moments here,
with no uniform magnitude restriction needed.

The last line of~\eqref{eq:planes-8} is at most
\begin{equation}\label{eq:planes-9}
  2M\delta+2\delta\log(1/\delta)+I+H_2(\delta),
\end{equation}
where \(H_2\) denotes binary entropy. To see this, split the law into the two parts
\(l,q-l\), and for \(\delta>0\) denote the normalized first part by the subscript \(l\).
The integral of \(2\log(p/q)\) on \(l\) is at most \(2\delta(s_l+\log(1/\delta))\), by the
chain rule for relative entropy given the graph label and \(l\le q\). In detail, divided
by \(2\delta\) this integral equals \(s_l+D_\mathrm{KL}(l/\delta\Vert
q)-D_\mathrm{KL}(P_l\Vert P)\), where \(P_l\) denotes the graph-label law after the
restriction and normalization. Here \(s_l\) is the corresponding conditional tangent
entropy. On each such plane both endpoint projections have determinant at least
\(e^{-M}\), so \(2s_l\le h_l(X)+h_l(C)+2M\). The integral on \(l\) of \(\log(f_X f_C)\) is
at most \(-\delta(h_l(X)+h_l(C))\), using the original marginal densities. Finally the
integral on \(l\) of \(\log(f/(f_X f_C))\) is at most \(I+H_2(\delta)\). Indeed the
weighted sum of the two relative entropies against \(f_X f_C\) after splitting is at most
\(I+H_2(\delta)\), and on the normalized first part subtracting its relative entropy
against \(f\) only decreases it. This proves~\eqref{eq:planes-9}. All split laws of
positive mass have finite relevant entropies by domination by a constant times the
original laws, also for projections.

For \(m=1-\delta\), the relative entropy integral for \(Q\) equals \(m\log m+m
D_\mathrm{KL}(Q/m\Vert P\times P)\), with value zero at \(m=0\). In particular \(m\log
m\ge-\delta\). Hence the excess of the left side of~\eqref{eq:planes-1} over its two main
terms is at most
\[
  -\int(\mathcal E_y+2A_{j,D}(\pi_y))f(y)\,dy
  -mD_\mathrm{KL}(Q/m\Vert P\times P)
  -2(D-M)\delta+2\delta\log(1/\delta)+H_2(\delta).
\]
By~\eqref{eq:planes-5}--\eqref{eq:planes-6} the first term is at most \(o(1)\) uniformly.
The last three terms involving \(\delta\) have supremum \(o(1)\) when \(M=o(D)\), by
continuity at zero of the two entropy terms and divergence of \(D-M\). This
proves~\eqref{eq:planes-1}. In case of equality up to \(o(1)\) we thus have
\begin{equation}\label{eq:planes-10}
  \delta\to0,\qquad \|Q-P\times P\|_\mathrm{TV}\to0,\qquad
                \int(\mathcal E_y+2A_{j,D}(\pi_y)) f(y)\,dy\to0.
\end{equation}
For the middle assertion use the relative entropy after normalizing the mass of \(Q\). In
particular the conclusions at the end of \S\ref{sub:planes-2} hold in probability for a
random \(y\), with weak convergence tested in any metric for weak convergence on the
compact sphere or its square. If convergence in probability failed, on a subsequence we
could choose \(y\) witnessing failure at fixed positive tolerance while \(\mathcal
E_y+2A_{j,D}(\pi_y)\to0\), using~\eqref{eq:planes-10} and the uniform lower bound on this
sum.

\subsection{Compactness in case of near equality}\label{sub:planes-4}

Suppose~\eqref{eq:planes-10} holds along a sequence and \(I\to0\). The following
normalizations are made \emph{after} constructing the couplings. We can change the matrix
variable by
\[
  Z=A Y R+T_0,\qquad A,R\in\mathrm{GL}_2(\mathbb K).
\]
Directions transform by \(A\). Indeed if \(u'\) denotes the new direction, then
\[
  n_{u'}^* Z=(n_{u'}^* A n_u)\,(n_u^*Y) R+n_{u'}^*T_0
\]
and \(n_{u'}^* A n_u\ne0\) by invertibility. Each graph label transforms bijectively to a
graph label, so the total variation comparison in~\eqref{eq:planes-10} is unchanged. The
endpoint independence assertion is transported to a pair of complementary linear
projections with possibly changing kernels. The maps \(B_y\) of \S\ref{sub:planes-2}
become projectively \(B_y A^{-1}\), and we use their positive polar representatives
normalized to determinant one. The near-uniformity conditions on the transformed
directions are unchanged. Indeed a left isometry preserves both \(\omega\)
and~\eqref{eq:planes-7}, and one may metrize weak convergence on the compact projective
spaces by the bounded Lipschitz metric for an invariant distance. This permits even a left
isometry depending on \(y\). Here we use these conditions in the sense that the
conditional laws, \textbf{after} applying the corresponding \(B\), converge weakly in
probability to \(\omega\) and~\eqref{eq:planes-7}.

First normalize the marginal direction law by \(A\) to have mean projector tending to
\(\tfrac12\mathrm{Id}\). The largest atom is \(o(1)\) since under \(Q\) the directions are
distinct and~\eqref{eq:planes-10} bounds the sum of the squared atom masses by \(o(1)\).
For a fixed sufficiently late member of the sequence the marginal law admits the
normalization by minimizing the integral of \(\log\|A u\|\) over determinant-one \(A\). In
fact if \(\|A\|\to\infty\), pass to a limit of the contracting directions. Dividing the
integrand by \(\log\|A\|\) gives limit 1 off this limiting direction and a lower bound
\(-1\) everywhere, proving coercivity. Use the first variation as in \S\ref{sub:planes-2}.
This gives the desired mean projector, in fact exactly.

We next prove tightness in two stages. First we use just the two \emph{directions}, which
must become independent by~\eqref{eq:planes-10}. Then we use the two \emph{offsets}, whose
joint law obeys that same estimate. This order matters since the directions must first be
well distributed in order to detect escape of a matrix by looking at its offsets.

\textbf{Tightness of the changes of direction.} After the left normalization the positive
matrices \(B\) are tight in the determinant-one space. To see this, take weak limits of
their laws in a compactification, for example by recording \(B^{-1}/\|B^{-1}\|\) and
allowing rank one limits. In the interior the conditional directions in the limit are the
images of \(\omega\) and~\eqref{eq:planes-7} under \(B^{-1}\). At a rank-one boundary
matrix the conditional single direction is a point mass on its image, and the conditional
pair has both directions there. Indeed the projective maps converge uniformly off any
neighborhood of the kernel, and both limiting uniform-direction marginals give zero mass
to the kernel. These assertions about conditional limits follow by adjoining the
conditional measures after applying \(B\) to the joint weak limit. They converge in
probability to fixed measures, so the indicated pushforwards converge by the just
described continuity. This also applies when recording additional variables such as the
transformed point. Explicitly, for any such compactified variables \(T\) determined by
\(y\), record jointly \(T\), the compactified matrix and the conditional direction measure
after applying \(B\), under \(f(y)dy\). Take a convergent subsequence. The measure
coordinate of the limit is constant, equal to \(\omega\) in the single case
or~\eqref{eq:planes-7} in the pair case. Integrating a continuous test against the
recorded measure and pushing the directions back by the recorded matrix is continuous at
each such limit tuple. The only possible discontinuity in the direction variables is at a
kernel of measure zero. This identifies the joint law with \(T\) in the limit, without
taking pointwise limits of conditional distributions. The subprobability in the pair
assertion loses vanishing mass by~\eqref{eq:planes-10}.

The limiting direction pair has the product law of its two marginals
by~\eqref{eq:planes-10}. Denote the single law by \(\lambda\). At any direction \(u_0\),
the only contribution to \(\lambda(\{u_0\})\) comes from rank-one matrices with image
\(u_0\). These matrices give both directions equal to \(u_0\), so
\[
  \lambda(\{u_0\})^2
     =\Pr(u=v=u_0)
     =\Pr(\text{rank one with image }u_0)
     =\lambda(\{u_0\}).
\]
A point mass is excluded by the mean projector. Thus \(\lambda\) has no atoms. Even a
continuously distributed rank-one image would still contribute its full probability on the
diagonal. That diagonal has measure zero under \(\lambda\times\lambda\), excluding all
boundary matrices. Thus the positive matrices are tight and the limiting direction law is
atomless and equivalent to \(\omega\), since it is a mixture of interior transforms of
\(\omega\).

\textbf{Right normalization and tightness of the point.} After the left change let \(Y_1=A
Y\). For \(v\in\mathbb K^2\) let \(r(v)\) be the least radius of a ball covering
probability \(3/4\) or more of \(Y_1v\), with arbitrary center. For each probability law
in the sequence this radius is absolutely homogeneous and continuous, positive away from
zero. Continuity at zero follows from tightness and \(\|Y_1 v\|\le\|Y_1\|\|v\|\). On the
unit sphere, the distributions converge weakly as \(v\) varies, have everywhere positive
densities and assign zero mass to ball boundaries. Bounded-radius balls with mass at least
\(3/4\) have bounded centers by tightness for the individual law. This gives lower
semicontinuity, while increasing the radius of a minimizing ball gives strict excess mass
and upper semicontinuity. Choose two columns \(v_i\) with \(r(v_i)\le1\) maximizing the
modulus of their determinant. Use them as the columns of \(R\) and center each resulting
column by translation. With probability at least \(1/2\) both columns of \(Z\) have norm
at most 1. For every unit \(v\) the concentration radius of \(Zv\) is at least
\(1/\sqrt2\). Indeed replacing column \(i\) by \(Rv/r(Rv)\) gives \(|v_i'|\le r(Rv)\) for
each scalar coordinate \(v_i'\) of \(v\), by the determinant inequality.

The resulting \(Z\) are tight. Take a subsequential weak limit allowing escape to
infinity, and, in case of escape, retaining the limiting matrix direction \(Z/\|Z\|\) of
norm 1, using for example the Frobenius norm. Let \(a\ge1/2\) denote the probability of
staying finite. Conditional on the recorded variables and \(B\), an escaping matrix has
both offsets \(n_u^* Z,n_v^* Z\) escaping almost surely, since annihilation of its
limiting matrix direction holds at most at one projective direction. This uses the
conditional limits above and absolute continuity of the directional marginals. Explicitly,
\(Z\mapsto Z/(1+\|Z\|_\mathrm{F})\) records the compactified matrix, and we can use
\(t\mapsto t/(1+t)\) on offset norms. At a boundary matrix \(D_0\) with \(n_u^*D_0\ne0\)
the compactified norm extends continuously with value 1, since
\(\|n_u^*D_0\|^2=\|D_0\|_\mathrm{F}^2-\|u^*D_0\|^2\) is independent of phase. For a finite
matrix both offsets are finite. Thus the finite part of each limiting offset law has mass
\(a\), as does the jointly finite part. Independence in the limit by~\eqref{eq:planes-10},
applied to the two compactified offset norms, now gives
\[
  a^2=\Pr(\text{both offsets finite})
      =\Pr(\text{matrix finite})=a .
\]
Since \(a\ge1/2\), there is no escape of mass. This proves tightness. Finally for every
nonzero \(v\) the limiting \(Zv\) is not a constant. Otherwise a ball of radius
\(\|v\|/3\) about that constant would have probability tending to one by weak convergence,
contradicting the lower concentration-radius bound.

\textbf{The two limiting independence conditions.} Pass to a limit and write \(Z\) for the
limiting variable. The matrix \(H=B^*B\) in the limit is positive definite of determinant
one and may a priori be random given \(Z\). We have the following exact properties.
\begin{itemize}
\item Given \(Z,H\), draw \(u,v\) with density, against \(\omega\times\omega\),
\begin{equation}\label{eq:planes-11}
  (\beta+1)\,k(u,v)\,(u^*Hu)^{-2\beta}(v^*Hv)^{-2\beta}.
\end{equation}
Then \((u,n_u^*Z)\) and \((v,n_v^*Z)\) are independent and identically distributed. This
is~\eqref{eq:planes-7} and~\eqref{eq:planes-10} under the inverse projective map. The
Jacobian of \(u\mapsto Bu\) on projective directions is \(\|Bu\|^{-2\beta}\), as is seen
by polar coordinates in \(\mathbb K^2\), with phases integrated out. Indeed the inverse
image of a unit ball sector under the volume-preserving transformation \(B\) has radial
cutoff \(\|Bu\|^{-1}\) in real dimension \(2\beta\), giving this Jacobian. Multiplying the
two Jacobians by the two factors in the transformation of \(k\)
gives~\eqref{eq:planes-11}. For computing the offset vectors we can choose representatives
continuous except at one direction, a set of marginal measure zero.
\item Two linear projections of \(Z\) onto spaces of real dimension \(2\beta\) each are
independent. More precisely take the two row spaces for reading the original endpoints off
\(Z\) and use orthonormal bases on each, disregarding translations. Take subsequential
limits of these bases. Independence follows from \(I\to0\) by total variation convergence
to the products of the corresponding marginals. The limiting row spaces will be
complementary once the law of \(Z\) is shown to be absolutely continuous, since any common
row would have to be a constant random variable.
\end{itemize}

\subsection{Identifying the limiting density}\label{sub:planes-5}

The rest of the argument can be isolated as a statement about exact independence. No
regularity of the limiting point law is assumed.

\begin{lemma}[Rigidity of the limiting law]\label{thm:planes-2}
Let \(Z\in V\) be random with \(Zv\) nonconstant for each nonzero column \(v\). Let \(H\)
be a possibly dependent random positive definite Hermitian matrix of determinant one. Draw
directions as in~\eqref{eq:planes-11} conditional on \(Z,H\), and suppose the resulting
two graph labels are independent. Then up to an invertible affine change of variable the
law of \(Z\) has density proportional to \(\det(1+ZZ^*)^{-2\beta}\). In particular no two
real linear images of \(Z\), both of rank \(2\beta\), are independent.
\end{lemma}

\begin{proof}
\textbf{Absolute continuity.} We first show that the law of \(Z\) is equivalent to
Lebesgue measure. Here equivalence means mutual absolute continuity. All spaces used for
conditioning are standard Borel, and we use regular conditional probabilities. For almost
every \(u,v\), conditioning on these directions in~\eqref{eq:planes-11} weights the law of
\(Z\) by a finite, strictly positive density, after integration in \(H\). Let
\(\lambda_u\) be the conditional law of the offset in the single graph label. Independence
implies that in the coordinates \(a=n_u^*Z,b=n_v^*Z\) the law of \(Z\) is equivalent to
\(\lambda_u\times\lambda_v\). All statements about almost every direction here use
\(\omega\).

For a law \(\lambda\) on rows in \(\mathbb K^2\) let its difference span be the smallest
\(\mathbb K\)-linear subspace supporting the law of \(a-a'\) for two independent draws.
Equivalently its annihilator consists of the columns \(v_0\) for which \(a v_0\) is
constant almost surely.

Fix a typical \(u,v\) and vary a third typical direction \(w\). Write
\[
  n_w^* Z = s_w a+t_w b.
\]
Both coefficients are nonzero for almost every \(w\). The law of the left side is
equivalent to \(\lambda_w\). The law of the right side is equivalent to the one obtained
from independent \(a,b\) of laws \(\lambda_u,\lambda_v\). Thus the difference span for
\(\lambda_w\) is the sum of the spans for \(\lambda_u,\lambda_v\). Indeed a linear form
constant on that sum of independent random rows must be constant on each summand
separately. This sum of spans is the whole space, since otherwise for some \(v_0\ne0\)
both \(a v_0\) and \(b v_0\) would be constant, making \(Zv_0\) constant contrary to
\S\ref{sub:planes-4}. Therefore almost every single direction has full difference span.

We may now take \(u,v\) as above with \(\lambda_u\) of full difference span. The pair of
coordinates \(a,n_w^*Z\) has law equivalent to \(\lambda_u\times\lambda_w\). By
conditional equivalence given \(a\), the translate by \(s_w a\) of the dilation
\(t_w\lambda_v\) is equivalent to \(\lambda_w\) for \(\lambda_u\)-almost every \(a\). Thus
\(\lambda_v\) is equivalent to its translate by \((s_w/t_w)(a-a')\) for almost every
independent pair from \(\lambda_u\) and almost every \(w\). The scalar \(s_w/t_w\) has law
equivalent to Lebesgue measure on \(\mathbb K\) by projective coordinates. By Fubini, for
almost every such difference the translations giving equivalence contain almost all scalar
multiples of that difference. For measurability, absolute continuity of one probability
with respect to another can be tested by the uniform small-set criterion on a countable
algebra generating the Borel sets. Indeed every Borel set can be approximated in the sum
of the two measures by this algebra.

The translations giving equivalence form a group. Since every scalar is a difference of
two scalars in a given conull subset, the group contains \emph{all} multiples of almost
every such difference. By the full difference span it is the entire space. Thus
\(\lambda_v\) is equivalent to its convolution with a strictly positive Gaussian density
and hence to Lebesgue measure. This holds for almost every \(v\). Using the equivalence
with a product in the two offset coordinates now proves the claim about \(Z\).

\textbf{Eliminating the conditional randomness in the matrix.} Write \(F(Z)\) for this
positive density and \(p(u,b)\) for the density of a single graph label against
\(d\omega(u)db\) in the limit. Change variables to the two offsets in~\eqref{eq:planes-11}
and use independence. Cancelling \(k(u,v)\) gives for almost every \(Z,u,v\)
\begin{equation}\label{eq:planes-12}
  p(u,n_u^*Z)p(v,n_v^*Z)
      =(\beta+1)F(Z)\,
       \mathbb E\big[(u^*H u)^{-2\beta}(v^*H v)^{-2\beta}\mid Z\big].
\end{equation}
This rank-one identity makes \(H\) deterministic given \(Z\). Indeed for a typical fixed
\(Z\) choose a set of positive direction measure on which \(u\mapsto p(u,n_u^* Z)\) is
bounded above and bounded away from zero, using a countable exhaustion by such sets.
Integrate~\eqref{eq:planes-12} against products of bounded functions there. The
conditional random integrals of \((u^*H u)^{-2\beta}\) have second moment matrix of rank
one with the given deterministic proportions. Using a countable determining family and the
exhaustion shows that the random function is almost surely proportional to \(p(u,n_u^*Z)\)
a.e. in \(u\). In more detail one can fix one positive test integral of \(p\), and
subtract multiples of that test from all others so their integrals against \(p\) vanish.
The second moments of the resulting integrals vanish. To see that this argument does not
require any bound on \(H\), let \(r(u)=p(u,n_u^*Z)\) and take as tests the indicators of
sets in a countable generating algebra intersected with \(\{1/j\le r\le j\}\), for every
integer \(j\ge1\). Each second moment is finite by~\eqref{eq:planes-12} and Tonelli. The
proportionality constant given by the fixed positive test works on all these sets
simultaneously and the sets \(\{1/j\le r\le j\}\) exhaust a conull set. It follows that
two matrices \(H\) in a conditional set of full measure have proportional forms by
continuity, hence are equal by determinant one. The conditional law is therefore a point
mass.

There is consequently a positive definite Hermitian matrix \(R_Z\), real symmetric in the
real case, such that
\begin{equation}\label{eq:planes-13}
  \begin{aligned}
       u^* R_Z u &= p(u,n_u^*Z)^{-1/(2\beta)},\\
    R_Z&=((\beta+1)F(Z))^{-1/(4\beta)} H,\qquad
     F(Z)=\frac1{\beta+1}(\det R_Z)^{-2\beta}.
  \end{aligned}
\end{equation}
Define \(S_Z=(\operatorname{tr}R_Z)\mathrm{Id}-R_Z\). Then \(\det S_Z=\det R_Z\), and for
almost every unit \(n\) the value \(n^*S_Z n\) depends a.e. only on \(n^*Z\). We give the
regularity argument implying
\begin{equation}\label{eq:planes-14}
  S_Z=A_0+B_0 Z^*+Z B_0^*+Z C_0 Z^*
\end{equation}
with \(A_0,C_0\) Hermitian.

\textbf{Regularity and the form of the density.} First \(S_Z\) is locally essentially
bounded. Choose finitely many good unit vectors \(n_i\) whose forms determine any
Hermitian matrix. Take a further good unit vector \(n\) with direction distinct from all
these and a perpendicular unit vector \(v\). For almost every \(Z\) in a fixed bounded
ball, \(n^*S_{Z+vx}n=n^*S_Z n\) for almost every row \(x\) in the unit ball. The entries
of \(S_{Z+vx}\) are bounded by a constant times the maximum of the functions of
\(n_i^*(Z+vx)\) furnished by the directions \(n_i\). Since \(n_i^*v\ne0\), as \(x\) varies
uniformly those arguments range with bounded densities over a fixed bounded set. The
finitely many functions are finite almost everywhere. Thus on a positive proportion of the
rows \(x\) all these values are bounded by a fixed constant, uniformly in \(Z\) in the
ball. This bounds \(n^*S_Z n\). Taking sufficiently many such further directions proves
the local bound.

Convolve the matrix entries with a smooth compactly supported approximate identity. Each
smooth matrix function still has the dependence on \(n^*Z\) for the stated good
directions, hence all directions by continuity of translations along the corresponding
kernels. Write its argument in rows \(x,y\). For the row vector \((1,t)\), its quadratic
value is
\begin{equation}\label{eq:planes-15}
  a(x)+2\operatorname{Re}(\overline t\, b(x,y))+|t|^2 c(y)
    =a(x+t y)+2\operatorname{Re}(\overline t\,b(x+t y,0))
                                               +|t|^2 c(0).
\end{equation}
The diagonal entries depend on just one row by the coordinate directions. Compare the
second-order terms in real \(t\) at zero. We get
\[
  c(y)=\tfrac12 D^2 a(x)[y,y]+2\operatorname{Re}D b(x,0)[y]+c(0).
\]
At fixed \(x\) this is a quadratic polynomial in the real variables of \(y\). Its
quadratic part is independent of \(x\), so the real Hessian of \(a\) is constant. In
particular \(a,c\) are polynomials of degree at most two with the same quadratic part.
Over \(\mathbb C\) the same comparison with purely imaginary \(t\) gives
\[
  c(y)=\tfrac12 D^2a(x)[iy,iy]+2\operatorname{Re}(-i D b(x,0)[iy])+c(0).
\]
Thus the real quadratic part is invariant under multiplication of \(y\) by \(i\), so it is
Hermitian. Take \(C_0\) in~\eqref{eq:planes-14} to give this common quadratic part. The
two rows of \(B_0\) may be chosen independently to give the two real linear terms on the
diagonal, and \(A_0\) gives the whole value at the origin. This expression has the
required dependence on \(n^*Z\). After subtracting it,~\eqref{eq:planes-15} has \(a=c=0,\
b(0,0)=0\). The first-order terms, using both real and purely imaginary \(t\) when
complex, give \(b(x,y)=b(x,0)\). Interchanging the two rows gives \(b(x,y)=b(0,y)\), so
the remainder is zero. The finite-dimensional polynomial space is closed under
distributional convergence, proving~\eqref{eq:planes-14} a.e. for the original matrix.

Positivity almost everywhere gives nonnegative definiteness everywhere for this polynomial
matrix and \(C_0\ge0\). If \(C_0\) has a null vector, vary \(Z\) by arbitrary real
multiples of matrices whose rows belong to the left kernel. The quadratic term is
unchanged and the affine variation must vanish by positivity. This would leave the
positive density invariant in nonzero directions, impossible. We have proved \(C_0>0\), so
completing the square gives
\[
  S_Z=A_1+(Z+T_1)C_0(Z+T_1)^*,\qquad A_1\ge0.
\]
If \(A_1\) has a null vector put it first in an orthonormal basis. On bounded row sets the
determinant is \(O(|x|^2)\) in the first row \(x\) of the translated matrix.
Formula~\eqref{eq:planes-13} is then nonintegrable at \(x=0\) in dimension \(2\beta\).
Hence \(A_1>0\).

By another invertible affine change the density is proportional to
\begin{equation}\label{eq:planes-16}
  \det(1+Z Z^*)^{-2\beta}.
\end{equation}
Suppose two real linear images, both of rank \(2\beta\), were independent. Their row
spaces have zero intersection since a common row would be independent of itself, hence
constant almost surely, contradicting absolute continuity for a nonzero row. Their kernels
therefore give two complementary real subspaces \(E_1,E_2\), both of dimension \(2\beta\).
In \(Z=x+y,\ x\in E_1,\ y\in E_2\), the components \(x,y\) would be independent since each
can be recovered from one of the linear images. Independence would make the polynomial
\(P(Z)=\det(1+ZZ^*)\) satisfy \(P(x+y)=P(x)P(y)\) on the two subspaces, by the product
density identity, continuity and \(P(0)=1\). More explicitly, the identity of the two
products of densities on any rectangle first holds almost everywhere in four variables,
then everywhere. Now \(P(Z)=1+\|Z\|_\mathrm{F}^2+|\det Z|^2\). If either subspace contains
an invertible matrix the proposed equality on a simultaneous dilation of two nonzero
vectors has degree at least six on the right, impossible. Otherwise all nonzero vectors
there are rank one. Comparing the fourth-order terms gives
\(|\det(x+y)|=\|x\|_\mathrm{F}\|y\|_\mathrm{F}\) for every nonzero pair. For rank-one
matrices this requires orthogonality of both their column directions and their row
directions, by the two determinant factors. With one nonzero \(x\) fixed, this constrains
the whole other space to real dimension at most \(\beta\), whereas its dimension is
\(2\beta\).
\end{proof}

\begin{proof}[Completion of the proof of Proposition~\ref{thm:planes}]
Applying Lemma~\ref{thm:planes-2} to the two limiting independence
conditions of \S\ref{sub:planes-4} gives the required contradiction.
\end{proof}

\section{Testing a family of affine graphs by entropy}\label{sec:graphs}

Use the notation of Section~\ref{sec:incidences}. Take a law \(\Pi\) as
in~\eqref{eq:incidences-4}, with \(K_0=\exp(L^{0.15})\). Write \(g\) for the motion under
this law. Take parameters \(Q,V\to\infty\) and an integer \(r\) satisfying
\[
  Q^{30}\le V\le L^{0.08},\qquad
    r\le 10Q^2,\qquad A+\log V=o(r).
\]
We apply this twice. With \(Q=\log L\) we allow \(V=L^{0.08}\), \(A=O(\log L)\), \(r\ge
Q^2\). With \(Q\) the box parameter we will have \(V=Q^{41}\), \(A=O(\log Q)\), and argue
by contradiction if \(r/\log Q\to\infty\).

\subsection{Assumptions on the auxiliary coordinates}\label{sub:graphs-1}

Use \(r\) blocks, with \(\beta_i\in\{1,2\}\), \(d=\sum_i 2\beta_i\), and a point map
\(z(a)\in\mathbb R^d\) with \(i\)-th part of real dimension \(2\beta_i\). Write
\[
  Z=(z(x),z(x'))\in\mathbb R^{2d}.
\]
In each paired block of real dimension \(4\beta_i\), identify \(Z_i\) isometrically with
the matrix variable of Section~\ref{sec:planes}, with the two endpoint projections
extracting the respective blocks of \(z(x),z(x')\). The identification is fixed for that
block, independently of the motion and of the sampled comparison. The real grid
coordinates below are the original coordinates before this last identification. We make
the following assumptions.
\begin{itemize}
\item Fix \(S\subseteq P\) containing all the endpoints used by \(\Pi\). On \(S\) the
vectors \(z\) have norm at most \(e^V\). For each occurring motion \(g\), the paired
coordinates of \textbf{all} of \(S_g^*\) lie in a common real affine \(d\)-plane of
tangent \(T_g\).
\item For each \(g\) there are directions \(u_i(g)\) in the respective projective lines,
such that both endpoint projections from \(L_{u_i}\) have determinant in absolute value at
least \(e^{-Q^4}\). The orthogonal projectors of \(T_g\) and \(\bigoplus_i L_{u_i}\) are
within \(e^{-3J}\) in operator norm, where \(Q^{12}\le J\le 2Q^{12}\). Moreover on the
occurring \(Z\)
\begin{equation}\label{eq:graphs-1}
  n_{u_i}^* Z_i = b_{g,i}+A_{g,i} Z_{<i}+O(e^{-2J}),\qquad
                     \|A_{g,i}\|\le e^{-2J}.
\end{equation}
Here the linear maps may be real-linear and the additive error is in Euclidean norm.
Keeping the term involving earlier coordinates allows them to be much larger than
\(e^{2J}\).
\item There are nested grids of sides \(e^{J}\) and \(e^{-J}\), \(e^J\) a power of two,
with labels \(C_+\) and \(C_-\) of \(Z\). The probability of being within \(e^{J/2}\) of
any coarse boundary is \(\le e^{-J/4}\). For a finite label \(V_0\) specifying the tangent
\(T_g\) to projector accuracy \(O(e^{-J})\) we have
\begin{equation}\label{eq:graphs-2}
  H(C_-\mid C_+,V_0)\ge 4dJ-o(r).
\end{equation}
The label may depend on \(g\). All grid data and this label are taken before adding any of
the independent randomization below. We may use representatives in the actual tangent
family at the cost of doubling the rounding error.
\end{itemize}

\begin{proposition}[Entropy obstruction for affine graphs]\label{thm:graphs}
No such data can exist along a sequence \(n\to\infty\).
\end{proposition}

\begin{proof}
There are \(e^{4dJ}\) finer labels in each coarse cell, so the hypothesis measures the
entropy deficit against a uniform label in that cell. The strategy is to use the
point-line bound with test functions supported on the scale between the two grids. After
smoothing, this forces a lower bound on the entropy along the affine graphs. The lower
bound is~\eqref{eq:graphs-10} below. Its test functions can be chosen to maximize the
right side of~\eqref{eq:planes-1} in each block. Near equality is then necessary on
average. The two endpoints, however, have small mutual information per block by
\S\ref{sub:incidences-2}, which rules out that near equality.

\subsection{Smoothing by a variable test}\label{sub:graphs-2}

Write \(h_0=H(C_+)+2dJ\). Add to \(Z\) independent Gaussian noise with covariance
\(\sigma^2\mathrm{Id}_{2d}\), \(\sigma=e^{J/8}\), calling the result \(Y\), with Gaussian
noise density \(\phi\). Then
\begin{equation}\label{eq:graphs-3}
  h(Y)\le h_0+o(1).
\end{equation}
Condition on the coarse cell, enlarge each side by \(2e^{J/2}\), and use the maximal
entropy estimate by second moment for the exceptional noise, after subtracting the cell
corner. The event of noise norm \(>e^{J/2}\) has probability \(p\ll d e^{-3J/4}\). On its
complement the log volume bound is \(2dJ+o(1)\). The remaining contribution including the
binary entropy is \(O(pd(J+\log(1/p)+1))=o(1)\) by the Gaussian bound on entropy at fixed
second moment.

In each block take \(D=Q^6\) in Section~\ref{sec:planes}. Take \(j\to\infty\) sufficiently
slowly in its lists that the suprema, Lipschitz constants, support radii and reciprocals
of the minimum \(c_u(w)\) are all \(\le e^Q\) for the untransformed weights, in both
dimensions. For each \(y\) take
\[
  w_y(v)=\prod_i w_i(B_i v_i),
  \quad w_i\in\mathcal W_j,\quad B_i\in\mathrm{SL}_2(\mathbb K_i),
                     \qquad \|B_i\|\le e^{10D}.
\]
All the choices may depend measurably on \(y\). The marginal law of \((g,Z,Y)\) is fixed
before choosing these tests, and will stay fixed throughout. We have \(\int w_y^{4/3}=1\).
For a tangent \(T=T_g\) use the orthogonal splitting into \(T,T^\perp\) and put
\begin{equation}\label{eq:graphs-4}
  \rho_{T,y}(s)=\int_T w_y(v+s)\,dv,\quad
  c_{T,y}=\int_{T^\perp}\rho_{T,y}^2,\quad
  q_{T,y}(v)= w_y(v)\rho_{T,y}(\operatorname{proj}_{T^\perp} v)/c_{T,y}.
\end{equation}
The last function is a probability density. Uniformly in the choices,
\begin{equation}\label{eq:graphs-5}
  \log c_{T_g,y}=
                \sum_i\log c_{u_i(g)}(w_i(B_i\,\cdot))+o(1).
\end{equation}
For clarity, \(w_y,q_{T,y}\) have support within the ball of radius \(e^{Q^8}\). They and
the integrals in~\eqref{eq:graphs-4}, as well as \(1/c_{T,y}\), are bounded by
\(e^{Q^{11}}\) at these tangents. Lipschitz constants in \(v\) or in the projector at
fixed \(y\), for nearby tangents within \(O(e^{-J})\), have the same bound. To check this,
the product bound for \(w_y\) and its Lipschitz constant has log \(O(r(D+Q+\log(2r)))\).
Integrate over balls of the support radius with log volumes bounded above by \(O(dQ^8)\),
using orthogonal identifications within \(O(\epsilon)\) of the identity for projectors at
distance \(\epsilon\) (by principal angles, or orthonormalizing projected bases). At the
direct sum of the given planes \(c\) is a product and has log bounded in absolute value by
\(O(r(D+Q))\) by~\eqref{eq:planes-2}. The bounds with log \(O(Q^{10})\) before division,
times the exponentially small perturbation, prove~\eqref{eq:graphs-5} and justify the
divisions. No regularity with respect to \(y\) is used.

Independently conditional on \(Z,g,Y\), add noise of density \(q_{T_g,Y}\) to \(Z\),
calling the new variable \(Z'\). The joint entropy satisfies
\begin{equation}\label{eq:graphs-6}
  h(Z',Y)\ge h_0+h(\phi)-o(r).
\end{equation}
Here is a proof for the dependent kernel. Condition on \(C_+,V_0\). At each fine cell use
the conditional law of \(Z,g\), filling empty cells with the cell center and a
representative tangent for the label. The output kernel at \(z',y\) is the mixture of
\[
  \phi(y-Z)\,q_{T_g,y}(z'-Z).
\]
If the fine cell label were uniform, the output density would be bounded above by
\begin{equation}\label{eq:graphs-7}
  e^{-2dJ}(1+o(1))\phi(y-z')
         \exp\left(\sigma^{-2} e^{Q^8}\|y-z'\|\right).
\end{equation}
In fact the extra factor bounds the Gaussian ratio on the support. At each fixed \(y\),
replace the input by a uniform point of the same fine cell and the tangent by the
representative. The uniform mixture of the new \(q\)'s is at most \(e^{-2dJ}\) by
convolution. Only a fraction \(\le e^{-2dJ+O(dQ^8)}\) of the fine cells can contribute at
any given \(z'\), so the Lipschitz estimate gives relative-to-\(e^{-2dJ}\) additive error
\(o(1)\). Let \(p_\mathrm{out}\) and \(p_\mathrm{ref}\) denote the actual and uniform-cell
output densities, respectively, at a given value of the conditioning labels. Data
processing gives
\[
  D_\mathrm{KL}(p_\mathrm{out}\Vert p_\mathrm{ref})
  \le 4dJ-H(C_-\mid C_+=c_+,V_0=v_0).
\]
The kernel after choosing a fine cell is the same in the two experiments. Use
\(h(p_\mathrm{out})=-\int p_\mathrm{out}\log
p_\mathrm{ref}-D_\mathrm{KL}(p_\mathrm{out}\Vert p_\mathrm{ref})\)
and~\eqref{eq:graphs-7}. All entropies here are finite for fixed parameters. The actual
density has bounded supremum and finite second moment, and its density ratio to the
reference is bounded by the number of fine cells in the coarse cell. The average input
cost relative to uniform after conditioning is \(o(r)\) by~\eqref{eq:graphs-2}, and the
mean log of the extra factor in~\eqref{eq:graphs-7} is \(o(1)\). The cross entropy with
\(\phi(y-z')\) is \(h(\phi)+o(1)\), by the noise support radius and the Gaussian second
moment. Thus the conditional entropy is at least \(2dJ+h(\phi)-o(r)\) on average. Finally
\[
  h(Z',Y)\ge h(Z',Y\mid C_+,V_0)+H(C_+)-H(C_+\mid Z').
\]
We have \(H(C_+\mid Z')=o(1)\) by the boundary assumption, since on the exceptional event
only \(3^{2d}\) neighboring labels need to be considered. This proves~\eqref{eq:graphs-6}.

\subsection{Integrated incidence estimate}\label{sub:graphs-3}

For a pair \(a\in S^2\) use \(Z_a\) for its pair coordinates. Set
\[
  b_y(z')=n^{-2}\sum_{a\in S^2}w_y(z'-Z_a)^{4/3},\qquad
                   \mathcal F_{g,y}(z')=\mathbb E_{a\sim m_g}w_y(z'-Z_a).
\]
Add a floor \(e^{-V^{1.3}}\) to \(b_y\) on the ball of radius \(e^{2V}\) in \(z'\), giving
\(b_{0,y}\), zero outside that ball. We have
\[
  \iint b_{0,y}(z')\,\phi(y-z')\,dz'dy\le1+o(1).
\]
Indeed in each summand of \(b_y\), bound \(\phi(y-z')\) by \(\phi(y-Z_a)\) times
\(\exp(\sigma^{-2}e^{Q^8}\|y-Z_a\|)\), which costs \(1+o(1)\) on integration, and use
\(\int w_y^{4/3}=1\) for every \(y\). For the Gaussian exponential moment one may use the
sum of absolute values of the \(2d\) scalar coordinates to bound the norm. The floor is
negligible by the volume bound. From the weighted estimate~\eqref{eq:incidences-3} we get
\begin{equation}\label{eq:graphs-8}
  \sum_{g\ \mathrm{occurring}}\frac{(k_g^*)^2}{n^3L}
     \iint \frac{\mathcal F_{g,y}(z')^2}{\sqrt{b_{0,y}(z')}}\phi(y-z')\,dz'dy
                                           \le V^{O(1)}.
\end{equation}
At each fixed \(y,z'\) use \(B=e^{Q^{11}},\ H=V^{1.5}\), extending by zero off \(S^2\).
The main term uses \(b_y^{3/2}/\sqrt{b_{0,y}}\le b_y\). On the ball the error after
division by \(\sqrt{b_{0,y}}\) is bounded by \(\exp(-V^{1.4})\) for large \(V\) since
\(L^{0.15}\gg V^{1.5}\), \(Q^{11}\ll V\). It is negligible even after integration against
\(\phi(y-z')\) since the log volume is \(O(dV)\). Integrals outside the common ball with
zero numerator are taken to be zero.

For a motion \(g\) let \(s\) be the normal coordinate of \(z'\) relative to the actual
affine graph, so it is the normal projection of the added noise. Let \(\tilde p_g(z',y)\)
be the joint output density from the same smoothing starting with \(m_g\), and
\(p_g(z',y)\) the one starting with the conditional input under \(\Pi\). By data
processing from~\eqref{eq:incidences-5},
\[
  \mathbb E_g D_\mathrm{KL}(p_g\Vert\tilde p_g)=O(A).
\]
On the actual law,
\[
  \log\tilde p_g(z',y)=\log\phi(y-z')+\log \mathcal F_{g,y}(z')
                        +\log\rho_{T_g,y}(s)-\log c_{T_g,y}+\epsilon,
                    \qquad \mathbb E|\epsilon|=o(1).
\]
This follows by factoring the normal part in~\eqref{eq:graphs-4} and replacing
\(\phi(y-Z_a)\) in each nonzero summand by \(\phi(y-z')\). The log error is bounded
pointwise by \(\sigma^{-2}(e^{Q^8}\|y-z'\|+e^{2Q^8})\). The uniform match law contains all
matches of positive conditional probability. For fixed parameters, the densities \(p_g\)
have finite entropy by boundedness and finite second moment. The relative entropy bound
then gives integrability of \(\log\tilde p_g\) under \(p_g\). Both \(\log\mathcal
F_{g,y}\) and \(\log\rho_{T_g,y}\) are bounded above, so the displayed identity also gives
integrability of their negative parts under the actual law.

Take relative entropy of the actual joint law of \(g,Z',Y\) against the unnormalized
measure on the left of~\eqref{eq:graphs-8}. This is at least \(-O(\log V)=-o(r)\). To
spell out the expansion, suppress \(Z',Y\) from the densities and write
\(r_g=(k_g^*)^2/(n^3L)\). The integral is
\[
  \mathbb E\log(\Pi(g)/r_g)+
   \mathbb E\big[\log p_g-2\log\mathcal F_{g,Y}
                 -\log\phi(Y-Z')+\tfrac12\log b_{0,Y}\big].
\]
Here \(\Pi(g)\) is the motion marginal. The first term is at most \(A\)
by~\eqref{eq:incidences-5}. Substitute for \(\log\mathcal F_{g,Y}\) using the preceding
identity, and note that \(\mathbb E(\log p_g-2\log\tilde p_g)=h(Z',Y\mid g)+2\mathbb E_g
D_\mathrm{KL}(p_g\Vert\tilde p_g)\). Since \(A=o(r)\) and \(\mathbb
E\log\phi(Y-Z')=-h(\phi)+o(1)\), we obtain
\begin{equation}\label{eq:graphs-9}
  \begin{aligned}
  -o(r)\le {}&h(Z',Y\mid g)-h(\phi)
        +\mathbb E\log\!\left(\rho_{T_g,Y}(s)^2/c_{T_g,Y}\right)
                   -\mathbb E\log c_{T_g,Y}
                         +\tfrac12\mathbb E\log b_{0,Y}(Z')+o(1).
  \end{aligned}
\end{equation}
The density \(\rho_{T_g,Y}^2/c_{T_g,Y}\) is exactly the conditional density of \(s\) given
\(Y,g\), by~\eqref{eq:graphs-4}. Indeed the normal projection of every possible input at
\(g\) is the same. Hence the log-density term cancels \(h(s\mid Y,g)\) in the entropy
chain rule. The floor satisfies
\[
  \mathbb E\log b_{0,Y}(Z')\le -h(Z',Y)+h(\phi)+o(1)
                              \le -h_0+o(r)
\]
by its integral estimate and~\eqref{eq:graphs-6}. Write \(h_N=\frac d2\log(2\pi
e\sigma^2)\), so \(h(\phi)=2h_N\). Conditional on \(Y,g,s\), the tangent coordinate of
\(Z'\) has entropy at most \(h_N+o(1)\) on average. Subtract the projection of \(Y\), use
the norm bound on the small noise, and use that the tangent projection of the independent
Gaussian given \(g\) has mean squared norm \(d\sigma^2\). The maximum entropy estimate and
Jensen suffice. The bounded kernel and Gaussian tails justify the entropy chain rule here,
including the normal density whose entropy is bounded above and below by the support and
supremum bounds. We conclude
from~\eqref{eq:graphs-3},~\eqref{eq:graphs-5},~\eqref{eq:graphs-9} that
\begin{equation}\label{eq:graphs-10}
  h(Y\mid g)-h_N\ \ge\
         \tfrac12 h(Y)+
           \mathbb E\sum_i\log c_{u_i(g)}(w_i(B_i\,\cdot))-o(r).
\end{equation}

\subsection{Summing over blocks}\label{sub:graphs-4}

For block \(i\), condition on \(Y_{<i}\). Let \(s_i\) denote the conditional tangent
entropy of that block given its direction \(u_i(g)\) and its normal coordinate as in
Section~\ref{sec:planes}, averaged over the past. By~\eqref{eq:graphs-1} we have
\begin{equation}\label{eq:graphs-11}
  h(Y\mid g)\le h_N+\sum_i s_i+o(1).
\end{equation}
Indeed in the conditional entropy of block \(i\) given \(g,Y_{<i}\), its normal coordinate
is predicted by~\eqref{eq:graphs-1} with the previous \(Z\)'s replaced by \(Y\)'s. The
mean squared residual is at most \(2\beta_i \sigma^2(1+O(d e^{-2J}))\), by the projected
Gaussian and coefficient norm bounds. The normal entropies therefore sum to at most
\(h_N+o(1)\). For the tangent coordinates conditional on the current normal coordinate,
keep the present direction and past, dropping the other information from \(g\).

The sum of the averaged conditional endpoint mutual informations \(I_i\) of these blocks
is at most \(I(x;x')=O(A)\). Indeed let \(X_i,C_i\) denote the two endpoint projections of
\(Y_i\), with \(X,C\) denoting the respective vectors. The chain rule gives
\[
  \begin{aligned}
        \sum_i I_i
          &=\sum_i\big(h(X_i\mid Y_{<i})+h(C_i\mid Y_{<i})\big)-h(Y)\\
          &\le h(X)+h(C)-h(Y)=I(X;C)\le I(x;x').
  \end{aligned}
\]
The first inequality drops the opposite endpoint's history, and the last uses independent
noises on the two endpoints. For each \(y\) use in~\eqref{eq:graphs-10} measurable choices
within \(o(1)\) per block of the maximum \(A_{j,D}\) against the direction law given
\(Y_{\le i}=y_{\le i}\). Equations~\eqref{eq:graphs-10},~\eqref{eq:graphs-11} give
\[
  2\sum_i s_i\ge
       h(Y)+2\sum_i\mathbb E A_{j,D}(\pi_{Y_{\le i}})-o(r).
\]
The Gaussian draw giving \(Y\) is made before this choice of test functions and its law is
unaffected by the choice. For each past the conditional laws of the current block given a
direction are nondegenerate finite Gaussian mixtures. The chain rule for \(h(Y)\)
and~\eqref{eq:planes-1} now force the average slack of that inequality to tend to zero,
while \(\sum_i I_i=o(r)\). This contradicts its strictness assertion, proving the
proposition.
\end{proof}

\section{Additive estimates and passage to grid labels}\label{sec:addition}

\subsection{Additive tools}\label{sub:addition-1}

For finite nonempty sets in an abelian group we use the triangle and covering estimates
\begin{equation}\label{eq:addition-1}
  \begin{aligned}
        |A-C|&\le |A-B|\,|B-C|/|B|,\\
        A&\subseteq A_0+B-B,\quad A_0\subseteq A,\quad
                                     |A_0|\le |A+B|/|B|.
  \end{aligned}
\end{equation}
In the first, use one representation of each difference and insert each \(b\in B\),
obtaining distinct ordered pairs of differences. In the second, take a maximal disjoint
family of translates \(a+B\). The first inequality holds also for compact sets in
Euclidean space with volume, \(|B|>0\), by integrating \(1_{A-B}*1_{B-C}\), which is at
least \(|B|\) on \(A-C\). The covering argument works the same way there, with the
conclusion about \(|A_0|\) still a cardinality bound. We call
\(\log(|A-B|/\sqrt{|A||B|})\) the Ruzsa distance. It satisfies the triangle inequality and
is unchanged by applying a common additive isomorphism. For \(k\) a positive integer write
\(kB\) for a sum of \(k\) copies of \(B\), \(0B=\{0\}\), and use \(k\cdot B\) when
distinguishing a scalar dilation from such a sum.

We use the Plünnecke--Ruzsa bound
\begin{equation}\label{eq:addition-2}
  |kB-lB|\le C^{k+l}|A|\quad
         \text{if } |A+B|\le C|A|,\qquad k,l\ge0.
\end{equation}
Here \(k,l\) are integers. For completeness choose a nonempty \(X\subseteq A\) minimizing
\(c=|X+B|/|X|\). For a finite set \(Z\), \(|X+B+Z|\le c|X+Z|\). Indeed add its translates
in some order. If \(X_1+z\) is the part of \(X+z\) already covered by previous translates,
the corresponding translate of \(X+B\) adds at most \(|X+B|-|X_1+B|\le c(|X|-|X_1|)\) new
elements. Iterate with \(Z\) a sum of copies of \(B\) and use~\eqref{eq:addition-1} with
middle set \(-X\). This proves~\eqref{eq:addition-2}.

For \(U\) finite with \(\kappa\ge1,\ |U-U|\le e^\kappa |U|\), we will repeatedly use a
proper symmetric coset progression
\begin{equation}\label{eq:addition-3}
  \begin{gathered}
           B=H+\left\{\sum_{i=1}^r x_i\beta_i:
                     x_i\in\mathbb Z,\ |x_i|\le M_i\right\}
                          \subseteq 2(U-U),\qquad U\subseteq A+2B,\quad A\subseteq U,\\
       r\ll\kappa^6,\qquad
       |\log(|B|/|U|)|+\log(2|A|)\ll\kappa^6\log(2+\kappa).
  \end{gathered}
\end{equation}
Here \(H\) is a finite subgroup, trivial in torsion-free groups, the \(M_i\) are positive
integers, and properness means the parametrization including \(H\) is injective. Use the
Bogolyubov--Ruzsa theorem of Sanders~\cite[Theorem~1.1]{sanders} with \(U,-U\) to get the
progression, rank and lower bound on \(|B|\). The upper bounds on \(|B|,|U+B|\) follow
by~\eqref{eq:addition-2}, and the cover follows by~\eqref{eq:addition-1}. In particular if
\(\kappa^6\log(2+\kappa)=o(\log|U|)\) in a torsion-free group, one side has \(\log
M_i\gg(\log|U|)/\kappa^6\).

\subsection{Concentration on incident cells}\label{sub:addition-2}

Let \(P'\subseteq P\). We will usually have \(|P'|\ge n/2\), a condition only needed here
for the large-set extraction~\eqref{eq:addition-7}. Give \(P'\) source labels \(i\) in an
abelian group and let \(\mu_i\) be their populations divided by \(n\). Give \(P'\) any of
at most \(B\) systems of target labels with masses \(\nu_j\) in the same units. Here \(B\)
is an integer. For each motion \(g\) of interest choose one target system. Write
\(l_g(i,j)\) for its number of matches in this cell product on \(P'\), and assume the
incident cell pairs have degrees at most \(b\) on both sides. Put
\[
  A_g=\sum_{l_g(i,j)\ge2}
             \frac{l_g(i,j)^2}{k_g^2\sqrt{\mu_i\nu_j}} .
\]
Use \(k_g\) on the original \(P\) throughout. Then
\begin{equation}\label{eq:addition-4}
  \sum_g k_g^2 A_g\ll B n^3 L.
\end{equation}
Indeed for fixed labels on the two sides and a fixed target system, the sum over motions
of \(l_g(i,j)(l_g(i,j)-1)\) counts comparisons of segments internal to the respective
cells. It is \(O(n^3L(\mu_i\nu_j)^{3/2})\) by Cauchy--Schwarz in length
and~\eqref{eq:incidences-1} on each cell. Use \(l^2\le2l(l-1)\) for \(l\ge2\) and sum.

For \(T>1\), the cell pairs with mass ratio outside \([1/T,T]\) have
\(\sum\sqrt{\mu_i\nu_j}\le 2b/\sqrt T\) at any one motion. For those of multiplicity
\(\ge2\), Cauchy--Schwarz bounds the total of their matches by \(k_g\sqrt{2b
A_g}\,T^{-1/4}\). A comparison at this motion containing one such match has at most
\(2k_g\) choices of position and other match. Thus, using~\eqref{eq:addition-4} and
Section~\ref{sec:incidences}, their total comparison cost is
\begin{equation}\label{eq:addition-5}
  \ll n^3 L\sqrt{Bb}\, T^{-1/4}.
\end{equation}
In the range \(k_g\ge K_0\ge2\), singleton cell pairs for which either mass is \(\ge v\)
cost \(O(b n^3/(vK_0))\), since there are at most \(2b/v\) of them at a motion. If there
are at most \(R\) source labels, \textbf{all} singletons cost \(O(bRn^3/K_0)\).

\subsection{Popular sums}\label{sub:addition-3}

Call some comparisons of segments of \(P'\) admissible. For each such comparison let
\(g,g'\) be its direct motions in the two target orders. Assume both are among the motions
of \S\ref{sub:addition-2} in the range \(k_g\ge K_0\), use the same target system, and
have the following property. Fix \(g\) and a pair of labels \((i,j)\). Let \(g'\) vary
with the comparison, requiring it to have an incidence at \((i,j)\). There are at most
\(b\) possibilities for
\[
  s=i(x)+i(y)
\]
over these comparisons. The pair \((i,j)\) can come from any match of \(g'\) on \(P'\).
Assume the source label count is at most \(R\), with \(bR\le K_0\). Take
\[
  T\ge(10LBb)^{100}.
\]
Apart from \(O(n^3)\) admissible comparisons, their first segments satisfy
\begin{equation}\label{eq:addition-6}
  T^{-2}\le\mu_{i(x)}/\mu_{i(y)}\le T^2,\qquad
             (\mu*\mu)(s)\ge T^{-8}\mu_{i(x)}.
\end{equation}
Indeed remove comparisons with singleton or mismatched cells in either motion as in
\S\ref{sub:addition-2}. The first assertion follows by matching both source endpoints to
one target point using the two orders.

For a dyadic \(m\le\mu_{i(x)}<2m\), let \(W_m(g')\) sum \(\sqrt{\mu_i\nu_j}\) over
incident pairs of \(g'\) with \(m\le\mu_i<2m\), \(m/T\le\nu_j\le2Tm\). If \(W_m(g')<1/T\),
at most \(k_{g'}\sqrt{A_{g'}/T}\) choices for its surviving first match are possible.
By~\eqref{eq:addition-4}, Cauchy--Schwarz and the \(O(L)\) mass ranges the cost of these
cases is \(O(n^3 L^2\sqrt{B/T})\).

Fix \(g\) and \(m\). The sums \(s\) still possible number at most \(bT^{3/2}/m\). In fact
choose a witnessing \(g'\) for each. Each potential incident pair contributes to at most
\(b\) of the sums, and summing its weight over all pairs in the indicated mass ranges
gives at most \(\sqrt T/m\) by Cauchy--Schwarz and the bounds \(1/m,T/m\) on the
respective label counts. It follows that the ordered source label pairs violating the
second assertion of~\eqref{eq:addition-6} among these possibilities have total
\(\mu\times\mu\)-mass \(O(b L T^{-13/2})\) after summing over \(m\).

For this \(g\) write \(v_i\) for the sum of \(l_g(i,j)/k_g\) over target labels with
multiplicity \(\ge2\) and mass ratio within \([1/T,T]\). Then
\[
  \sum_i v_i^2/\mu_i\le b\sqrt T\, A_g.
\]
Let \(\mathcal A\) denote the violating source label pairs under consideration. The
comparison count at \(g\) is bounded using Cauchy--Schwarz by
\[
  k_g^2 \sum_{(i,j)\in\mathcal A} v_i v_j
   \le k_g^2 \left(\sum_i v_i^2/\mu_i\right)
                \sqrt{(\mu\times\mu)(\mathcal A)}
   \ll k_g^2 b\sqrt T\,A_g (bLT^{-13/2})^{1/2}.
\]
Sum by~\eqref{eq:addition-4}. This proves~\eqref{eq:addition-6}.

Here is the extraction we use. Assume \(|P'|\ge n/2\). Suppose all but \(\epsilon n^2\)
ordered pairs of \(P'\), including exceptions for equal points,
satisfy~\eqref{eq:addition-6}, where \(\epsilon=o(1)\). There exists \(E\subseteq P'\), of
size at least \(|P'|-O(\epsilon n)\), whose label set \(X\) satisfies
\begin{equation}\label{eq:addition-7}
  |X-X|\le T^{O(1)} |X|,\qquad
  \frac{n}{|X|T^{O(1)}}\le
     \#\{x\in E:i(x)=i\}\le\frac{nT^{O(1)}}{|X|}\qquad(i\in X).
\end{equation}
To prove this require~\eqref{eq:addition-6} in both orders and retain points with at least
\(3|P'|/4\) good neighbors. The retention rule depends only on the label, declaring pairs
good exactly by the label conditions even on the diagonal. Thus whole cells are retained.
Any two retained points have at least \(|P'|/2\) common good neighbors. Write \(a,c\) for
the least and greatest original masses of retained labels. This gives \(c\le T^4 a\),
hence both bounds on the populations. The set of sums with convolution mass \(\ge
T^{-8}a\) has size \(\le T^8/a\). For any \(i,j\in X\), the common neighbors give at least
\(1/(4T^2 c)\) different representations of \(i-j=(i+z)-(j+z)\) by those sums, since each
neighbor label has mass \(\le T^2 c\). Thus \(|X-X|\le4T^{18} c/a^2\),
proving~\eqref{eq:addition-7}.

To infer the premise of this extraction from the comparison bound, suppose there are
\(D(P)\le n/\sqrt L\) distances. If apart from \(a_0 n^2\) exceptional segments of \(P'\)
all the comparisons among its remaining segments are admissible except for \(N\)
comparisons, then
\[
  \epsilon\ll a_0+\sqrt{(1+N/n^3)/\sqrt L} .
\]
Indeed compare the violating segments with themselves and use Cauchy--Schwarz on lengths.
If instead we know that the \(\Pi_0\)-probability of nonadmissible comparisons among
segments of \(P'\) is at most \(p\), the same argument using \S\ref{sub:incidences-2}
gives \(\epsilon\ll\sqrt{p+L^{-1/4}}\).

\subsection{Verification for affine grids}\label{sub:addition-4}

Let \(z(x)\) be vector coordinates on the points with a real affine action \(z(gx)=M_g
z(x)+t_g\) on matches, and \(M_{g'}=-M_g\) in each admissible comparison. Use rectangular
grids with integer labels, rescaled on each side to unit cubes. In these units assume
\(\|M_g\|+\|M_g^{-1}\|\le U\) in dimension \(d\). The hypotheses on degrees and sums in
\S\ref{sub:addition-3} hold with \(b=(10+10\sqrt d\, U)^{O(d)}\). Indeed the image or
inverse image of one cube meets at most that many cubes. For the sums use
\[
  t_{g'}=t_g+M_g(z(x)+z(y))
\]
in rescaled units. An arbitrary match of \(g'\) between given labels thus specifies
\(z(x)+z(y)\) up to an error \(O((1+U)\sqrt d)\) using the two cell corners and
\(M_g^{-1}\). This bounds the number of possible sums of source labels. Fixed translations
of the two grid origins simply change the translations in the formulas.

At a motion with \(k_g\ge K_0\) retained after requiring \(A_g\le e^h\), any collection of
at least \(k_g e^{-h}\) of its matches on the set used in computing \(A_g\) occupies many
source cells. Specifically suppose the source labels belong to a set \(X\), the source and
target populations are bounded above by \(n e^{h/100}/|X|\), \(b\le e^{h/100}\), and
\(b|X|\le K_0 e^{-2h}\) with \(h\to\infty\). Then there are at least \(e^{-5h}|X|\) source
labels of the collection. Singletons account for \(o(k_g e^{-h})\), and for \(N\) source
labels the squared count from repeated cell pairs is at most \(k_g^2 A_g N b
e^{h/100}/|X|\), by Cauchy--Schwarz. This argument permits further restriction to any
subset of the matches. In this use we can recompute \(A_g\) on the set \(E\) obtained
from~\eqref{eq:addition-7} with masses there divided by \(n\), using~\eqref{eq:addition-4}
anew. For one target system the cost of removing motions with \(A_g>e^h\) is \(O(n^3 L
e^{-h})\). The same bound holds for comparisons requiring one match from a specified
collection at each motion that numbers \(<k_g e^{-h}\) there, by~\eqref{eq:incidences-1}.

\section{A single affine coordinate}\label{sec:affine}

Assume \(D(P)\le n/\sqrt L\), \(W=\log L\), and \(n\) large. Suppose \(Z:P\to\mathbb C\)
is injective and on the matches of each direct motion of multiplicity at least two
satisfies
\begin{equation}\label{eq:affine-1}
  Z(gx)=u_g Z(x)+t_g.
\end{equation}
This holds, for instance, for any embedding of the coordinate field in
\S\ref{sub:incidences-5}. For the two target orders of a comparison the multipliers are
negatives, by taking the two ratios of \(Z\)-differences. The middle range uses
\(K_0=\exp(L^{0.15})\). For either order the complement costs \(O(n^3 L^{0.15})\)
comparisons by Section~\ref{sec:incidences}.

\begin{lemma}[A bound on the concentration of slopes]\label{thm:affine}
There exist an absolute \(C\) and \(P_0\subseteq P\) of size at least
\(n(1-O(L^{-0.06}))\) such that for all \(W^3\le H\le L^{0.01}\) and \(u\ne0\),
\begin{equation}\label{eq:affine-2}
  \sum_{\substack{g\ \mathrm{middle}\\ |u_g/u-1|\le e^{-CH}}}
       \#\{x\in P_0:gx\in P_0\}^2
                         \le n^3 e^{-100H}.
\end{equation}
After a single invertible affine change of \(Z\), \(|Z|\le e^{C W^3}\) on \(P_0\) and
every disk of radius \(e^{-CH}\) contains images of at most \(ne^{-H}\) of its points for
the same range of \(H\).
\end{lemma}

\begin{proof}
We first locate the scales of most differences. A progression of grid labels will then control the number of motions whose slopes lie in a prescribed disk.
\subsection{A short list of moduli}\label{sub:affine-1}

All but \(O(n^2 L^{-1/4}\sqrt W)\) segments have \(\log|Z(x)-Z(y)|\) in a fixed union of
\(L^{O(1)}\) intervals of length one. To see this put an ultrametric on the points, taking
as distance the minimum over paths from one to the other of the largest \(Z\)-edge length.
Concatenation gives the ultrametric inequality, and the distance \(d_*(x,y)\) satisfies
\[
  d_*(x,y)\le |Z(x)-Z(y)|\le n d_*(x,y)
\]
by using a path without repeated vertices. Form the rooted tree of balls of this finite
ultrametric, with the children of each nonsingleton ball obtained by partitioning it at
distances strictly less than its diameter. The smallest ball containing two points has
diameter their ultrametric distance.

Keep the nodes of population \(>nL^{-10}\). There are at most \(n^2 L^{-10}\) ordered
pairs whose smallest common node was removed, using the maximal removed subtrees. In the
retained tree record the integer parts of the log diameters of its leaves and branching
nodes, numbering \(O(L^{10})\) by disjointness of the leaves. The remaining nodes are in
\(O(L^{10})\) chains with a unique retained child at each node. Its shell consists of all
its points outside that child. On a chain combine shells of the same integer log level,
recording every level with combined mass at least \(L^{-10000}\) in units of \(n\). There
are at most \(L^{10000}\) such levels per chain. The recorded levels give the required
number of intervals after allowing the factor \(n\).

For pairs with smallest common node in an unrecorded shell level, orient one segment per
unordered pair to start in that shell. Compare these directed segments among themselves.
For each ordered pair of chains partition possible first matches in their light shells by
the difference of the two integer levels. Each part has size at most \(n^2 L^{-10000}\),
by fixing the target. At a given motion only \(O(L)\) parts per partition are needed,
by~\eqref{eq:affine-1} and the approximation by \(d_*\). Hence~\eqref{eq:incidences-6}
with \(J=\lceil L^{25}\rceil\) bounds these comparisons by \(O(n^3 W)\). By
Cauchy--Schwarz in length there are \(O(n^2 L^{-1/4}\sqrt W)\) such oriented segments.
Counting both orientations finishes the proof of the list bound.

Call the segments in the list regular. On comparisons of two regular segments, in both
target orders the moduli \(|u_g|\) are covered by \(B=L^{O(1)}\) dyadic ranges \([b,2b)\).
Choose the target grid side to be \(b\) times the source side for such a motion.
By~\eqref{eq:affine-1}, in rescaled coordinates the two linear parts in the two orders are
negatives and have norms and inverse norms at most two. Thus
\S\S\ref{sub:addition-2}--\ref{sub:addition-4} of Section~\ref{sec:addition} apply with
constant degree bounds, for every prescribed source grid.

\subsection{A coarse grid with a long progression of differences}\label{sub:affine-2}

Scale the image by a similarity to put it in a unit square, then use nested dyadic grids
of sides \(2^{-j}\), \(j\ge0\). Put \(v=\exp(-L^{0.03})\). At any fixed level, except for
\(O(n^2 L^{-0.15})\) pairs, two occupied cells at the endpoints have masses comparable up
to \(L^{C_0}\) whenever the larger mass is \(\ge v/100\). Here \(C_0\) is sufficiently
large and absolute. In fact compare the violating regular segments among themselves. In
the two orders compare both source masses to the same target mass. Either the larger
source mass differs from it by a factor \(>L^{C_0/2}\), or the smaller one does and the
target mass is at least \(vL^{-C_0/2}/100\). In the middle range
apply~\eqref{eq:addition-5} and the singleton bound of \S\ref{sub:addition-2}, giving a
total of
\[
  O\big(n^3(L\sqrt B\,L^{-C_0/8}
                   +L^{C_0/2}/(vK_0))\big)=O(n^3).
\]
Adding the ends in both orders, using Cauchy--Schwarz, and then adding the nonregular
exceptions gives the assertion. This is an estimate at each level separately, with no sum
over levels.

Let \(J\) be the first index where at least half the points have cell mass \(<v\), which
exists by injectivity. Since each parent has at most four children, at least \(1/2-4/100\)
of the points have cell mass \(\ge v/100\) there. The comparison at this level, with each
of these two large sets in turn, removes \(O(nL^{-0.15})\) points and leaves masses in
\([v L^{-C_0}/100,v L^{C_0}]\). Keep just the whole cells in this range, with at most
\(100L^{C_0}/v\) labels.

Use \S\ref{sub:addition-3} on this set, with admissible comparisons of regular segments in
the middle range in both orders. In~\eqref{eq:addition-7} we may use \(T=L^{O(1)}\), and
the extraction gives a further set \(E\) of size \(n(1-O(L^{-0.15}))\) consisting of whole
retained cells. Its level \(J\) labels \(X\subseteq\mathbb Z^2\) satisfy
\begin{equation}\label{eq:affine-3}
  \log|X|=L^{0.03}+O(W),\qquad |X-X|\le L^{O(1)}|X|,\qquad
       \max_i\#\{x\in E:i(x)=i\}\le n L^{O(1)}/|X|.
\end{equation}
This extraction uses the cost \(O(n^3 L^{0.15})\) of the ends and the nonregular exception
estimate in \S\ref{sub:affine-1}.

In level \(J\) units put \(N_s(A)\) equal to the number of side-\(s\) grid squares met by
\(A\subseteq\mathbb Z^2\), for \(s\ge1\) a power of two. At each such scale
\begin{equation}\label{eq:affine-4}
  N_s(3X-2X)\le L^{O(1)} N_s(X),\qquad
   \max_{\text{side-}s\text{ square}}\#\{x\in E:i(x)\text{ in square}\}
                                    \le n L^{O(1)}/N_s(X).
\end{equation}
For the first take the \(\ge|X|/N_s(X)\) labels in a largest square and add them to a
family of \(\gg N_s(3X-2X)\) representatives from \(3X-2X\) separated by \(>2s\) in
maximum norm, obtained by coloring grid squares. All sums are distinct and lie in
\(4X-2X\), so~\eqref{eq:addition-2} gives the result. For the second add the labels in the
indicated square to a similarly separated family from \(X\), bounding the sums by
\(|2X|\), and use~\eqref{eq:affine-3}.

By~\eqref{eq:addition-3}, \(2X-2X\) contains a progression \(jv_0,\ 0\le j\le M\) with
\(a=\|v_0\|_\infty\ge1\) and \(\log M\ge L^{0.025}\). Take \(s\) a power of two with
\(Ma\le s<2Ma\). Then for every integer \(W^3\le m\le L^{0.019}\), \(s'=s2^{-m}\ge a\) and
\begin{equation}\label{eq:affine-5}
  N_{s'}(X)\gg L^{-O(1)}2^m N_s(X).
\end{equation}
Indeed add the progression to \(\gg N_s(X)\) representatives of \(X\) separated by
\(>4s\). In each translate, one coordinate ranges over an arithmetic progression of
diameter \(Ma\) with step \(a\le s'\), meeting \(\gg 2^m\) intervals of length \(s'\).
Different translates cannot meet the same fine square. Now apply~\eqref{eq:affine-4} to
this subset of \(3X-2X\). The argument also works if \(s\) is larger than the original
unit square in the scaled coordinates.

Omit the side-\(s\) parents with fewer than \(ne^{-W^2}/N_s(X)\) points of \(E\). Call the
remainder \(E_0\). The loss is at most \(ne^{-W^2}\), and
by~\eqref{eq:affine-4}--\eqref{eq:affine-5} each side-\(s'\) child in a remaining parent
contains at most \(e^{-c m}\) times its population for some absolute \(c>0\). The grids
here correspond to grids on \(Z\) of sides \(s2^{-J},s'2^{-J}\), using the common origin.

\subsection{Prescribing a slope to high accuracy}\label{sub:affine-3}

Take \(m\) as above and \(u\ne0\). Use the \(E_0\) parents as source cells and a grid of
side \(|u|s2^{-J}\) as target cells on \(E_0\). For a motion with \(|u_g/u-1|\le 2^{-m}\)
the two cell degrees are bounded. In each product of parents, with \(z_0\) the
\(Z\)-corner of the source parent, partition the potential matches \((x,x')\) by the grid
index of
\[
  Z(x')-u(Z(x)-z_0)
\]
at side \(|u|s'2^{-J}\). On matches at the motion this expression is within
\(O(|u|s'2^{-J})\) of \(u_g z_0+t_g\), so only \(O(1)\) parts per product are needed
there. A part contains \(O(e^{-cm})\) times the number of potential matches in the
product, by fixing \(x'\) and using the child bound on \(x\). The number of source parents
is at most \(|X|\le K_0^{0.1}\). Therefore~\eqref{eq:incidences-9} bounds the sum of
squared multiplicities on \(E_0\) in the indicated slope disk in the middle range by
\[
  O\big(n^3(L e^{-cm/2}+K_0^{-1/4})\big).
\]
Taking \(m=\lceil C_1 H\rceil\) with \(C_1\) fixed sufficiently large
proves~\eqref{eq:affine-2} on \(E_0\), with a sufficiently large \(C\).

\subsection{Center and radius}\label{sub:affine-4}

We spell out one consequence of~\eqref{eq:affine-2}. Let \(w\) assign nonzero complex
numbers to the first endpoints in a collection of comparisons on \(E_0\). Suppose that, in
the middle range, for \(H_0=W^3\) we have
\[
  w(x')/w(x)=u_g(1+O(e^{-2CH_0})).
\]
Then there are only \(O(n^3)\) such comparisons in this range. Indeed partition the first
matches by this ratio in log modulus and angle with mesh \(e^{-CH_0}/100\). For a given
motion, \(O(1)\) parts suffice. For those of size \(\le n^2
e^{-H_0}\),~\eqref{eq:incidences-6} gives \(O(n^3)\). There are at most \(e^{H_0}\) larger
parts and in each of these the multipliers belong to a single relative disk of radius
\(e^{-CH_0}\). Apply~\eqref{eq:affine-2} to these disks. This argument also works for
\(w\) depending on the individually prescribed coordinate and on the point set, as long as
the partition is fixed across the motions being counted.

Put \(\epsilon=L^{-0.07}\). No disk of positive radius containing the \(Z\)-images of
\(\epsilon n\) or more points of \(E_0\) can have \(\epsilon n\) or more other points
outside its concentric enlargement by \(e^{2CH_0}\). Otherwise compare the segments from
outside to inside with themselves. Taking \(w\) on the outside endpoints to be \(Z\) minus
the disk center gives exactly the relative approximation just used, by taking ratios of
differences. Including the ends costs \(O(n^3 L^{0.15})\), whereas Cauchy--Schwarz gives
at least \(n^3\epsilon^4\sqrt L=n^3 L^{0.22}\), impossible.

Center at a smallest-radius closed disk containing at least \(\epsilon n\) points of
\(E_0\) and normalize the radius to one. Keep the points in the stated enlargement as
\(P_0\). Every disk of radius \(1/2\) contains fewer than \(\epsilon n\) of their images.
We claim every disk of radius \(e^{-C'H}\) contains at most \(ne^{-H}\) of them, for
sufficiently large \(C'\) and the range of \(H\) in the lemma. If this fails, such a disk
has radius larger than the normalized terminal mesh of~\eqref{eq:affine-3}, since a
smaller disk meets only \(O(1)\) terminal cells and \(H\le L^{0.01}\). Take the next
coarser dyadic mesh comparable to the radius. The disk meets \(O(1)\) of its cells, so one
has mass \(\gg e^{-H}\). By~\eqref{eq:affine-4} the total number of occupied cells at this
coarser mesh is then at most \(\exp(H+O(W))\). Consider the \(\gg n^2\) segments of
\(P_0\) with normalized \(Z\)-difference of modulus at least \(1/2\). By rounding the four
endpoints, all multipliers comparing such segments belong to at most \(e^{5H}\) relative
disks of radius \(e^{-CH}\), for \(C'>C+10\). Apply~\eqref{eq:affine-2} and add the ends.
The total of \(O(n^3 L^{0.15})\) contradicts Cauchy--Schwarz. Increasing \(C\) in the
original statement proves Lemma~\ref{thm:affine}.
\end{proof}

\section{Simultaneous affine coordinates}\label{sec:simultaneous}

Normalize \(0,1\in P\), put \(F=\mathbb Q(P)\), \(L=\log(2n)\), \(W=\log L\), and assume
\(D(P)\le n/\sqrt L\). Take any \(1\le r\le W^{10}\) distinct embeddings
\(\sigma_i:F\to\mathbb C\). No degree or algebraicity hypothesis is made. Write
\(Z_i(x)=\sigma_i(x)\) and \(u_i(g)=\sigma_i(u)\) for the multiplier of the affine action
on this coordinate when \(g\) has multiplier \(u\) and matches at least two points. These
actions follow by applying the embeddings to the motion identities. Use
\[
  h=W^{100},\qquad H=W^{200},\qquad R=W^{400},\qquad Q=W^{1000}.
\]

\begin{proposition}[Simultaneous normalization]\label{thm:simultaneous}
For large \(n\), there is a set \(S\subset P\) of size at least \(n(1-O(L^{-0.01}))\) and
an invertible lower triangular complex affine change
\[
  V=T(Z_1,\ldots,Z_r)^{\mathsf T}+c
\]
with the following properties.
\begin{itemize}
\item On \(S\), \(\|V(x)\|\le2\sqrt r\). For every complex-linear row \(f\) of norm one
and disk of radius \(e^{-R}\), at most \(ne^{-H}\) of the values \(f(V(x))\), \(x\in S\),
lie in the disk, counting points.
\item There is a family \(\mathcal G\) of middle-range motions with
\begin{equation}\label{eq:simultaneous-1}
  V(gx)=M_g V(x)+b_g,\qquad
  M_g=T\operatorname{diag}(u_i(g)) T^{-1},\qquad
  \|M_g\|\le e^{2R},\qquad |\log|u_i(g)||\le C W^3 .
\end{equation}
The affine identities hold on all matches in \(P\). In the law \(\Pi_0\) the event that
all endpoints lie in \(S\) and the motions in both target orders belong to \(\mathcal G\)
has probability \(1-O(L^{-0.01})\).
\item For each \(i\),~\eqref{eq:affine-2} holds on \(S\) for \(u_i(g)\), including on
further subsets.
\end{itemize}
\end{proposition}

\begin{proof}
We construct the coordinate system one embedding at a time. The induction must preserve both the distribution in projections and a common family of admissible motions.
\subsection{Starting family and grids}\label{sub:simultaneous-1}

Take the intersection of the sets in Lemma~\ref{thm:affine}, with loss \(O(rn
L^{-0.06})\), and normalize each \(Z_i\) as in that lemma. We continue to denote these
coordinates by \(Z_i\). A segment in the intersection is called regular if every
normalized difference has modulus at least \(\exp(-C W^3)\). The exceptions number
\(O(rn^2 e^{-W^3})\). Any motion comparing two regular segments has \(|\log |u_i(g)||\le
C'W^3\) for all \(i\). Start with all middle-range motions satisfying these bounds, with
\(K_0=\exp(L^{0.15})\) as in Section~\ref{sec:affine}. The cost of comparisons of regular
segments outside the family in either order is \(O(n^3 L^{0.15})\). Shrink the set of
points and the motion family as indicated below. In each of \(W^{O(1)}\) operations
removing motions we will lose \(O(n^3)\) comparisons of segments on the then current set,
hence also on further subsets. We may thus use \(O(n^3 L^{0.16})\) for the total cost on
regular segments at every stage. The definition of regularity is kept fixed.

We describe a grid operation on the working point set \(P'\) of size \(n(1-o(1))\).
Suppose the first \(m\le r\) coordinates after some invertible lower triangular affine
change, written as \(v\), obey
\begin{equation}\label{eq:simultaneous-2}
  \|v\|\le e^{10R},\qquad
  \|M_g\|\le e^{20R},
\end{equation}
using \(M_g\) for their motion matrices on the current family. Grid them with squares of
side
\[
  \delta_i=e^{-(m+1-i)Q^{2/3}}
\]
in complex coordinate \(i\). In units of the grid, the strictly lower entries of the
matrices are \(\le e^{20R-Q^{2/3}}\), so the matrices and inverses have norm at most
\(\exp(O(W^3+\log r))\), by the diagonal bounds. Grid labels are integer vectors of
dimension \(2m\). The log number of labels is \(O(r^2 Q^{2/3})=o(\log K_0)\). The two
target orders give negative linear parts of each other, with degree and sum bounds
\(b\le\exp(O(r(W^3+\log r)))\) by \S\ref{sub:addition-4}.

Apply \S\ref{sub:addition-3} with a single target system, \(T_\mathrm{grid}=\exp(W^{40})\)
in place of its \(T\), and admissibility requiring regular segments and the current family
in both orders. We obtain \(E\subseteq P'\), \(|P'\setminus E|=O(n L^{-0.15})\), with
label set \(X\) satisfying
\begin{equation}\label{eq:simultaneous-3}
  |X-X|\le e^{h/100}|X|,\qquad
      e^{-h/100}n/|X|\le\#\{x\in E:i(x)=i\}
                          \le e^{h/100}n/|X|\quad(i\in X).
\end{equation}
Here \(i(x)\) is the whole label. Now restrict motions as in \S\ref{sub:addition-4},
requiring \(A_g\le e^h\) computed on \(E\) and at least \(k_g e^{-h}\) matches in \(E^2\).
The cost on \(E\) of removing the failing motions is \(O(n^3 L e^{-h})\). At every
remaining motion, any \(k_g e^{-h}\) or more of the matches in \(E^2\) have source points
occupying at least \(e^{-5h}|X|\) cells. This last statement will be used also when some
points of \(E\) have subsequently been removed.

\subsection{Diameter of a projection with few occupied squares}\label{sub:simultaneous-2}

We give the argument in a form also used in Section~\ref{sec:degree}. Use grids and
matches as in \S\ref{sub:simultaneous-1}. We allow real coordinates in a later use, with
the rows taken on the complexification. For a complex-linear row \(f\) let \(N(f)\) count
the unit square cells of \(\mathbb C\) met by \(f(v(E))\). In the following estimates on a
row we require its variation over a whole geometric grid cell to be \(o(1)\). Thus the
same bound holds on differences between a point and its cell corner, even if the corner is
unoccupied. This holds in \S\ref{sub:simultaneous-1} for every row of norm \(\le
e^{Q^{0.60}}\).

A unit square or disk in the image meets the image of at most
\begin{equation}\label{eq:simultaneous-4}
  C e^{h/100}|X|/N(f)
\end{equation}
source cells, counting cells containing a point with the indicated property. Indeed choose
\(\gg N(f)\) points with image separations greater than ten, by coloring the unit squares.
Take all differences of their cell indices with those of the cells under consideration,
using a representative in the disk or square. These differences of labels are distinct.
Equality would identify the differences of actual coordinates up to two cell errors, which
give \(o(1)\) error under \(f\). Use~\eqref{eq:simultaneous-3}. Consequently, if \(f\)
takes at least \(ne^{-H}\) points into a unit disk then \(\log N(f)\le H+h\). Also
\begin{equation}\label{eq:simultaneous-5}
  \log N(fM_g)\le\log N(f)+7h
\end{equation}
for rows satisfying the cell error requirement on both sides, at each retained motion.
Indeed the \(fM_g\) images of representatives of at least \(e^{-5h}|X|\) cells lie in
\(N(f)\) translated unit squares, by the matches and~\eqref{eq:simultaneous-1}.
Apply~\eqref{eq:simultaneous-4}.

We record the parameters of the next argument. The matrices are simultaneously similar
over \(\mathbb C\) to the diagonal action of \(m\le W^{10}\) embeddings, with multipliers
of absolute log modulus \(O(W^3)\) and the prescribed-slope estimate of
Lemma~\ref{thm:affine} on \(E\). Suppose
\begin{itemize}
\item every word \(f M_{g_1}\cdots M_{g_j}\) of length \(0\le j\le m\) has \(o(1)\) cell
error,
\item \(W^3\le H_1\le L^{0.01}\) and \(H_1\ge 100 m(\log N(f)+7mh+m C_2 W^3)\), where
\(C_2\) is sufficiently large and absolute,
\item any set of at least \(\epsilon n^2\) directed segments of \(E\) has more than
\(n^3\) internal comparisons with retained in-order motion, with \(m^2\epsilon=o(1)\).
\end{itemize}

Then on some \(E_f\subseteq E\) we have
\begin{equation}\label{eq:simultaneous-6}
  |E\setminus E_f|=O(m^2\epsilon n),\qquad
  \operatorname{diam} f(v(E_f))\le\exp(O(m H_1)).
\end{equation}
For the proof start with \(\mathcal F_m=\{f\}\) and for decreasing \(i\) put
\[
  \mathcal F_{i-1}=\{b(M_g-u_i(g)I):
                         b\in\mathcal F_i,\ g\ \text{retained}\}.
\]
In a simultaneous diagonal basis each step kills one more coordinate, so \(\mathcal F_0\)
consists of zero rows. The families are finite. For every row \(b\) arising we have
\begin{equation}\label{eq:simultaneous-7}
  \log N(b)\le H_1/10.
\end{equation}
Expand each product into at most \(2^m\) words with coefficients of modulus \(\le
e^{O(mW^3)}\). Each word has log support \(\le\log N(f)+7mh\)
by~\eqref{eq:simultaneous-5}. Choose a basis of the occurring words from them, maximizing
the absolute determinant in their span. All occurring words are combinations of this basis
with coefficients of modulus at most one by Cramer's rule. Consequently \(b\) is a
combination of at most \(m\) words with coefficients bounded by \(2^m e^{O(mW^3)}\). Each
tuple of their unit squares gives evaluations of \(b\) in a disk of radius \(m2^m
e^{O(mW^3)}\). This proves~\eqref{eq:simultaneous-7}, without any bound on the initial
similarity.

Prove~\eqref{eq:simultaneous-6} by ascending induction. At level zero use diameter
\(D_0=1\) on \(E\). Suppose every member of \(\mathcal F_{i-1}\) has diameter \(\le
D_{i-1}\) on a common set \(E_{i-1}\). Put
\[
  U_i=D_{i-1}\exp((10C+10)H_1)
\]
with \(C\) at least the constant of Lemma~\ref{thm:affine} and the constant in the log
modulus bound. For a fixed \(b\in\mathcal F_i\) there cannot be \(\epsilon n^2\) segments
of \(E_{i-1}\) with
\begin{equation}\label{eq:simultaneous-8}
  |b(v(x)-v(y))|>U_i .
\end{equation}
Indeed, in every internal comparison at a retained motion, the ratio of the two
\(b\)-differences differs from \(u_i(g)\) by at most \(D_{i-1}/U_i\) in absolute value, by
the induction hypothesis. By~\eqref{eq:simultaneous-7}, rounding the four \(b\)-values to
their unit squares puts \(u_i(g)\) in at most \(e^{H_1}\) relative disks of radius \(e^{-C
H_1}\) around nonzero values. This uses~\eqref{eq:simultaneous-8} for the denominator and
\(e^{-C W^3}\le|u_i(g)|\le e^{C W^3}\). By~\eqref{eq:affine-2} these comparisons number
\(< n^3\), a contradiction.

By averaging, omitting \(O(\epsilon n)\) points for one \(b\) suffices for diameter
\(2U_i\). Use a maximum absolute determinant basis of \(\mathcal F_i\), omitting the
points for the basis rows to obtain \(E_i\). Then \(D_i=2m U_i\) suffices for all members,
and this step loses \(O(m\epsilon n)\) points. This proves~\eqref{eq:simultaneous-6}.

In \S\ref{sub:simultaneous-1} take \(\epsilon=L^{-0.03},\ H_1=1000 r^2H\). For any set of
that many segments in relative units, removing the nonregular segments still leaves \(\gg
n^2 L^{-0.03}\) segments, giving \(\gg n^3 L^{0.44}\) comparisons by Cauchy--Schwarz
before \(O(n^3L^{0.16})\) omissions. For \(\|f\|\le e^{Q^{0.55}}\) all words under
consideration have norm at most \(\exp(Q^{0.55}+20rR)\le e^{Q^{0.60}}\). Therefore if
\(f\) takes \(ne^{-H}\) points of \(E\) into a unit disk,~\eqref{eq:simultaneous-6}
applies, giving diameter \(\le e^{\sqrt{RH}}\) on the remainder since \(O(r^3
H)\le\sqrt{RH}\) for large \(n\).

\subsection{Normalizing by maximum determinants}\label{sub:simultaneous-3}

Continue with \S\ref{sub:simultaneous-1}. For the present step assume additionally that on
every subset of \(E\) of size at least \(n/2\), every unit functional on \(v\) has
diameter at least \(e^{-20R}\). Then discarding \(\le W^{O(1)}n L^{-0.03}\) more points,
we obtain a further lower triangular affine normalization satisfying the disk bound on the
remainder as well as the point norm bound.

To see this, on the current set choose \(m\) differences of \(v\) of maximum absolute
determinant and send them linearly to an orthonormal basis by \(A\). A basis exists by the
diameter assumption. All differences in the new coordinates have norm at most \(\sqrt m\)
by maximality. Each unit functional has diameter at least \(1/\sqrt m\) because some basis
vector gives such an evaluation. We have \(\|A\|\le\sqrt m e^{20R}\), by taking an output
unit functional maximizing the norm of its pullback and using its diameter. Compose on the
left with a unitary chosen so \(A\) is lower triangular, using orthogonalization of
columns starting at the last. Translate one point to zero.

If a unit functional in these coordinates violates the disk bound,
apply~\eqref{eq:simultaneous-6} in the old chart, on the fixed \(E\) from
\S\ref{sub:simultaneous-1}, to \(e^R\) times the pullback of that functional. Its norm
fits the restriction. Since it takes at least \(ne^{-H}\) points of \(E\) into a unit
disk, the last conclusion of \S\ref{sub:simultaneous-2} applies. Thus removing at most
\(O(r^2 n L^{-0.03})\) points of the current set gives a new diameter \(\le
e^{-R+\sqrt{RH}}\) for that unit functional in the current chart. Every determinant of
\(m\) differences now has modulus \(\le e^{-R+\sqrt{RH}} m^{O(m)}\) in this chart by using
this functional as the first row in an orthonormal basis and expanding. In the old
coordinates the maximum determinant has therefore fallen by at least the factor
\(e^{R/2}\). Repeat the chart choice and test.

The initial maximum determinant is at most \(e^{O(mR)}\) by~\eqref{eq:simultaneous-2}. The
diameter assumption gives a lower bound \(e^{-20mR}\), since we can add one column at a
time tested by a unit functional perpendicular to the preceding columns. Thus \(O(m)\)
iterations suffice. All claims about the size of the current set hold throughout since the
losses even through this many iterations are \(o(n)\). This gives the reconditioning.

With the final chart write \(V\) for its new coordinates and \(S\) for this remainder. We
check~\eqref{eq:simultaneous-1} on the updated motion family. Require at least \(k_g
e^{-h}\) point matches on \(S\), as permitted at the end of \S\ref{sub:simultaneous-1}.
For any retained motion, the source labels in the grid of \S\ref{sub:simultaneous-1} of
these matches number at least \(e^{-5h}|X|\). To ensure this gives large mass \textbf{on
\(S\)}, first omit cells with fewer than \(ne^{-10h}/|X|\) points of \(S\), for a loss
\(\le ne^{-10h}\), and require \(\ge k_g e^{-h}\) matches on this slightly smaller set.
The resulting omittable match cost in the family of comparisons on the smaller set is as
before. We may keep this smaller set in the conclusion. It still satisfies the disk bound
and the norm bound. In these matched cells there are at least \(ne^{-15h}\) points of the
smaller set. The transformed source coordinates of each are within \(e^{-Q^{0.61}}\) of an
actual match by the bound on \(\|A\|\) and the grid widths. The norm of the transformed
linear part is \(\le e^{O(R)}\) a priori, since \(\|A^{-1}\|\le e^{O(R)}\) by the columns
that defined it. Thus the affine map in the new coordinates sends all these points to
vectors of norm \(\le 3\sqrt m\), even for points that are not matches. If the transformed
operator norm were \(>e^{2R}\), a unit linear functional on the source, obtained by
normalizing the pullback of a maximizing output functional, would take these points into a
disk of radius \(3\sqrt m e^{-2R}\). This contradicts the disk bound. We
get~\eqref{eq:simultaneous-1}.

\subsection{Adding one embedding}\label{sub:simultaneous-4}

Inductively suppose we have normalized the first \(m-1\) coordinates as \(v_0\),
with~\eqref{eq:simultaneous-1}, the disk bound and the point norm bound. The working set,
denoted \(P'\), has lost \(o(n)\) points. Take the next coordinate \(Z=Z_m\) with its
individual normalization of \S\ref{sub:simultaneous-1}. Let
\[
  \epsilon=L^{-0.03}.
\]
Minimize \(s\ge0\) so that an affine function \(\ell\) of \(v_0\) has
\[
  |Z(x)-\ell(v_0(x))|\le s
  \quad\text{on some }Y\subseteq P',\quad |Y|\ge n\epsilon .
\]
This minimum exists, by the finite number of subsets and the closedness of the
finite-dimensional restriction spaces. For \(m=1\) use \(\ell\) constant.

Here is an observation on detecting small values of an affine function at the matched
points of the old chart. When \(m\ge2\) keep the grid from \S\ref{sub:simultaneous-1} for
that chart, in its coordinates \textbf{before} reconditioning, with \(X,E\) as there. Fix
the present \(P'\) as the set at the end of \S\ref{sub:simultaneous-3} for the previous
\(m-1\) coordinates. Any specified \(k_g e^{-h}\) or more matches in \(P'\times P'\) at a
retained motion occupy \(\ge e^{-5h}|X|\) source cells, each with at least
\(ne^{-10h}/|X|\) points of \(P'\), by \S\ref{sub:simultaneous-3}. Even if the matches are
required to belong to smaller subsets, in the disk argument here we count the whole cells
on this fixed \(P'\). Their diameters in the normalized chart are \(\le e^{-Q^{0.61}}\).
In particular, if the modulus of an affine function on the source points of these
incidences is \(\le b\), then its linear part has norm \(\le 2b e^R\). Otherwise a unit
functional takes all the indicated cells on the subset into a disk of radius
\(b/\|\text{linear part}\|+e^{-Q^{0.61}}<e^{-R}\), impossible by the disk bound. This
reasoning also covers \(b=0\). The number of points in these cells is at least
\(ne^{-15h}>ne^{-H}\). The constant term satisfies \(|c|\le b+2\sqrt r\,\|\text{linear
part}\|\).

If \(s=0\) and \(m\ge2\), compare regular segments of \(Y^2\) in order, also excluding
segments on the rich subfield-lines of \S\ref{sub:incidences-5} for the pairs of
embeddings \((j,m)\), \(j<m\). This excludes at most \(O(r n^2 L^{-0.1})\) segments. There
are \(\gg n^2\epsilon^2\) segments left. Among the comparisons we may require \(\ge k_g
e^{-h}\) matches from \(Y\) to \(Y\), at loss \(O(n^3 L e^{-h})\). On these incidences the
relation \(Z=\ell(v_0)\) shows
\[
  \ell(M_g v_0(x)+b_g)-u_m(g)\ell(v_0(x))-t_g=0,
\]
where \(t_g\) is the scalar translation of \(Z\) and \(M_g,b_g\) refer to \(v_0\). By the
observation, its linear part vanishes identically. The linear part of \(\ell\) is nonzero
by injectivity on \(Y\). Therefore \(u_m(g)\) is an eigenvalue of \(M_g\), hence equals
one of the \(u_j(g)\) for \(j<m\). The comparison bound of \S\ref{sub:incidences-5} gives
a cost \(O(r n^3 L^{0.1})\), plus the previous omissions. This is impossible by
Cauchy--Schwarz since \(\epsilon^4\sqrt L=L^{0.38}\). For \(m=1\) zero width is already
impossible by injectivity.

Write
\[
  w=(Z-\ell(v_0))/s,\qquad v=(v_0,w).
\]
We have \(|w|\le1\) on \(Y\). On all matched points the new row acts by
\begin{equation}\label{eq:simultaneous-9}
  w(gx)=u_m(g) w(x)+c_g v_0(x)+b'_g.
\end{equation}
At any retained motion with \(\ge k_g e^{-h}\) matches from \(Y\) to \(Y\),
\(\|c_g\|,|b'_g|\le e^{2R}\) by the observation with \(b=1+|u_m|\) and the individual
slope bound. For \(m=1\) the translation bound follows from one match.

There cannot be a set \(A\) of \(\ge n\epsilon\) points with \(|w|>e^{5R}\). Otherwise
compare the regular segments of \(A\times Y\) in order, requiring at least \(k_g e^{-h}\)
matches on \(Y\), at the same cost since the second endpoint must go from \(Y\) to \(Y\).
For the outside endpoints~\eqref{eq:simultaneous-9} gives
\[
  |w(x')/w(x)-u_m(g)|\le e^{-2R}.
\]
Apply \S\ref{sub:affine-4} to the ratios \(w(x')/w(x)\) using the multiplier \(u_m(g)\) in
\(Z\). The error is small enough since \(|u_m(g)|\ge e^{-C W^3}\). The cost of these
middle-range comparisons is \(O(n^3)\). Even with the previous omissions this contradicts
the lower bound \(\gg n^3 L^{0.38}\).

Delete these \(<n\epsilon\) points of large \(w\). To check~\eqref{eq:simultaneous-2} on
the new set, require \(\ge k_g e^{-h}\) matches there at the same permissible cost on it.
Apply the observation now with \(b=e^{5R}(1+|u_m|)\) in~\eqref{eq:simultaneous-9}, to get
\(\|c_g\|\le e^{7R}\). This ensures~\eqref{eq:simultaneous-2}. For any unit functional on
\(v\) with coefficient of \(w\) of modulus \(\ge e^{-10R}\), a diameter \(<e^{-20R}\) on
at least \(n/2\) points contradicts minimality of \(s\) after division by that coefficient
and adjusting the constant. With a smaller coefficient the old unit direction after
normalization has diameter \(<e^{-R}\) on those points by \(|w|\le e^{5R}\), contradicting
the disk bound in the old coordinates. This proves the diameter assumption needed for
\S\ref{sub:simultaneous-3}. Apply \S\S\ref{sub:simultaneous-1}--\ref{sub:simultaneous-3}
at this \(m\). This completes the induction, with total losses \(W^{O(1)} nL^{-0.03}\) and
the initial point losses from \S\ref{sub:simultaneous-1}. They fit the stated bounds.

The surviving point set has the asserted size, and the number of comparisons among regular
segments of it with either direct order excluded is \(O(n^3 L^{0.16})\). Its
\(\Pi_0\)-probability is \(O(L^{-0.17})\) by \S\ref{sub:incidences-2}. Each segment under
\(\Pi_0\) is uniform, so the omitted points and nonregular segments cost \(O(L^{-0.01})\)
in probability. This proves Proposition~\ref{thm:simultaneous}.
\end{proof}

\section{Bounding the degree by simultaneous affine coordinates}\label{sec:degree}

Let \(P\subset\mathbb C\) be a set of \(n\) points, \(L=\log(2n)\), \(W=\log L\), and
\(|\Delta(P)|\le n/\sqrt L\). Normalize by a direct similarity to have \(0,1\in P\), and
put \(F=\mathbb Q(P)\).

\begin{proposition}[Assertion~\ref{assertion:A}]\label{thm:degree}
For sufficiently large \(n\), \(F\) is a number field of degree at most \(100W^2\). It is
stable under complex conjugation.
\end{proposition}

\begin{proof}
We use Proposition~\ref{thm:simultaneous}, an estimate for growth of grid labels by a
contracting difference of matrices, and the entropy test of Proposition~\ref{thm:graphs}.
The argument includes embeddings taking multipliers of rotations off the unit circle.

We describe the chain of implications before choosing scales. Assume there are too many
embeddings. Use the orbits of the two conjugation operations to find many pairs of
reciprocal multipliers or many individual rotations. On a restricted list of these orbits
the simultaneous normalization of Section~\ref{sec:simultaneous} gives point coordinates
spread in every real direction. We choose an order and scales for the blocks so that the
motions are close to block diagonal. This has two uses. A difference of two motions'
linear parts will give a contraction invertible in every direction. The graphs of the
motions themselves will also have the block planes required in \S\ref{sub:graphs-1}.

For the first use, let \(X\) be the occupied cells at a fine mesh \(e^{-T}\), in real
dimension \(d\). We prove that \(\log |X|\) is almost \(dT\). To see why one should expect
this, compare two features of an iterated sum of a progression and its images under the
contraction.
\begin{itemize}
\item The progression lies inside a fixed sum and difference of occupied labels. A motion
matching many of these labels can be used in a covering estimate. This gives an upper
bound for the volume of the thickened sum in terms of \(|X|e^{-dT}\).
\item The long generators of the progression have substantial width in every direction. At
a suitable iterate of the contraction, any frequency in a large range detects oscillation
along at least one such generator without aliasing on its integer parameter. This gives a
lower bound for the same volume by Fourier inversion.
\end{itemize}

For the second use, we sum the entropy deficits on successive grids. The estimate on
\(|X|\), together with cell population bounds, forces near-maximal entropy on some step
even after conditioning on approximate directions of the graphs.
Proposition~\ref{thm:graphs} rules this out. The proof below keeps track of a deficit much
smaller than \(T\), since we need the deficit \emph{per step} to be small.

\subsection{The embeddings and the reference law}\label{sub:degree-1}

By \S\ref{sub:incidences-5}, \(F\) is generated by the unit-modulus ratios of differences
of equal length and so is conjugation-stable. Write \(\tau\) for this nontrivial
involution (the points cannot be collinear for large \(n\)). The embeddings \(F\to\mathbb
C\) are acted on by two commuting involutions, precomposition by \(\tau\) and
postcomposition by ordinary conjugation. On any multiplier \(u\) of a direct motion
comparing two nonzero equal-length segments, the corresponding actions on the embedding
value are inversion and complex conjugation. An orbit is of one of three types.
\begin{enumerate}
\item two real embeddings exchanged by \(\tau\).
\item a pair of conjugate complex embeddings exchanged by \(\tau\), with multipliers on
the unit circle.
\item four complex embeddings, with multipliers
\(\lambda,\overline\lambda,1/\lambda,1/\overline\lambda\).
\end{enumerate}

Let \(\Pi_0\) be the comparison law in \S\ref{sub:incidences-2}. Each single segment is
uniform, and the probability of a family of \(N\) ordered comparisons is
\(O(\sqrt{N/(n^3\sqrt L)})\). If \(\mathcal D\) is a fraction \(\rho\) of all directed
nonzero segments then
\begin{equation}\label{eq:degree-1}
  \Pi_0\{\text{both segments in }\mathcal D\}\ge\rho^2,
\end{equation}
by conditioning on length and Jensen. These estimates allow imposing some restrictions by
probability as well as by unweighted count.

Suppose the number of embeddings exceeds \(100W^2\), possibly infinite. Subdivide the
four-element orbits using the following rule on one fixed representative \(\lambda\),
viewed as a function of the in-order comparison. Write
\[
  Q_0=L^{0.0001},\qquad \eta=L^{-0.006}.
\]
If \(\Pi_0\{||\lambda|-1|>e^{-Q_0}\}\le\eta\), call the orbit nearly compact. Of the
remaining orbits, call an orbit nearly real if
\(\Pi_0\{|\operatorname{Im}\lambda|>e^{-Q_0}\}\le\eta\). The rest are called separated.
Group the exact compact case with the nearly compact ones. There are now at most four
groups. Select \(m=\lceil W^2\rceil\) orbits from a single group. Use the following list
of embeddings in the given order within each orbit.
\begin{itemize}
\item for compact or nearly compact orbits use just the chosen representative and its
ordinary conjugate.
\item for real orbits use the two embeddings.
\item for nearly real and separated orbits use all four, the representative and its
conjugate followed by their precompositions by \(\tau\).
\end{itemize}

Apply Proposition~\ref{thm:simultaneous} to the resulting list in consecutive orbit order,
with \(h=W^{100}, H=W^{200}, R=W^{400}\). The exclusions of endpoints and motions there
together have \(\Pi_0\)-probability \(O(L^{-0.01})\). Thus in a separated orbit there
exist retained motions witnessing the two strict inequalities in the tests above, possibly
different motions. For the nearly real or nearly compact groups impose the complementary
smallness conditions on the selected list at a further cost \(O(m\eta)\) in probability,
for both orders of the target. Negation of \(\lambda\) does not affect those tests. We can
restrict throughout to motions occurring in comparisons passing these initial tests,
always requiring both direct orders. The first-witness assertions for separated orbits use
just these initial exclusions.

For each selected embedding there is a retained motion with \(|\lambda^2-1|\ge
e^{-W^{500}}\), writing \(\lambda\) here for its own multiplier. Indeed otherwise all
retained comparisons would have slopes in two relative disks about \(1,-1\), impossible
by~\eqref{eq:affine-2}, for example with parameter \(W^{450}\), and the
count-to-probability bound. The estimate holds on the selected set by
Proposition~\ref{thm:simultaneous}.

\subsection{Real linear maps on the successive quotients}\label{sub:degree-2}

The coordinates of Proposition~\ref{thm:simultaneous}, translated by the value at one
point, lie in a real form of real dimension equal to the number of listed embeddings. In
the original coordinates this real form consists of lists with real entries on the real
embeddings and conjugate entries at conjugate embeddings. The complex-linear invertible
change transports this real form to a new one, denoted \(E\). In particular the ambient
space is \(E\oplus iE\) over the reals, even though the two summands may meet at very
small angles. Use its induced Euclidean metric. Each norm-one real linear form extends to
a complex-linear functional on the ambient complexification of norm at least one, so the
real slab estimate at half-width \(e^{-R}\) and mass \(ne^{-H}\) holds by applying the
disk estimate of Proposition~\ref{thm:simultaneous} to the extension divided by its norm.
Here an interval of the real functional corresponds to a subset of the complex disk on
\(E\). Take real orthonormal coordinates respecting the flag of whole orbits. This is
possible since the complex lower triangular changes preserve the vanishing of successive
initial lists, and each whole orbit in the list is closed under ordinary conjugation. We
get real block lower triangular motion matrices of norm at most \(e^{2R}\). Each orbit
quotient is simultaneously similar to the real representation on the embeddings selected
from that orbit. For a nearly compact orbit this uses just the conjugate pair in the
selected list. Indeed the induced maps on the successive quotients are conjugated by the
fixed isomorphisms induced by the triangular change.

We describe the changes \textbf{on each quotient}, applied as a block diagonal linear
transformation in the orthonormal coordinates. In each change multiply by a common
positive scalar on that quotient to give least singular value one, with norm equal to the
corresponding condition number. In particular the slab estimate persists through all the
changes. In the real pair case the desired action is
\(\operatorname{diag}(\lambda,1/\lambda)\). For the complex pair it is ordinary complex
multiplication by \(\lambda\). For a four-element orbit it is the direct sum of two such
complex multiplications for \(\lambda,1/\lambda\), with a further modification for the
nearly real case below.

We verify the condition number bounds. The two gap estimates below use
\[
  \lambda^2-1=(|\lambda|^2-1)+2i\lambda\operatorname{Im}\lambda .
\]
\begin{itemize}
\item In the real pair case a witnessing motion above separates its two eigenvalues by
\(\ge e^{-2W^{500}}\) using the bounds \(e^{-C W^3}\le|\lambda|\le e^{C W^3}\) for all
retained motions. The two eigenline projections have norm \(\le e^{W^{510}}\) by the
linear interpolation formula. Taking orthonormal coordinates on each eigenline gives the
required change with condition number \(\le e^{W^{520}}\).
\item In the compact and nearly compact case a witness with \(|\lambda^2-1|\ge
e^{-W^{500}}\) has \(|\operatorname{Im}\lambda|\ge e^{-2W^{500}}\). In an orthonormal
basis the quotient matrices are
\((\operatorname{Re}\lambda)\mathrm{Id}+(\operatorname{Im}\lambda)J_0\), where \(J_0\) is
similar over the reals to the standard quarter turn. Its norm is at most \(e^{W^{510}}\)
by the witness. This norm equals the condition number of the similarity, by singular-value
decomposition. Use that change. On all the selected motions \(\lambda\) can be replaced by
\(\lambda/|\lambda|\) up to error \(e^{-Q_0}\).
\item In the four-element case we first split off the two real planes for \(\lambda\) and
\(1/\lambda\). In the separated case use a witness for \(||\lambda|-1|>e^{-Q_0}\). In the
nearly real case the witness with \(|\lambda^2-1|\ge e^{-W^{500}}\) gives a gap
\(||\lambda|-1|\ge e^{-2W^{500}}\), since \(|\operatorname{Im}\lambda|\le e^{-Q_0}\). The
two lists of two eigenvalues have cross separations at least \(e^{-2Q_0}\), or
\(e^{-3W^{500}}\) respectively. The corresponding spectral projections have norms \(\le
e^{O(Q_0)}\) or \(\le e^{W^{510}}\) respectively. For example use the two monic real
quadratics with those root lists and a Bézout identity with linear multipliers. Its
coefficient matrix has determinant up to sign the product of the four cross differences,
and all entries are bounded by \(e^{O(W^3)}\). Evaluating the resulting projection
polynomials at the witness proves the bounds, allowing repeated roots within either list.
The planes are common invariant planes since the original representation is a direct sum.
Use separate orthonormal coordinates on the planes for the induced metric on each. The
splitting change has condition number bounded by a constant times the sum of the two
projection norms.
\item For separated orbits, the other witness with \(|\operatorname{Im}\lambda|>e^{-Q_0}\)
also has \(|\operatorname{Im}(1/\lambda)|\ge e^{-2Q_0}\). The quarter-turn argument now
gives ordinary complex coordinates on both planes with total condition number \(\le
e^{O(Q_0)}\).
\item For nearly real orbits, on each invariant plane use an orthonormal basis with the
quarter-turn structure \(J_0\) of the form
\[
  \begin{pmatrix}0&-1/a\\a&0\end{pmatrix},
                   \qquad a\ge1.
\]
This follows from the same singular-value decomposition (the sign may be changed by a
reflection). The actual lower entries of the motion matrices have size \(\le e^{W^{520}}\)
by the norm bounds, whatever the size of \(a\). The upper entries are \(\le e^{-Q_0/2}\)
in absolute value, including on the reciprocal plane. The two real diagonal scalars on the
planes are \(\operatorname{Re}\lambda,\operatorname{Re}(1/\lambda)\). The second is within
\(e^{-Q_0/2}\) of \(1/\operatorname{Re}\lambda\). Reorder these four coordinates to take
first the two first coordinates, one from each plane, and then the two second coordinates.
Up to the stated small errors this gives two successive real reciprocal pairs, with a
lower block between them.
\end{itemize}

\subsection{Removing the lower entries at the scale of the test}\label{sub:degree-3}

Use the real reciprocal pairs, complex reciprocal pairs and single compact complex
coordinates just described as the final blocks, \(r=m\) or \(2m\), of real dimensions
\(2\beta_i\) with \(\beta_i=1\) for real pairs or compact coordinates and \(\beta_i=2\)
for complex reciprocal pairs. Put
\[
  (A,T)=
  \begin{cases}
     (L^{0.0003},L^{0.001}) &\text{for the separated group},\\
     (W^{3000},L^{0.00005}) &\text{otherwise}.
  \end{cases}
\]
Multiply block \(i\) by \(\exp((r+1-i)A)\). Denote the resulting point map by \(z_0\) and
the motion matrices by \(M_g\). For sufficiently large \(n\) we have
\begin{equation}\label{eq:degree-2}
  \begin{aligned}
  &\|z_0\|\le e^{10r A},\qquad
        \|M_g\|+\|M_g^{-1}\|\le e^{O(W^3)},\\
  &M_g=\operatorname{diag}(D_i(g))+N_g+E_g,\qquad
    \|N_g\|\le e^{-A/2},\quad \|E_g\|\le e^{-10T}.
  \end{aligned}
\end{equation}
Here \(N_g\) is strictly block lower triangular. The matrix \(D_i\) is complex
multiplication by a number of modulus 1 in the compact case and \((x,y)\mapsto(\lambda_0
x,\lambda_0^{-1} y)\) in the other cases, over \(\mathbb K_i=\mathbb R\) or \(\mathbb C\).
We use the actual value \(\lambda_0=\lambda\) for real and separated orbits and
\(\lambda_0=\operatorname{Re}\lambda\) for nearly real ones. The errors \(E_g\) vanish in
the separated and real groups. In the other cases the amplification by \(e^{rA}\) of
errors \(\le e^{-Q_0/2}\) is harmless since \(rA+10T=o(Q_0)\). All earlier lower blocks
are small by the changes of scales and the condition number estimates,
giving~\eqref{eq:degree-2}. The slab estimate continues to hold. The swapped-target matrix
for a comparison is exactly the negative before any approximation.

For a reciprocal pair whose coordinates on the source and target are \((a,b),(c,d')\),
respectively, arrange them in the matrix
\[
  \begin{pmatrix} a & d'\\ c & b\end{pmatrix}.
\]
The paired tangent for \(D_i\) is \(L_u\) with direction \(u=(1,\lambda_0)\) in projective
coordinates. Its two endpoint determinants are
\((|\lambda_0|/(1+|\lambda_0|^2))^{\beta_i}\ge e^{-W^4}\). For a compact block with
complex source \(a\), target \(c\), make the real isometric change to the two complex
numbers \((a+c)/\sqrt2,\,-i(c-a)/\sqrt2\), used as two real rows in a matrix. A rotation
of angle \(\theta\) has paired tangent \(L_u\) for \(u=(\cos(\theta/2),\sin(\theta/2))\).
The endpoint projections have determinant \(1/2\) on that tangent.

\subsection{A terminal grid and projected size}\label{sub:degree-4}

Put \(d=\sum_i 2\beta_i\) and use real coordinate cells of side \(\delta=e^{-T}\) on
\(z_0\). The number of labels has log \(O(r(T+rA))\le L^{0.0015}\), and the degrees and
sum bound in \S\ref{sub:addition-4} are \(\le e^{O(r(W^3+\log r))}\)
by~\eqref{eq:degree-2}. By \S\ref{sub:addition-3} with \(T_\mathrm{grid}=\exp(W^{40})\) as
in \S\ref{sub:simultaneous-1}, there is a subset \(S\) of size at least
\(n(1-O(L^{-0.0025}))\) with label set \(X\) satisfying
\begin{equation}\label{eq:degree-3}
  |X-X|\le e^{h/100}|X|,\qquad
   n e^{-h/100}/|X|\le \#\{x\in S:i(x)=i\}
                                  \le n e^{h/100}/|X|\quad (i\in X).
\end{equation}
Here admissibility requires both ordered motions to be retained. Before the extraction the
omitted comparisons and endpoints cost \(O(L^{-0.01}+m\eta)\) in probability, so the bound
on the exceptional fraction at the end of \S\ref{sub:addition-3} suffices. Apply also the
two tests of \S\ref{sub:addition-4} computed on \(S\), as in \S\ref{sub:simultaneous-1}.
At a retained motion there are at least \(e^{-5h}|X|\) source labels with matches in
\(S^2\). The additional lost comparisons cost \(O(n^3 L e^{-h})\) in either order. The
total \(\Pi_0\)-probability cost of all exclusions, including endpoints outside \(S\), is
\(O(L^{-0.0025})\).

We need that for every unit real row \(\ell\) in these coordinates,
\begin{equation}\label{eq:degree-4}
  \ell(z_0(S))\ \text{cannot be covered by } e^{W^{4000}}
                               \text{ intervals of length } e^{-W^{5000}}.
\end{equation}
Suppose otherwise. Use \(f=e^{W^{5000}}\ell\) on the complexification, so \(\log
N(f)\le2W^{4000}\). The complexified action is still simultaneously similar to the
original diagonal one with all the listed embeddings. Words of length at most \(d\le4m\)
have row norm at most \(\exp(W^{5000}+O(m W^3))\) by~\eqref{eq:degree-2}, so their cell
errors tend to zero. Apply \S\ref{sub:simultaneous-2} with \(S\) in place of \(E\), \(d\)
in place of its \(m\), \(H_1=W^{4020}\) and \(\epsilon=L^{-0.001}\). For its last
hypothesis, \(\epsilon n^2\) segments give internal comparison probability \(\ge
L^{-0.002}\) by~\eqref{eq:degree-1}, while the exclusions cost \(O(L^{-0.0025})\) and any
\(n^3\) comparisons have probability \(O(L^{-1/4})\). Thus~\eqref{eq:simultaneous-6} gives
diameter \(\le e^{W^{4040}}\) for \(f\) on \(n(1-o(1))\) points. Dividing by the scaling
contradicts the real slab estimate. This proves~\eqref{eq:degree-4}.

\subsection{A contracting matrix and a progression}\label{sub:degree-5}

Choose two motions with contracting difference as follows. Partition the list of all
original complex multiplier values with mesh \(e^{-2H_0}\), \(H_0=W^{2000}\). Since the
retained comparisons have probability \(1-o(1)\), their count is \(\gg n^3\sqrt L\). There
are \(\le e^{30m H_0}\) bins by the modulus bounds. Use the largest bin and the
prescribed-slope estimate with parameter \(mH_0\) about each multiplier of one of its
motions to find a second motion in that bin separated from the first in \textbf{each}
multiplier by at least \(e^{-C_1 mH_0}\), with \(C_1\) a sufficiently large absolute
constant. Indeed the cost of the forbidden disks is \(O(m n^3 e^{-100mH_0})\).
By~\eqref{eq:degree-2}, the difference \(D_0\) of these two real matrices satisfies
\begin{equation}\label{eq:degree-5}
  \|D_0\|\le e^{-H_0},\qquad \|D_0^{-1}\|\le e^{W^{2010}}.
\end{equation}
Indeed the original scalar differences have absolute values between \(e^{-C_1mH_0}\) and
\(2e^{-2H_0}\). Replacing the scalars as in \S\ref{sub:degree-3} changes each difference
by at most \(O(e^{-Q_0/2})\) in the nearly real and nearly compact cases. The resulting
moduli are precisely the singular values of the difference of the block diagonal parts
in~\eqref{eq:degree-2}, with repetition for complex scalars. The strictly lower parts are
much smaller than the lower singular value in the block diagonal estimate.

Put \(Z_0=\delta X\), \(B_\delta=B(0,10\sqrt d\,\delta)\) a closed Euclidean ball, and
\(C=Z_0-Z_0+B_\delta\). For \(q\ge0\),
\begin{equation}\label{eq:degree-6}
  \sum_{j=0}^q D_0^j(2C)\subseteq F_q+C,\qquad
                       |F_q|\le\exp(O((q+1)h)).
\end{equation}
To verify the covering bounds let \(U=Z_0+B_\delta/4\). Any fixed sum and difference of
\(Z_0\), thickened by \(e^{O(W^3)} B_\delta\), has volume \(\le \delta^d|X|e^{O(h)}\),
by~\eqref{eq:degree-3} and~\eqref{eq:addition-2}, using \(d(W^3+\log(2d))\ll h\). This
holds also for \(M_g Z_0\), by the norm and inverse bounds of~\eqref{eq:degree-2}. For any
retained motion,
\[
  U\cap\left(M_g Z_0+b_g+e^{C_2 W^3}B_\delta\right)
\]
has volume at least \(\delta^d|X|e^{-O(h)}\) with \(C_2\) sufficiently large. In fact each
of the \(\ge e^{-5h}|X|\) matched source labels gives a target corner within
\(e^{O(W^3)}\delta\) of the image of its corner. The degree bound gives at least
\(e^{-O(h)}|X|\) distinct such target labels. Use disjoint balls of radius \(\delta/4\)
about these target corners in the intersection. Writing \(D\) for the intersection, the
volume triangle inequality of \S\ref{sub:addition-1} gives
\[
  |M_g C+U|\le |M_g C-D|\,|D+U|/|D|\le \delta^d |X|e^{O(h)} .
\]
Here bound \(D\) in the first numerator by the thickened image and in the second by \(U\).
The same upper bound holds for \(2C+U\) directly. Since \(U-U\subseteq C\), the covering
estimate there covers each of \(M_g C,2C\) by \(e^{O(h)}\) translates of \(C\). As \(C\)
is symmetric, \(D_0 C\) is also so covered, by first covering with translates of \(2C\).
Iterate by applying \(D_0\) to the previous inclusion and covering \(2C+D_0 C\) to
obtain~\eqref{eq:degree-6}.

Apply~\eqref{eq:addition-3} to \(X\) and multiply by \(\delta\), giving a proper
progression
\[
  B=\left\{\sum_{i=1}^k j_i\beta_i':
           |j_i|\le N_i,\ j_i\in\mathbb Z\right\}\subseteq 2(Z_0-Z_0),
  \qquad Z_0\subseteq A_1+2B,
\]
with \(k,\log(2|A_1|)\le W^{700}\). Call indices with \(N_i\ge e^{W^{2200}}\) long. For a
real row \(\xi\) put \(m(\xi)=\max_{i\ \mathrm{long}} N_i|\xi\beta_i'|\), with zero for an
empty maximum. Then
\begin{equation}\label{eq:degree-7}
  e^{-W^{5100}}\|\xi\|\le m(\xi)\le e^{20rA}\|\xi\|.
\end{equation}
The upper bound follows by membership of \(N_i\beta_i'\) in \(2(Z_0-Z_0)\)
and~\eqref{eq:degree-2}. Failure of the lower bound for a unit row would, upon freezing
the offset and all short indices in the cover of \(Z_0\), cover \(\xi(z_0(S))\) by at most
\(\exp(O(W^{700}(1+W^{2200})))\) intervals of length \(O(k e^{-W^{5100}}+\sqrt
d\,\delta)\), contradicting~\eqref{eq:degree-4}.

\subsection{Size of the grid}\label{sub:degree-6}

Take \(q=\lceil3T/H_0\rceil\), \(p=\lceil100dT\rceil\). Let \(\mu\) be the law of
\[
  \sum_{j=0}^q D_0^j\sum_{l=1}^p B_{j,l},
\]
where all \(B_{j,l}\) are independent and uniform on the subprogression using just the
long indices. For \(e^{W^{5200}}\le\|\xi\|\le e^{2T}\), we claim
\(|\widehat\mu(\xi)|\le2^{-p}\), using characters \(e^{2\pi i \xi x}\).

Indeed put \(m_j=m(\xi D_0^j)\) for all \(j\ge0\).
By~\eqref{eq:degree-5},~\eqref{eq:degree-7}, \(m_0\ge10\) and \(m_j<10\) for \(j\ge q\),
since \(rA=o(T)\). Take the last \(j\) with \(m_j\ge10\). The characteristic polynomial of
\(D_0^{-1}\) expresses \(\xi D_0^j\) as a combination of the next \(d\) rows with
coefficients of magnitude \(\le2^d e^{d W^{2010}}\), by Cayley--Hamilton
and~\eqref{eq:degree-5}. Hence
\[
  10\le m_j\le10d\,2^d e^{dW^{2010}}
                                \le e^{W^{2100}}.
\]
For a maximizing long index \(i\), \(|\xi D_0^j\beta_i'|<1/4\) and \(N_i|\xi
D_0^j\beta_i'|\ge10\). The normalized geometric sum on \([-N_i,N_i]\) at this frequency
has modulus \(<1/2\), and taking the \(p\)-th power proves the claim. This argument
requires no conditioning estimate on the long generators.

Convolve \(\mu\) with the centered Gaussian of covariance \(\delta^2 I\). The new density
is at most \(\exp(O(dW^{5200}))\) by Fourier inversion. On the lowest frequencies use the
volume bound. On the indicated middle range use \(2^{-p}\) times the integral \(O(1)^d
e^{dT}\) of the Gaussian transform, and above \(e^{2T}\) use the Gaussian tail. With
probability at least \(1/2\) the noise lies in \(B_\delta\). At any level the sum of \(p\)
copies of the long progression is covered by \((2p+1)^k\) translates of \(B\), by
splitting its parameter intervals. Thus~\eqref{eq:degree-6} and the volume bound on
\(C+B_\delta\) show that the support of \(\mu\) thickened by \(B_\delta\) has volume at
most
\[
  \delta^d |X|\exp\big(O((q+1)(h+k\log(2p)))\big).
\]
Comparing gives
\begin{equation}\label{eq:degree-8}
  \log |X|\ge dT-O(dW^{5200}+(q+1)W^{710})
                                 \ge dT-TW^{-1200}.
\end{equation}

\subsection{Choice of scale and conclusion}\label{sub:degree-7}

Let \(\Pi\) be \(\Pi_0\) conditioned on the retained comparisons. It
satisfies~\eqref{eq:incidences-4} with \(A\) there equal to \(2W\). Take
\(J\in[W^{12},2W^{12}]\) a multiple of \(\log2\), and round all the paired block
directions in \S\ref{sub:degree-3} to accuracy \(e^{-2J}\) in projector norm using a label
\(V_0\) with entropy \(O(rJ)\). Such nets exist by ordinary fixed-dimensional packing in
each block. The tangent \(T_g\) to the exact paired affine graph is within \(e^{-3J}\) of
the direct sum of the block planes in projector norm by~\eqref{eq:degree-2}. Indeed a unit
graph vector changes by at most \(\|N_g+E_g\|\) when replacing the linear part on its
source, in both directions. Consequently the label specifies the tangent to within
\(O(e^{-J})\).

Use nested grids on \(z_0\) with common shift uniform modulo side one, from side one down
by successive log steps \(2J\) to the last side at least \(e^{-T}\). At every shift the
last-grid entropy for a uniform point of \(S\) is at least \(dT-O(TW^{-1200}+dJ)\)
by~\eqref{eq:degree-3},~\eqref{eq:degree-8} and bounded overlap with at most \(e^{O(dJ)}\)
terminal cells. Each endpoint law under \(\Pi\) gives the same single entropies up to
\(o(1)\). Indeed the total variation difference is \(O(L^{-0.0025})\), and the log label
count is \(\le L^{0.0015}\). We use the entropy difference bound
\(H_2(\epsilon)+\epsilon\log N\) at total variation \(\epsilon\) on \(N\) labels, by
coupling. The pair of matched endpoints \(x,x'\) loses at most \(O(W)\) from the sum of
the entropies, by~\eqref{eq:incidences-5}.

For each step consider the deficit from \(4dJ\) of the conditional entropy of the finer
pair label given the coarser one and \(V_0\). It is nonnegative by the label count. By the
chain rule, subtracting the initial entropy and the cost of \(V_0\) just once, the sum of
these deficits is at most
\[
  O(TW^{-1200}+dJ+drA+d\log(2d)+rJ+W).
\]
Dividing by \(\lfloor T/(2J)\rfloor\) gives \(o(1)\) for both choices of \(A,T\). For each
step, by averaging the shift, the expected probability of either endpoint lying within a
fraction \(e^{-J/2}\) of a coarser boundary is \(O(d e^{-J/2})\). By averaging and
Markov's inequality some shift and step have both \(o(1)\) deficit and boundary
probability at most \(e^{-J/4}\).

Rescale \(z_0\) by the reciprocal geometric mean of the two selected sides to obtain
\(z\), so the new grids have sides \(e^{\pm J}\) and the point norms are \(\le e^{2T}\).
Use \(Q=W,\ V=L^{0.08}\) in Section~\ref{sec:graphs}. The entropy parameter from
\S\ref{sub:incidences-2} is \(2W\), so its sum with \(\log V\) is \(o(r)\). The exact
affine graph holds for all matches in \(S^2\). The normal component in block \(i\) of an
occurring pair is constant for the diagonal affine action, plus the normal projection of
the target contribution from \(N_g\) acting on earlier source coordinates, and from
\(E_g\) acting on the whole source. The earlier-coordinate operator has norm at most
\(e^{-A/2}\) and the latter error is \(\le e^{-8T}\) by~\eqref{eq:degree-2}. These
verify~\eqref{eq:graphs-1}. The choice of scale, endpoint determinants and tangent
estimate verify its other hypotheses. Proposition~\ref{thm:graphs} gives a contradiction.

Thus \(F\) has at most \(100 W^2\) embeddings. Since \(F\) is finitely generated, a
nonempty transcendence basis would give infinitely many embeddings by choosing
algebraically independent complex images and extending over the remaining finite algebraic
extension. Hence \(F\) is algebraic and its degree equals the number of embeddings in
characteristic zero. This proves Proposition~\ref{thm:degree}.
\end{proof}

\Needspace{18\baselineskip}\bigskip
\part{Geometry and residue classes}

\section{Two motions of opposite orientations}\label{sec:two-motions}

In this section the reference size \(n\) can be an upper bound for the number of points.
We will need that on suitably spread sets a typical equal-length comparison has a motion
of multiplicity exceeding \(\sqrt n\) in at least one orientation. We first prove the
incidence estimate used to obtain this fact.

\subsection{Geometry and incidence bounds}\label{sub:two-motions-1}

A comparison \(xy,x'y'\) determines two motions taking \(x,y\) to \(x',y'\) in order. They
are the direct motion \(g\) and a unique reversing isometry \(h\), obtained by composing
\(g\) with reflection in the line through \(x,y\). Write \(P_g=\{x\in P:gx\in P\}\),
\(k_g=|P_g|\), and similarly for either orientation. The rich-motion
estimate~\eqref{eq:incidences-1} applies in either orientation by reflecting the source
set if necessary and applying the theorem on its union with the target. The same holds for
subset restrictions, for the incidence arguments in Section~\ref{sec:incidences} with two
point sets, and for~\eqref{eq:addition-4} by the internal length counts.

Use real projective parameters
\[
  g(z)=(\bar a z+b)/a,\qquad h(z)=(\bar c\bar z+d)/c,\qquad
  a,b,c,d\in\mathbb C,\qquad a,c\ne0 .
\]
Each pair of parameters is taken up to a common nonzero \textbf{real} factor. This gives
precisely the two motion spaces, each a real projective three-space with a line omitted.
The equation for agreement of their actions is
\[
  2i\operatorname{Im}(\bar a c z)=a d-bc.
\]
It is solvable exactly when \(\operatorname{Re}(a d-bc)=0\), which is a nondegenerate
projective point-plane duality. The lines for a point match \((x,x')\) in the two spaces
are
\[
  b=a x'-\bar a x,\qquad d=c x'-\bar c\bar x.
\]
They are dual to one another, since every pair of points on the respective lines satisfies
the incidence equation. They have no points on the omitted parameter lines. The lines in
each family are distinct since the real-linear expressions in their free variables
determine \(x,x'\). A comparison is a pair of intersecting lines with intersection \(g\)
and spanning plane dual to \(h\), or equivalently a pair of dual lines meeting at \(h\)
and spanning the plane dual to \(g\). The sources simultaneously matched by \(g,h\) are on
the line fixed by \(g^{-1}h\), the supporting line of \(xy\).

\subsection{A count with selected planes}\label{sub:two-motions-2}

\begin{lemma}[Intersection count with selected planes]\label{thm:two-motions}
Take \(M\le R^2\) distinct lines in real projective three-space and a set \(\mathcal G\)
of planes each containing at most \(R\) of these lines. Write \(k_\pi\) for the number of
lines in \(\pi\). At points on at least \(b\) and fewer than \(2b\) of the \(M\) lines,
\(2\le b\le R\), the number of ordered pairs of distinct lines spanning planes of
\(\mathcal G\) is
\begin{equation}\label{eq:two-motions-1}
  O\left(R^3+\sum_{\pi\in\mathcal G}k_\pi\right).
\end{equation}
\end{lemma}
\begin{proof}
We may restrict to finitely many planes and choose a generic affine chart preserving all
finitely many intersections.

Successively remove the current lines contained in any one plane or regulus with more than
\(bR\) current lines. Here a regulus is a smooth doubly ruled quadric. At each removal, a
line still present after the step meets that surface in at most two points. So ordered
pairs with one line removed at the step and the other still present, at points in the
indicated range of original multiplicity, cost \(O(bM)\). Include them irrespective of the
span condition. There are at most \(M/(bR)\) steps, giving \(O(R^3)\) such pairs. Pairs
removed together in a plane have ineligible span. In a regulus removal at most two lines
of any one plane are removed, by the plane section of the quadric. The ordered eligible
pairs removed together thus cost at most the sum in~\eqref{eq:two-motions-1} over all
steps, by charging the removed lines to their planes of incidence.

At points of original multiplicity in \([b,2b)\) and remaining multiplicity \(j<b/2\), the
\(j(j-1)\) remaining ordered pairs are bounded by the pairs between removed and remaining
lines already estimated. For \(b\) above an absolute constant,~\eqref{eq:incidences-11} of
\S\ref{sub:incidences-6} with plane bound \(bR\) gives at most \(O(M^{3/2}/b^2+M b
R/b^3+M/b)=O(R^3/b^2)\) points of remaining multiplicity at least \(b/2\). This
proves~\eqref{eq:two-motions-1} for large \(b\). For bounded \(b\) use the Guth--Katz
two-rich-point theorem~\cite[Theorem~2.10]{guth-katz} on the remaining lines. It gives
\(O(R^3)\) points on at least two of them since all plane and regulus occupancies are
\(O(R)\). To meet the square count in that statement, take \(N=\lceil C R\rceil\) with
\(C\) larger than the plane constant and pad to \(N^2\) lines generically. One can add
lines successively skew to the preceding ones and outside the finitely many reguli
determined by triples of preceding skew lines. Indeed any five distinct lines in a regulus
include three in the same ruling and therefore pairwise skew. A triple of skew lines
determines the regulus uniquely. In homogeneous coordinates \((v,w)\in\mathbb
R^2\oplus\mathbb R^2\) the three can be written \(w=0,\ v=0,\ w=v\), since the third is
the graph of an invertible map relative to the first two. A quadratic form through all
three is then a multiple of \(\det[v,w]\). Thus plane occupancies are at most \(N\) and
regulus occupancies stay \(O(N)\). This finishes the proof of~\eqref{eq:two-motions-1}.
\end{proof}

\subsection{A cut of controlled width}\label{sub:two-motions-3}

Suppose \(P\) lies in the unit disk. Fix \(2\le Q\le n/2,\ B\ge2,\ 2\le V\le n/Q\). For an
absolute \(C_0\) sufficiently large, consider comparisons with
\[
  \begin{aligned}
                &k_g\le n/Q,\qquad |P\cap\operatorname{line}(x,y)|\le B,\\
                &\#\{z\in P_h:\operatorname{dist}(z,\operatorname{line}(x,y))
                                                       \le C_0/Q\}\le V.
  \end{aligned}
\]
Their number, also with orientations interchanged, is
\begin{equation}\label{eq:two-motions-2}
  O(n^3(B+\log(2V))).
\end{equation}
We use two affine charts of the \(g\) space, normalizing the larger of the absolute real
and imaginary components of \(a\) by setting the corresponding signed coordinate to one.
Assign ties consistently. Each parameter point used is then in a fixed bounded box in its
chart, by the match equations. The motion action on the disk is Lipschitz in these
parameters with an absolute constant throughout a fixed enlargement of that box. Each
match line meets both charts in affine lines.

Apply Guth's polynomial partitioning theorem for varieties~\cite[Theorem~0.3]{guth} in
each chart to the at most \(n^2\) lines. A nonzero polynomial of degree \(\le\lceil
Q\rceil\) has each open component of its complement meeting \(O(n^2/Q^2)\) of the lines.
Multiply it by \(O(Q)\) linear factors for grid cuts of mesh \(1/Q\) in the three
coordinates, over the whole box and with a margin on every face. Each open component of
the complement of the zero set of the product \(F_0\) still meets \(O(n^2/Q^2)\) lines. A
component containing an assigned motion has widths at most \(1/Q\) throughout, so its
motions differ by \(\le C_0/Q\) pointwise on the unit disk.

Only \(O(Q^3)\) such components contain assigned motions. For a direct proof put \(D=\deg
F_0=O(Q)\). In each of these finitely many bounded components fix a point of the
component. The polynomial \(F_0\) vanishes on the boundary. For sufficiently small
\(\epsilon>0\), the modulus of
\[
  F_0(t)+\epsilon\sum_{i=1}^3 t_i^{D+1}
\]
at the fixed point exceeds its supremum on the boundary, simultaneously in all these
components. Thus there is an interior critical point of this polynomial in each. The three
equations for its gradient have leading terms \(\epsilon(D+1)t_i^D\). On their common
zeros every monomial therefore reduces to a linear combination of monomials with each
exponent below \(D\), by decreasing total degree. Since polynomials interpolate arbitrary
values on any finite set of distinct points, there are at most \(D^3\) such zeros.

On the zero set take \(m_\ell\) to be the least order of a partial derivative of \(F_0\),
allowing order zero, not vanishing identically on a given line \(\ell\). The order of
vanishing \(m_g\) at any point \(g\) of this line is at least \(m_\ell\). It is larger at
no more than \(\deg F_0\) points, by restricting one witnessing derivative. Comparisons
with a strict inequality for either line therefore cost \(O(n^2 Q(n/Q))=O(n^3)\). At a
remaining boundary point with \(m_g\ge1\), choose a partial derivative of order \(m_g-1\)
with nonzero gradient there. It vanishes identically on every incident line with
\(m_\ell=m_g\). All those lines are in its tangent plane. If an eligible pair occurs they
thus have sources on its supporting line, by \S\ref{sub:two-motions-1}. There are at most
\(B\) of them, so these pairs cost \(O(B\sum_{k_g\ge2} k_g)=O(Bn^3)\).

For each open component take in the dual space the lines corresponding to all the lines
meeting this component. Select the planes corresponding to its assigned \(g\)'s with
\(2\le k_g\le n/Q\). Each such plane contains exactly \(k_g\) of the selected lines. For
any comparison being counted here, every selected dual line through \(h\) comes from
\((z,hz)\) for which some direct motion of this component sends \(z\) to \(hz\). Thus
\(|hz-gz|\le C_0/Q\), and \(z\) lies in the specified strip since \(g^{-1}h\) is
reflection in the line of \(xy\). Hence this dual intersection has restricted multiplicity
at most \(V\). Apply~\eqref{eq:two-motions-1} with \(R=C_1 n/Q\) for sufficiently large
absolute \(C_1\), over dyadic ranges through \(V\). The \(R^3\) terms sum over components
to \(O(n^3)\) per range, and the plane terms also to \(O(n^3)\) since each \(g\) was
assigned just once. This proves~\eqref{eq:two-motions-2}. Interchanging orientations uses
a reflected input, with the same argument for the two congruent point sets.

\subsection{A bound for crowded strips}\label{sub:two-motions-4}

For a unit vector \(e_\theta=(\cos\theta,\sin\theta)\) use the normalized angular measure
on \([0,2\pi)\). If \(\nu\) is a discrete probability in the unit disk, put
\[
  f_r(\theta,t)=\int\frac1{2r}1_{\{|t-e_\theta\cdot x|\le r\}}\,d\nu(x)
                       \qquad (0<r\le1).
\]
Below we keep samples at distinct labeled points, allowing unequal probabilities.

For \(0<r\le a\le1\) and \(0<\delta<1\),
\begin{equation}\label{eq:two-motions-3}
  \|f_r-f_a\|_2^2 \ll_\delta
     \frac{\sum_x\nu(x)^2}{r}
          +a^\delta\sum_{x\ne y}\frac{\nu(x)\nu(y)}{(|x-y|+r)^{1+\delta}}.
\end{equation}
The norm uses the product of angular measure and \(dt\). In the inner product of
\(f_u,f_v\) the kernel at \(d=|x-y|\) is the average of \(\psi_{uv}(d\cos\theta)\), with
\(\psi_{uv}\) the convolution of two uniform interval densities of radii \(u,v\). Its
support is in \([-2b,2b]\) with \(b=\max(u,v)\), its integral is 1, and its supremum is at
most \(1/(2b)\). Thus the kernel is \(O(1/(d+b))\), and for \(d>4b\) it is \(1/(\pi
d)+O(b^2/d^3)\), by using the density \(1/(\pi\sqrt{d^2-t^2})\) of \(d\cos\theta\). In the
norm difference the main terms cancel for \(d>4a\). For all positive \(d\) the resulting
bound is \(O_\delta(a^\delta/(d+r)^{1+\delta})\). The diagonal costs \(O(1/r)\),
proving~\eqref{eq:two-motions-3}.

In particular, since \(f_a\le 1/(2a)\),
\begin{equation}\label{eq:two-motions-4}
  \int_{\{f_r\ge 1/a\}} f_r^2
          \le4\|f_r-f_a\|_2^2 .
\end{equation}
If \(x,y\) are distinct members of a set \(E\), \(|E|=m\), and the segment \(xy\) has at
least \(V\) points of \(E\) in its strip of width \(\epsilon\) on each side, then at
\(r=10\epsilon\le1\) the normalized density of the uniform law on \(E\) is at least
\(V/(2mr)\) whenever \(\theta\) is within \(\epsilon\) of a normal and \(t\) within
\(\epsilon\) of the projection of \(x\). All the points here are in the unit disk. Both
\(x,y\) contribute to \(f_r\) throughout this parameter region, whose area is \(\gg r^2\).
Consequently
\begin{equation}\label{eq:two-motions-5}
  \#\{(x,y)\in E^2:x\ne y,\ \text{the stated strip has at least }V\text{ points}\}
                   \ll m^2 \int_{\{f_r\ge V/(2mr)\}} f_r^2 .
\end{equation}
This uses positivity in expanding \(f_r^2\), with no separation assumption on the length
of the segment.

\subsection{Motion domains with a spatial bound}\label{sub:two-motions-5}

\begin{proposition}[A bound using both orientations]\label{thm:two-motions-2}
Suppose \(P\) has at most \(n\) points in the unit disk, \(L=\log(2n)\), and \(F\ge
L^{100}\), \(S\le\sqrt n,\ F^{3000}\le K\le S F^{50}\). Assume
\begin{equation}\label{eq:two-motions-6}
  |P\cap B(x,u)|\le n F u^{1.35}\qquad(1/S\le u\le 1).
\end{equation}
Then for every \(B\ge2\)
\begin{equation}\label{eq:two-motions-7}
  \#\{\text{comparisons}: k_h\le K,\ k_g\le n F^{200}/K,\
                   |P\cap\operatorname{line}(x,y)|\le B\}
                                 \ll n^3 (B+\log F).
\end{equation}
The orientations may be interchanged.
\end{proposition}

\begin{proof}
For distinct points in the domains \(P_h\), the key bound is
\[
  \sum_h \#\{x\ne y\in P_h: |x-y|\le u\}
                           \ll n^3 L F u^{1.35}\quad(1/S\le u\le 2).
\]
Take a bounded-overlap square cover with every such close pair in one square of side
\(O(u)\), doing this also for the target pair. For two fixed squares with populations
\(b,c\), the number of matched segments internal to the respective squares is
\(O(L(bc)^{3/2})\) by Cauchy--Schwarz and Guth--Katz. Sum and
use~\eqref{eq:two-motions-6}. Dyadic summation gives
\begin{equation}\label{eq:two-motions-8}
  \sum_h\sum_{x\ne y\in P_h} (|x-y|+1/S)^{-1.2}\ll n^3 L F.
\end{equation}
In particular the diagonal of the energy need not be included below the cutoff.

Set \(Q=K/F^{200},\ V=F^{1000}\). When \(m=k_h>V\) take \(\epsilon=C_0 F^{200}/m\),
\(r=10\epsilon\), \(a=F^{-100}\). For large \(F\) and \(m\le K\) we have \(1/S\le r\le a\)
and \(V/(2mr)\ge1/a\). Thus the number of ordered pairs in \(P_h\) with \(>V\) points of
\(P_h\) in the strip of half-width \(C_0/Q\) about their line is bounded
by~\eqref{eq:two-motions-5}, enlarging the width to \(\epsilon\) if necessary.
Combining~\eqref{eq:two-motions-3}--\eqref{eq:two-motions-5} with \(\delta=0.2\), the
bound after summing in \(h\) is
\[
  O\left(\sum_{m=k_h>V,\ m\le K}\frac{m^2}{F^{200}}
                               + F^{-20} n^3 L F\right)=O(n^3).
\]
Here the first term uses the diagonal and Guth--Katz, and the other
uses~\eqref{eq:two-motions-8}. The case \(m\le V\) needs no exceptions.
Apply~\eqref{eq:two-motions-2} with these \(Q,V\), noting \(Q\ge2\) and \(n/Q\ge S
F^{150}\ge F^{3100}\), to all remaining comparisons. This proves~\eqref{eq:two-motions-7}.
It applies also on any subset, with both multiplicities computed on that subset and the
unchanged reference parameters \(n,F,S,K\).
\end{proof}

\section{Spatial spread to the scale \texorpdfstring{\(n^{-1/2}\)}{1/sqrt(n)}}\label{sec:spread}

Take \(n\) distinct points in the plane with \(D(P)\le n/\sqrt L\), \(L=\log(2n),\ W=\log
L\), and put
\[
  F=\exp(W^{6100}).
\]
The large fixed powers in the proof will be used only through \(\log F=L^{o(1)}\).

\begin{proposition}[Spatial spread]\label{thm:spread}
A similarity and a subset of size \(n(1-O(W^{-4}))\) put the points of this subset in the
unit disk with
\begin{equation}\label{eq:spread-1}
  |P_\mathrm{sub}\cap B(x,r)|\le n F r^{1.35}
             \qquad(n^{-1/2}\le r\le1).
\end{equation}
\end{proposition}
In particular the comparison estimate~\eqref{eq:two-motions-7} applies on any subset of
this one with \(S=\sqrt n,\ K=\sqrt n F^{50}\). Both multiplicities \(\le K\) meet the two
upper cutoffs of that estimate.

The argument starts at scales where the number of grid labels is small enough for the
estimates of Section~\ref{sec:addition}. Extending the range is the main task. Suppose we
have the ball bound down to scale \(1/R\) but the points occupy few cells at that scale.
The exponent \(1.35>4/3\) allows a circular average estimate to control the mean square
count of approximate matches. This rules out a middle range of multiplicities. The cut in
Section~\ref{sec:two-motions} treats simultaneous low multiplicity in both orientations.
Thus we can work with large motions for both orders of the target. Their composition,
after inverting one, gives either a half-turn or a reflection. We recover additive energy
in both cases, using a projection estimate for the reflection case. The contraction
argument then forces far more occupied cells than assumed. Section~\ref{sub:spread-9} uses
this contradiction for the points in the most populated cells at each new scale.

\subsection{A consequence of the grid argument}\label{sub:spread-1}

Use a parameter \(w\ge W\), \(w^{6000}\le T\le L\), \(\delta=e^{-T}\), \(h=w^{100},\
H_0=w^{2000}\). Let \(X\subset\delta\mathbb Z^2\) be in the disk of radius two with
\(|X-X|\le |X| e^{h/100}\). Suppose that
\begin{itemize}
\item in every unit real projection, \(X\) cannot be covered by \(e^{w^{4000}}\) intervals
of length \(e^{-w^{5000}}\),
\item two isometries with the same orientation, linear parts \(U_1,U_2\), send at least
\(e^{-10h}|X|\) members of \(X\) each to within \(10\delta\) of points of a common
\(Y\subset\delta\mathbb Z^2\), where \(|Y-Y|\le |X|e^{h/100}\),
\item \(\|D_0\|\le e^{-H_0},\ \|D_0^{-1}\|\le e^{w^{2010}}\) for \(D_0=U_1-U_2\).
\end{itemize}

Then
\begin{equation}\label{eq:spread-2}
  \log|X|\ge 2T-Tw^{-700}.
\end{equation}
We give the details of the reduction to \S\S\ref{sub:degree-5}--\ref{sub:degree-6}, since
the common set \(Y\) can differ from \(X\). Let \(B\) be the disk of radius \(100\delta\),
\(C_X=X-X+B\), \(C_Y=Y-Y+B\). The intersection of each \(U_i X+t_i+B/4\) with \(Y+B/4\)
has area at least \(\delta^2 |X|e^{-O(h)}\), using disjoint disks of radius \(\delta/4\)
at the matched source images. In particular \(|Y|\ge |X|e^{-O(h)}\). The additive
estimates of \S\ref{sub:addition-1} show that all fixed sums and differences of \(Y\),
thickened by any fixed positive multiple of \(B\), have volume at most \(\delta^2|X|
e^{O(h)}\), and likewise for \(U_i X\). Through the above intersections the volume
triangle inequality and covering estimate give a cover of each \(U_i C_X\) by \(e^{O(h)}\)
translates of \(C_Y\), and of \(C_Y\) by as many translates of each \(U_i C_X\). They also
give the cover of \(2C_X\) by translates of \(C_X\) and likewise for \(Y\).

To obtain the required self-map, use \(D=U_1^{-1}D_0\). Indeed \(D_0 C_X\) is covered by
\(e^{O(h)}\) translates of \(C_Y\), hence by as many translates of \(U_1 C_X\), so \(D
C_X\) has the required cover by \(C_X\). Both norm bounds on \(D_0\) hold on \(D\). We
have~\eqref{eq:degree-6} with \(D\) and \(C_X\). Use~\eqref{eq:addition-3} on \(X\) to
give the progression there with rank and log cover count \(\le w^{700}\). With long
threshold \(\exp(w^{2200})\), the same freezing argument gives~\eqref{eq:degree-7} using
the first bullet above and an upper bound \(8\|\xi\|\) from the disk. Thus the Fourier
calculation of \S\ref{sub:degree-6} in dimension two applies with \(w\) replacing \(W\).
The error bound there is \(O(w^{5200}+(1+T/w^{2000})w^{710})\), using \(\log(2T)=O(w)\).
It is \(o(Tw^{-700})\) since \(T\ge w^{6000}\). This proves~\eqref{eq:spread-2}.

\subsection{Initial scales}\label{sub:spread-2}

Apply Lemma~\ref{thm:affine} to the physical coordinate \(Z(x)=x\), and shrink the
resulting set by \(\exp(-CW^3)\) to put it in the unit disk. These transformations are
direct similarities. The prescribed-multiplier bound~\eqref{eq:affine-2} for this subset
\(P_0\) uses the physical multiplier, with middle multiplicities still measured on the
full configuration. In the new units disks of radius \(\exp(-2C H)\) contain at most
\(ne^{-H}\) points of \(P_0\) for \(W^3\le H\le L^{0.01}\).

Fix \(W^{6000}\le T\le L^{0.08}\). Use the grid of side \(\delta=e^{-T}\) on \(P_0\). In
\S\S\ref{sub:addition-3}--\ref{sub:addition-4} take a single target system with
\(T_\mathrm{grid}=L^{1000}\), constant degree bounds and admissibility in the middle range
in both target orders. The log label count is \(O(T)\ll L^{0.15}\). The omitted
comparisons cost \(O(n^3 L^{0.15})\) by~\eqref{eq:incidences-1}, so a further loss \(O(n
L^{-0.15})\) points gives a set with label corners \(X\) satisfying~\eqref{eq:addition-7}
with factors \(L^{O(1)}\). Impose the two motion tests of \S\ref{sub:addition-4} with
\(h=W^{100}\) on this further set. In the middle range there remain \(\gg n^3\sqrt L\)
ordered comparisons by Cauchy--Schwarz in length, since the tests cost \(O(n^3 L
e^{-h})\). At each retained motion at least \(e^{-5h}|X|\) source corners go within
\(3\delta\) of target corners.

There is a retained rotation with \(|\sin\theta|\ge e^{-2CW^3}\) by the
prescribed-multiplier bound at \(H=W^3\) about \(1,-1\). If \(X\) projected along a unit
row \(\ell\) were covered by \(e^{W^{4000}}\) intervals of length \(e^{-W^{5000}}\), the
matched source corners for this rotation would lie in at most \(e^{2W^{4000}}\)
intersections of strips with directions \(\ell,\ell U_\theta\), enlarged for the
\(3\delta\) error. By the sine bound each intersection and its \(\sqrt
2\,\delta\)-neighborhood fit in a disk of radius \(e^{-2C W^{4500}}\). The population of
those source cells is at least \(ne^{-6h}\) by the lower cell bound, contradicting the
disk estimate with \(H=W^{4500}\).

Divide the unit circle into at most \(\exp(3H_0)\) arcs of diameter \(\le e^{-H_0}\) with
\(H_0=W^{2000}\). The most used arc supports at least \(n^3 e^{-4H_0}\) comparisons. By
the prescribed-multiplier bound with \(H=H_0\) around any occurring multiplier in it, we
obtain two retained motions in this arc with multiplier gap at least \(e^{-C H_0}\).
Thus~\eqref{eq:spread-2} applies with \(w=W,\ Y=X\). Consequently every disk of radius
\(e^{-T}\) has at most \(ne^{-1.95T}\) points of this set by the cell mass upper bound.

Take \(O(W)\) such scales with \(T\) increasing by a factor of \(1.01\) from \(W^{6000}\)
to \(L^{0.08}\), including the upper endpoint. Intersect the resulting subsets of \(P_0\).
The total loss including \(P_0\) is \(O(n L^{-0.05})\). For radii between consecutive
scales use the larger one. In particular for \(e^{-L^{0.08}}\le r\le 1\) this subset has
\begin{equation}\label{eq:spread-3}
  |P_\mathrm{sub}\cap B(x,r)|\le nF r^{1.8},
\end{equation}
using the trivial estimate above \(e^{-W^{6000}}\). We will continue by excluding a
sparsely occupied scale given a weaker upper bound on ball populations.

\subsection{A sparsely occupied scale and a mean square estimate}\label{sub:spread-3}

For the remainder of this local argument, \(n\) is a reference size and \(P\) denotes a
subset in the unit disk. Take \(R\) a power of two with \(\exp(L^{0.04})\le R\le\sqrt n\).
Write \(A\lesssim_* B\) if \(A\le F^{O(1)}B\), and use \(\gtrsim_*,\asymp_*\) accordingly.
All such factors are \(R^{o(1)}\). The next claim will be proved through
\S\ref{sub:spread-8}.

\begin{lemma}[Exclusion of sparse grids]\label{thm:spread-2}
For sufficiently large \(n\) the following three conditions cannot hold simultaneously.
\begin{equation}\label{eq:spread-4}
  \begin{aligned}
        &n/W^5\le |P|\le n,\qquad |\Delta(P)|\le n/\sqrt L,\\
        &|P\cap B(x,u)|\le n F u^{1.35}\quad(1/R\le u\le1),\\
        &P\text{ meets at most }R^{1.41}\text{ cells at scale }1/R.
  \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Suppose~\eqref{eq:spread-4} holds. For either orientation take a grid of mesh \(1/R\) on
the angle and both translation coordinates of isometries \(g\) meeting the disk with its
image. Use a bounded box containing all the needed translations and \(O(R)\) arcs of
comparable length for the angle. For a representative \(g_\xi\) per parameter box let
\[
  M_\xi=\#\{(x,x')\in P^2: |x'-g_\xi x|\le C_0/R\}
\]
with a fixed sufficiently large \(C_0\). Then
\begin{equation}\label{eq:spread-5}
  \sum_\xi M_\xi^2\lesssim_* n^4/R .
\end{equation}

Indeed let \(\nu\) be the uniform probability on \(P\) smoothed with a smooth probability
bump of radius \(C_1/R\), positive and bounded below by \(c_1 R^2\) on the half-radius
disk, with \(C_1\) sufficiently large after \(C_0\). For \(s=1.34\), the energy
\(I_s(\nu)=\iint |x-y|^{-s}d\nu(x)d\nu(y)\lesssim_*1\). This follows at scales above
\(1/R\) from the middle condition of~\eqref{eq:spread-4}, and below it from the density
bound \(\lesssim_* R^{2-1.35}\). For \(A(v)=\int|\widehat\nu(v e_\theta)|^2
d\theta/(2\pi)\), Wolff's circular average estimate~\cite{wolff}, in the form stated by
Yu~\cite[Theorem~3.1]{yu} gives
\[
  A(v)\ll v^{-s/2+0.001} I_s(\nu)\quad (v\ge 1).
\]
The support can be scaled into the unit disk at constant cost. Since \(s/2-0.001>2-s\) and
\(\int_0^\infty A(v)v^{s-1}\,dv\ll I_s(\nu)\) by the Riesz energy formula (also in Yu,
\S\ref{sub:graphs-3}), we have \(\int_0^\infty A(v)^2 v\,dv\lesssim_*1\). Equivalently, by
Plancherel in translation and averaging the orthogonal linear part \(U\) over its circle
in either orientation,
\[
  \int\!\!\int\left(\int \nu(x)\nu(Ux+t)\,dx\right)^2dt\,dU
                                                      \lesssim_*1 .
\]
For every parameter in box \(\xi\) the inside integral is \(\gg M_\xi R^2/n^2\) by the
choice of bump. Each box has measure \(\asymp R^{-3}\), proving~\eqref{eq:spread-5}.

\subsection{Excluding intermediate multiplicities}\label{sub:spread-4}

We can replace \(P\) by the union of cells having at least \(n/N\) points, where
\(N=R^{1.42}\), losing at most \(nR^{-0.01}\) points. Write \(P\) for this restriction. In
this and later uses all motion multiplicities refer to a specified point set on which
matches are counted. Here use this \(P\).

For either orientation, the cost in ordered segment matches of all motions in
\begin{equation}\label{eq:spread-6}
  R\le k_g\le n/R^{0.48}
\end{equation}
is \(O(n^3)\). To see this, use grid masses \(\alpha_i=|P_i|/n\) on occupied cells and
point-match counts \(l_{g,ij}\) between them. Put
\[
  A_g=\sum_{l_{g,ij}\ge2}
       l_{g,ij}^2/(k_g^2\sqrt{\alpha_i\alpha_j}).
\]
We have \(\sum_{k_g\ge2} k_g^2 A_g\ll n^3 L\) by the internal Guth--Katz estimate, as
in~\eqref{eq:addition-4}. Remove motions with \(A_g>L^{10}\), at cost \(O(n^3 L^{-9})\).
Each motion gives a relation of bounded degree in both directions between grid cells since
the maps are isometries. If \(l_{g,ij}>0\), all point pairs between these cells are
counted by \(M_\xi\) for its parameter box, with \(C_0\) in \S\ref{sub:spread-3}
sufficiently large. Thus
\[
  M_\xi\gg n^2 L^{-20}\min(k_g/N^2,1/N).
\]
In fact if at least half the matches are singleton cell comparisons, use
\(\alpha_i,\alpha_j\ge1/N\). Otherwise Cauchy--Schwarz gives
\(\sum_{l_{g,ij}\ge2}\sqrt{\alpha_i\alpha_j}\gg L^{-10}\), then use Cauchy--Schwarz over
\(O(N)\) comparisons.

In a dyadic range \(k\le k_g<2k\) in~\eqref{eq:spread-6}, retain only boxes meeting the
last lower bound with \(k\). By~\eqref{eq:spread-5},
\[
  \sum M_\xi^{3/2}\lesssim_* n^3 R^{-1}\max(N/\sqrt k,\sqrt N),
                  \qquad \sum M_\xi\lesssim_* n^2 R^{-1}\max(N^2/k,N).
\]
For each retained box use its corresponding real point-pair lines and motion points. With
\(N_\xi\) motion points, \(\sum N_\xi\ll n^3/k^2\), and all the point matches of each
motion are incidences. Omit translations, after reflecting the input for the reversing
case. As in \S\ref{sub:incidences-3}, apply the point-line bound of
\S\ref{sub:incidences-6} with plane bound \(n\) to each box and sum, allowing \(2k\)
choices of second match per incidence. Though the line sets can overlap between boxes, the
assigned motions are disjoint. By Cauchy--Schwarz on the first term of that bound and
Hölder on the second, the cost divided by \(n^3\), restoring translations, is
\[
  \ll \left(\frac{\sum M_\xi^{3/2}}{n^3}\right)^{1/2}
       +\left(\frac{\sum M_\xi}{k n^2}\right)^{1/3}
       +\frac1k+\frac{k}{n}\frac{\sum M_\xi}{n^2}+\frac{k}{n}.
\]
The last summand handles translations after the possible reflection. The first two
summands are \(\lesssim_* R^{-0.04}\) using \(k\gg R\). The fourth is \(\lesssim_*
R^{-0.06}\) since \(n\ge R^2\) and \(k\le n/R^{0.48}\). Thus summation over \(O(L)\)
ranges proves the claim.

We will also use this argument on further sets \(P'\) inside \(P\) having at most \(N\)
occupied cells and minimum population \(n/N\), or even \(n/(N L^{O(1)})\),
keeping~\eqref{eq:spread-5} as an upper bound from the initial set.

\subsection{Both target orders give large motions}\label{sub:spread-5}

Use \(P'\) as at the end of \S\ref{sub:spread-4}, including possibly \(P\) itself, of size
at least \(n/(10W^5)\). We may ignore ordered segments lying on a line of more than
\(B=L^{0.10}\) points of \(P'\), losing \(O(n^2 L^{-0.10})\) segments. Indeed no line has
more than \(n/\sqrt L+1\) points by distances from an extreme point. The
Szemerédi--Trotter count from \S\ref{sub:incidences-5} over the reals \(O(n^2/j^3+n/j)\)
of lines with at least \(j\ge2\) points summed dyadically with weight \(O(j^2)\) suffices.

In each equal-length pair of the remaining segments we may require, for \textbf{each} of
the two orders of the target, at least one of its two motions (direct or reversing) to
have
\begin{equation}\label{eq:spread-7}
  k_g>n/R^{0.48},\qquad A_g\le L^{10}.
\end{equation}
We call this an eligible motion. The cost in matches of imposing this requirement is
\(O(n^3 L^{0.10})\). Indeed \S\ref{sub:spread-4} excludes~\eqref{eq:spread-6} with the
stated cost even on \(P'\), and the bound for \(A_g\) has already been seen. If both
multiplicities for one order are below \(R\), apply~\eqref{eq:two-motions-7} with
\(S=K=R\), noting \(R\le\sqrt n\), and use \(\log F=o(L^{0.10})\). Comparisons with a
reversed target still count at most all ordered matches of that type. Thus any family of
these remaining directed nonzero segments among which every match was excluded has size
\(O(n^2 L^{-0.20})\), by Cauchy--Schwarz on lengths. We also allow a fixed number of
further discards of at most \(O(n^3)\) matches.

For the initial \(P\) after \S\ref{sub:spread-4} we obtain a common range of cell masses.
Indeed take source segments whose two endpoint cell masses differ by more than
\(L^{200}\). For a match to another such segment compare both endpoints to the same first
target endpoint, using~\eqref{eq:spread-7} for the two orders. One mass comparison has
ratio outside \([L^{-100},L^{100}]\). At a motion, the sum of \(\sqrt{\alpha_i\alpha_j}\)
on these comparisons is \(O(L^{-50})\) by bounded degree. Hence for repeated occurrences
their match cost is \(O(n^3 L^{-24})\), using Cauchy--Schwarz with \(A_g\) and the two
total square bounds. There are \(O(N)\) singleton occurrences per motion. Their cost is
\(O(n^3 N R^{0.48}/n)=o(n^3)\) by the rich-motion bound. The number of such source
segments is \(O(n^2 L^{-0.10})\), including the loss for rich supporting lines.

Now use a point-weighted median \(1/m\) of the cell masses. Each point of a mass outside
\([L^{-200}/m,L^{200}/m]\) has at least \(|P|/2\) partners making a mismatched segment.
Delete all such cells. This deletes \(O(n W^5 L^{-0.10})\) points. The remaining set
\(P_0\) still has at least \(n/(2W^5)\) points. Its cell masses are in the indicated
range, and
\[
  R^{1.35}\lesssim_* m\le N .
\]
The lower bound is by~\eqref{eq:spread-4}. All sets \(P'\subset P_0\) formed from whole
occupied cells, with size \(\ge n/(10W^5)\), have the same mass bounds and may use the
preceding count on their own motions.

For any such \(P'\) and motion as in~\eqref{eq:spread-7} the following statements hold.
Write \(X\) for the grid indices in \(P'\), \(v_i\) for the fraction of the point matches
at the motion with source index \(i\).
\begin{equation}\label{eq:spread-8}
  |X|\asymp_* m,\qquad \sum_i v_i^2\lesssim_* 1/m,\qquad
     \#\{i:v_i>0\}\gtrsim_* m .
\end{equation}
In the bound on \(\sum_i v_i^2\) repeated occurrences cost \(O(L^{210}/m)\) up to the
absolute cell degree, using \(A_g\) in~\eqref{eq:spread-7}. Singletons cost \(O(1/k_g)\)
by the same degree. In fact~\eqref{eq:spread-7} implies \(k_g\ge mR^{0.10}\) by \(n\ge
R^2\). Cauchy--Schwarz proves the last bound. Every estimate in this paragraph holds with
just \(L^{O(1)}\) factors in place of \(\lesssim_*\).

\subsection{Popular sums or popular perpendicular bisectors}\label{sub:spread-6}

Use representatives \(a=i/R\) of each grid index \(i\in X\), and write \(E\) for the set
of these representatives. It is \(1/R\)-separated in a fixed disk. If necessary enlarge
this disk by a fixed factor in the estimates below. Put \(\delta=1/R\). The uniform law
\(\nu\) on \(E\) obeys
\begin{equation}\label{eq:spread-9}
  \nu(B(x,u))\lesssim_* u^{1.35}\qquad(\delta\le u\le1),
\end{equation}
by~\eqref{eq:spread-4} and \S\ref{sub:spread-5}. These bounds, and all constants in the
rest of the argument, are uniform over \(P'\).

For representatives \(a,b\) at distance bounded below by \(F^{-D_0}\), write \(\mathcal
B(a,b)\) for their perpendicular bisector, with parameters the angle of its unit normal
and signed offset from the origin. Use both choices of directed normal for counting, or
the choice pointing from \(a\) to \(b\). The signed offset is the projection of
\((a+b)/2\) onto that normal. Angles are on the circle, and their bins have lengths
comparable to \(\delta\). Use offset bins of width \(\delta\). Choose \(D_0\) large and
fixed, so the number of ordered pairs of actual points at separation \(<2F^{-D_0}\) is
negligible compared with \(|P'|^2\), by~\eqref{eq:spread-4}.

We claim that for some fixed sufficiently large \(D_1\), at least a constant times
\(|P'|^2\) ordered segments of \(P'\) of separation \(\ge 2F^{-D_0}\) have representative
pairs \(a,b\) with at least one of the two properties below.
\begin{itemize}
\item their exact representative sum has at least \(m/F^{D_1}\) representations in
\(E^2\).
\item the parameter bin of \(\mathcal B(a,b)\) contains at least \(m/F^{D_1}\) ordered
pairs of representatives at separation \(\ge F^{-D_0}\).
\end{itemize}

Here and below the second count uses a consistent choice of directed normal pointing from
the first representative to the second. The bin count can also be made with both choices,
splitting by sign if needed.

For the proof count matches within the long segments failing both conditions, imposing
\S\ref{sub:spread-5}. Fix the eligible in-order motion \(g\), and write \(f\) for an
eligible swapped-target motion. Then \(g^{-1}f\) interchanges the two actual source
endpoints \(x,y\). It is either the half-turn about \((x+y)/2\), or reflection in their
perpendicular bisector. By~\eqref{eq:spread-8} its action takes \(\gtrsim_* m\) different
representatives of \(E\) within \(O(\delta)\) of members of \(g^{-1}E\). In the half-turn
case these matches determine the sum to \(O(\delta)\). Each pair from \(E\times g^{-1}E\)
permits \(O(1)\) representative sums. Thus at fixed \(g\) at most \(\lesssim_* m\)
representative sums can occur.

In the reflection case we may use \(\gtrsim_*m\) representative matches displaced at least
\(F^{-D_2}\) by the reflection, for a sufficiently large fixed \(D_2\). Indeed a strip of
this half-width about any line meets \(\lesssim_* m F^{-0.35D_2}\) representatives
by~\eqref{eq:spread-9} and a cover by disks, with exponent in \(\lesssim_*\) independent
of \(D_2\). This is smaller than half the lower bound from~\eqref{eq:spread-8} for
sufficiently large \(D_2\). Each displaced pair in \(E\times g^{-1}E\) determines the
reflection parameters to \(O(\delta F^{D_2})\) up to change of sign, by normalizing a
difference and using the midpoint. The parameters for \(a,b\) differ from the actual ones
by \(O(\delta F^{D_0})\) up to sign. Thus each such displaced pair permits \(\lesssim_*1\)
bins for the original representatives \(a,b\), and there are at most \(\lesssim_*m\)
possible bisector bins at this \(g\).

Consequently the bad candidates at \(g\) use \(\lesssim_*m^2 F^{-D_1}\) source
representative pairs, with the implied powers of \(F\) independent of \(D_1\).
Cauchy--Schwarz and~\eqref{eq:spread-8} bound their cost at \(g\) by \(\lesssim_* k_g^2
F^{-D_1/2}\). Choose \(D_1\) sufficiently large to keep their total \(O(n^3)\). By
\S\ref{sub:spread-5} the bad family has size \(O(n^2 L^{-0.10})\) after restoring segments
on rich lines. This proves the claim.

Using the individual mass bounds, either there are \(\gtrsim_* m^2\) ordered
representative pairs with the first property, or there are that many with the second. In
the first case the additive energy
\[
  \mathcal E(E)=\#\{(a,b,c,d)\in E^4:a+b=c+d\}
\]
is \(\gtrsim_* m^3\). We prove the same conclusion for the second case next.

\subsection{From bisectors to differences}\label{sub:spread-7}

Assume the second case of \S\ref{sub:spread-6}. Each of the pairs under consideration is
assigned a bin \((\theta,t)\) of its perpendicular bisector, with parameters the centers
of the bins. Let \(e=e_\theta\) and use \(e^\perp\) for the rotated normal. For such a
pair,
\[
  b=a+2(t-e\cdot a)e+O(\delta).
\]
In particular \(b\) is within \(O(\delta)\) of the same transverse coordinate
\(e^\perp\cdot a\) as \(a\). For fixed \(a,\theta,t\) there are \(O(1)\) choices of \(b\)
by the separation. We have \(\gtrsim_* m^2\) pairs, and their number of bins is
\(\lesssim_*m\) by the popularity threshold. If a bin qualifies but contributes only some
of the pairs counted in its threshold, the same bin count applies.

For each \(\theta\), place the representatives into strips of width \(\delta\) by the
coordinate \(e^\perp\cdot x\). We can discard all pairs with either point in a strip
containing \(> F^{D_3} m/R\) representatives, retaining \(\gtrsim_*m^2\) pairs, with
\(D_3\) a sufficiently large fixed constant. For this tail bound we may use
\S\ref{sub:two-motions-4} in a disk of radius two, by fixed rescaling, with changes of
absolute constants. For each strip enlarge it by a fixed number of neighboring strips so
that a pair in the angle bin with a given first member lies in the enlargement of that
first strip, and likewise for a specified second member. For every enlargement of
population at least the threshold, the projection density \(f_r\) of
\S\ref{sub:two-motions-4} for \(\nu\) with \(r=C_3\delta\), \(C_3\) sufficiently large,
satisfies
\[
  f_r\gg F^{D_3}m/|E|
\]
on a rectangle of angles of width \(c_3\delta\) about the transverse direction and offsets
of width \(c_3\delta\) about the strip center. On that rectangle its square has integral
at least a fixed positive constant times the square of the enlargement population divided
by \(|E|^2\). These rectangles have bounded overlap. The off-diagonal sum with exponent
\(1.2\) in~\eqref{eq:two-motions-3} is \(\lesssim_*1\) by~\eqref{eq:spread-9} and the
minimum separation. Its diagonal term is \(O(R/|E|)\lesssim_* R^{-0.35}\). Taking
\(a_0=F^{-D_3/2}\) in~\eqref{eq:two-motions-3}--\eqref{eq:two-motions-4}, we find
\[
  \#\{\text{discarded pairs}\}\lesssim_* m^2(R^{-0.35}+F^{-D_3/10}),
\]
with losses independent of \(D_3\). The assertion follows by choosing it sufficiently
large.

Write \(d_\theta(x)\) for the number of surviving pairs with first member \(x\) and angle
bin \(\theta\). We have \(d_\theta(x)\lesssim_* m/R\) by the strip threshold, since only
boundedly many neighboring strips for the partner are needed and heavy strips were removed
on both sides. Remove bins \((\theta,t)\) with fewer than \(m F^{-D_4}\) of the surviving
pairs, where \(D_4\) is sufficiently large after \(D_3\). This retains \(\gtrsim_* m^2\)
pairs by the total bin count. Recompute \(d_\theta\) on them. There are at most
\(\lesssim_* m/R\) remaining offset bins per angle, by summing \(d_\theta(x)\) at this
angle. Consequently
\begin{equation}\label{eq:spread-10}
  \sum_{\theta,x} d_\theta(x)^2\gtrsim_* m^3/R,\qquad
             \#\{(\theta,t,t'):\text{both bins remain}\}\lesssim_* m^2/R.
\end{equation}

The first count in~\eqref{eq:spread-10} uses ordered pairs \((x,y),(x,y')\) with common
angle. We may require \(|y-y'|\ge F^{-D_5}\) for a sufficiently large fixed \(D_5\).
Indeed if \(y\ne y'\), the number of possible angle bins at distance \(d=|y-y'|\) is
\(O(1+1/d)\) because the difference has transverse component \(O(\delta)\). For fixed
\(y,y',\theta\) there are at most \(\lesssim_*m/R\) choices of \(x\), again by the strip
threshold. By~\eqref{eq:spread-9} the sum of \(1+1/d\) over pairs at \(0<d\le F^{-D_5}\)
is \(\lesssim_* m^2 F^{-0.35D_5}\), by summing dyadically down to the minimum separation
\(\delta\). The diagonal contributes at most \(\lesssim_* m^2\) to the original count,
since an ordered pair uses just one angle. These losses suffice.

For each retained triple of bins in~\eqref{eq:spread-10}, the number of these
configurations is \(O(|E|)\) by fixing \(x\). By~\eqref{eq:spread-10} and the last lower
bound, at least \(\gtrsim_*m^2/R\) triples of bins yield \(\gtrsim_*m\) configurations
apiece, choosing fixed exponents sufficiently large in both occurrences of \(\gtrsim_*\).
In each configuration,
\[
  y'-y=2(t'-t)e_\theta+O(\delta).
\]
The pair \(y,y'\) determines \(x\) to \(O(\delta)\) for a fixed triple of bins by
reflection in the first bisector. Thus there are \(\gtrsim_*m\) different ordered pairs
with difference within \(O(\delta)\) of this vector, and at least one exact difference in
the grid has \(\gtrsim_*m\) representations by separation of grid differences. The same
exact difference is obtained in at most \(\lesssim_* m/R\) bin triples. Indeed its size is
at least \(F^{-D_5}\), determining the angle bin up to \(O(F^{D_5})\) possibilities, and
then each allowed \(t\) permits \(O(1)\) choices of \(t'\). We have found \(\gtrsim_*m\)
distinct differences with \(\gtrsim_*m\) representations each. This proves
\begin{equation}\label{eq:spread-11}
  \mathcal E(E)\gtrsim_*m^3 .
\end{equation}

\subsection{A piece with small additive doubling}\label{sub:spread-8}

In either case~\eqref{eq:spread-11} gives a subset \(E_1\subseteq E\) with
\(|E_1|\gtrsim_* m\) and \(|E_1-E_1|\lesssim_*m\). We recall the short polynomial
Balog--Szemerédi--Gowers argument. Write \(M=|E|\) and suppose the energy is at least
\(M^3/K\). Use the bipartite graph on two copies of \(E\) whose sums occur at least
\(M/(2K)\) times. There are at most \(2KM\) such sums and the graph has density at least
\(\alpha=1/(2K)\), by bounding the energy of all other sums. Call an ordered pair on the
left bad if it has fewer than \(\gamma M\) common neighbors, where
\(\gamma=\alpha^3/1000\). The neighborhood \(U\) of a uniform right vertex has expected
size at least \(\alpha M\) and expected number of bad pairs at most \(\gamma M^2\). There
is a choice with size at least \(\alpha M/2\) and at most \(\alpha^2 M^2/100\) bad pairs,
since the size test has success probability at least \(\alpha/2\) and the other failure
probability is at most \(\alpha/10\). Remove the vertices with more than \(|U|/4\) bad
partners in \(U\), keeping at least half. Any two kept vertices have at least \(|U|/2\)
vertices of \(U\) good with both, hence are joined by at least \((|U|/2)\gamma^2 M^2\)
walks of length four. The alternating sum of the four edge sums equals the difference of
the endpoints, and the edge sums determine the walk from its first vertex. Counting
quadruples using one witness pair per difference gives at most \(K^{O(1)} M\) differences,
allowing an absolute factor. This proves the stated extraction.

Extract a piece and remove its whole cells from \(P_0\). Repeat up to the time when at
least half the points have been removed. The preceding estimates apply each time since
they hold on every remaining set of whole cells of size at least \(n/(10W^5)\). By the
cell population lower bound each piece removes \(\gtrsim_*n\) points, so there are
\(\lesssim_*1\) disjoint pieces, each of size \(\asymp_*m\) with difference set of size
\(\lesssim_*m\). Now let \(P'\) be the union of their cells restricted to \(P_0\).

There are \(\gg n^3\sqrt L/W^{20}\) comparisons on this \(P'\) with eligible in-order
motions by \S\ref{sub:spread-5} and Cauchy--Schwarz. Fix an orientation accounting for at
least half. By~\eqref{eq:spread-8} each eligible motion sends \(\gtrsim_*m\)
representatives to within \(3\delta\) of target representatives. Assign the motion to one
ordered pair of pieces with \(\gtrsim_*m\) such correspondences.

Put \(w=W^{100}\), \(H_0=w^{2000}\), \(H_2=w^{2009}\). Use angle parameters of the
orthogonal linear parts, composing first with reflection in the reversing case. There must
be more than \(e^{10H_0}\) arcs of mesh \(e^{-H_2}\) occupied by these motions. Otherwise
for each such arc use the representative orthogonal part \(U_0\) to partition potential
point matches \((x,x')\) by the grid index of \(x'-U_0x\) at mesh \(e^{-H_2}\). For a
motion in the arc, a bounded number of these parts suffice, by the translation.
By~\eqref{eq:spread-4} each part has size \(\lesssim_* n^2 e^{-1.35 H_2}\), by fixing
\(x\) and using \(e^{-H_2}>1/R\). Equation~\eqref{eq:incidences-6}, reflecting the source
as needed, gives total comparison cost \(O(n^3 H_0)\), a contradiction.

Pigeonhole into at most \(e^{3H_0}\) coarser arcs of diameter at most \(e^{-H_0}\) and
into the \(\lesssim_*1\) pairs of pieces. There are two motions assigned to one piece pair
\(X,Y\) with angular separation at least \(e^{-H_2}\) and at most \(e^{-H_0}\), by taking
fine arcs of comparable lengths. The difference of their linear parts is a similarity with
scale twice the sine of half this angle. They meet the two matrix bounds of
\S\ref{sub:spread-1} and the correspondence and doubling bounds there since \(\log
F=o(w^{100})\).

Here \(\log R\ge L^{0.04}\) exceeds any fixed power of \(w\) for large \(n\). For the
remaining projection hypothesis, in any direction a strip of width \(u=e^{-w^{5000}}\) has
\(\lesssim_*m u^{0.35}\) representatives of the full union by~\eqref{eq:spread-9} and a
disk cover. This estimate applies since \(u\ge1/R\). Even \(e^{w^{4000}}\) such strips
cannot cover \(X\) of size \(\gtrsim_*m\). Apply~\eqref{eq:spread-2} at \(T=\log R\) to
get \(\log |X|\ge(2-o(1))\log R\), impossible since \(|X|\lesssim_*m\le
F^{O(1)}R^{1.42}\). This proves Lemma~\ref{thm:spread-2}.
\end{proof}

\subsection{Extending the range}\label{sub:spread-9}

\begin{proof}[Completion of the proof of Proposition~\ref{thm:spread}]
Begin with~\eqref{eq:spread-3}, writing \(P_\mathrm{sub}\) for that set. Set \(T_0=\lfloor
L^{0.05}\rfloor\), and increase the integers by \(T_j=\lfloor1.01 T_{j-1}\rfloor\),
stopping at and truncating to \(\lfloor\frac12\log_2 n\rfloor\). Put \(R_j=2^{T_j}\).
There are \(O(W)\) steps.

At each \(j\ge1\), remove all the current points in cells at scale \(1/R_j\) having at
least \(n/R_j^{1.40}\) current points. Before removal, the current set
obeys~\eqref{eq:spread-1} down to \(1/R_j\). Indeed for \(1/R_j\le r\le1/R_{j-1}\), at the
preceding step every disk of radius \(1/R_{j-1}\) had \(O(n R_{j-1}^{-1.40})\) points
left, by the cell bound, or by~\eqref{eq:spread-3} and \(F=R_0^{o(1)}\) at the initial
scale. We have \(R_j^{1.35}\le R_{j-1}^{1.40}\). Larger radii use the previous bounds.
Thus the proposed removal cannot have size \(\ge n/W^5\), by Lemma~\ref{thm:spread-2}
applied to it, since it meets at most \(R_j^{1.40}\) cells. Summing the losses gives
\(O(n/W^4)\). The final cell estimate covers the remaining factor at most two down to
\(n^{-1/2}\), proving~\eqref{eq:spread-1} and Proposition~\ref{thm:spread}.
\end{proof}

One consequence will be used with exclusions. On any subset of the output one can omit
segments on lines with more than \(L^{0.1}\) points of the subset, losing \(O(n^2
L^{-0.1})\) segments. With \(K=\sqrt n F^{50}\), comparisons for which both multiplicities
are \(\le K\) in either one of the two target orders then number \(O(n^3 L^{0.1})\),
by~\eqref{eq:two-motions-7}. We can add arbitrary further comparison exclusions of this
same total order of magnitude. In any further restriction of the segment set choose a
reference segment of each remaining length to minimize the number of excluded comparisons
to it. In a class of size \(m\) with \(N\) excluded comparisons that minimum is at most
\(N/m\le\sqrt N\). Thus by Cauchy--Schwarz all but \(O(n^2 L^{-0.2})\) remaining segments
admit an unexcluded comparison to their reference.

\section{Local coordinates and addition}\label{sec:local}

We now give estimates that will be used twice, to reach the first box and to improve a
box. The two uses have different loss parameters. The second only has a comparison lower
bound for unions of rectangles, which is why we track the form of the sets of segments
throughout.

\subsection{Hypotheses}\label{sub:local-1}

Let \(P\subset K\) for a conjugation-stable number field in \(\mathbb C\). Let
\(L=\log(2n)\), let \(S\to\infty,\ S\le L\), put \(w=\log S\), and take \(H\le L^{0.005}\)
such that \(w^C=o(H)\) for every fixed \(C\). Let \(K_0=\exp(L^{0.15})\). Use
\textbf{area} for cardinality in \(P^2\) divided by \(n^2\), and \textbf{mass} for
cardinality in \(P\) divided by \(n\). Assume the following rectangle bound.

\begin{itemize}
\item Whenever the nonzero segments of a union of at most \(\exp(H^{20})\) disjoint
rectangles \(A\times B\subset P^2\) have area at least \(S^{-0.02}\), the number of
comparisons among them is greater than \(n^3 L S^{-0.60}\).
\end{itemize}

For \(S=L,\ H=L^{0.005},\ D(P)\le n/\sqrt L\) this follows from Cauchy--Schwarz, since
\(S^{-0.04}\sqrt L>L S^{-0.60}\). Later \(S=T^G,\ H=T^{10}\) with \(G\) a large fixed
constant. The rectangle bound then requires a separate proof. In either case,
by~\eqref{eq:incidences-1}, the restriction to the middle range \(K_0\le k_g\le n/K_0\)
costs \(O(n^3 L^{0.15})=O(n^3 L S^{-0.85})\) comparisons in total. We can impose this on
either or both target orders. Also~\eqref{eq:incidences-6}, with \(J\le\exp(H^{19})\),
\(\lambda\le(2JS)^{-16}\), gives \(O(n^3 L S^{-0.85})\) comparisons.

Here are the local data. Use a fixed list of \(b\ge1\) scalar coordinates, each of the
form \(Z(z)=z\) or \(Y(z)=\bar z\) at a finite place of \(K\). We use the completion, its
valuation ring \(\mathcal O\), a uniformizer \(\varpi\), normalized integer order, and
first residue field \(\mathcal O/\varpi\mathcal O\) of size \(p^f\). These symbols may
refer to different places in different coordinates. A depth \(h\) label on integral
elements is reduction modulo \(\varpi^h\mathcal O\), \(h\ge0\). Depth zero gives a single
label. Parents at depth \(h\) split into children at \(h+1\). Use componentwise depths for
tuples of coordinates, with labels in the product of additive groups of the indicated
quotients.

Consider at most \(S^C\) disjoint rectangles \(\rho=A_\rho\times B_\rho\), \(C\ge1\)
fixed, of total area at least \(S^{-0.002}\). In each rectangle and each coordinate allow
a separate affine change \(v\mapsto a v+c\), \(a\ne0\), common to its two sides. Require
both sides integral and all cross-differences units in these coordinates. Between segments
of \(\rho,\rho'\) of equal length the direct motion in these systems is affine with
\textbf{diagonal unit} linear part \(G_g\), the ratios of the new segment differences.
This holds since \(u\) acts on the original coordinates by \(u,\bar u=u^{-1}\). In the
swapped-target order the linear part is \(-G_g\). When using a label of the source, read
the target at the \textbf{source depths}, in the target's own affine system. Thus each
motion gives a partial bijection on those labels, irrespective of the target's own depth
choices. The affine constants are integral since at least one match exists.

We consider either of the following settings.

\begin{enumerate}
\item Each coordinate satisfies \(f\log p\le\sqrt H\).
\item There is just one scalar coordinate, with arbitrary residue field, and \(A_\rho\)
has constant first residue in its system for each \(\rho\).
\end{enumerate}

We prove a common extraction. The notation \(S^{O_C(1)}\) in this section and the next has
an exponent depending only on \(C\), independent of \(b\), the primes and the degrees.
Fixed factors depending on \(b\) can be absorbed by one power of \(S\) for large \(S\).

\begin{proposition}[Extraction of additive label sets]\label{thm:local}
On rectangles of total area \((1-o(1))\) times the initial total, each of area \(\ge
S^{-C-3}\), there are positive depths per coordinate and subsets of each side retaining
\(1-o(1)\) of that side. Write \(X_\rho,Y_\rho\) for their two label sets at those depths
and \(r_\rho=|X_\rho|\). Then
\begin{equation}\label{eq:local-1}
  \begin{aligned}
  \log r_\rho&\le O_b(H),\\
  |X_\rho-X_\rho|,\ |X_\rho-Y_\rho|,\ |Y_\rho-Y_\rho|&\le S^{O_C(1)}r_\rho,\\
  \text{mass of each retained label}&\ \in
  [S^{-O_C(1)}/r_\rho,\ S^{O_C(1)}/r_\rho].
  \end{aligned}
\end{equation}
Every single-coordinate projection of \(X_\rho\) has log size \(\ge3H\). These conclusions
involve point masses on the corresponding side. In what follows \(X,Y\) without argument,
or with rectangle subscript, denote label sets when discussing addition. We use \(Y(z)\)
for the conjugate coordinate.
\end{proposition}

\begin{proof}
We compare label populations first. We shall then choose the depths and use the two orders of the target segment to count popular sums.
\subsection{Comparing masses}\label{sub:local-2}

Omit rectangles of area \(<S^{-C-3}\), losing area at most \(S^{-3}\). For any chosen
depths, measure a label's mass on its own original side. Take \(v\) to be the lower median
of the masses on the first side, \textbf{over points}. Write \(D=1000(C+10)\). Except on
rectangles of total area \(O(S^{-0.015})\), simultaneously for all depths with \(v\ge
e^{-H^2}\), all but \(O(S^{-0.005})\) of each side as a fraction have label masses in
\begin{equation}\label{eq:local-2}
  [v S^{-6D},v S^{6D}].
\end{equation}

Indeed choose one system of depths per tested rectangle. Call a segment bad when the
larger endpoint mass is at least \(vS^{-3D}\) and the smaller less than \(S^{-2D}\) times
the larger. The bad segments form a disjoint union of at most \(2 S^{C+3D} e^{H^2}\)
rectangles, grouping by the larger endpoint label, with the other side the union of all
offending labels. In any comparison of bad segments, match each of the source points to
the \textbf{same first target point}, using the two target orders. The masses at the
source depths in one such match have ratio outside \([S^{-D},S^D]\), with larger mass at
least \(v S^{-4D}\). For if the larger source mass is comparable with the first target
mass to within \(S^D\), compare this target mass with the smaller source mass.

For fixed rectangle pair and side pair, \eqref{eq:addition-4}--\eqref{eq:addition-5}
apply. In those estimates the two sides carrying labels can be arbitrary subsets, since
their proofs only use that the total mass on each side is at most one and that there is a
partial bijection here. The repeated incidences with those ratios cost \(O(n^3 L
S^{-D/4})\), and the singletons involving a mass \(\ge v S^{-4D}\) in the middle range
cost \(O(n^3 e^{H^2} S^{4D}/K_0)\). Sum over at most \(4 S^{2C}\) choices and add the ends
globally. By the rectangle bound the bad area is \(<S^{-0.02}\). Thus subject to the
indicated loss of rectangles their fraction is at most \(S^{-0.005}\) in each.

Comparing the weak upper and lower halves of the first side with the second now puts all
but \(4S^{-0.005}\) of the second within \(S^{2D}\) of the median. Comparing this part
back with the first puts all but \(2S^{-0.005}\) of the first within \(S^{4D}\) of the
median. This gives~\eqref{eq:local-2}. Choosing a failing system on each failing rectangle
proves simultaneity. Depth zero on unused coordinates permits all sublists.

\subsection{A child estimate and a choice of depths}\label{sub:local-3}

We record an application of~\eqref{eq:incidences-9}. Fix source and target rectangles and
prescribed first-residue multipliers on the coordinates being tested. On one side of the
source read parents at any given depths, with at most \(K_0^{0.1}\) occupied parents.
Suppose within each such parent no joint child accounts for more than a fraction
\(\lambda\) of the points there. Allow arbitrary restrictions of this side made
\textbf{before} computing the parent and child fractions. For the specified multipliers
the number \(l_g\) of matches from this side to a specified target side, in the middle
range, satisfies
\begin{equation}\label{eq:local-3}
  \sum_g l_g^2\ll n^3(L\sqrt\lambda+K_0^{-1/4}).
\end{equation}
Indeed read parents on the target at the source depths. Within each pair of parents
subtract representatives, divide each coordinate by the corresponding power of the
uniformizer and reduce to first residues. Partition potential matches by target digit
vector minus the prescribed diagonal times source digit vector. Each part has fraction
\(\le\lambda\) by fixing the target point. Each motion uses one part in a parent pair and
has the partial bijection property. This proves~\eqref{eq:local-3}. With this hypothesis
on one side we can count comparisons using Cauchy--Schwarz against \(k_g\) on the other,
giving \(O(n^3 L(\lambda^{1/4}+K_0^{-1/8}))\). With the same bound on both sides we get
\(O(n^3 L(\sqrt\lambda+K_0^{-1/4}))\).

For each individual coordinate take the last depth \(h\) of first-side median \(v\ge
e^{-8H}\). There is such a positive depth by the hypotheses on first residues and the
lower bound on side sizes. In fact with \(e^{\sqrt H}\) possible labels the total mass in
labels smaller than \(e^{-8H}\) is at most \(e^{\sqrt H-8H}\). A last depth exists by
injectivity and \(1/n<e^{-8H}\). We claim that except on rectangles of total area
\(o(S^{-0.002})\),
\begin{equation}\label{eq:local-4}
  e^{-8H}\le v\le e^{-4H}.
\end{equation}
In setting 1, if \(v>e^{-4H}\), the comparable parents in~\eqref{eq:local-2} number \(\le
e^{4H} S^{6D}\). Their children of mass \(<e^{-8H}\) therefore have negligible total mass
by the alphabet bound. This contradicts the next median.

In setting 2, by~\eqref{eq:local-2} at depth one, retain \(1-o(1)\) of each second side in
at most \(S^{6D+C+3}\) first labels, since the first side there is constant at this depth.
Suppose the rectangles violating~\eqref{eq:local-4} have area totaling at least
\(S^{-0.01}\). On their first sides take the points in comparable parents at \(h\) with
child mass \(<e^{-8H}\). These account for at least \(1/2-o(1)\) of the first side by the
next median. Discard parents where the fraction taken is less than \(e^{-H}\). We have
retained at least a third of the side, with at most \(e^{4H}S^{6D}\) parents and every
child fraction \(\le e^{-3H}S^{6D}\le e^{-2H}\). Compare the resulting rectangles with one
another. For any pair there are \(S^{O_C(1)}\) possible first-residue multipliers by
taking ratios, since only that many first residues occur on the retained sides.
Use~\eqref{eq:local-3} on the first side against \(k_g\) and sum over these multipliers
and the rectangle pairs. With the ends this costs \(O(n^3 L S^{-0.85})\), contradicting
the rectangle bound. This proves~\eqref{eq:local-4}.

Now take the joint depth given by these individual choices. Its first-side median is at
least \(e^{-10bH}\). Indeed on \(1-o(1)\) of that side all the individual labels belong to
sets of size \(\le e^{8H} S^{6D}\), and the joint labels there of mass smaller than
\(e^{-10bH}\) account for negligible mass. Apply~\eqref{eq:local-2} at the joint depth and
restrict both sides to the whole labels satisfying~\eqref{eq:local-2}. Denote the
resulting sides by \(A^0,B^0\) and their label sets by \(X^0,Y^0\). Write \(r\)
provisionally for the reciprocal joint median in that rectangle. Both label counts are
between \(r S^{-6D-C-4}\) and \(r S^{6D}\). On any \(1-o(1)\) fraction of \(A^0\), each
coordinate projection has log size at least \(3H\),
by~\eqref{eq:local-2},~\eqref{eq:local-4} for the individual depths and the lower bound on
the side size.

\subsection{Popular sums}\label{sub:local-4}

Count comparisons within the union of \(A^0\times B^0\). The following restrictions
together cost \(O(n^3 L S^{-0.85})\). Use the middle range in both target orders. For
fixed rectangle pair and side pair use the source sides just defined and the original
target sides at the source depths. Use~\eqref{eq:addition-4}--\eqref{eq:addition-5} with
one partial bijection at each motion. For either order and each of its two matches impose
the following conditions.

\begin{itemize}
\item Require \(A_g\le S^D\), with \(A_g\) as in \S\ref{sub:addition-2}. Restrict matches
to repeated incidences at label pairs with mass ratio within \(S^D\).
\item Require at least \(k_g S^{-D}\) such matches in the indicated side pair at this
motion.
\end{itemize}

Here \(g\) denotes the motion of the order in question. The first restriction costs
\(O(n^3 L S^{-D/4}+n^3 r S^{6D}/K_0)\) per side pair by Section~\ref{sec:addition}. For
the second count at most \(k_g^2 S^{-D}\) comparisons per motion and
use~\eqref{eq:incidences-1}. This proves the stated cost after summation. These estimates
hold also if the source sides have been further restricted to unions of labels
with~\eqref{eq:local-2}, and if we count just a subset of the comparisons.

The target labels used have mass in \([S^{-7D}/r,S^{7D}/r]\), giving at most \(r S^{7D}\)
choices per side. Let \(v_i(g)\) count the restricted matches at source label \(i\)
divided by \(k_g\). The partial bijection and the definition of \(A_g\) give
\begin{equation}\label{eq:local-5}
  \sum_i v_i(g)^2\le S^{8D}/r.
\end{equation}
Thus the second restriction requires \(\ge r S^{-10D}\) different label pairs.

Call a sum \(s\in X^0+Y^0\) popular if it has at least \(r S^{-100D}\) representations
there. Fix the rectangles and the in-order motion \(g\). If \(s\) occurs in a surviving
comparison, the swapped motion has translation equal to the translation of \(g\) plus
\(G_g s\) at the source depths. For the swapped order, each of the \(\ge r S^{-10D}\)
label pairs from the first side to the opposite target side specifies \(s\), by
invertibility. There are at most \(r^2 S^{13D}\) possible pairs. Hence the candidate sums
number at most \(r S^{23D}\). The unpopular candidates use at most \(r^2 S^{-77D}\) source
pairs. By~\eqref{eq:local-5} on both sides and Cauchy--Schwarz on this set of pairs, the
count of comparisons here is at most \(k_g^2 S^{-77D/2+8D}\). Sum over \(g\) and rectangle
pairs and add the exclusions. We obtain \(O(n^3 L S^{-0.85})\).

The unpopular segments are a disjoint union of at most \(\exp(O_b(H)+O_C(w))\) label
rectangles. Comparing them with themselves and using the rectangle bound shows their area
is \(<S^{-0.02}\). Apart from rectangles of total area \(O(S^{-0.015})\), at most a
fraction \(S^{-0.005}\) in each are unpopular. Delete points with unpopular sums to at
least \(1/10\) of the opposite side. This retains \(1-o(1)\) of each side and whole
labels. Write \(X,Y\) for the retained labels.

There are at most \(rS^{112D}\) popular sums. Any two retained labels on one side have at
least \(r S^{-O_C(1)}\) common partner labels giving popular sums, by the population
bounds. Each partner gives a distinct representation of their difference by a difference
of popular sums. Hence \(|X-X|,|Y-Y|\le r S^{O_C(1)}\). For \(x\in X,y\in Y\), at least
\(r^2 S^{-O_C(1)}\) pairs of labels \(x',y'\) give all three sums \(x+y',x'+y',x'+y\)
popular. Indeed for independent points on the two sides before deletion, each of the three
failures has probability \(\le1/10\), and we use the upper bounds on label masses. These
give distinct representations of \(x+y\) as the first sum minus the second plus the third.
Hence \(|X+Y|\le r S^{O_C(1)}\). Cover \(Y\) by \(S^{O_C(1)}\) translates of \(X-X\),
by~\eqref{eq:addition-1}, and use~\eqref{eq:addition-2} to bound \(|X-Y|\). Since \(|X|\)
is within \(S^{O_C(1)}\) of \(r\), this proves~\eqref{eq:local-1} with \(r_\rho=|X|\) as
asserted.
\end{proof}

\subsection{Projections and many motions with small mixed sumsets}\label{sub:local-5}

We record two consequences. First, on any additive projection \(\pi\) of the label group,
\(|\pi X|,|\pi Y|\) are comparable within \(S^{O_C(1)}\). The maximum population in a
projected class on either retained side, as a mass, is
\begin{equation}\label{eq:local-6}
  \le S^{O_C(1)}/|\pi X|.
\end{equation}
Indeed subtract from a largest fiber one representative of each image label of \(X\). The
results are distinct, giving the bound on fiber sizes using~\eqref{eq:local-1}.
Interchanging sides proves comparability. Every fixed sum and difference of copies of
\(\pi X,\pi Y\) has size at most \(|\pi X| S^{O_C(1)}\), allowing the exponent also to
depend on the fixed number of summands. In the original group this follows by covering and
Plünnecke--Ruzsa as just used. For the projection, add to representatives a largest fiber
of \(X\), of size at least \(|X|/|\pi X|\), and apply the original bound with one more
summand. The same reasoning includes a set \(sX\) for any additive automorphism \(s\)
satisfying \(|X-sX|\le S^{O_C(1)}|X|\), by covering it with translates of \(X-X\).

Second, after \textbf{any further removal of \(o(1)\) of each retained side}, one can
choose two rectangles \(\rho,\rho'\), a family \(\mathcal M\) of at least \(n^3 L
S^{-O_C(1)}\) comparisons between these rectangles after the removals, and a reference
in-order motion \(g_0\) from this rectangle pair. For the in-order motion \(g\) of every
comparison in \(\mathcal M\) we have the middle range and, with \(X=X_\rho\),
\begin{equation}\label{eq:local-7}
  |X-G_{g_0}^{-1}G_g X|\le S^{O_C(1)}|X|.
\end{equation}
Moreover for any sublist of coordinates the sizes of the projections of \(X_\rho\) and
\(X_{\rho'}\) at \textbf{first residues} are comparable within \(S^{O_C(1)}\). These
statements refer to the label sets in~\eqref{eq:local-1} before the further removals.

To prove this apply the rectangle bound after the removals. Use \S\ref{sub:local-4}'s
incidence restrictions on the first match of \(g\), with the first sides
from~\eqref{eq:local-1} on source and target, still reading the target at source depths.
The same proof, enlarging the counted matches to those on these sides, gives the same
costs. Apply also the inverse restrictions reading at target depths. For any surviving
\(g\) the matches from the first side of~\eqref{eq:local-1} into the other first side
of~\eqref{eq:local-1} occupy at least \(S^{-O_C(1)}|X_\rho|\) source labels at their own
depths, and at least \(S^{-O_C(1)}|X_{\rho'}|\) target labels at theirs. These two
conclusions concern the whole set of such matches of \(g\), so they hold simultaneously
even if obtained from different restrictions of these matches. By the fiber bounds used
in~\eqref{eq:local-6}, the matches occupy at least the corresponding \(S^{-O_C(1)}\)
fractions of every projection to first residues. The two occupied projections have the
same size, by the affine unit correspondence. This proves comparability.

Pigeonhole a rectangle pair with \(\ge n^3 L S^{-O_C(1)}\) surviving comparisons. For a
uniform such comparison take the set \(U_g\) of target labels used by the first-match
restriction at source depths. These sets have size at least \(r_\rho S^{-O_C(1)}\), lie in
a fixed set of size at most \(r_\rho S^{O_C(1)}\) by the target mass restriction, and lie
in the respective affine images of \(X_\rho\). For two independent draws the expected
intersection size is at least \(r_\rho S^{-O_C(1)}\) by Cauchy--Schwarz. Since each size
is at most \(r_\rho\), fix one draw \(g_0\) for which a fraction \(\ge S^{-O_C(1)}\) of
the comparisons have intersection with \(U_{g_0}\) of size at least \(r_\rho
S^{-O_C(1)}\), enlarging the implicit exponents. Take those comparisons as \(\mathcal M\).
Use the triangle estimate in~\eqref{eq:addition-1} between the two affine images through
their intersection, and apply \(G_{g_0}^{-1}\) after removing the translations. This
proves~\eqref{eq:local-7}.

\section{Tests at the first residues}\label{sec:residues}

This section assumes \S\ref{sub:local-1}. We deduce two tests, with powers depending only
on the exponent \(C\) in the rectangle count.

\begin{proposition}[Residue tests]\label{thm:residues}
\begin{itemize}
\item \textbf{Large characteristics.} In setting 2 of \S\ref{sub:local-1} necessarily
\(p\le S^{A(C)}\) for some fixed \(A(C)\).
\item \textbf{Joint test.} Use setting 1 with a fixed list of distinct rational primes
\(p_i\le S^B\), \(B\) fixed, one place at each, and \textbf{both} coordinates \(z,\bar z\)
there. In some rectangle of area \(\ge S^{-C-3}\), on a subset of at least half its first
side, every joint class on any sublist using one first residue per prime has size at most
\begin{equation}\label{eq:residues-1}
  n S^{C_0(C)}/q,\qquad q=\prod p_i,
\end{equation}
where the product is over the sublist. The exponent \(C_0(C)\) is independent of \(B\),
list length, residue degrees and ramification. Thresholds for sufficiently large \(S\) can
depend on the fixed list length and \(B,C\).
\end{itemize}
\end{proposition}

\begin{proof}
A long direction in the additive progression forces many child labels above a parent. We first prove the assertion in large characteristic, then use pairs of directions for the joint assertion.
\subsection{Long directions}\label{sub:residues-1}

Use the extraction~\eqref{eq:local-1}. For each source label set \(X=X_\rho\) take the
progression of~\eqref{eq:addition-3} in its finite additive group,
\[
  \mathcal B=H_0+\left\{\sum_{j=1}^k a_j z_j:
                  a_j\in\mathbb Z,\ |a_j|\le M_j\right\}
              \subseteq 2(X-X),\qquad X\subseteq A+2\mathcal B.
\]
We have \(k+\log(2|A|)\ll_C (1+w)^7\). In setting 2 let \(M=\lceil\exp(\sqrt H)\rceil\).
For the joint test let \(M\) be the product of \textbf{all} the rational primes in the
list. Call a generator long if \(M_j\ge M\). In each scalar coordinate at least one long
generator or element of \(H_0\) is nonzero. Otherwise its projection has log size at most
\(\log|A|+k\log(5M)=o(H)\), contrary to Section~\ref{sec:local}.

For each scalar coordinate take as parent depth the minimum order of long generators and
subgroup elements in that coordinate, giving zero the order of the full label depth. The
child depth is one more, possible by nonvanishing. All the indicated directions have
parent zero and can be read on child digits after division by these parent powers of
uniformizers. For any selection of coordinates denote by \(\pi_-,\pi_+\) the projections
to their parent and child depths. If \(N\) distinct children at zero parent occur in
\(\pi_+\mathcal B\), then
\begin{equation}\label{eq:residues-2}
  |\pi_+ X|/|\pi_- X|\ge N S^{-O_C(1)}.
\end{equation}
Indeed add those \(N\) children to a single representative per parent in \(\pi_+X\) and
apply the projected sum bound of \S\ref{sub:local-5}. The same holds using \(\mathcal
B+s\mathcal B\) in place of \(\mathcal B\) if \(s\) is a diagonal unit satisfying
\(|X-sX|\le S^{O_C(1)}|X|\).

For any selection to be tested, omit on each side of the rectangle parents with mass less
than \(S^{-E}/|\pi_-X|\), with \(E\) a sufficiently large constant depending only on
\(C\). By the size comparison of \S\ref{sub:local-5} this loses \(o(1)\) of each side even
over all sublists. For this test use the larger sets with its own omissions alone. On them
every child fraction in a retained parent on either side is at most \(S^{O_C(1)}/N\),
by~\eqref{eq:local-6} and~\eqref{eq:residues-2}. No omission depends on \(s\). At
prescribed first-residue multipliers on the tested coordinates, comparisons from these
sides to another rectangle in the middle range number at most
\begin{equation}\label{eq:residues-3}
  O(n^3 L (S^{O_C(1)}/\sqrt N+K_0^{-1/4}))
\end{equation}
by~\eqref{eq:local-3} applied on both sides. Only the source parent count is needed. Its
log is \(O_b(H)\). In our uses \(N\le\exp(O_b(\sqrt H))\), so the last error is
negligible.

In setting 2 at least \(\min(M,p)\) children at zero parent occur, by varying a long
coefficient or taking multiples of a subgroup element attaining the minimum order. The
first labels on each first side are constant, so by \S\ref{sub:local-5} the corresponding
second sides have at most \(S^{O_C(1)}\) first labels. Apply the rectangle bound to all
surviving rectangles after the omissions. Between any two there are at most \(S^{O_C(1)}\)
possible first-residue multipliers by taking ratios. Sum~\eqref{eq:residues-3} over these
and all rectangle pairs with \(N=\min(M,p)\), then include the ends globally. This implies
\(\min(M,p)\le S^{O_C(1)}\). Since \(M\) exceeds any fixed power, this proves the first
test.

\subsection{Two independent directions}\label{sub:residues-2}

For the joint test write \(V_i\) for the \(\mathbb F_{p_i}\)-span of the pairs of child
digits of the long generators and subgroup elements over \(p_i\). It is a subspace of a
pair of residue fields, with both projections nonzero. The product of these spaces is
attained at zero parents by \(\mathcal B\). Indeed one may prescribe each long coefficient
modulo all the distinct \(p_i\) independently by the Chinese remainder theorem. For
subgroup elements arbitrary integer combinations are available. This uses just the first
digit of each increment, regardless of ramification.

Use both coordinates on every sublist \(I\) of primes
in~\eqref{eq:residues-2}--\eqref{eq:residues-3}, with \(N=\prod_{i\in I}|V_i|\). Use
\S\ref{sub:local-5} after the indicated omissions to get \(\mathcal M,g_0,\rho,\rho'\).
Draw a uniform comparison of \(\mathcal M\), with motion \(g\). Its relative diagonal unit
\(s=G_{g_0}^{-1}G_g\) satisfies~\eqref{eq:local-7}. In each pair its first residues are
\(s_i=(v_i,v_i^{-1})\), since the changes of units cancel and the original multipliers act
by reciprocal factors. Thus on \(I\), prescribing just one of the two first entries at
every position prescribes both first-residue multipliers of \(g\) there.
By~\eqref{eq:residues-3} and the size of \(\mathcal M\), the atom probabilities of this
subvector are at most
\[
  S^{O_C(1)} q_I^{-1/2},\qquad q_I=\prod_{i\in I}p_i.
\]

If \(V_i\) has dimension one, it is spanned by a vector nonzero in both entries. Any
\(s_i\) preserving it has \(v_i^2=1\). In fact both factors must act by the same scalar
from \(\mathbb F_{p_i}\). Hence the probability of simultaneous preservation on a
specified sublist \(I\) of one-dimensional spaces is \(\le 2^b S^{O_C(1)} q_I^{-1/2}\).
Since \(4^b\le S\) eventually, summing over sublists with \(q_I\) above a sufficiently
large fixed power shows that there is an \(s\) for which the product of primes over all
preserved one-dimensional spaces is at most \(S^{O_C(1)}\).

Fix that choice in \(\mathcal B+s\mathcal B\). Its children include the product of
\(V_i+s_i V_i\), with dimension at least two in every position outside the indicated
exceptions. We can therefore take \(N\ge S^{-O_C(1)}q_I^2\)
in~\eqref{eq:residues-2}--\eqref{eq:residues-3} simultaneously for every \(I\). The same
parents were omitted, so~\eqref{eq:residues-3} still applies to all of \(\mathcal M\).
Drawing \(s\) anew under the original uniform comparison law gives
\begin{equation}\label{eq:residues-4}
  \max_v\Pr\{s_I=v\}\le S^{O_C(1)}/q_I.
\end{equation}
Here \(s_I\) uses either entry in each position of \(I\).

\subsection{A collision argument}\label{sub:residues-3}

Take any sublist \(J\) with one entry per prime. Write \(E\) for that projection of
\(X=X_\rho\) to first residues and \(r_I=|\pi_I E|\) for \(I\subseteq J\),
\(r_\varnothing=1\). The support of \(s_I\) has size at most \(S^{O_C(1)}r_I^2\). Indeed
the numerator and denominator of the multiplier before the fixed normalization are
projected cross-differences on the target and the source. These are nonzero at every
entry. Each vector of differences has at most \(S^{O_C(1)}r_I\) possible values by the
projected mixed difference estimate and first-residue size comparison in
\S\ref{sub:local-5}. Consequently
\begin{equation}\label{eq:residues-5}
  q_I\le S^{O_C(1)}r_I^2.
\end{equation}

Choose \(J_0\subseteq J\) maximizing \(q_{J_0}/r_{J_0}\). Draw \(a,a',z,z'\) independently
uniformly from \(\pi_{J_0}E\), independently of \(s\). Then
\[
  \frac{S^{-O_C(1)}}{r_{J_0}}\le
   \Pr\{a-a'=s_{J_0}(z-z')\}
      \le\sum_{I\subseteq J_0}\frac{S^{O_C(1)}}{r_I^2 q_{J_0\setminus I}}.
\]
For the lower bound, conditional on \(s\), use the collision probability of
\(a-s_{J_0}z\), whose support has size \(\le S^{O_C(1)}r_{J_0}\) by \S\ref{sub:local-5}
and~\eqref{eq:local-7}. For the upper bound use the exact zero set \(I\) of \(z-z'\), on
which \(a-a'\) must vanish too. Each vanishing constraint has probability at most
\(S^{O_C(1)}/r_I\) by subtracting representatives from a largest fiber on \(\pi_{J_0}E\),
as in~\eqref{eq:local-6}. On the complement the scalar vector is prescribed,
so~\eqref{eq:residues-4} applies.

Absorbing \(2^b\le S\), some \(I\subseteq J_0\) satisfies
\[
  r_I^2 q_{J_0\setminus I}\le S^{O_C(1)}r_{J_0}
                              \le S^{O_C(1)}r_I q_{J_0\setminus I}
\]
by maximality. Hence \(r_I\le S^{O_C(1)}\) and \(q_I\le S^{O_C(1)}\)
by~\eqref{eq:residues-5}. It follows from the first inequality that \(q_{J_0}/r_{J_0}\le
S^{O_C(1)}\). Maximality gives \(r_J\ge q_J S^{-O_C(1)}\). Apply~\eqref{eq:local-6} to the
retained first side in that section. This proves~\eqref{eq:residues-1} simultaneously for
all choices of entries.
\end{proof}

\section{Common integral coordinates with small first classes}\label{sec:normalization}

Continue with \S\ref{sub:local-1}. Given \(B\ge100\) fixed, take any finite list of places
over \(p>S^A\), with \(A\) sufficiently large depending only on \(B\). For this section
use one of two conditions.

\begin{itemize}
\item The rectangle bound holds with no restriction on the set of segments. This is the
case for \(S=L,\ D(P)\le n/\sqrt L\).
\item The number of places and each residue field size are at most \(\exp(H^{12})\).
\end{itemize}

\begin{proposition}[Simultaneous integrality and diffuseness]\label{thm:normalization}
There are separate affine changes in \(z,\bar z\) at each place and a \textbf{single set}
\(P_0\), omitting \(O(n S^{-0.0003})\) points, on which the new coordinates are all
integral and each single first residue at each place has mass \(\le S^{-B}\). In
particular each affine change is common to all points being retained.
\end{proposition}

\begin{proof}
We first make a choice at each individual place. The exceptional sets obtained this way
can have a large union, as the number of places is arbitrary in the first case. To control
the union we assign each exceptional point to the first place at which it must be deleted.
We do this in two stages. For nonintegral points we can use segments whose lengths
determine the place of deletion. For the heavy first residues the lengths need no longer
do this. Instead, when comparing two segments, we test the place of deletion of the first
segment alone. We use both target orders to distinguish the possible masses of a target
residue.

We use the following consequence of~\eqref{eq:incidences-8}. In the middle range, if the
first match has to belong to one prescribed part per motion of a fixed partition of a
subset of point pairs, with parts of mass in \(P^2\) at most \(\lambda\), the comparison
cost is
\begin{equation}\label{eq:normalization-1}
  O(n^3 L(\lambda^{1/4}+K_0^{-1/8})).
\end{equation}
Use Cauchy--Schwarz against \(k_g\). Either match can be prescribed. When summing over
many tests we impose the middle range once and count the ends only once.

\subsection{Individual balls}\label{sub:normalization-1}

Put \(D_*=10^5(B+1000)\). At one place in one coordinate, take a smallest-radius ball
containing at least \(n/10\) points. The radius can be taken at a value of the discrete
absolute value, with center one of the input points in that coordinate. Each child
contains fewer than \(n/10\). We show that fewer than \(nS^{-0.001}\) points are outside,
and fewer than that many belong to children of mass \(>S^{-D_*}\).

Partition the exterior by shells of constant order of the difference to the ball center.
Call shells of mass at most \(S^{-100}\) light. Compare segments from the light shells to
the inside with one another. On their first matches the difference of shell orders is
prescribed by the direct multiplier in this coordinate, since each segment has order that
of its shell. Each part with prescribed difference has area \(\le S^{-100}\) by fixing the
first point. Thus~\eqref{eq:normalization-1} with the ends, and the rectangle bound on a
single rectangle, give segment area \(<S^{-0.02}\). If the claimed exterior bound fails,
take the inside against each of the at most \(S^{100}\) other shells. In each rectangle
translate and scale by the shell depth, so both sides are integral with unit
cross-differences, and the inside has a fixed first residue. Together these have area
\(\ge S^{-0.002}\). Indeed the inside has mass at least \(1/10\), the exterior has mass at
least \(S^{-0.001}\) under this assumption, and the loss from light shells has area less
than \(S^{-0.02}\). This is impossible by the large characteristic test of
Section~\ref{sec:residues}, applied to this one coordinate with \(C=100\). If the bound
for children fails, use each offending child against the rest of the ball. The latter has
mass at least \(0.8\), and there are at most \(S^{D_*}\) rectangles. Scale now to the ball
depth for the same contradiction with \(C=D_*\). The rectangles are disjoint because the
first sides are disjoint. We take the exponent \(A\) in the hypothesis large enough for
both uses.

Choose the two changes sending the respective balls to the valuation ring. At place \(i\)
let \(N_i\) be the points integral in both coordinates, and \(V_i\) those in \(N_i\) after
omitting the indicated heavy children. Then
\begin{equation}\label{eq:normalization-2}
  |P\setminus N_i|\le 2n S^{-0.001},\qquad
  |P\setminus V_i|\le 4n S^{-0.001}.
\end{equation}
Every single residue occurring on \(V_i\) has mass at most \(S^{-D_*}\) even on all points
integral in that coordinate.

\subsection{Discarding nonintegral points}\label{sub:normalization-2}

Remove the complements of \(N_i\) in order, always from the remaining points, stopping if
the total number removed reaches \(n S^{-0.0003}\). Suppose there is such a stop. Use
\(C_i\) for the disjoint groups removed at place \(i\), \(\alpha_i\) for their masses, and
\(Y\) for the remainder, with \(|Y|\ge(1-o(1))n\). At group \(i\) take segments from
\(x\in C_i\) to \(y\in Y\cap V_i\) requiring different residues in any coordinate where
\(x\) is integral. There are \((1-o(1))n\) choices per \(x\)
by~\eqref{eq:normalization-2}. The product of normalized differences has negative order.
At this same place the product has nonnegative order on every segment of a later group,
and in either case it equals the squared length times the product of the two scale
factors. Thus different groups have disjoint sets of lengths. The ordering is essential
here. For a later group, both its first points and the final remainder escaped the
deletion at place \(i\). We never need integrality of earlier deleted points at a later
place.

In the version with a rectangle budget these segment sets are disjoint unions of
rectangles. At each \(i\) group the first points by which coordinates are integral and the
residue in the integral coordinate if present. This uses at most \(1+2\exp(H^{12})\)
rectangles per place. For all \(i\) together this fits the budget, as does any
subcollection of groups.

For groups with \(\alpha_i\le S^{-100}\), the first match of a comparison of these
segments must lie in the union of \(C_i\times C_i\) for these groups, of area \(\le
S^{-100}\). By~\eqref{eq:normalization-1} and the rectangle bound their segments have area
\(<S^{-0.02}\). There remain at most \(S^{100}\) groups to compare internally. At one such
group, the in-order direct motion on the two coordinates has reciprocal multipliers. We
use the following alternatives.

\begin{enumerate}
\item If a multiplier has negative order, on matches \(y\mapsto y'\) of integral points
one source coordinate residue is forced. Indeed the difference of any two outputs is
integral. The partition by that source residue on \(Y\cap V_i\)
gives~\eqref{eq:normalization-1} with \(\lambda=S^{-D_*}\).
\item Otherwise both multipliers are units. In one nonintegral coordinate of \(x\) group
first points by the coset of \(\mathcal O\) there. In the swapped-target motion \(x\mapsto
y'\) such a coset is prescribed, since its slope is a unit and \(y'\) is integral.
Thus~\eqref{eq:normalization-1} applies with \(\lambda=S^{-1000}\) for cosets of mass at
most \(S^{-1000}\). The same applies to \(x'\) by interchanging the segments. Here \(x'\)
is nonintegral in the same coordinate by the unit relation on differences. We count
separately for either choice of the coordinate.
\item On the remaining comparisons both cosets used in that coordinate have mass
\(>S^{-1000}\). There are at most \(S^{2000}\) ordered choices. For each the in-order
first-residue multiplier is prescribed. Indeed the two coordinate differences
\(x-y,x'-y'\), in the normalized coordinate, have common negative order and their leading
residues are fixed by the cosets. On \(y\mapsto y'\) the multiplier thus fixed modulo
\(\varpi\) prescribes the form of the affine relation up to a translation. Partition these
point pairs by the translation residue. Each part has area \(\le S^{-D_*}\) by fixing one
point and using~\eqref{eq:normalization-2}. Use~\eqref{eq:normalization-1} again.
\end{enumerate}

In these estimates the partitions given by either cosets or first residues are made before
specifying the motion. For example, with multiplier residue \(u_0\) fixed by a coset pair,
the last partition groups \((y,y')\) by the residue of \(Z(y')-u_0 Z(y)\), writing \(Z\)
for the coordinate in question. The common translation of any motion in that case fixes
the part. This avoids a factor of the residue field size in the count.

The bounds for the three cases per group, divided by \(n^3 L\), are together at most a
constant times
\[
  S^{-250}+(1+S^{2000})(S^{-D_*/4}+K_0^{-1/8}).
\]
Here the swapped motion and its inverse have the same multiplicity. We have excluded the
ends for both target orders on the full set of comparisons, once for all groups. After
summing over the at most \(S^{100}\) groups, the middle-range costs are \(O(n^3 L
S^{-2})\). With the ends this contradicts the rectangle bound since the area from these
remaining groups is \(\gg S^{-0.0003}\). Thus all nonintegral points can be removed with
the stated loss.

\subsection{Discarding heavy residues}\label{sub:normalization-3}

Write \(P_1\) for the common integral remainder. While any single first class has mass
\(>S^{-B}\) among current points remove that class. Stop if at least \(n S^{-0.0003}\)
points have been removed in this step. No removal exceeds \(4n S^{-0.001}\)
by~\eqref{eq:normalization-2}. If stopped, let \(C_j\) be the successive groups, numbering
at most \(S^B\), and \(Y\) the final remainder. For each removal, with corresponding place
\(i\), take segments \(xy\) from \(C_j\) to \(Y\cap V_i\) separated in both residues at
\(i\). Again there are \((1-o(1))n\) choices per \(x\). Under the second condition of this
section there are at most \(S^B\exp(2H^{12})\) disjoint rectangles by grouping first
points by both residues.

Compare these segments with one another, now allowing arbitrary groups as targets. At the
source place \(i\) the target points are integral and the source segment differences are
units. Thus both target differences are units since their product is the same. Both direct
orders act by affine units. Read the single coordinate of the removal. Set
\(D'=100(B+10)\). If \(x'\) lies in a class of mass at most \(S^{-D'}\) on \(P_1\), then
for a fixed in-order motion its residue is prescribed by the fixed source class,
so~\eqref{eq:normalization-1} gives cost \(O(n^3 L(S^{-D'/4}+K_0^{-1/8}))\) per group.
Otherwise use \(y\mapsto x'\) in the swapped order. Its two class masses on \(P_1\) differ
by a factor greater than \(S^{D_*-D'}\). By~\eqref{eq:addition-5} and the singleton
estimate there, the cost is
\[
  O(n^3 L S^{-(D_*-D')/4}+n^3 S^{D'}/K_0)
\]
per group. In using that estimate take the entire \(P_1\) with this one residue as the
cell label on both sides. A unit affine map at the place has an integral translation there
as soon as we have a single match of integral points. It then gives a partial bijection
between source and target labels throughout \(P_1\). The repeated counts are taken on
these full cells, and for singleton cells the larger mass exceeds \(S^{-D'}\).

Both \(D'/4\) and \((D_*-D')/4\) exceed \(B+10\). Summing over the at most \(S^B\) source
groups and adding the ends therefore contradicts the rectangle bound on the union of the
segments, of area \(\gg S^{-0.0003}\). There is no such stop. The two stages of
simultaneous deletion each cost less than \(n S^{-0.0003}\) points, proving
Proposition~\ref{thm:normalization}.
\end{proof}

\section{Partial affine symmetries with small correlations on proper projections}\label{sec:symmetries}

This lemma concerns one scalar coordinate in each of several residue fields, with no bound
on their degrees. The role of the proper projections is to remove the main terms that
arise from averaging in a single direction. Here all asymptotics are along sequences,
\(P\to\infty\), with fixed \(m\).

Let \(F_i\) be finite fields of \textbf{distinct} characteristics \(p_i\) in
\([P,P^{1.1}]\), \(1\le i\le m\). Write \(R=\prod_i F_i\),
\(G=\prod_i\operatorname{Aff}(F_i)\), with nonzero slopes. Use counting measure unless an
average is indicated. For a function \(a\) on \(R\) let \(a_J\) denote its marginal
\textbf{sum} on coordinates \(J\subseteq [m]\), and put \(q_J=\prod_{i\in J}p_i\).
Projections of an affine map are denoted by \(g_J\). The action of \(g\) on functions is
\((g a)(x)=a(g^{-1}x)\).

\begin{lemma}[Affine correlations on products of finite fields]\label{thm:symmetries}
Let \(P^{0.8}\le r\le P^{2m}\). Let \(a,b\ge0\) satisfy the following bounds, displayed
for \(a\) and required for both.
\begin{equation}\label{eq:symmetries-1}
  \|a\|_1\le rP^{o(1)},\qquad \|a\|_\infty\le P^{o(1)},\qquad
  \|a_{\{i\}}\|_\infty\le rP^{-1+o(1)},\qquad
  \|a_{[m]\setminus\{i\}}\|_\infty\le p_i P^{o(1)}.
\end{equation}
Write \(M_J(g)=\langle g_J a_J,b_J\rangle\), \(M=M_{[m]}\). For \(\eta=P^{-o(1)}\),
\(0<\eta\le1\), the number of maps satisfying
\begin{equation}\label{eq:symmetries-2}
  M(g)\ge \eta r,\qquad
  M_J(g)\le 10^{-2m} q_{[m]\setminus J}\,M(g)
                         \quad(J\subsetneq[m])
\end{equation}
is at most \(rP^{o(1)}\). The empty projection is included. Thus its correlation is
\(\|a\|_1\|b\|_1\), with no dependence on the map. The asymptotic upper bound means that
for every fixed \(\delta>0\), along any sequence satisfying the hypotheses, fewer than
\(rP^\delta\) maps qualify for all sufficiently large \(P\). The degrees of the finite
fields may vary with \(P\).
\end{lemma}

\begin{proof}
The proof uses two different accuracies in the powers of \(P\). We remove the main
contributions from averaging on additive lines, leaving a function \(f\) whose correlation
with the target is still large for all maps under consideration. The bounds for its line
averages save a factor \(P^{\epsilon/3}\) in norm, where \(\epsilon\) tends slowly to
zero. We will keep losses in \emph{correlations} below that saving. In counting maps it
suffices to lose \(P^{o(1)}\).

If too many maps work, one finds an approximate group with a large subset of strongly
correlated maps. In each coordinate this forces either few maps at a prescribed point pair
or many translations along a line. Distinct characteristics allow us to construct the
translations separately on individual coordinates. Finally, the gain for line averages
lets us count using just Fourier coefficients that are nonconstant in every translated
coordinate. On these frequencies the action of the remaining slopes is free.

\subsection{Removing averages on additive lines}\label{sub:symmetries-1}

A direction at \(i\) is a one-dimensional \(\mathbb F_{p_i}\)-subspace \(V\) of \(F_i\),
embedded in \(R\) on coordinate \(i\). Write \(E_V\) for averaging translations by this
subgroup, an orthogonal projection. All such projections commute. Choose
\(\epsilon=\epsilon(P)\to0\) so slowly that \(P^\epsilon\to\infty\) and the losses
in~\eqref{eq:symmetries-1}, and \(1/\eta\), are \(P^{o(\epsilon)}\). Use
\[
  \mathcal{V}_i=\{V:\|E_V a\|_2^2\ge rP^{-\epsilon}\},\qquad
                 f=\prod_i\left(1-\sum_{V\in\mathcal{V}_i}E_V\right)a .
\]
There are \(P^{o(1)}\) chosen directions at each coordinate. Indeed in \(\langle E_V
a,a\rangle\) the diagonal contributes at most \(rP^{-1+o(1)}\). The summed off-diagonal
contributions over all directions at \(i\) are bounded by
\(p_i^{-1}\|a_{[m]\setminus\{i\}}\|_2^2\le rP^{o(\epsilon)}\), by uniqueness of the
direction of a nonzero difference. Consequently \(\|f\|_1\le rP^{o(1)}\),
\(\|f\|_\infty\le P^{o(1)}\), and the two marginal bounds in~\eqref{eq:symmetries-1} hold
for \(|f|\) as well, since taking any of these averages preserves the bounds for
nonnegative arrays.

We also need the sharper estimates
\begin{equation}\label{eq:symmetries-3}
  \|f\|_2\le \sqrt r P^{o(\epsilon)},\qquad
  \|E_V f\|_2\le \sqrt r P^{-\epsilon/3}
                    \quad\text{for every direction}.
\end{equation}
For each \(i\), in the joint spectral decomposition of the commuting projections, the
operator \(1-\sum_{V\in\mathcal{V}_i} E_V\) has norm at most one except on characters
trivial on at least two of the selected directions. For two distinct directions at \(i\),
\[
  \|E_V E_W a\|_2^2\le p_i^{-2}\|a_{[m]\setminus\{i\}}\|_2^2
                              \le rP^{-1+o(1)},
\]
by partitioning into cosets of their sum. Thus the entire exceptional part of \(a\) has
squared norm at most \(rP^{-1+o(1)}\), which remains true after applying the product of
the operators. Off that exceptional part the product has norm at most one, and kills the
range of every selected \(E_V\). This proves~\eqref{eq:symmetries-3}, using the selection
threshold for unselected \(V\).

For \(g\) as in~\eqref{eq:symmetries-2},
\begin{equation}\label{eq:symmetries-4}
  \langle g f,b\rangle\ge M(g)/2 .
\end{equation}
To check this, expand the product defining \(f\). In a summand averaging at the
coordinates of a nonempty set \(I\), for source \(x\) and target \(y\) we need
\(x_i=(g^{-1}y)_i\) off \(I\). For the coordinates in \(I\) where there is inequality, the
direction is specified. For each coordinate of equality in \(I\) one pays at most
\(P^{o(1)}\) possible directions but retains the factor \(1/p_i\). Summing absolute values
over all choices of directions for this \(I\) therefore costs at most
\[
  \frac{M_{I^c}(g)}{q_I}+
       \sum_{D\subsetneq I}
        P^{o(1)} q_{I\setminus D}^{-1}\frac{M_{D^c}(g)}{q_D}.
\]
This is at most \((10^{-2m}+o(1)) M(g)\), which proves~\eqref{eq:symmetries-4}.

\subsection{Finding an approximate group in a large family}\label{sub:symmetries-2}

Suppose for a contradiction that the set in~\eqref{eq:symmetries-2} has size at least \(r
P^\delta\) along a subsequence for fixed \(\delta>0\). We detail a growth argument in
order to keep track of~\eqref{eq:symmetries-3}. First take \(S_0\) to be the maps in
question. At each fixed step a proportion \(P^{-o(\epsilon)}\) of the ordered pairs
\(g,h\in S_j\) have \(g^{-1}h\in S_{j+1}\), where for \(j\ge1\)
\[
  S_j=\{g:\langle g f,f\rangle\ge r\eta_j\}
\]
with \(\eta_j=P^{-o(\epsilon)}\) positive. In fact at \(j=0\),~\eqref{eq:symmetries-4} and
Cauchy--Schwarz give a lower bound \((\eta r/2)^2/\|b\|_2^2\) for the average inner
product of \(g f,h f\). For later \(j\) use \(r^2\eta_j^2/\|f\|_2^2\). Take half of this
lower bound as the new threshold, and use~\eqref{eq:symmetries-3} to bound each inner
product from above. All functions here are real.

At any fixed step the size is at most \(r^2 P^{o(1)}\). For \(j\ge1\), any such map has
\(\sum_x |f(x) f(gx)|\ge r\eta_j\), and the part on any one coordinate hyperplane
\(x_i=c\) is at most \(rP^{-1+o(1)}\). Thus pairs of matches differing in every coordinate
give total product weight at least \(r^2 P^{-o(1)}\) per map. Their two sources and two
images specify the map, and the total weight is at most \(\|f\|_1^4\). For \(S_0\) use
\(a,b\) in the same way.

By letting the number of steps tend to infinity sufficiently slowly, all these bounds hold
uniformly through those steps, the product of the proportions is \(P^{-o(\epsilon)}\), and
all thresholds are \(r P^{-o(\epsilon)}\). To make the diagonal choice, for each fixed
\(h\ge2\) take \(P\) sufficiently far along the sequence that the product of the first
\(h\) proportions is at least \(P^{-\epsilon/h}\), all normalized thresholds through step
\(h\) are at least \(P^{-\epsilon/h}\), and every size through that step is at most \(r^2
P^{1/h}\). Let \(h\) increase as these requirements are met. Since \(|S_{j+1}|\ge
|S_j|P^{-o(\epsilon)}\) with the stated simultaneous control, every size is at least \(r
P^{\delta-o(1)}\). Among \(1\le j<h\) there is therefore a step with
\[
  \frac{|S_{j+1}|}{|S_j|}
  \le \left(\frac{|S_h|}{|S_1|}\right)^{1/(h-1)}
  \le P^{(2m+o(1))/(h-1)}=P^{o(1)}.
\]
Here \(|S_{j+1}|\) is bounded below by the number of the selected pairs divided by
\(|S_j|\), since fixing the product \(g^{-1}h\) and one factor determines the other.

Use Tao's noncommutative Balog--Szemerédi--Gowers theorem~\cite[Theorem~5.4]{tao} with
\(S_j^{-1}, S_j\) and the pairs just selected. We obtain a finite symmetric set \(H\subset
G\) containing the identity, an element \(x_0\in G\), and \(\mathcal{B}\subset x_0H\cap
S_j\) satisfying
\begin{equation}\label{eq:symmetries-5}
  |\mathcal{B}|\ge rP^{\delta-o(1)},\quad
  |H^k|\le |\mathcal{B}|P^{o(1)}\quad(k\ge1\ \text{fixed}).
\end{equation}
We also use that \(H^k\) is covered by \(P^{o(1)}\) left translates of \(H\) for each
fixed \(k\), from the approximate group conclusion. The polynomial losses there suffice,
since the proportion of pairs is at least \(P^{-o(1)}\) and the set of their products has
size at most \(|S_j|P^{o(1)}\). For the translate we use \(S_j=S_j^{-1}\), by reality of
the correlation. Every member of \(\mathcal{B}\) has correlation at least
\(rP^{-o(\epsilon)}\), independent of the size losses in~\eqref{eq:symmetries-5}.

\subsection{Translations in a single coordinate}\label{sub:symmetries-3}

Let \(N\) be the normal subgroup of translations, \(T=H^4\cap N\), identifying
translations with vectors. Write \(T_i\) for its coordinate projection and \(U_i\) for the
set of slopes of elements of \(H\) at \(i\). For any fixed \(k\), \(H^k\cap N\) is covered
by \(P^{o(1)}\) translates in \(N\) of \(T\). Indeed cover \(H^k\) as above, choose one
element of \(N\) in each translate meeting \(N\), and take differences within that
translate. In particular all coordinate projections have size at most \(P^{o(1)}|T_i|\).

Pass to a subsequence on which \(\log_P|U_i|\), \(\log_P|T_i|\) have limits, which are
finite by \S\ref{sub:symmetries-2} and~\eqref{eq:symmetries-5}. Let \(I\) be the indices
where \textbf{both} limits are positive. At \(i\notin I\), for each input value except
possibly one, an input and output pair permits at most \(P^{o(1)}\) different projected
maps of \(x_0H\). If \(|U_i|=P^{o(1)}\) this is immediate. Otherwise \(|T_i|=P^{o(1)}\).
Fix an element of \(H\) with projected affine map \(z\mapsto uz+c\), \(u\ne1\). For
\(z\mapsto vz+d\) from \(H\), the commutator is a translation whose \(i\)-component is
\((u-1)d-(v-1)c\), up to sign according to order. It lies in \(T_i\). A specified pair
\(z,z'=vz+d\) then gives \(P^{o(1)}\) choices unless \(z=-c/(u-1)\). The fixed left factor
\(x_0\) changes only the output used in this argument.

We show that for each \(i\in I\) the slopes \(U_i\) lie in \(\mathbb F_{p_i}^\times\) and
there is a direction \(V_i\) at \(i\) of which at least \(p_i P^{-o(1)}\) translations
belong to \(H^k\) for a fixed \(k\). Importantly, these translations have all other
coordinates zero.

First, polynomials of bounded expression length in the slopes of \(H\), using
\(0,1,+,-,\times\), act by multiplication on \(T\) with images in \(H^{O(1)}\cap N\). This
is conjugation for a slope, then distribution of products and addition of translations. It
follows that for every such scalar \(s\) in projection \(i\),
\begin{equation}\label{eq:symmetries-6}
  |T_i+sT_i|\le |T_i| P^{o(1)} .
\end{equation}
Thus when \(i\in I\), every such \(s\) is a quotient of differences of \(T_i\), by a
nontrivial collision among the pairs in~\eqref{eq:symmetries-6}. The number of scalars
accessible in any fixed number of steps is bounded above by \(|T_i|^4=P^{O_m(1)}\).

Here are details of the elementary growth fact we use. Start with \(A=U_i\cup\{0,1\}\) in
the finite subfield \(E_i\) generated by \(U_i\). A bounded number of sum, difference and
product steps gives at least \(\tfrac12\min(|A|^2,|E_i|)\) elements. Indeed put
\(D=(A-A)/(A-A)\) with nonzero denominators. It contains \(A\), is closed under negation
and inversion of nonzero elements, and if \(D\ne E_i\) some sum or product of two of its
members lies outside \(D\). For that quotient \(s\), the pairs in \(A+sA\) give distinct
elements. Clear the denominator. If \(D=E_i\), averaging the collision count in \(A+sA\)
over \(s\) gives at most \(|A|^2+|A|^4/|E_i|\). Clear a denominator of a suitable \(s\)
after using Cauchy--Schwarz. This proves the growth assertion, keeping \(A\) in the
enlarged set. In the latter case the actual bound on the new size is
\((|A|^{-2}+|E_i|^{-1})^{-1}\).

In these steps we may enlarge the set to include all the results of a bounded number of
operations. The new set still generates the same field. Since the initial size is at least
\(P^{c_i}\) for a fixed \(c_i>0\), the upper bound following~\eqref{eq:symmetries-6} shows
in boundedly many steps that \(|E_i|\le P^{O_m(1)}\) and a set of size \(\ge |E_i|/3\) is
reached. One more growth step gives more than half of \(E_i\), and adding such a set to
itself fills \(E_i\). All bounds on the number of steps here can depend on the subsequence
limits. Thus every element of \(E_i\) is represented by a bounded expression, uniformly in
\(P\).

For \(i,j\in I\), \(i\ne j\), there is a bounded expression in slope tuples whose
\(j\)-component is zero and whose \(i\)-component is nonzero. Otherwise the \(i\)-value of
an expression representing any element of \(E_j\) would be well-defined, by taking
differences. Taking sums and products and subtracting their representatives would give a
unital field homomorphism \(E_j\to E_i\), impossible in distinct characteristics. More
explicitly, fix representatives \(A_t\) of the members \(t\in E_j\) by expressions in
slope tuples. Among
\[
  A_0,\quad A_1-1,\quad
  A_{t+t'}-A_t-A_{t'},\quad A_{tt'}-A_t A_{t'}
\]
some expression must be nonzero at \(i\). All are zero at \(j\) and have bounded length.
For \(j\notin I\) with \(|U_j|=P^{o(1)}\), two slope tuples give a difference with the
same zero and nonzero requirements by pigeonhole.

Multiply these expressions, then multiply by a variable bounded expression taking all
values of \(E_i\) in projection \(i\). Apply to a fixed vector of \(T\) nonzero at \(i\).
This yields translations in \(H^{O(1)}\) whose \(i\)-values fill a nonzero multiple of
\(E_i\), with zero at all other coordinates except possibly those with \(|T_j|=P^{o(1)}\).
At those coordinates there are only \(P^{o(1)}\) joint possibilities by the covering at
the start of this section. Fixing the latter values and taking differences with a single
translation yields a set \(D_i\) of at least \(|E_i|P^{-o(1)}\) translations purely at
\(i\), still in a bounded power of \(H\).

For any such set \(D_i\), \(|D_i|\le p_i P^{o(1)}\). In fact \(\mathcal{B}D_i\) has size
at most \(|\mathcal{B}|P^{o(1)}\), so at least \(|D_i|P^{-o(1)}\) different maps of
\(\mathcal{B}\) agree up to a right translation at \(i\), by counting product
representations. For a fixed \(g\), summing \(\langle g v |f|, |f|\rangle\) over all
translations \(v\) at \(i\) gives at most
\(\|f\|_1\|(|f|)_{[m]\setminus\{i\}}\|_\infty\le r p_i P^{o(1)}\).
Indeed at each target \(y\) the evaluation of the translated source runs over the entire
fiber with coordinates off \(i\) equal to those of \(g^{-1}y\). Take \(g\) to be a product
\(\beta d\) with many representations, \(\beta\in\mathcal{B},\ d\in D_i\). The
translations \(d^{-1}\) are distinct for these representations and \(g d^{-1}=\beta\).
Each of those maps contributes at least \(rP^{-o(1)}\), as claimed. Since \(|E_i|\) is a
positive power of \(p_i\), it is \(p_i\). This proves the assertion about \(V_i,D_i\).

\subsection{Counting by Fourier coefficients on cosets}\label{sub:symmetries-4}

Put \(V=\prod_{i\in I} V_i\), zero off \(I\), \(v=|V|\). This includes \(V=\{0\}\) when
\(I\) is empty. The maps of \(\mathcal{B}\) take \(V\)-cosets to \(V'\)-cosets for a fixed
\(V'\), the image directions of \(V\) under the linear part of \(x_0\). Use bases for the
one-dimensional factors of \(V\) and their images as bases of \(V'\). In these bases the
linear parts on \(V\) are tuples \(s\in\prod_{i\in I}\mathbb F_{p_i}^\times\). The number
of left cosets \(g V\) meeting \(\mathcal{B}\) is at most
\[
  |\mathcal{B}|P^{o(1)}/v .
\]
Indeed each contributes at least \(vP^{-o(1)}\) different elements to \(\mathcal{B}\prod
D_i\subset x_0 H^{O(1)}\). We may keep cosets each having at least \(vP^{-o(1)}\) members
of \(\mathcal{B}\), retaining at least half the maps, by choosing a threshold half of the
average.

Let \(f_*=\prod_{i\in I}(1-E_{V_i}) f\). By~\eqref{eq:symmetries-3} the cost in
correlation of using \(f_*\) in place of the source \(f\) is at most \(m r
P^{-\epsilon/3+o(\epsilon)}\), less than half the threshold on \(\mathcal{B}\). For a
retained coset \(gV\),
\begin{equation}\label{eq:symmetries-7}
  \left(\mathbb E_{t\in V}
        |\langle g t f_*,f\rangle|^2\right)^{1/2}
                          \ge r P^{-o(1)} .
\end{equation}
For each \(V\)-coset \(X\) and \(V'\)-coset \(Y\), let \(f_X,f_Y\) be the restrictions of
\(f\) expressed using arbitrary origins on the cosets. Use \textbf{normalized} Fourier
coefficients and normalized norms on each coset. Denote the local \(1\)- and \(2\)-norms
by \(a_X,b_X\), and similarly for \(Y\). We have \(\sum_X a_X\le (r/v)P^{o(1)}\), \(\sum_X
b_X^2\le (r/v)P^{o(1)}\), and the same for \(Y\). By the triangle inequality in the norm
in~\eqref{eq:symmetries-7} over \(X\), then Parseval in \(t\) within each summand, we get
\begin{equation}\label{eq:symmetries-8}
  \sum_{X,\ Y=gX} R(X,Y,s)\ge (r/v)P^{-o(1)},\qquad
  R(X,Y,s)=
     \left(\sum_{\xi:\ \xi_i\ne0\ (i\in I)}
                 |\widehat f_X(s\xi)|^2|\widehat f_Y(\xi)|^2\right)^{1/2}.
\end{equation}
Indeed on \(X\) the map with added right translation has linear part \(s\) in these bases,
with the variable translation \(t\) applied before \(s\). In the normalized inner product
on \(X\), character \(\xi\) on \(Y\) thus pairs with \(s\xi\) on \(X\), contributing a
coefficient of modulus \(|\widehat f_X(s\xi)|\,|\widehat f_Y(\xi)|\) in \(t\) when every
component is nonzero. The nonzero frequency restriction comes from \(f_*\). The factor
\(v\) removed in~\eqref{eq:symmetries-8} is from using normalized coefficients. In the
empty product there is just one frequency satisfying the vacuous restriction.

We give a counting detail to allow very small masses on some cosets. As \(R\le b_X b_Y\),
sources with any of the exceptional input coordinates from \S\ref{sub:symmetries-3}, all
at \(i\notin I\), cost at most \((r/v)P^{-1/2+o(1)}\) by~\eqref{eq:symmetries-1} for
\(|f|\), its supremum bound and Cauchy--Schwarz. Also \(R\le a_X b_Y\) and \(R\le b_X
a_Y\). Thus we may require both \(b_X,b_Y\ge P^{-o(1)}\), with the small threshold chosen
so their omissions cost at most one quarter the lower bound, using the summed \(1\)-norm
estimates. Each of the two coset lists left has size at most \((r/v)P^{o(1)}\). We can
then require \(R\ge P^{-o(1)}\) with another loss of at most one quarter. As \(R\le
P^{o(1)}\), there are at least \((r/v)P^{-o(1)}\) surviving pairs per retained coset of
maps.

For each fixed pair \(X,Y\) the number of slope tuples passing this test is \(P^{o(1)}\).
In fact the action on full-support frequencies is free, giving
\(\sum_s R(X,Y,s)^2\le b_X^2 b_Y^2\).
Once these slopes are given, \(X\mapsto Y\) specifies translations modulo \(V'\) at \(i\in
I\). Off \(I\) the coordinates are singletons on the cosets, so \S\ref{sub:symmetries-3}
gives at most \(P^{o(1)}\) possibilities for the remaining maps. These data specify the
coset \(gV\). In fact changing a translation by an element of \(V'\) on the output side
amounts to composing on the right by the corresponding translation in \(V\).

To finish, let \(D\) be the number of retained cosets of maps. Count triples \((gV,X,Y)\)
with the pair \(X,Y\) surviving for that coset. The lower bound per coset and upper bound
per pair give
\[
  D(r/v)P^{-o(1)}\ \le\ \#\{\text{triples}\}
       \ \le\ (r/v)^2 P^{o(1)}.
\]
These are bounds on cardinalities by real numbers. No lower bound for \(r/v\) was assumed
in discarding small terms. Thus
\[
  |\mathcal{B}|\le 2vD\le rP^{o(1)}.
\]
This contradicts~\eqref{eq:symmetries-5} and proves Lemma~\ref{thm:symmetries}.
\end{proof}

\section{Bounds for classes in large characteristics}\label{sec:large-classes}

Assume \S\ref{sub:local-1}. Fix \(b\ge2\), an integer, and put \(C=10^7,\ B=10^8\). Use
any finite collection of places of \(K\) over \(p>S^A\), with \(A\) sufficiently large in
terms of \(b\). The argument distinguishes three ways in which the desired bounds can
fail. A single large residue class gives a problem about affine lines in a finite-field
grid. Simultaneous concentration at \emph{distinct rational primes} gives a problem about
a product of affine groups, handled by Section~\ref{sec:symmetries}. For the two
coordinates at the \emph{same place}, we use preservation of the product of coordinate
differences instead. No independent choice of the two multipliers at such a place is
possible. The residues of the two coordinates are allowed to be dependent even before any
motion is applied.

We will use two ranges.

\begin{itemize}
\item In the \textbf{unrestricted range} take \(S=L,\ H=L^{0.005},\ D(P)\le n/\sqrt L\),
with no upper bound on the primes. Use \(F\) from Section~\ref{sec:spread} and \(K_*=\sqrt
n F^{50}\). Mark as eligible the places with \(p\le\sqrt n F^{-20}\).
\item In the \textbf{box range} assume \(p\le\exp(H^{10})\), that the number of places and
residue field sizes are at most \(\exp(H^{12})\), and that \(H^{10}\le S\). Use
\(K_*=K_0=\exp(L^{0.15})\). All the places are eligible.
\end{itemize}

Form intervals \([R,R^{1.1})\) starting with \(R=S^A\) and replacing \(R\) by \(R^{1.1}\),
through the last start not exceeding the eligibility bound. Their number is \(O(\log S)\)
in either range. Take the normalizations of Section~\ref{sec:normalization} with the
present \(B\). In the unrestricted range intersect the resulting set with that of
Proposition~\ref{thm:spread}, using spread up to a similarity, with no change to the
arithmetic coordinates. Denote the set so obtained by \(P_0\), of size \((1-o(1))n\).
Write \(X,Y\) for the two residues at any place. Mass is measured in units of \(n\).

At a direct or reversing motion with at least two matches on \(P_0\), write the affine
action on the new coordinates, interchanging the two inputs in the reversing case. The two
multipliers are reciprocal, since their product is the ratio of the squared lengths. Call
the motion a unit at this place if both are units. In that case it acts by affine
bijections in the residues. Otherwise one input residue and one output residue are each
constant on the point matches, by taking differences of matches.

\begin{proposition}[Large residue characteristics]\label{thm:large-classes}
In the box range there exists \(U\subseteq P_0\) with \(|P_0\setminus U|<n S^{-0.005}\)
with these two properties.

\begin{enumerate}
\item At all listed places each single coordinate class in \(U\) has mass at most
\(S^C/\min(p,\sqrt n)\).
\item In any one interval, for a list of at most \(b\) eligible places with distinct
rational primes, each joint class of one chosen coordinate per place has mass at most
\begin{equation}\label{eq:large-classes-1}
  S^C/\min(q,\sqrt n),\qquad q=\prod p.
\end{equation}
At each eligible place a joint class of \textbf{both} coordinates has mass at most \(1/(p
S^{100})\).
\end{enumerate}

In the unrestricted range there exists \(U\subseteq P_0\) with \(|P_0\setminus U|< n
L^{-0.02}\) satisfying property 1. It has a disjoint decomposition
\(U_1,\ldots,U_N,U_{N+1}\), with one group per successive interval, possibly empty, and a
final remainder. On \(U_{\ge j}=\bigcup_{i\ge j}U_i\) property 2 holds for all intervals
strictly before \(j\). For \(j\le N\) with interval start \(R\), in either orientation
\begin{equation}\label{eq:large-classes-1a}
  \sum_{K_*\le k_g\le n/R^{0.5}} k_g(U_j)^2
                             \ll_b n^3 L S^{-30},
\end{equation}
where \(k_g=k_g(P_0)\) and \(k_g(E)\) counts point matches internal to \(E\).
\end{proposition}

\begin{proof}
We first control incidences involving two large classes in a fixed test. We then sum over a sequence of removals, using the order of removal in the incidence bound.
\subsection{Three tests}\label{sub:large-classes-1}

Throughout \S\S\ref{sub:large-classes-1}--\ref{sub:large-classes-3} take \(k_g=k_g(P_0)\).
By Sections~\ref{sec:incidences} and~\ref{sec:two-motions} we have in either orientation
\begin{equation}\label{eq:large-classes-2}
  \#\{g:k_g\ge h\}\ll n^3/h^2\quad(h\ge2),\qquad
  \sum_{l_g(D,E)\ge2} l_g(D,E)^2\ll n^3 L(\alpha\beta)^{3/2},
\end{equation}
where \(l_g(D,E)\) counts matches from a set of mass \(\alpha\) to one of mass \(\beta\).
The second estimate follows by counting comparisons internal to the respective sets as in
\S\ref{sub:addition-2}. In particular this second estimate holds for any two subsets of
the original \(P\), without using \(P_0\) or the hypotheses on the primes. Consider a
current subset \(P'\subseteq P_0\). We test it at the following fixed places for the
stated mass threshold \(D_0\). The possible choices of coordinates at those places will be
called the partitions of the test.

\begin{itemize}
\item Test 1 uses one place, either single coordinate, \(D_0=S^C/\min(p,\sqrt n)\).
\item Test 2 uses between two and \(b\) eligible places in one interval with distinct
rational primes, one coordinate each, \(D_0=S^C/\min(q,\sqrt n)\).
Require~\eqref{eq:large-classes-1} already on every proper sublist for all choices of
coordinates, and suppose~\eqref{eq:large-classes-1} fails on this list for some choice.
Each proper subproduct is then \(<\sqrt n\), since a larger or equal one would already
give the desired bound.
\item Test 3 uses one eligible place in an interval, both coordinates together, \(D_0=1/(p
S^{100})\), requiring the conclusion of test 1 there.
\end{itemize}

Use \(K_*\le k_g\le n/S^{10^6}\) for test 1 and \(K_*\le k_g\le n/R^{0.5}\) for tests 2
and 3. In the box range use just \(K_0\le k_g\le n/K_0\) for all tests, which satisfies
those upper restrictions for large \(n\).

For any source partition use the corresponding target partition, changing each coordinate
to the other one in tests 1 and 2 for reversing motions. Call classes of mass \(>D_0
S^{-1000}\) heavy. For motions unit at every place of this test let \(l_g\) count point
matches on \(P'\) between heavy classes. In the stated ranges we claim
\begin{equation}\label{eq:large-classes-3}
  \sum_g k_g l_g\ll n^3 L S^{-500}.
\end{equation}
This bound is for a fixed test, partition and orientation.

Use \(A_g\) of \S\ref{sub:addition-2} on these partitions. By~\eqref{eq:large-classes-2},
\(\sum k_g^2 A_g\ll n^3 L\). Omit \(A_g>S^{1000}\) or \(l_g<k_g S^{-1000}\) at cost
\(O(n^3 L S^{-1000})\). The number of heavy classes on either side is bounded by
\[
  S^{1000}/D_0\le J_*,\quad
  J_*=
  \begin{cases}
    \sqrt n S^{1100}&\text{in the unrestricted range},\\
    S^{1100}\exp(b H^{10})&\text{in the box range}.
  \end{cases}
\]
In both cases \(J_*/K_*\) is smaller than every fixed negative power of \(S\). The partial
bijection of labels thus bounds singleton occurrences between heavy classes by \(o(k_g
S^{-1000})\). Group the heavy classes into dyadic ranges \([1/r_j,2/r_j)\) of mass. There
are \(O_b(S)\) ranges on each side by the displayed bounds, so for each remaining \(g\)
some pair of ranges accounts for \(\ge k_g S^{-1004}\) repeated point matches. Call their
label sets \(D,E\), with \(|D|\le r_1,\ |E|\le r_2,\ r=\max(r_1,r_2)\). For the reduced
map \(\rho\) let \(m_\rho=|\rho D\cap E|\). Cauchy--Schwarz bounds the square of the
repeated count by \(2 k_g^2 A_g m_\rho/\sqrt{r_1 r_2}\), so
\begin{equation}\label{eq:large-classes-4}
  m_\rho\ge S^{-4000}\sqrt{r_1 r_2},\qquad
  r_1,r_2\ge m_\rho\ge r S^{-8000},\qquad
  S^B\le r\le 2 S^{1000}/D_0.
\end{equation}
The last bounds use individual diffuseness on \(P_0\) and the heavy threshold.

For fixed mass ranges and dyadic \(k\le k_g<2k\) assign each motion to its reduced map or
a projection thereof specified below. For each assigned map use the real point-pair lines
from those ranges with labels compatible in the specified projection. Write \(M_\rho\) for
their number, indexing now by assigned maps. In the full projection \(M_\rho\le 4 n^2/r\)
by the partial bijection and the two mass ranges. Put
\[
  U_1=\sum M_\rho/n^2,\qquad U_2=\sum M_\rho^{3/2}/n^3.
\]
The contribution to~\eqref{eq:large-classes-3} from these fixed ranges, divided by
\(n^3\), is
\begin{equation}\label{eq:large-classes-5}
  \ll S^{1004}
  \left(\sqrt{U_2}+(U_1/k)^{1/3}+1/k+k U_1/n\right)+k/n.
\end{equation}
Indeed if \(N_\rho\) motions are assigned, each has \(\ge k S^{-1004}\) incidences with
the indicated lines, apart from translations after the possible reflection. Apply the
point-line bound of \S\ref{sub:incidences-1} with plane bound \(n\). Multiply the summed
incidences by \(O(k S^{1004})\), using \(\sum N_\rho\ll n^3/k^2\) with Cauchy--Schwarz and
Hölder. Translations cost \(O(n^2 k)\) by their first moment. This
proves~\eqref{eq:large-classes-5}.

\subsection{Counting the assigned maps}\label{sub:large-classes-2}

\textbf{Test 1.} There are at most \(2r S^{40000}\) reduced affine maps
satisfying~\eqref{eq:large-classes-4}. Otherwise select \(N=\lceil r S^{40000}\rceil\) of
their lines against \(D\times E\), padding the sets to size \(\lceil r\rceil\). This is
possible since \(r\le 2p S^{1000-C}\), so also \(\lceil r\rceil N\ll p^2\) and \(\lceil
r\rceil^3\le N^3\). By Stevens and de Zeeuw~\cite[Theorem~4]{stevens-zeeuw} the incidences
are \(O(r^{5/4} N^{3/4}+N)\), contradicting \(N r S^{-8000}\) by \(r\ge S^B\). Hence
\(U_1\ll S^{40000}, U_2\ll S^{40000}/\sqrt r\).

\textbf{Test 3.} Here \(p S^{-C}\le r\le2p S^{1100}\) by test 1
and~\eqref{eq:large-classes-4}. There are \(O(r^{4/3} S^{16000})\) reduced maps
satisfying~\eqref{eq:large-classes-4}. In fact the reciprocal slopes preserve the
quadratic form \(XY\) on differences, after interchanging inputs if needed. In the union
of \(D\), interchanged if appropriate, and \(E\), the number of comparisons of equal
\textbf{nonzero} quadratic distance is \(O(r^{10/3})\). To see this, work in the algebraic
closure, changing \(XY\) to a sum of two squares by an invertible linear change. The set
has size \(<p^{4/3}\) for large \(A\). At each apex, two distinct endpoints at the same
nonzero quadratic distance have nonisotropic difference, since in product coordinates
agreement in one entry would force agreement in the other. Hence Murphy, Petridis, Pham,
Rudnev and Stevens~\cite[Theorem~4, last assertion]{mpprs} bounds the sum of squares of
nonzero distance counts per apex, summed over apexes, by \(O(r^{7/3}+r^2)\). Apply
Cauchy--Schwarz over apexes to get the asserted comparison count.

Each map counted uses at least \(\tfrac12 r^2 S^{-16000}\) ordered pairs of nonzero
distance. Indeed any single coordinate in \(D\) occurs at most \(r S^{-B}\) times, by the
lower mass of its labels and individual diffuseness. An ordered pair of nonzero distance
and its image specify the reduced map. This gives the map bound, and thus \(U_1\ll r^{1/3}
S^{16000},\ U_2\ll r^{-1/6} S^{16000}\).

\textbf{Test 2.} We select projections giving \(U_1\le R^{0.05},\ U_2\le R^{-0.2}\) for
sufficiently large \(A\) and then sufficiently large \(S\). We may prove this along
sequences \(A\to\infty,\ S\to\infty\), so that \(S^{O_b(1)}=R^{o(1)}\). Otherwise take a
counterexample sequence of that form. Pass to a subsequence of fixed length \(m\). The
fields have distinct characteristics in \([R,R^{1.1}]\). Use \(a=1_D,\ a'=1_E\) on their
product, indexing the target coordinates according to the input. For each proper
\(J\subsetneq[m]\) the marginal sums satisfy
\begin{equation}\label{eq:large-classes-6}
  \|a_J\|_\infty,\|a'_J\|_\infty\le r S^C/q_J,
\end{equation}
where \(q_J\) is the prime product on \(J\). This follows from~\eqref{eq:large-classes-1}
there and the minimum mass \(1/r\) per label. In particular \(r\ge R S^{-C}\). Set
\(M_I(\rho)=\langle \rho_I a_I,a'_I\rangle\) for the marginal correlation in
Section~\ref{sec:symmetries}, distinct from the line counts in~\eqref{eq:large-classes-5}.

For each reduced map choose an inclusion-minimal \(I\) with
\[
  M_I(\rho)\ge r S^{-8000} q_{I^c}(10^{-2m})^{m-|I|}.
\]
This holds for the whole list by~\eqref{eq:large-classes-4}. It fails for the empty list
since \(M_\varnothing\le r^2\) and \(r\le2q S^{1000-C}\). For any proper \(J\subsetneq
I\),
\[
  M_J(\rho)<10^{-2m} q_{I\setminus J} M_I(\rho).
\]
If \(I=[m]\), Section~\ref{sec:symmetries} applies to \(a,a'\) with its parameter \(P=R\).
Indeed~\eqref{eq:large-classes-6} gives its singleton and complementary marginal bounds,
using \(r\le 2q S^{1000-C}\) in the latter, and~\eqref{eq:large-classes-4} gives the
needed correlation. Thus at most \(r R^{o(1)}\) full maps are assigned, with contributions
\(\le R^{o(1)}\) to \(U_1\) and \(\le R^{-1/2+o(1)}\) to \(U_2\).

If \(I\) is proper then \(M_I\le r^2 S^C/q_I\) by~\eqref{eq:large-classes-6}, so \(q
R^{-o(1)}\le r\le q R^{o(1)}\). Use Section~\ref{sec:symmetries} on \(I\) with arrays
\(a_I/q_{I^c}, a'_I/q_{I^c}\) and size parameter \(r'=r/q_{I^c}=q_I R^{o(1)}\). The
supremum bound follows from~\eqref{eq:large-classes-6} on \(I\) and the two marginal
bounds follow from~\eqref{eq:large-classes-6} with the same division. The size parameter
lies between \(R^{0.8}\) and \(R^{2|I|}\). All correlations scale by \(q_{I^c}^{-2}\), so
the lemma applies. There are \(\le q_I R^{o(1)}\) assigned maps on \(I\). Use the lines
compatible in that projection. Each projected map uses at most \(n^2 S^C/q_I\) lines
by~\eqref{eq:large-classes-1} on \(I\). This gives the same upper bounds for the
contributions to \(U_1,U_2\). Summing over at most \(2^b\) projections proves the claim.

To finish~\eqref{eq:large-classes-3}, in test 1 use \(r\ge S^B,\ k/n\le S^{-10^6}\), and
\(K_*\) larger than every fixed power of \(S\). In tests 2 and 3 we have \(k\gg K_*\ge R,\
k/n\le R^{-1/2}\) and in test 3 also \(R S^{-C}\le r\le 2R^{1.1} S^{1100}\). Thus in each
test~\eqref{eq:large-classes-5} is \(O_b(S^{-510})\) for \(A\) sufficiently large. There
are \(O(L)\) motion ranges and \(O_b(S^2)\) mass-range pairs. This
proves~\eqref{eq:large-classes-3}.

\subsection{Removing groups in order}\label{sub:large-classes-3}

Run all tests of type 1. Then run the intervals in increasing order, in each using test 3
and test 2 in increasing order of list length, so required sublists have already been
treated. While the desired \(D_0\) fails in a test, use the following rules in order,
recomputing masses on the current set \(P'\).

\begin{enumerate}
\item If in any partition the classes of mass \(>D_0 S^{-200}\) have total mass at least
\(S^{-100}\), choose one such partition and remove the union of its indicated classes as
one group.
\item Otherwise remove a single largest class across the test's partitions.
\end{enumerate}

The removals are disjoint, and at most \(S^{100}\) use the first rule. Every second-rule
group has mass \(>D_0\), so their number is at most \(J_*\).

Here is a common estimate on the union \(U_0\) of any consecutive stretch of groups. Use a
range of full multiplicities \(k_g\) satisfying the restrictions of all their tests, in
either orientation. Then
\begin{equation}\label{eq:large-classes-7}
  \sum_g k_g(U_0)^2\ll_b n^3 L S^{-30}.
\end{equation}
We take ranges defined by \(k_g\) so they are invariant under inversion. Let \(e_j(g)\)
count matches from group \(j\) into \(U_0\) whose target is removed no earlier than the
source. Let \(f_j(g)\) count all matches on \(P'\) just before that removal. Since later
matches are among those counted by \(f_j(g)\), we have
\[
  \left(\sum_j e_j(g)\right)^2\le2\sum_j e_j(g) f_j(g).
\]
Every other match on \(U_0\) is counted on inversion. Thus it suffices to sum the right
side. Write \(e,f\) at one group.

For a first-rule group, nonunits at any one prescribed place contribute \(O(n^3 L
S^{-B})\) for \(f\ge2\). Indeed both source and target have fixed single-coordinate
residues, so sum~\eqref{eq:large-classes-2} over the pairs of possible classes, using
\(\sum\alpha_i^{3/2}\le\sqrt{\max\alpha_i}\) on each side, allowing either forced
coordinate. For \(f=1\) the cost is \(O(n^3/K_*)\) by the first moment. On unit motions
count matches to heavy targets by~\eqref{eq:large-classes-3}, since their source is heavy.
For the others the target mass is at most \(S^{-800}\) times the source mass.
Use~\eqref{eq:addition-5} on repeated incidences between the corresponding classes with
this ratio, at cost \(O(n^3 L S^{-200})\) for their counts times \(f\le k_g\). Singleton
incidences here number at most \(J_*\) per motion, since each source label has only one
image. This costs \(O(n^3 J_*/K_*)\) per group.

For a second-rule group of mass \(\alpha>D_0\), on unit motions every match from the group
enters one target class with mass \(\beta_j\le\alpha\). Across its partition
\[
  \sum_j\beta_j^{3/2}
  \le \sqrt\alpha S^{-100}+\sqrt{D_0 S^{-200}}
  \le2\sqrt\alpha S^{-100}.
\]
Thus~\eqref{eq:large-classes-2} bounds the sum of \(e^2\) over \(e\ge2\) by \(O(n^3 L
S^{-100}\alpha^2)\), and the sum of \(ef\) there by \(O(n^3 L S^{-50}\alpha)\) by
Cauchy--Schwarz. The same works on nonunits in tests 1 and 2. At nonunit places take the
forced target coordinates and at unit places the images of the chosen coordinates. Every
match from the group still enters a single class of an allowed partition, with a bounded
number of choices of partitions.

For test 3 on nonunits let \(M=S^C/p\). By test 1 and the estimate for first-rule nonunits
we have \(\sum_{f\ge2}f^2\ll n^3 L M\). Also a target coordinate is forced, giving
\(\sum_{e\ge2}e^2\ll n^3 L\alpha^{3/2}\sqrt M\) by~\eqref{eq:large-classes-2}. Thus for
\(e\ge2\) the sum of \(ef\) is
\[
  O(n^3 L\,\alpha(M^3/\alpha)^{1/4})
       \ll n^3 L S^{-50}\alpha
\]
since \(\alpha>1/(p S^{100})\) and \(p>S^A\). Finally occurrences \(e=1\) cost
\(O(n^3/K_*)\) per second-rule group. Use \(\sum\alpha\le1\) over those groups and the two
bounds on group counts. This proves~\eqref{eq:large-classes-7}.

\subsection{Stopping rules}\label{sub:large-classes-4}

In the box range, stop if the number removed reaches \(n S^{-0.005}\).
Apply~\eqref{eq:large-classes-7} to their union \(U_0\) in the full middle range of the
box tests. Adding the ends, of cost \(O(n^3 L^{0.15})\) by~\eqref{eq:large-classes-2},
gives a contradiction to the rectangle bound on \(U_0^2\), since the nonzero area is at
least \(S^{-0.02}\). Thus no stop occurs and we take the final remainder.

In the unrestricted range stop test 1 if it has removed at least \(n L^{-0.02}\) points.
If this happens take \(U_0\) all points so removed. By~\eqref{eq:large-classes-7} the cost
of comparisons on \(U_0\) in the range of test 1 in either orientation is \(O(n^3 L
S^{-30})\). Full multiplicities \(>n/S^{10^6}\) cost \(O(n^3\log S)\)
by~\eqref{eq:large-classes-2}. This leaves comparisons with both multiplicities below
\(K_*\). By \S\ref{sub:spread-9}, after omitting \(O(n^2 L^{-0.1})\) segments on rich
lines of \(P_0\), these comparisons cost \(O(n^3 L^{0.1})\). This contradicts
Cauchy--Schwarz giving \(\gg n^3 L^{0.42}\) on the remaining \(\gg n^2 L^{-0.04}\)
segments of \(U_0\). Hence this stop cannot occur.

Take \(U\) to be the remainder after all tests of type 1. Run the intervals to completion,
using as \(U_j\) the union of all groups removed during interval \(j\), and as \(U_{N+1}\)
the final remainder. The suffix property holds because completed upper bounds persist
under taking subsets. Apply~\eqref{eq:large-classes-7} separately to each interval to
obtain~\eqref{eq:large-classes-1a}. This proves Proposition~\ref{thm:large-classes}.
\end{proof}

\section{Orders in large characteristics}\label{sec:large-orders}

Use the setting and constants of Section~\ref{sec:large-classes}. For a nonzero segment
let \(a_\nu,b_\nu\) be the orders of its two normalized differences at a place \(\nu\). On
\(U\) both are nonnegative integers, and \(h_\nu=a_\nu+b_\nu\) is determined by the
squared length since the product is that length times a fixed factor. Call \(h_\nu>0\) a
hit. This means agreement in at least one of the two residues. If there is no double
agreement, then the ordered allocation there is \((0,h_\nu)\) or \((h_\nu,0)\). Returning
to the two original orders uses only fixed shifts.

Work on \(U\) in the box range and on any \(U_{\ge j}\) in the unrestricted range. Call
this set \(V\) and call the eligible places with property 2 guaranteed on this set active.
These are all eligible places in the box range and the eligible places of intervals
strictly before \(j\) in the unrestricted range. Suppose there are at most \(d\) places
per rational prime. We use the elementary reciprocal prime bound \(\sum_{p\le
x}1/p\ll\log\log(3x)\), which follows already by bounding the Euler product at \(1+1/\log
x\) by \(1+\log x\), for \(x\ge2\). Write \(\mathcal I\) for one interval and \(J\) for
the number of \textbf{distinct rational primes} with a hit at an active place in it.
Proposition~\ref{thm:large-classes} gives the following estimates in ordinary pairs of
\(V\).

\begin{itemize}
\item Over all active places, double agreements have total count at most \(n^2 S^{-100}
d\sum_p 1/p\), with the sum through the eligibility bound.
\item For any \(1\le s\le b\) for which every product of \(s\) distinct active
characteristics in \(\mathcal I\) is at most \(\sqrt n\),
\begin{equation}\label{eq:large-orders-1}
  \sum_{x,y\in V,\ x\ne y}\binom{J(x,y)}s
             \le n^2 S^C \left(2d\sum_{p\in\mathcal I}1/p\right)^s.
\end{equation}
\end{itemize}

For the second, fix \(s\) primes and choose one place and one agreeing coordinate per
prime. Count pairs by fixing the first point and using~\eqref{eq:large-classes-1}, then
sum over choices. In the box range the product condition is automatic for fixed \(b\). The
sums of reciprocals are \(O(\log S)\) there. We will transfer these estimates to segments
subject to a further sieve in the box argument.

\subsection{Order lists in the unrestricted range}\label{sub:large-orders-1}

\begin{proposition}[Order allocations in large characteristics]\label{thm:large-orders}
Take \(0<\theta<1/2\) and assume \(d\le L^{\theta/10}\). There is a threshold
\(A=A(\theta)\) so that, for the list at \(p>L^A\), the \(U\) from
Section~\ref{sec:large-classes} satisfies the following. Apart from \(O_\theta(n^2
L^{-c_\theta})\) nonzero segments of \(U\), \(c_\theta>0\), the vectors of the two orders
at \textbf{all} listed places take at most \(\exp(L^\theta)\) values per squared length.
\end{proposition}

\begin{proof}
Put \(\zeta=\theta/10\), take \(b\) even with \(\zeta b/2>C+50\), then take \(A\)
sufficiently large for Section~\ref{sec:large-classes}. Assign every unordered pair in
\(U\) to the earlier of its two groups, orienting with its first point in that group and
choosing either order for a tie. Work separately for each \(j\) with segments thus
beginning in \(U_j\), so their second points belong to \(V=U_{\ge j}\). Use the active
places for this \(j\). Exclude all double agreements at active places, costing \(O(n^2
L^{-98})\) segments by the first estimate above. The total number of hits at active
places, counting places, is \(O(n^2 L^{C+\zeta}\log L)\) by the single-coordinate bounds.
Remove segments with more than \(L^{C+10}\) such hits.

On intervals with \(R\le n^{1/(2b)}\), use~\eqref{eq:large-orders-1} with \(s=b/2\), since
the products are at most \(n^{1.1/4}\). Exclude \(J>L^{2\zeta}\), at cost \(O_\theta(n^2
L^{-20})\) per interval by the choice of \(b\). In these intervals combined at most \(O(W
L^{3\zeta})\) active places are hit on each remaining segment.

To compare segments within group \(j\) use full multiplicities \(k_g\) on \(P_0\) and
\(l_g=k_g(U_j)\). A comparison in order has a first match internal to \(U_j\), so at \(g\)
there are at most \(k_g l_g\) such comparisons. Use the line exclusions and multiplicity
estimate of \S\ref{sub:spread-9} on \(P_0\). Excepting \(O(n^3 L^{0.1})\) comparisons we
have some in-order motion, direct or reversing, with \(k_g>K_*\). We may also require
\[
  l_g>k_g/F^5>\sqrt n F^{45}.
\]
Indeed the other cases cost \(O(n^3 L/F^5)\) by the comparison bound at \(g\). For \(j\le
N\), with interval start \(R\), we may require \(k_g>n/R^{0.5}\). The excluded cost \(\sum
k_g l_g\) in the range from \(K_*\) to this cutoff is \(O_b(n^3 L S^{-15})\)
by~\eqref{eq:large-classes-1a} and Cauchy--Schwarz. Also require
\(l_g>k_g/R^{0.1}>n/R^{0.6}\), costing \(O(n^3 L/R^{0.1})\). Impose the exclusions in
either orientation if that motion has \(k_g>K_*\) and fails a relevant restriction.

Such a selected motion is unit at \textbf{all inactive places}. A nonunit over \(p>\sqrt n
F^{-20}\) would give \(l_g\le\sqrt n F^{20} L^C\) by property 1. A nonunit over \(R\le
p\le\sqrt n F^{-20}\) for \(j\le N\) would give \(l_g\le n L^C/R\le n/R^{0.6}\). Both use
the forced input residue. Also, at active places in any interval with start
\(R'>n^{1/(2b)}\), the motion is nonunit over fewer than \(b\) distinct rational primes in
that interval. Otherwise \(b\) such primes give a product exceeding \(\sqrt n\) and \(b\)
forced input residues. By~\eqref{eq:large-classes-1} on \(V\), this gives \(l_g\le\sqrt n
L^C\), impossible. Thus at most \(O_b(W L^\zeta)\) active nonunit places occur in such
intervals combined.

Choose the reference segment per squared length within group \(j\) after the preceding
segment restrictions, as in \S\ref{sub:spread-9}. The comparison exclusions have total
count \(O(n^3 L^{0.1})\) for this group. Except for \(O(n^2 L^{-0.2})\) additional
segments, each remaining segment admits an in-order comparison to its reference with such
a selected motion. At every unit place its two normalized orders are preserved, after one
global interchange for a reversing motion. At a nonunit place a hit is necessary by the
forced input residue. The list of active places hit is fixed at each length, of size at
most \(L^{C+10}\). By the interval estimates, relative to either global order, changes are
needed in only \(O_b(W L^{3\zeta})\) positions. Each has at most the two allocations
indicated above. Including the choice of positions, the log number of vectors per length
is \(O_b(W^2 L^{3\zeta})\). We may restore both segment orders since their valuations
agree. There are only \(O(W)\) groups to combine, leaving the log number \(<L^\theta\) and
the exceptional count as asserted.
\end{proof}

\section{Small characteristics and exceptional coordinates}\label{sec:small-classes}

Use \S\ref{sub:local-1}, with fixed \(A>1\), \(0<\epsilon<1\), and a list of places, one
over each of some distinct primes \(S^\epsilon\le p\le S^A\). Assume \(f\log p\le\sqrt H\)
for each. We work with both coordinates at each place.

We will obtain some \(\eta>0\) with \(\eta<\epsilon/4\), and \(\beta>0\). There are at
most \(S^{3\eta}\) primes of this list to set aside. At each remaining prime, called good,
we normalize the two coordinates by separate affine changes. A point is called an outlier
at the prime if at least one coordinate is then nonintegral.

\begin{proposition}[Small residue characteristics]\label{thm:small-classes}
There are constants \(b_0,D\), independent of the fixed integer \(b\) in the next
assertion. For large enough \(S\) depending also on \(b\), outside \(O(n S^{-\beta})\)
points, each point is an outlier at most \(b_0\) times. On this retained set, for every
sublist of at most \(b\) good primes and a choice of one first residue per prime, each
joint class has mass
\begin{equation}\label{eq:small-classes-1}
  \le S^D/q,\qquad q=\prod p
\end{equation}
over the chosen sublist. At an outlier prime put the same extra symbol in place of both
residues, even if one coordinate is integral. In particular, a joint class specifies
exactly which of its primes have both coordinates integral. The constants may depend on
\(A,\epsilon\).
\end{proposition}

\begin{proof}
We first select the local balls. An estimate on a prescribed list of outliers will allow us to bound the number of outliers of a typical point, after which we can control joint classes.
\subsection{Balls and joint classes for a prescribed list}\label{sub:small-classes-1}

First consider a rectangle of area at least \(S^{-1/2000}\) with the following properties
at \(b_2\) distinct primes from the list. In one coordinate per prime the first side is
inside a ball and the other side outside it. In the other coordinate either there is an
inside and an outside side in one of the two orders, or all cross-differences have the
same absolute value. We show such a rectangle is impossible if \(b_2\) is a sufficiently
large fixed integer depending only on \(\epsilon\).

In any inside-outside comparison the order of a difference depends only on the outside
endpoint. For each side form the vector of these orders where that side is outside,
allowing an empty vector. For the points on one side with vectors of mass \(\le S^{-20}\),
take them against the opposite side, orienting with these points first. In comparisons of
these segments the first match must have a prescribed vector difference for each motion,
given by multiplier orders. Partition first matches by this difference. By fixing the
target each part has area \(\le S^{-20}\). By~\eqref{eq:normalization-1} and the rectangle
bound the area of these segments is \(<S^{-0.02}\). Apply this on both sides.

Refining by the other vectors gives at most \(S^{40}\) rectangles with total area at least
\(S^{-0.002}\). All cross-differences in each coordinate now have fixed order, so both
sides lie in a common ball of the corresponding radius by the ultrametric inequality.
Normalize to this ball, giving unit cross-differences. In the designated first-side
coordinate at each prime the first residue is fixed. Apply~\eqref{eq:residues-1} with
\(C=40\). Since the product of the \(b_2\) primes is at least \(S^{\epsilon b_2}\), take
\(\epsilon b_2>C_0(40)+45\) for a contradiction.

Choose \(0<\eta<\epsilon/4\) so small that \(2\eta b_2<1/2000\), and write
\(\alpha=S^{-\eta}\). If a coordinate at a prime has a ball with mass in
\([\alpha,1-\alpha]\), take its members against its complement. We may retain at least a
quarter of each side to meet the second-coordinate condition just used. Indeed take a
smallest ball in the second coordinate containing at least a quarter of the first side. If
at least a quarter of the second side is outside, keep these and the inside of the first
side. Otherwise if at least a quarter of the first side is outside, use these and the
inside of the second. In the remaining case more than three quarters of both sides are
inside, each child having less than a quarter of the first side. Accumulate children until
at least a quarter of the first side is reached, still less than half. The complementary
children also have at least a quarter. Give the group with more second-side points to that
side and the other group to the first.

Each such prime thus supplies a rectangle of area \(\ge\alpha^2/16\). If there are \(M\ge
S^{3\eta}\) such primes, the mean number of their rectangles containing a uniform point
pair is at least \(M\alpha^2/16\to\infty\). Count \(b_2\)-subsets of these memberships and
use convexity of the linearly interpolated binomial coefficient. Some \(b_2\) distinct
rectangles then have common area \(\gg_{b_2}\alpha^{2b_2}\). Their intersection is a
rectangle contradicting the preceding proof. This proves the exception bound. For each
good prime take in each coordinate a smallest ball of mass at least \(\alpha\). It has
mass \(>1-\alpha\) and each child has mass \(<\alpha\). Normalize these balls to the
valuation ring. In particular the outliers at any good prime have mass \(\le2\alpha\).

Fix a list \(J\) of a bounded number of good primes. Let \(P_J\) be the points integral in
both coordinates throughout \(J\). For a prescribed choice of one coordinate per prime, at
most \(n S^{-1/2000}\) points in \(P_J\) belong to joint classes on \(P_J\) of mass
\(>S^{C_*}/q_J\), with \(C_*=C_0(1)+10\), \(q_J=\prod_{p\in J}p\). Indeed otherwise use
them against \(P_J\) with different first residues in \textbf{both} coordinates at each
prime. There are \(\gg n^2 S^{-1/2000}\) pairs since at most \(2|J|\alpha n\) partners per
point fail separation there. Color each residue in each coordinate independently with two
colors. Take first points of the first color throughout and second points of the second
color throughout. Each separated pair survives with probability \(2^{-4|J|}\). Some
rectangle thus has area \(\ge S^{-1/1000}\). Its first side uses at most \(q_J S^{-C_*}\)
patterns in the chosen coordinates. Applying \eqref{eq:residues-1} to this single
rectangle gives a subset of half this first side of mass at most \(S^{C_0(1)-C_*}\),
impossible.

Define \(V_J\subseteq P_J\) by requiring this upper bound on class masses for all sublists
\(I\subseteq J\) and all choices of their coordinates, always using classes measured on
\(P_I\). Thus
\begin{equation}\label{eq:small-classes-2}
  |P\setminus V_J|\ll_{|J|} n (S^{-\eta}+S^{-1/2000}).
\end{equation}

\subsection{A comparison at a prescribed list of outliers}\label{sub:small-classes-2}

Write \(O(x)\) for the list of good primes where \(x\) is an outlier. There is a
sufficiently large fixed \(a\) such that for any \(a\) good primes \(J\), comparisons
\(xy,x'y'\) with
\begin{equation}\label{eq:small-classes-3}
  J\subseteq O(x),\qquad y\in V_J,\qquad y'\in P_J
\end{equation}
number \(O_a(n^3 L S^{-100})\) in the middle range of both direct target orders. There is
no condition on \(x'\). We count ends separately later. We use~\eqref{eq:normalization-1}.

If at least \(a/2\) places are nonunit for the in-order motion, fix their subset and
signs. On \(y\mapsto y'\) one source residue per such place is forced, since both points
are integral there. By~\eqref{eq:small-classes-2} and the definition of \(V_J\), this
prescribed class has mass at most \(S^{C_*-\epsilon a/2}\). The partition of point matches
by source classes suffices for the desired bound when \(a\) is large enough.

Otherwise fix the unit subset \(I\subseteq J,\ |I|>a/2\). Group points by their joint
cosets modulo the two valuation rings throughout \(I\), recording the coordinates up to
additive integral changes. All matches \(x\mapsto y'\) in the swapped order for one motion
require a single such source coset. On cosets of mass \(\le S^{-1000}\) use the partition
by this coset and~\eqref{eq:normalization-1}. Use the inverse swapped motion on
\(x'\mapsto y\) in the same way. Thus there remain at most \(S^{2000}\) coset pairs. For
each, the first-residue multiplier is prescribed on \(I\). At every place there, in a
nonintegral coordinate of \(x\), the difference from \(y\) has fixed negative order and
leading residue. The difference from \(x'\) to \(y'\) in the same coordinate has the same
order, with leading residue fixed by the other coset. The two multipliers are reciprocal.

For fixed multipliers on \(I\) partition potential matches \(y\mapsto y'\) by their
translation residues in one chosen coordinate per prime there. Each part has area at most
\(S^{C_*-\epsilon a/2}\) by fixing the target, and the motion uses one part.
Equation~\eqref{eq:normalization-1} summed over coset pairs proves the claim for
\(\epsilon a/2>C_*+10000\). All subset and sign choices cost constants depending on \(a\).

\subsection{Reducing to bounded lists by sampling primes}\label{sub:small-classes-3}

Take \(\beta=\min(\eta/10,10^{-5})\). Suppose at least \(n S^{-\beta}\) points have
\(|O(x)|\ge400a\). By the \(O_A(\log S)\) dyadic ranges, some set of size \(\gg_A n
S^{-\beta}/\log S\) has \(k\le|O(x)|<2k\) for one \(k\ge400a\). Sample the good primes
independently with probability \(100a/k\). Each point in this set has expected sampled
count in \([100a,200a]\) with variance at most \(200a\). Chebyshev and averaging give one
sample for which at least half the points have between \(50a\) and \(400a\) sampled
outliers. Retain these points and denote their sampled lists by \(O_1(x)\).

Whenever a set of \(2a\) primes belongs to at least \(n S^{-50}\) remaining lists, remove
those points as a group and give the group this record. There are at most \(S^{50}\)
records. Take \(U\) to be the larger of the union of these groups and the final remainder,
so \(|U|\ge n S^{-2\beta}\) for large \(S\). In \(U^2\) use segments from \(x\) to \(y\in
V_{O_1(x)}\), requiring at every sampled outlier of \(x\) different residues in any
coordinate in which \(x\) is integral. This excludes
\(O_a(n(S^{-\eta}+S^{-1/2000}))=o(|U|)\) partners per point by~\eqref{eq:small-classes-2}
and the child masses. The segments form disjoint rectangles by grouping first points by
their sampled lists, integrality flags there, and residues of the integral coordinates
there. Their number of rectangles is at most \(S^{O_a(A+1)}\exp(O_a(\sqrt H))\), within
the rectangle budget. The area is \(\ge S^{-0.02}\).

In every comparison of these segments the target lists \(O_1(x'),O_1(y')\) are disjoint,
by the target segment condition. Also
\begin{equation}\label{eq:small-classes-4}
  O_1(x)\subseteq O_1(x')\cup O_1(y').
\end{equation}
Indeed the normalized product has negative order at each prime in \(O_1(x)\) by the source
condition. Thus at least one target point is an outlier there, and these primes are
sampled.

If \(U\) is the union of recorded groups, on the record at \(x\) one of the target points
is integral at a sublist of at least \(a\) entries, by disjointness. Take \(a\) such
primes \(J\). Condition~\eqref{eq:small-classes-3} holds in one of the two target orders
since \(V_{O_1(x)}\subseteq V_J\). Summing over records and their \(a\)-sublists costs
\(O_a(n^3 L S^{-50})\) in the middle range. If \(U\) is the final
remainder,~\eqref{eq:small-classes-4} implies one target point shares at least \(2a\)
sampled outliers with \(x\). For each \(x\), at most \(\binom{400a}{2a}n S^{-50}\) points
of the remainder can do this, by termination. Thus the match is in a fixed subset of point
pairs of area \(O_a(S^{-50})\). Use~\eqref{eq:normalization-1} with this subset as one
part in either target order. In both cases, adding the ends globally gives a contradiction
to the rectangle bound.

This proves the first assertion of Proposition~\ref{thm:small-classes} with \(b_0=400a\).
Only the rectangle bound was used for lower estimates on comparisons.

\subsection{Simultaneous upper bounds with missing entries}\label{sub:small-classes-4}

Remove the exceptional points just found. Set
\[
  C_1=6(A+1)(b_0+1),\qquad F_1=C_*+4C_1+100,\qquad
  D=F_1+C_1+100 .
\]
Fix \(b\) as in the proposition. Maximize
\[
  (\text{current class mass})\cdot q
\]
over all lists of at most \(b\) good primes, all single-coordinate choices, and all
classes including outlier symbols. While the maximum exceeds \(S^D\), remove a maximizing
class. Stop if at least \(n S^{-\beta}\) points have been removed in this step.

Suppose there is such a stop. Write \(C_i\) for the successive removed classes,
\(\alpha_i\) for their masses and \(Y\) for the remainder. There are at most \(S^{Ab}\)
classes removed, since each has mass \(>S^D/q\ge S^{-Ab}\). Each such list has more than
\(3b_0\) primes by the choice of \(D\). Hence the removed class has mass at most
\(2S^{-\eta}\), since this already holds for each single-coordinate class including
outliers. So \(Y\) has size \((1-o(1))n\). On any sublist \(J\) of the list for \(C_i\),
each class on \(Y\) has mass at most
\begin{equation}\label{eq:small-classes-5}
  \alpha_i q/q_J
\end{equation}
by the maximization, where \(q\) is the original prime product for \(C_i\).

Take segments from \(x\in C_i\) to \(y\in Y\cap V_{J_i}\) for that list \(J_i\), separated
in every coordinate integral at \(x\) on \(J_i\). These conditions exclude only \(o(n)\)
partners per first point by~\eqref{eq:small-classes-2} and the child mass bounds. The area
is \(\gg S^{-\beta}\), and by grouping first points within each removed group by
integrality and the corresponding residues, there are at most \(S^{Ab}\exp(O_b(1+\sqrt
H))\) disjoint rectangles.

Compare these segments with one another. For each comparison \(xy,x'y'\) retain the
sublist \(J\) of \(J_i\) on which \(x,x',y'\) are all integral in both coordinates. At
most \(3b_0\) primes are omitted, so \(q/q_J\le S^{C_1}\). On \(J\) the two source
differences per prime are units by separation and the target differences are integral. The
product is preserved, so both direct orders act by affine units there. Use the coordinates
chosen for \(C_i\), on \(J\). Throughout \(C_i\) their \(J\)-label is constant and
contains no outlier symbols. In the middle ranges, sum the following costs for each \(i\)
and possible \(J\).

\begin{itemize}
\item If the \(J\)-label of \(x'\) on \(P_J\) has mass at most \(S^{F_1}/q_J\), use the
in-order motion. The matches from \(C_i\) to these labels have one target label per
motion. For their counts \(a_g\) when repeated, \eqref{eq:large-classes-2} summed over
target labels gives
\[
  \sum_g a_g^2\ll n^3 L\alpha_i^{3/2}(S^{F_1}/q_J)^{1/2}
                       \le n^3 L S^{-50}\alpha_i^2
\]
using \(\alpha_i>S^D/q\). Use Cauchy--Schwarz against \(k_g\) on the other match.
\item Otherwise use the swapped motion. Its repeated counts from \(C_i\) to \(Y\cap P_J\)
satisfy \(\sum_g a_g^2\ll n^3 L S^{C_1/2}\alpha_i^2\) by~\eqref{eq:small-classes-5} and
the same argument. For \(y\mapsto x'\) the source-to-target mass ratio on \(P_J\) is at
most \(S^{C_*-F_1}\). The sum of the squares of the corresponding total repeated counts is
\(\ll n^3 L S^{(C_*-F_1)/2}\), by Cauchy--Schwarz with \(A_g\) and the mass-ratio estimate
in \S\ref{sub:addition-2}. Apply Cauchy--Schwarz between the two counts.
\end{itemize}

Repeats here are computed on the indicated cells before any further restrictions, and give
upper bounds on comparisons using those cells. Singleton matches cost
\(O(n^3(1+S^{Ab})/K_0)\) per \(i,J\) by the first moment. Indeed for matches from \(C_i\)
one target label is possible, and in the second case the \(x'\) labels of the indicated
mass number at most \(q_J\), with a partial bijection. Summing the repeated costs using
\(\sum_i\alpha_i\le1\) gives \(O_b(n^3 L S^{-10})\). Adding singletons and the ends
contradicts the rectangle bound. This proves~\eqref{eq:small-classes-1} and
Proposition~\ref{thm:small-classes}.
\end{proof}

\subsection{Counting agreements}\label{sub:small-classes-5}

On the retained set let \(N\) count good primes at which both points are integral in both
coordinates and at least one first residue agrees. Then
\begin{equation}\label{eq:small-classes-6}
  \sum_{x\ne y}\binom{N(x,y)}b
  \ll_b n^2 S^D\left(2\sum_{p\le S^A}1/p\right)^b.
\end{equation}
For each choice of \(b\) primes and one agreeing coordinate per prime
use~\eqref{eq:small-classes-1} with one endpoint fixed. For each such choice, allow the
diagonal as well in the upper bound. The event is then a disjoint union of rectangles.
Across all choices there are at most \(S^{O_b(A+1)}\exp(O_b(\sqrt H))\) rectangles used,
by grouping by the common labels. For any fixed \(\gamma>0\), choose \(b\) with
\(b\gamma/3>D+4\). Then \(N>S^{\gamma/3}\) occurs on at most \(O_{b,A}(n^2 S^{-3})\)
pairs, using even the harmonic sum over all integers. On all remaining pairs both
normalized difference orders are zero at each good prime except in at most
\(S^{\gamma/3}+2b_0\) positions, including the outliers.

\Needspace{18\baselineskip}\bigskip
\part{From differences to a lattice}

\section{From orders to additive growth}\label{sec:first-doubling}

\begin{proposition}[A small difference set]\label{thm:first-doubling}
Let \(D(P)\le n/\sqrt L\) and let \(P\subset K\) in a conjugation-stable field of degree
\(d\le100 W^2\), where \(L=\log(2n), W=\log L\). Then for every fixed \(0<\theta<1/4\), a
subset \(V\) with \(|V|=(1-o(1))n\) has
\begin{equation}\label{eq:first-doubling-1}
  |V-V|\le n\exp(L^\theta).
\end{equation}
All plane coordinates are elements of the field in this assertion. There are no size or
discriminant assumptions on it.
\end{proposition}

\begin{proof}
We construct lists of possible orders and archimedean magnitudes. These lists control the number of displacements at each distance.
\subsection{Lists of levels}\label{sub:first-doubling-1}

Take any fixed \(A>1\). Use as individual coordinates \(z\) at every finite place above
\(p\le L^A\), and \(\sigma z\) at every embedding into \(\mathbb C\). Their number is at
most \(L^{A+1}\) for large \(L\). For each finite place there is a list of \(L^{O_A(1)}\)
orders, and for each embedding a list of \(L^{O_A(1)}\) intervals of length one, such that
all but \(O_A(n^2 L^{-1/4}\sqrt W)\) segments satisfy all lists simultaneously. At the
embeddings the test concerns \(\log|\sigma(z-z')|\).

For a finite place take the ultrametric of the discrete valuation. At an embedding use the
following ultrametric on the points. Let \(d_*(x,y)\) be the minimum over paths from \(x\)
to \(y\) through the point set of the largest edge length in the image. Concatenation
gives the ultrametric inequality and we have
\[
  d_*(x,y)\le|\sigma(x-y)|\le n d_*(x,y)
\]
by using a simple path. In each case use the finite rooted tree of balls on the point set,
suppressing repetitions, with singleton leaves. At a finite place label each internal node
by the order of a difference of two points in different children, and at an embedding by
the integer part of the log of their \(d_*\) distance. These levels are well-defined by
the ball property. In a comparison, the target level minus the source level at each
coordinate is determined by the direct multiplier up to at most \(O(L)\) possible
integers. Indeed the difference is exact at a finite place, and at an embedding differs
from \(\log|\sigma u|\) by at most \(2L+2\). The assertion holds also in the
swapped-target order.

Put \(T=A+20,\ T'=100(A+2T+20)\). Retain nodes with population \(>n L^{-T}\). Exclude
pairs whose last common node in any tree is unretained. Maximal unretained nodes bound
this loss by \(O(n^2 L^{A+1-T})\) pairs. In each retained tree record the levels of the
leaves and branching nodes. Each kind has at most \(L^T\) nodes. The other retained nodes
make up at most \(2L^T+1\) chains. At each such node its shell is the set of points
outside its unique retained child but inside the node. The shells along one chain are
disjoint. Combine shells of the same level within a chain. Record any level with at least
\(n L^{-T'}\) points in its combined shell. This contributes at most \(L^{T'}\) levels per
chain.

In every unordered pair still violating some list, choose one witnessing coordinate and
chain. Orient the pair starting with an endpoint in its light shell, possible by the last
common node property. Compare this set of oriented pairs with itself. Use the
\textbf{source} witness coordinate on both segments, regardless of the target's witness.
For each possible source chain consider the following partitions, always requiring a
source point from its light shells.

\begin{itemize}
\item If the target at this coordinate has last common node a retained leaf or branching
node, partition first point matches by the source shell level. At a motion at most
\(O(L^{T+1})\) parts are possible.
\item Otherwise take a partition for each target chain in that coordinate, requiring the
matched target point in a shell of that chain, light or heavy. Partition by target shell
level minus source shell level. At a motion \(O(L)\) parts suffice. Either target endpoint
can supply this shell point, so we count in both target orders.
\end{itemize}

All parts have area at most \(L^{-T'}\) by fixing the target point. The numbers of
partitions and marks in~\eqref{eq:incidences-6} are bounded by \(J=L^{A+2T+10}\), counting
all coordinates. Thus if the oriented witnesses have area \(\rho\), Cauchy--Schwarz on
lengths and that estimate give
\[
  \rho^2\sqrt L\ll\log(2J)+L J^{3/2}L^{-T'/4}\ll_A W.
\]
This proves the simultaneous assertion for levels. At an embedding each recorded level can
be covered for the actual log sizes by \(O(L)\) intervals of length one, as required.

\subsection{Counting displacements}\label{sub:first-doubling-2}

Fix \(0<\gamma<\theta/4\). Use \S\ref{sub:large-orders-1} with its \(\theta\) replaced by
\(\gamma\), choosing \(A\) there for the range \(p>L^A\). It suffices to list the finite
set of places there at which some nonzero difference or its conjugate has nonzero order.
We have \(d\le L^{\gamma/10}\) for large \(n\). On \(U\) of size \((1-o(1))n\), except on
\(o(n^2)\) segments, the order patterns there number at most \(\exp(L^\gamma)\) per
squared length.

Use the lists of \S\ref{sub:first-doubling-1} with this \(A\). For \(L^\epsilon\le p\le
L^A,\ \epsilon=\gamma/10\), use Section~\ref{sec:small-classes} with \(S=L,\
H=L^{0.005}\), applying it at most \(d\) times with one place per prime to cover all the
places. Its residue degree requirement follows from \(d\log p\le100 W^2 A W<\sqrt H\).
Take the same constants and the same fixed \(b\) as in \S\ref{sub:small-classes-5} for
this \(\gamma\). Each application costs \(O(n^2(L^{-\beta}+L^{-3}))\) segments, so the
combined loss is \(o(n^2)\). Within each application all orders in the first coordinate
are fixed by the normalizations except at at most \(L^{\gamma/3}+2b_0+L^{3\eta}\) places.
Include also the primes below \(L^\epsilon\). There are at most \(O(d L^{\gamma/3})\)
exceptional positions altogether. At each one a list of \(L^{O_A(1)}\) orders suffices by
\S\ref{sub:first-doubling-1}. Including the choices of positions among at most \(L^{A+1}\)
places, the total log number of patterns over \(p\le L^A\) is \(O_{A,\gamma}(d
L^{\gamma/3} W)\le L^\gamma\) for large \(n\).

The orders at all finite places determine the principal fractional ideal of a displacement
by unique factorization of ideals. Thus outside the combined exclusions, this ideal has at
most \(\exp(2L^\gamma)\) possibilities per squared length. There are at most \(\exp(O_A(d
W))\) choices of log-size intervals at all embeddings by \S\ref{sub:first-doubling-1}.
Given these choices and one realizing displacement \(v\), any other \(v'\) has \(v'/v\) a
unit of \(\mathcal O_K\), of modulus at most \(e\) at every embedding. The number of such
units is at most \(\exp(O(d^2))\) uniformly. Indeed their monic integer minimal
polynomials have degree at most \(d\), all roots have modulus at most \(e\), and hence
each coefficient is bounded by \((1+e)^d\). Count the polynomials and their roots.

We may keep just segments passing in both orders, losing \(o(n^2)\) segments. The set
\(M\) of their displacements has size at most \(n\exp(3L^\gamma)\) by summing over
lengths. Delete vertices of \(U\) missing more than \(|U|/4\) neighbors in this relation,
counting the diagonal as missing. This leaves \(V\) of size \((1-o(1))n\). For \(x,y\in
V\) at least \(|U|/2\) points \(z\in U\) give both \(x-z,y-z\in M\), providing distinct
representations of \(x-y\) in \(M-M\). Thus \(|V-V|\le2|M|^2/|U|\),
giving~\eqref{eq:first-doubling-1}.
\end{proof}

\section{Algebraic models for short relations}\label{sec:products}

We need to control the heights of coordinates without any initial bound even on the field
discriminant. We first give quantitative algebraic preliminaries. For a finite list of
algebraic numbers a \textbf{log size bound} \(h\) means that one positive ordinary integer
\(\le e^h\) makes all entries algebraic integers whose absolute values at every embedding
are \(\le e^h\). For integral lists we can specify clearing integer 1. Individual bounds
can be added to get a common bound. Products, sums and taking coefficients of determinants
of order \(t\) have bounds polynomial in \(t\) times \(1+h\) when a common bound \(h\) is
given, by expansion. For the inverse of a nonzero element in degree \(d\) one can use the
integral norm after clearing, with bound \(O(d(1+h))\). We use these estimates also for
polynomial coefficients, allowing factors polynomial in the number of coefficients and the
degrees for polynomial arithmetic of bounded depth.

\subsection{Elimination estimates}\label{sub:products-1}

Take at most \(m\) affine unknowns (pad to \(m\) by adding variables set to zero),
\(O((m+1)^4)\) equations of degree at most four in the unknowns, and coefficients integral
in a number field \(k\) with log size \(\le h\), clearing integer 1. Allow polynomial
dependence of degree at most four on one parameter \(T\), with the same coefficient bound.
For each unknown \(y_j\) there is a nonzero polynomial \(F_j(T,Y)\) over the integers of
\(k\) of degree and coefficient log size at most
\begin{equation}\label{eq:products-1}
  e^{O(m)},\qquad e^{O(m)}(1+h)
\end{equation}
respectively, vanishing at \((T,y_j)\) for every isolated affine complex solution in that
fiber. A specialization to the identically zero polynomial in \(Y\) is permitted. There is
also the version without parameters.

Form \(m\) linear combinations of all equations with independent indeterminate
coefficients \(a\). Homogenize in \(z_0,\ldots,z_m\) to degree four, add \(s z_i^4\) to
combination \(i\) for \(1\le i\le m\), and adjoin \(Y z_0-z_j\). Index rows and columns of
a square matrix by monomials of degree \(3m+1\). For a row label divisible by some
\(z_i^4\), \(i>0\), choose one such \(i\) and use the coefficients of the corresponding
perturbed polynomial multiplied by the label divided by \(z_i^4\). Otherwise \(z_0\)
divides the label, and we use the linear equation times the label divided by \(z_0\). The
determinant is nonzero since the term using \(s\) in every row of the first kind and \(Y\)
in every other row has coefficient 1 at the corresponding bidegree in \(s,Y\). A common
nonzero zero forces the determinant to vanish by evaluating the monomials. There are
\(\binom{4m+1}{m}=e^{O(m)}\) rows. Expansion gives~\eqref{eq:products-1} for the degrees
and log sizes, even including the variables \(a,s\), since each entry is a sum of
polynomially many terms of bounded degree.

Take the coefficient of the lowest power of \(s\) present, then any nonzero coefficient in
\(a\) of that polynomial as \(F_j\). To verify the assertion, fix \(T\) and an isolated
solution of the initial equations. For a Zariski dense set of \(a\) it is isolated in the
square system of combinations. Indeed at each step avoid vanishing identically on every
positive-dimensional irreducible component through the point still present. By isolation
in the original system, on each such component some original equation does not vanish
identically. Thus the forbidden choices lie in finitely many proper linear subspaces.
Every such cut lowers the maximal positive dimension through the point. Induction on rows,
using density of choices at each step, proves the required density of tuples.

For such \(a\), the point at \(s=0\) is approached by solutions at \(s\ne0\) of the
perturbed square system in the affine chart \(z_0=1\). Indeed \(m\) equations in \(m+1\)
affine variables have a component of dimension at least one through it, by the dimension
theorem. The component cannot be contained in \(s=0\) by isolation, and a nonempty Zariski
open subset of an irreducible complex variety is dense in its complex topology. Set \(Y\)
to the \(j\)-th coordinate along approaching solutions, divide the zero determinant by its
fixed lowest power of \(s\), and take the limit. The resulting coefficient vanishes at the
required value for a dense set of \(a\), thus identically in \(a\). This
proves~\eqref{eq:products-1}.

For systems without parameters, \textbf{any} nonempty complex solution set has a point
over a number field of degree \(\le e^{O(m^2)}\) over \(k\), with a common log size bound
\begin{equation}\label{eq:products-2}
  d^{O(1)} e^{O(m^2)}(1+h),\qquad d=[k:\mathbb Q].
\end{equation}
Here are details of the reduction to isolated solutions. The sum of degrees of irreducible
components of the affine zero set is at most \(\exp(O((m+1)^4))\) by successive
applications of the projective Bézout inequality and discarding components at infinity. A
component contained in a hypersurface being used is simply retained. Take the projective
closure of the affine zero set. As long as the maximum dimension is positive, cut by an
integer hyperplane containing no component of the current set or of its intersection with
the hyperplane at infinity. Each of these two degree sums stays bounded by the original
degree sum. The forbidden coefficients lie in at most twice this many proper linear
subspaces. On an integer grid of side larger than their number these cannot cover the
grid, by solving for one coordinate per subspace. Thus log size \(O((m+1)^4)\) suffices.
Every cut of a positive-dimensional projective component is nonempty and drops dimension
by one, by the projective dimension theorem. The locus at infinity starts of strictly
smaller maximum dimension and becomes empty by the final cut. This gives a nonempty finite
affine intersection using at most \(m\) additional equations. Apply~\eqref{eq:products-1}
at one point and take the product of the individual degree bounds. For each coordinate a
nonzero integral leading coefficient clears its root to an algebraic integer, and we may
use the absolute rational norm of that coefficient instead. At each embedding the modulus
of the leading coefficient is bounded below by the inverse of the upper modulus bound to
power \(d-1\), by its norm. The elementary root bound and multiplication of the clearing
integers prove~\eqref{eq:products-2}.

\subsection{A coefficient field}\label{sub:products-2}

From now through Section~\ref{sec:heights} suppose \(L=\log(2n)\to\infty,\ W=\log L\), and
\(K\subset\mathbb C\) is conjugation stable of degree \(d\le 200W^2\). Fix \(0<\xi<0.01\),
and set
\[
  \epsilon=\xi/10000,\quad \tau=\xi/4,\quad
  \gamma=\tau/10,\quad \delta=\gamma/4 .
\]
Consider the subfields generated over \(\mathbb Q\) by all elements of \(K\) of log size
\(\le\exp(2^j L^\delta)\) at each successive \(j\) from 0 through \(1+\lceil\log_2
d\rceil\). They are conjugation stable. Since strict inclusions at least double the
degree, two successive fields agree. Put \(H=\exp(2^j L^\delta)\) at the lower step and
denote this common field by \(k\). Thus
\begin{equation}\label{eq:products-3}
  L^\delta\le\log H\le4d L^\delta,\qquad
  \{z\in K:\text{log size}\le H^2\}\subseteq k.
\end{equation}

Choose a rational basis of \(k\) of integral elements with log size \(O(d^2(H+1))\),
clearing integer 1. Indeed monomials of length at most \(d\) in the generators of size at
most \(H\) span, since stability of the increasing spans implies stability under
multiplication by all generators, and a finite-dimensional rational domain is a field.
Select independent monomials and clear. The determinant of their embedding matrix has
nonzero integer square, the discriminant of the basis. The index of their integer span in
\(\mathcal O_k\) is at most the absolute value of this determinant by the discriminant
formula. Thus rational coordinates for any element of \(k\) of log size \(h\ge H\) have
log size \((d+2)^{O(1)}h\), using the index times the clearing integer for denominators,
and Cramer's rule in the embedding matrix for absolute values. This also bounds the
rational multiplication table of the basis, increasing the absolute power. No bound on
\(\operatorname{disc} K\) is being assumed.

\subsection{Modeling a list and its products}\label{sub:products-3}

Let \(\alpha_1,\ldots,\alpha_m\) be any elements of \(K\), including 1, with \(2\le m\le
3L^\epsilon+10\). Write
\[
  m'=(d+2)(m+1),\quad N=\lceil e^{2L}\rceil,\quad
  h_0=100(H+\log(2N)),\qquad G=\exp(C(m')^{10})
\]
with a sufficiently large absolute \(C\). On \(k^m\) evaluate vectors by \(\sum
x_j\alpha_j\in K\), and on \(k^{m^2}\) by \(\sum x_{jl}\alpha_j\alpha_l\). In each kernel
take the \(k\)-span of the relations with coefficients integral in \(k\) of log size at
most \(h\), clearing integer 1. There is some
\begin{equation}\label{eq:products-4}
  h=h_0 G^j,\qquad 0\le j\le m+m^2
\end{equation}
at which both spans are unchanged on increasing to \(Gh\), by adding their dimensions. Let
\(E,F\) be the respective spaces modulo the spans at this \(h\). Evaluation factors
through them. In particular any relation in the original lists with coefficients of common
log size at most \(Gh\) holds in the quotient, by clearing and~\eqref{eq:products-4}. At
these scales, for every fixed absolute constant in the exponent,
\begin{equation}\label{eq:products-5}
  e^{O((m')^4)}h < H^2<\exp(L^\gamma)
\end{equation}
for sufficiently large \(L\). Indeed \((m')^{12}=o(L^\delta)\) by the choice of
\(\epsilon\).

Tensoring representatives and projecting induces a symmetric \(k\)-bilinear map
\begin{equation}\label{eq:products-6}
  M:E\times E\longrightarrow F.
\end{equation}
Tensoring any defining short relation with a coordinate vector, in either order, gives a
defining relation in products. Symmetry follows from exchange of factors. Denote the class
of a coordinate vector corresponding to 1 by \(e\). Use bases in both spaces chosen among
the original coordinate vectors. Then coordinates of projected standard vectors, and all
coefficients of \(M\), have log size \((m')^{O(1)} h\). Indeed extend a short basis of
each relation subspace by the indicated coordinate vectors, and use cofactor inversion and
the norm for denominators on matrices of size at most \(m^2\).

\begin{lemma}[Absence of zero divisors]\label{thm:products}
After scalar extension to \(\mathbb C\), \(M(c,c')=0\) implies \(c=0\) or \(c'=0\).
\end{lemma}

\begin{proof}
Otherwise normalize a nonzero coordinate of each vector to 1. Apply~\eqref{eq:products-2}
to the resulting equations and these two normalizations. After the coefficient clearing
just bounded there is a solution over \(k'\) of degree at most \(e^{O(m^2)}\) over \(k\)
with entries of common log size \(\le e^{O((m')^2)}h\). Use the chosen basis elements,
evaluated as actual generators in \(K\), to evaluate both vectors in \(K k'\). Since
evaluation takes the bilinear map to multiplication, one vector, say \(c\), evaluates to
zero. Multiply it by its integer clearing factor and take the trace of each entry from \(K
k'\) to \(K\). This gives an integral relation among the evaluated basis elements. It is
nonzero since the normalized entry gives the clearing integer times the extension degree.
All conjugates of the trace coefficients have log size \(\le e^{O((m')^2)}h\), using the
bound on the relative degree. By~\eqref{eq:products-3} and~\eqref{eq:products-5} these
coefficients in \(K\) belong to \(k\). By the choice of \(G\) their bound is below \(Gh\),
so the relation holds in \(E\). This contradicts independence of its chosen basis and
proves the assertion.
\end{proof}

\subsection{Fibers}\label{sub:products-4}

The projective product map \(\mathbb P(E)\times\mathbb P(E)\to\mathbb P(F)\) over
\(\mathbb C\) has finite fibers, each of size at most \(e^{O(m^2)}\). Indeed it is a
linear projection of the Segre variety with center disjoint from that variety by
\S\ref{sub:products-3}. A positive-dimensional projective fiber would meet the center,
since the center is a hyperplane in the linear subspace over any image point if nonempty.
An empty center gives injectivity. The bound follows by Bézout in affine charts with one
coordinate of each factor fixed to 1, using at most \(m^2\) quadratic equations for
proportionality to a fixed product. This also bounds the number of solutions with
prescribed nonzero affine product and one factor normalized by a specified coordinate,
since the other scalar is then fixed. These facts and the no-zero-divisor property persist
after applying any embedding of \(k\) to the coefficients, by extension of embeddings to
automorphisms of \(\mathbb C\).

\section{Factorizations of a moving product}\label{sec:factorizations}

Use the notation of Section~\ref{sec:products}, writing \(\mathrm{ev}\) for evaluation.
Let \(a,b\in E\) be projections of integer vectors with entries of absolute value at most
\(N\). Assume both \(e,a\) and \(e,b\) are independent pairs. The vector polynomial
\begin{equation}\label{eq:factorizations-1}
  Q(T)=M(Te+a,Te+b)
\end{equation}
never vanishes at a complex \(T\), by \S\ref{sub:products-3}. Let \(\mathcal C\) consist
of all first and second projective factors over \(k\) of \([M(e,e)]\), taking
representatives with first nonzero coordinate equal to 1 in the chosen basis. By
\S\ref{sub:products-4} its size is at most \(e^{O(m^2)}\), independently of \(a,b\). Each
\(C\in\mathcal C\) has \(\mathrm{ev}(C)\ne0\), by evaluation of the nonzero multiple of
\(M(e,e)\). It has log size \(\le e^{O((m')^2)} h\) by~\eqref{eq:products-1} for a
prescribed affine product with this first factor normalization, using the elementary root
bounds as in \S\ref{sub:products-1}.

\begin{lemma}[Factors of a moving product]\label{thm:factorizations}
Let \(2\le B\le N\). Except at most
\begin{equation}\label{eq:factorizations-2}
  e^{O((m')^4)}(1+h)^{O(1)} B^{1/2}
\end{equation}
integers \(|t|\le B\), every factorization \(M(w,w')=Q(t)\) in which \(w,w'\) are
projections of integer vectors of entries bounded in absolute value by \(N\) satisfies one
of the following.

\begin{itemize}
\item One of \(w,w'\) is projectively in \(\mathcal C\).
\item For some \(C\in\mathcal C,\ \lambda\in k^\times\), and \(v=te+a\) or \(te+b\),
\begin{equation}\label{eq:factorizations-3}
  \mathrm{ev}(w)=\lambda\,\mathrm{ev}(C)\,\mathrm{ev}(v),
          \qquad M(e,w)=\lambda M(C,v).
\end{equation}
\end{itemize}
\end{lemma}

\begin{proof}
We first show that, apart from the stated exceptional specializations, the factors arise from a tuple of rational functions. We then use the degree of the product.
\subsection{Rational specializations}\label{sub:factorizations-1}

For each of at most \(m\) choices of \(j\), consider the system
\begin{equation}\label{eq:factorizations-4}
  M(c,d_1)=Q(T),\qquad c_j=1.
\end{equation}
For an actual factorization take \(c=w/w_j,\ d_1=w_jw'\) where \(w_j\ne0\). Write the
coordinates in the rational basis of \(k\) from \S\ref{sub:products-2}, using separate
rational variables for each basis coefficient, with one common \(T\). The resulting
rational equations have \(O(m')\) variables other than \(T\), \(O((m')^4)\) equations of
degrees at most four, and integral coefficients of log size \((m')^{O(1)}h\) after
clearing. This follows from the basis and projection bounds and \(\log(2N)\le h\). In each
complexified fiber the embedding matrix effects an invertible change of variables to the
product of systems~\eqref{eq:factorizations-4}, one for each embedding of \(k\). Indeed it
takes multiplication in the rational basis to coordinatewise multiplication. Each embedded
system has finite fibers by \S\ref{sub:products-4} and independence
in~\eqref{eq:factorizations-1}. Thus all solutions in each fiber are isolated.

By~\eqref{eq:products-1}, for each rational coordinate variable \(Y\) there is a nonzero
\(F(T,Y)\in\mathbb Z[T,Y]\) vanishing at every solution, of degree \(\le e^{O(m')}\) and
log coefficient size \(\le e^{O(m')}h\). Factor over \(\mathbb Q\), taking primitive
integral factors. Their degrees and log coefficient sizes satisfy the same bounds with
enlarged absolute constants. Indeed for \(D=\deg F\) substitute \(T=X,\ Y=X^{1+D}\),
preserving coefficients of each factor without overlap. For a univariate divisor bound its
coefficients by the absolute leading coefficient times the product of \(1+|\rho|\) over
its roots \(\rho\). Use the elementary root bound for the original polynomial and
divisibility of the leading coefficient. This costs a polynomial factor in \(D\) in log
size.

Omit zeros of factors in \(T\) alone, and zeros of leading coefficients of the other
factors in \(Y\). For an irreducible factor \(F_0\) of \(Y\)-degree \(l\ge2\) with leading
coefficient \(A_0(T)\), form
\[
  A_0(T)^{l-1} F_0(T,Y/A_0(T)).
\]
This is integral and monic in \(Y\) and irreducible over \(\mathbb Q(T)\), hence
irreducible in \(\mathbb Q[T,Y]\). A rational root of the initial specialization now gives
an integral root. The total degree and log coefficient size are still at most
\(e^{O(m')}\) and \(e^{O(m')}h\) respectively, by expansion. For an irreducible integral
polynomial of this form with total degree \(D_1\) and maximum coefficient modulus \(H_1\),
\S\ref{sub:factorizations-3} bounds the number of integers \(|t|\le B\) giving an integral
root by
\[
  O\big(B^{1/2}(1+D_1+\log(2BH_1))^{24}\big).
\]
Since \(\log(2B)\le h\), summation over charts, coordinates and factors costs at
most~\eqref{eq:factorizations-2}.

Thus for all remaining integer parameters every rational coordinate of an actual solution
comes from some factor linear in \(Y\), giving a rational function. Combining them gives
at most \(e^{O((m')^2)}\) candidate tuples of functions in \(k(T)\), with numerator and
denominator degrees \(\le e^{O(m')}\). For each tuple failing~\eqref{eq:factorizations-4}
identically as a system, in the sense of not satisfying the system over \(k(T)\), discard
the zeros of one nonzero residual equation after clearing denominators. There are at most
\(e^{O(m')}\) per tuple. These omissions and all denominator zeros
fit~\eqref{eq:factorizations-2}. We have proved that every solution of interest outside
the exceptions specializes a rational-function solution of~\eqref{eq:factorizations-4}.

\subsection{Polynomial factors}\label{sub:factorizations-2}

Choose polynomial representatives \(f(T),g(T)\) in the two projective classes of such a
rational-function solution, primitive over \(k[T]\), by removing the common polynomial
divisor of each tuple. Each vector is nonzero at every finite complex argument. Since
\(M\) has no zero divisors, \(M(f,g)\) too is primitive, and by the leading term its
degree is \(\deg f+\deg g\). The primitive vector \(Q\) has degree two. Proportional
primitive tuples over \(k[T]\) differ by a scalar in \(k^\times\). Rescale \(g\) to get
\begin{equation}\label{eq:factorizations-5}
  M(f(T),g(T))=Q(T),\qquad \deg f+\deg g=2.
\end{equation}
The leading projective factors belong to \(\mathcal C\). The projective equalities
specialize at every allowed \(t\) since all vectors are nonzero there and the rational
functions have no poles there. Thus a constant factor gives the first alternative of the
lemma.

Otherwise both factors are linear. Normalize the first nonzero coordinate of the leading
vector of \(f\) to 1 by reciprocal rescaling of \(f,g\), writing \(f(T)=CT+C'\). The
coefficients of these normalized linear solutions have log size \(\le e^{O((m')^2)}h\). To
see this directly consider~\eqref{eq:factorizations-5} as equations on all their
coefficients, including the one normalization. The complex solution set is finite. Indeed
for each of \(T=0,1,2\), only finitely many pairs of projective values are possible.
Agreement at all three values for a factor forces projective agreement identically by the
degree-two cross products. The factors in any solution are primitive over \(\mathbb C[T]\)
by~\eqref{eq:factorizations-1}, and both have degree one. Thus the projective classes
determine each up to a constant, fixed by the normalization and product. This proves
finiteness. Apply~\eqref{eq:products-1} now to these \(O(m)\) variables without parameter,
and use the root bounds and common clearing as before.

Evaluate~\eqref{eq:factorizations-5} while keeping \(T\) formal, obtaining
\[
  \mathrm{ev}(f(T))\,\mathrm{ev}(g(T))=(T+\mathrm{ev}(a))(T+\mathrm{ev}(b))
                          \qquad\text{in }K[T].
\]
The leading factors have nonzero evaluation, so by unique factorization
\(\mathrm{ev}(f(T))=\mathrm{ev}(C)(T+\mathrm{ev}(a))\) or the version with \(b\). We have
\(w=\lambda(Ct+C')\) for some \(\lambda\in k^\times\), by specialization. Comparing a
nonzero coordinate, the bound on \(w\) in the model and the coefficient bounds just proved
give log size \(\le e^{O((m')^2)}h\) for \(\lambda\), with enlarged constants. Thus the
evaluation identity in~\eqref{eq:factorizations-3} holds. Written in the original product
list, this is a relation with coefficients of log size \(\le e^{O((m')^4)}h<Gh\), using
the chosen basis generators for \(C\), and the given integer representatives for \(w,v\).
By \S\ref{sub:products-3} it holds also in \(F\), giving the second identity
in~\eqref{eq:factorizations-3}.
\end{proof}

\subsection{A uniform integral-root bound}\label{sub:factorizations-3}

Here is the determinant argument for the estimate used in \S\ref{sub:factorizations-1}.
For a related bound see Dèbes and Walkowiak~\cite[p.~1063, (4)]{debes-walkowiak}. The
polynomial dependence on degree and log coefficient size is important here.

Let \(F\in\mathbb Z[T,Y]\) be irreducible over \(\mathbb Q\), monic of degree \(l\ge2\) in
\(Y\), of total degree \(D_1\) with maximum coefficient modulus \(H_1\). Take \(B\ge2\)
and
\[
  R=R_0+D_1+\lceil\log(2BH_1)\rceil,
\]
where \(R_0\) is a sufficiently large absolute integer. We count integers \(|t|\le B\) for
which \(F(t,y)=0\) for some \(y\in\mathbb Z\). By the elementary root bound,
\[
  |y|\le 1+(D_1+1)H_1 B^{D_1}\le U=\exp(R^3).
\]
The resultant in \(Y\) of \(F,F_Y\) is nonzero, by irreducibility and characteristic zero,
and has degree at most \(2D_1^2\) in \(T\). Discard its zeros. Every remaining solution
has \(0<|F_Y(t,y)|\le\exp(R^5)\).

Choose \(R^6\) distinct primes between \(2\sqrt B\) and \(R^{10}\sqrt B\). There are
enough by \(\pi(X)\gg X/\log X\), since \(\log(R^{10}\sqrt B)\le2R\). The prime bound
follows, for instance, from
\[
  4^a/(2a+1)\le\binom{2a}{a}\le (2a)^{\pi(2a)}
\]
for positive integers \(a\), using the factorial orders prime power by prime power. Each
remaining solution has some chosen \(p\) with \(F_Y(t,y)\ne0\bmod p\), by the bound on its
modulus. For each \(p\) there are at most \(lp\) possible residue pairs since the
polynomial is monic.

Fix one such prime and residue pair with nonvanishing derivative. Take \(k=R^5,\ M=kl\).
On the integer solutions of this class evaluate the \(M\) monomials
\[
  T^i Y^j,\qquad 0\le i<k,\quad 0\le j<l .
\]
Every determinant on \(M\) rows is divisible by \(p^{M(M-1)/2}\). Indeed choose one
solution \((a,b)\) in this class, which we can suppose nonempty. Over \(\mathbb
Z/p^{M^2}\mathbb Z\) there is a polynomial \(f(Z)\) with \(f(0)=b\) for which
\(F(a+Z,f(Z))\) is divisible by \(Z^{M^2}\). Solve successively for its coefficients of
orders 1 through \(M^2-1\), each time with invertible coefficient \(F_Y(a,b)\). Then every
solution in the class has \(y\equiv f(t-a)\bmod p^{M^2}\). Both values give roots modulo
that power, and the divided difference in \(Y\) is a unit by reduction modulo \(p\). Thus
modulo this power we have an evaluation determinant of polynomials in \(t\) alone. It is
divisible by the Vandermonde product on these \(M\) arguments, as is seen by lifting the
polynomials to integer coefficients and using alternation. Every difference is divisible
by \(p\), proving the assertion.

On the other hand the absolute determinant is at most
\[
  M!\,B^{M(k-1)/2} U^{M(l-1)/2}.
\]
The log of this bound divided by \(M(M-1)/2\) is at most
\[
  \frac{k-1}{M-1}\log B+\frac{l-1}{M-1}R^3
                +\frac{2\log M}{M-1}
              \le \tfrac12\log B+O(R^{-2})<\log p .
\]
All these determinants vanish. Thus the class lies on a nonzero rational polynomial \(G\)
of \(Y\)-degree less than \(l\) and \(T\)-degree less than \(k\), also when there are
fewer than \(M\) rows. Its resultant with \(F\) in \(Y\) is nonzero since \(F\) is
irreducible over \(\mathbb Q(T)\). This bounds the number of possible \(t\)'s in the class
by \(lk+D_1 l\). Summing over the classes and restoring the discarded zeros gives
\[
  2D_1^2+R^6 l R^{10}\sqrt B\,(lk+D_1 l)
           \ll R^{24}\sqrt B,
\]
as claimed.

\section{Compressing the heights}\label{sec:heights}

\begin{proposition}[Height compression]\label{thm:heights}
Start with a sequence \(D(P)=o(n/\sqrt L)\), in fields as in Assertion~\ref{assertion:A}.
For any fixed sufficiently small \(\rho>0\), pass to \((1-o(1))n\) points and apply a
similarity. Relabel the new size, parameter and points by \(n,L,P\). There is a
conjugation-stable field \(K\) of no larger degree, equal to the field generated by all
differences divided by one nonzero difference, with \(P\subseteq\mathcal O_K\) and
\begin{equation}\label{eq:heights-1}
  \begin{gathered}
    \kappa=\max(1,\log(|P-P|/n))\le L^\rho,\qquad
                  \max_{z\in P,\sigma}\log^+|\sigma z|\le\exp(L^\rho),\\
    B=\left\{\sum_{i=1}^r x_i\beta_i:\ |x_i|\le M_i,\ x_i\in\mathbb Z\right\}
        \subseteq 2(P-P),\qquad P\subseteq A+2B,\qquad A\subseteq P,\\
                  r+|\log(|B|/n)|+\log(2|A|)\le L^\rho .
  \end{gathered}
\end{equation}
The progression is proper and \(M_i\) are positive integers, \(M_1=\max M_i\). In
particular \(\beta_i\) are integral. We will use the further field-generation property in
\S\ref{sub:heights-5}.
\end{proposition}

\subsection{Content of affine forms}\label{sub:heights-1}

Take the parameters, field and subfield of Section~\ref{sec:products}. Put
\(\sigma_0=\tau/2,\ \omega_0=\tau/8\). For a vector-valued affine form
\[
  F_1(x)=A_0+\sum_{j=1}^r x_j A_j
\]
over \(\mathcal O_k\), assume \(r\le L^\epsilon\), that the coefficient vectors including
the constant have rank at least two over \(k\), and that every coefficient at every
embedding has log absolute value \(\le\exp(L^\gamma)\), using \(\log 0=-\infty\). On an
integer box \(|x_j|\le M_j,\ e^{L^\tau}\le M_j\le e^{2L}\), except for a fraction at most
\(\exp(-L^{\omega_0}/2)\), the vector is nonzero and its \textbf{content}, the ideal of
its entries, takes at most
\begin{equation}\label{eq:heights-2}
  \exp(L^{2\tau})
\end{equation}
values. The bounds are uniform.

At each prime ideal subtract the minimum order of all coefficients by dividing locally by
a generator of this common order. Call an additional positive order a hit, also counting
the zero vector as hitting. If all variable coefficients now vanish in the residue field,
a hit is impossible by the constant. Otherwise, fixing the other variables, a hit
determines at most one residue of some integer variable modulo the rational prime \(p\)
since the integers map onto the prime subfield.

Let \(Z=\exp(L^{\sigma_0})\). We exclude hits above \(p>Z\). If the variable coefficient
vectors have rank one, choose a nonzero two-row minor of \(A_0,A_i\) for some \(i>0\). Any
hit must divide this minor, by taking the same minor of \(F_1(x),A_i\). Its absolute norm
has \(O(d\exp(L^\gamma))\) distinct prime divisors. Over each there are at most \(d\)
prime ideals, and each hit for \(p>Z\) costs a fraction at most \(1/Z+e^{-L^\tau}\).

If \(A_i,A_j\) for \(i,j>0\) are independent, choose a nonzero two-row minor of them.
Handle primes over divisors of its norm by the same counting estimate. All primes of
positive common order are on that list. For the rest fix every variable other than
\(x_i\). The same minor of \(F_1(x),A_i\) is independent of \(x_i\), and vanishes for at
most a fraction \(e^{-L^\tau}\) of choices by its nonzero coefficient on \(x_j\).
Otherwise its norm has \(O(d(\exp(L^\gamma)+L))\) prime divisors. Off the first list the
vector \(A_i\) is nonzero in the residue field, so each candidate over \(p>Z\) costs at
most \(1/Z+e^{-L^\tau}\) in \(x_i\). This proves an exceptional bound
\(o(e^{-L^{\omega_0}})\) in both cases, including all zero values.

For the smaller primes let \(l=\lceil L^{\omega_0}\rceil\). Any \(l\) distinct primes
\(p\le Z\) have product \(q\) with \(\log q=o(L^\tau)\). The distribution on residue
vectors modulo \(q\) on the integer box is bounded by \((1+q e^{-L^\tau})^r\le2\) times
uniform. Uniformly a hit at a specified prime ideal above each of these primes costs at
most \(1/q\) by the Chinese remainder theorem. Thus at least \(l\) distinct hit rational
primes cost at most
\[
  2\frac{(d\sum_{p\le Z}1/p)^l}{l!}
  \le 2\frac{(O(d\log L))^l}{l!}=o(e^{-L^{\omega_0}}).
\]
The remaining supports of extra orders take \(O(l\log(2Z)+dl)\) in log count. Each order
is \(O(d(\exp(L^\gamma)+L))\) using the norm of a nonzero entry. Thus recording orders
costs another \(O(dl(L^\gamma+\log(2d)))\) in log count, proving~\eqref{eq:heights-2}.

Consequently for two such forms on their respective retained boxes, the scalar
\(\lambda\in k^\times\) in \(F_1(x)=\lambda F_2(y)\) takes at most \(\exp(O(L^{2\tau}))\)
values. The ideal of \(\lambda\) is specified by the two contents. Its log absolute values
at all embeddings are bounded in absolute value by \(O(d(\exp(L^\gamma)+L))\), since a
nonzero integral entry has a lower bound by its norm as well as the upper bound. Divide
these ranges into unit intervals. At a fixed ideal and set of intervals, ratios to one
realizing scalar are units bounded by \(e\) in every embedding. As in
\S\ref{sub:first-doubling-2} the additional log count for intervals and units together is
\(O(d(L^\gamma+\log(2d))+d^2)\). Fixed scalar changes clearing the two forms do not affect
the count.

\subsection{A preliminary progression and bad segments}\label{sub:heights-2}

We prove a height assertion before deriving~\eqref{eq:heights-1}. Suppose \(P\subset K,\
D(P)\le n/\sqrt L\), with \(d\le 200W^2\) as in Section~\ref{sec:products} and a covering
\begin{equation}\label{eq:heights-3}
  P\subseteq A+\left\{\sum_{j=1}^r x_j\beta_j:x_j\in\mathbb Z,\ |x_j|\le M_j\right\},
  \qquad
        r,\log(2|A|)\le L^\epsilon,\qquad
        \prod_j(2M_j+1)\le n e^{L^\epsilon}.
\end{equation}
The \(\beta_j\ne0\) and offsets lie in \(K\), and widths are positive integers. We claim
that a similarity over \(K\) puts \(1-o(1)\) of the points in \(\mathcal O_K\) with log
absolute values at every embedding at most \(\exp(L^\xi)\).

Order the widths decreasingly and divide by \(\beta_1\), so \(\beta_1=1\). By counting the
possible point representations in~\eqref{eq:heights-3} we have \(r\ge1,\ \log M_1\ge
L^{0.9}\) for large \(L\). Fix one representation per point. A displacement has
representation
\begin{equation}\label{eq:heights-4}
  v=s+\sum_{j=1}^r x_j\beta_j,\qquad
    s\in A-A,\quad |x_j|\le2M_j .
\end{equation}
All parameter boxes together have size \(\le n\exp(O(L^\epsilon))\). Call \(j\) long when
\(2M_j\ge e^{L^\tau}\), and define the residual offset \(s_x=s+\sum_{j\
\mathrm{short}}x_j\beta_j\). Call a segment bad if some \(\beta_j\) with \(j\) long, or
the residual offset \(s_x\), has no log size bound \(\exp(L^\gamma)\). We will show the
number of bad segments is \(o(n^2)\).

For any ordered offset pair \(s,t\in A-A\) used to compare~\eqref{eq:heights-4} to
\(w=t+\sum y_j\beta_j\), apply Section~\ref{sec:products} to the list
\[
  \beta_1,\ldots,\beta_r,s,t
      \quad\text{and their conjugates}
\]
of length \(m=2r+4\), allowing repetitions. Write \(\widehat v,\widehat v^*,\widehat
w,\widehat w^*\) for the projections into \(E\) of the four expressions for the
differences and their conjugates. The two copies of 1 project to \(e\) by a short
relation. Fixing the short parameters on either side, each projected vector is an affine
form in its own long variables. On a bad segment its form and its conjugate form both have
coefficient rank at least two, including the constant. Indeed the coefficient of \(x_1\)
or \(y_1\) is \(e\). If the rank is one, all long coefficients and the constant are
multiples of \(e\), with multipliers of log size \((m')^{O(1)}(h+L)\) by the projection
bounds and the short-parameter bounds. By evaluation and~\eqref{eq:products-5}, the
corresponding long coefficients and residual offset would all have log size at most
\(\exp(L^\gamma)\), even if tested on their conjugates.

\subsection{Segment exclusions and slope count}\label{sub:heights-3}

For each fixed choice of short parameters giving bad segments, the tuples where such a
form belongs to any specified line through the origin in \(E\) cost a fraction at most
\(e^{-L^\tau}\) of its long box. Indeed a linear functional vanishing on the line gives a
nonzero affine polynomial on the box for a suitable choice of functional, by the rank
property. A nonzero constant has no zero, and otherwise one variable has at most one
possible value for given others. Exclude on each side such tuples for the lines \(k e\)
and \(k C\) for all \(C\in\mathcal C\) of Section~\ref{sec:factorizations}. There are at
most \(1+e^{O(m^2)}\) lines. In particular any remaining bad source expression and its
conjugate have the form \(x_1 e+a,\ x_1 e+b\) satisfying the independence conditions of
that section.

For equal lengths,
\[
  M(\widehat w,\widehat w^*)=M(\widehat v,\widehat v^*).
\]
The original product relation has integer coefficients of modulus \(O((m+1)^2 N^2)\) with
\(N\) from \S\ref{sub:products-3}, below \(e^{h_0}\), so is valid in \(F\). With
\(x_2,\ldots,x_r\) fixed, use Lemma~\ref{thm:factorizations} with \(B=2M_1\) on the
parameter \(x_1\), skipping fibers excluded completely by failure of independence. The
additional exceptional fraction of the source box is at most
\[
  e^{O((m')^4)}(1+h)^{O(1)} B^{-1/2}
                     =o(\exp(-L^\tau)),
\]
by~\eqref{eq:products-5} and \(\log M_1\ge L^{0.9}\). This works for every corresponding
target tuple. The constant-factor alternative has already been excluded for bad targets.
Thus in comparisons of surviving bad segments~\eqref{eq:factorizations-3} gives
\begin{equation}\label{eq:heights-5}
  w=\lambda\,\mathrm{ev}(C)\,v_0,\qquad
  M(e,\widehat w)=\lambda M(C,\widehat v_0),
\end{equation}
where \(v_0\) is \(v\) or its conjugate, with the corresponding projected expression, and
\(\lambda\in k^\times\).

For each \(C\) in this finite set, the two linear maps \(M(e,\cdot)\) and \(M(C,\cdot)\)
are injective by Section~\ref{sec:products}. The two affine forms in the second equation
of~\eqref{eq:heights-5} therefore retain rank at least two in the long variables for bad
segments. At fixed short parameters they can be separately cleared into integral forms of
log sizes \(\le e^{O((m')^4)} h\) by the bounds of
Sections~\ref{sec:products}--\ref{sec:factorizations}, within the hypothesis of
\S\ref{sub:heights-1}. Apply its exclusions on both sides, separately within \textbf{each}
short-parameter fiber of its own side. The form on either side is independent of the short
variables on the opposite side. Thus the exceptional fraction per form is at most
\(\exp(-L^{\omega_0}/2)\) over the entire box, including any variation of its own short
parameters.

All these exclusions together cost \(o(n^2)\) segments. Indeed take the union over all
ordered offset pairs \(s,t\), conjugation choices and possible \(C\)'s. The total number
is \(\exp(O(L^\epsilon+(m+1)^2))=\exp(o(L^{\omega_0}))\). Use the box cardinality bound
after~\eqref{eq:heights-4}, and that each displacement occurs on at most \(n\) segments.
For \textbf{counting} the scalars in~\eqref{eq:heights-5} one can also multiply by the
number of choices of short parameters on both sides, \(\le\exp(O(r L^\tau))\). For each
such choice \S\ref{sub:heights-1} gives \(\le\exp(O(L^{2\tau}))\) scalars. Hence across
all comparisons of the remaining bad segments, one of the two isometry multipliers in each
comparison is from a fixed list overall of size
\begin{equation}\label{eq:heights-6}
  \le\exp(O(L^{2\tau})).
\end{equation}
This follows from the first equality of~\eqref{eq:heights-5}, since \(\mathrm{ev}(C)\) is
fixed for \(s,t,C\). The two choices of \(v_0\) correspond to the direct and reversing
isometries.

For any fixed multiplier and orientation, point multiplicities sum to \(n^2\) over
translations. Those below \(n\exp(-L^{3\tau})\) thus contribute \(o(n^3)\) comparisons
over~\eqref{eq:heights-6}. All motions above that threshold in both orientations together
cost \(O(n^3(1+L^{3\tau}))\) by~\eqref{eq:incidences-1} and \S\ref{sub:two-motions-1}. If
\(B_0\) bad segments remain, Cauchy--Schwarz on lengths yields
\[
  B_0^2\ll D(P)n^3(1+L^{3\tau})=o(n^4).
\]
Restoring the excluded segments proves the bad-segment assertion.

Take a base point with \(1-o(1)\) of the points good partners. The displacements to those
points use at most \(r\) long coefficients and
\[
  |A-A|\prod_{j\ \mathrm{short}}(4M_j+1)
                \le\exp(O(rL^\tau+L^\epsilon))
\]
residual offsets. Each has log size \(\le\exp(L^\gamma)\). Multiply all these
displacements by the product of their clearing integers. Its log is at most \((r+\exp(O(r
L^\tau+L^\epsilon)))\exp(L^\gamma)\). By~\eqref{eq:heights-4} all resulting log absolute
values are at most this plus \(O(L+\log(2r)+\exp(L^\gamma))\), which together is
\(\le\exp(L^\xi)\) since \(\tau+\epsilon<\xi\). Translation by the base point and this
scaling prove the height assertion under~\eqref{eq:heights-3}.

\subsection{The final progression}\label{sub:heights-4}

\begin{proof}[Proof of Proposition~\ref{thm:heights}]
Return to the sequence in the proposition. Choose \(0<\xi<\min(0.01,\rho/10)\), using
\(\epsilon=\xi/10000\). Apply Section~\ref{sec:first-doubling} with
\(\theta<\epsilon/100\). After passing to its subset the distance assumption still holds
and the degree is at most \(200W^2\) for the new size. The log doubling parameter
\(\kappa\) is at most \(L^{\epsilon/50}\) in the new notation for large \(L\).
By~\eqref{eq:addition-3}, we have a covering~\eqref{eq:heights-3} here. In fact the proper
progression used there has rank and log size excess and log covering count at most
\(O(\kappa^6\log(2+\kappa))\). Doubling its widths for the cover costs at most \(r\log 2\)
more in log size. The generators and translates belong to \(K\) since the progression is
contained in \(2(P-P)\).

Use the height assertion, losing \(o(n)\) more points. Translate an integral point to
zero, divide by a nonzero integral difference \(\alpha\), and multiply by the positive
integer \(|N_{K/\mathbb Q}(\alpha)|\). The resulting points are integral by the norm
formula. They belong to the field generated by ratios of differences to \(\alpha\), which
is conjugation stable by~\eqref{eq:incidences-10}, since this is the field of the
configuration with two points normalized. Their log absolute values at all embeddings are
\(O((d+2)(1+\exp(L^\xi)))\). Use this minimal field henceforth. The log doubling estimate
has increased by at most \(O(1)\), since subset restriction does not increase the
difference set and \(|P|\) has changed by a factor \(1-o(1)\). Relabeling sizes and taking
a fresh proper progression from~\eqref{eq:addition-3} now proves~\eqref{eq:heights-1}.
\end{proof}

\subsection{Generating the field}\label{sub:heights-5}

Let \(R=L^a,\ 0<a<0.01,\ \rho<a/100\). In~\eqref{eq:heights-1} call indices with \(M_i\ge
e^{R^{0.4}}\) wide. The first is wide because \(\log M_1\ge L^{1-2\rho}\) for large \(n\),
by properness, rank and size. The ratios \(\beta_i/\beta_1\) on wide indices generate
\(K\). Indeed write \(K_1\) for the field they generate. Freezing the offsets from \(A\)
and all other variables puts \(P\) in at most
\[
  \exp(O(L^\rho(1+R^{0.4})))
\]
cosets of \(\beta_1 K_1\). For each direct motion with at least \(\exp(L^{0.2})\) point
matches, two distinct matches have sources in a common coset and targets in a common
coset. Taking their differences gives multiplier in \(K_1\). By~\eqref{eq:incidences-10}
applied after normalizing two points, these multipliers generate \(K\).

\section{From rotations to a box}\label{sec:rotation-model}

We prove a common step for Assertions~\ref{assertion:B} and~\ref{assertion:C}. We give the
quantitative hypotheses separately so the density of the sieved pairs can be tracked when
the auxiliary parameter is very small compared to \(\log\log n\).

\subsection{Hypotheses and conclusion}\label{sub:rotation-model-1}

Let \(K\subset\mathbb C\) be a number field stable under conjugation \(\tau\), of degree
\(d=R^{o(1)}\), where \(R\to\infty,\ R\le L^{0.01},\ L=\log(2n)\). A rotation is an
element of \(K\) with \(u\tau u=1\). Use the height
\[
  h(u)=\log N_K\operatorname{den}_K(u)+
               \sum_{\sigma:K\to\mathbb C}\log^+|\sigma u|,
\]
with the denominator ideal given by the negative part of the orders, taken positively.
Thus \(h(u^{-1})=h(u)\) on rotations, and conjugation exchanges numerator and denominator.

Suppose \(P\subseteq K,\ |P|=n,\ D(P)\le n/\sqrt L\). Use \(U=P-P\),
\(\kappa=\max(1,\log(|U|/n))\), and assume
\begin{equation}\label{eq:rotation-model-1}
  \begin{gathered}
  B=\{\alpha x=\textstyle\sum_i\beta_i x_i:x\in\mathbb Z^r,\ |x_i|\le M_i\}
                   \subseteq 2U,\qquad P\subseteq A+2B,\\
  \kappa\le R^{0.005},\qquad r+|\log(|B|/n)|+\log(2|A|)\le R^{0.01}.
  \end{gathered}
\end{equation}
Here \(B\) is proper, \(M_i\) are positive integers, \(\beta_i\ne0,\ A\subseteq K\). Fix
one representation \(p=s_p+\alpha x_p,\ s_p\in A,\ |x_{p,i}|\le2M_i\) per point. For
displacements we always allow the representations induced by the two point
representations, even when more than one is used for the same displacement.

Let \(\mathcal P\subseteq P^2\) be a set of passing ordered pairs with parameter
\(0<\omega\le1,\ \omega\sqrt L\ge R^{0.4}\). For any \(X,Y\subseteq P\) of masses \(a,b\),
assume
\begin{equation}\label{eq:rotation-model-2}
  \frac{|(X\times Y)\cap\mathcal P|}{\omega n^2}
  \ \le\
  \begin{cases}
  C_0 ab &\min(a,b)\ge e^{-R^{0.32}},\\
  R^{C_0} ab &\min(a,b)\ge e^{-R^{30}},\\
  R^{C_0}(ab)^{0.95} &\text{always},
  \end{cases}
\end{equation}
with \(C_0\) fixed, using all applicable bounds. Suppose a collection of \(\gg\omega n^2\)
nonzero passing segments has been retained and assigned at most \(D(P)R^{0.04}\) colors
refining length. Apart from \(O(\omega n^3 R^{0.21})\) ordered comparisons, all
comparisons within colors have displacement ratio \(u\) satisfying
\begin{equation}\label{eq:rotation-model-3}
  h(u)\le R^2,\qquad
  (v_{\mathfrak p}(u))_{\mathfrak p\mid p,\ p\le R^J}
                            \text{ belongs to a list of size }\le e^{R^{0.1}},
     \quad J=(d+2)^{10}\lceil\log R\rceil .
\end{equation}
This list is joint across all colors and the subscripts use orders in \(K\).

\begin{proposition}[Construction of a box from rotations]\label{thm:rotation-model}
Under these hypotheses a similarity puts \(\gg n\) of the points into a box of parameter
\(R^{20}\) in a conjugation-stable subfield \(E\subseteq K\), using \(n\) in the box
volume bound. The constants in the proportion depend only on those in the counting
hypotheses. If additionally
\begin{itemize}
\item on the first range of~\eqref{eq:rotation-model-2} its left side is at least \(c_0
ab\), \(c_0>0\) fixed, and
\item at most \(O(\omega n^2 R^{-0.04})\) passing pairs are outside the retained
collection,
\end{itemize}

then the conclusion holds for all but \(O(n R^{-0.03})\) points.
\end{proposition}

\begin{proof}
The proof first uses incidence estimates to restrict to an intermediate range of heights.
Rotations in that range with a large overlap generate \(E\). In
\S\ref{sub:rotation-model-3} we construct an \(E\)-vector space from the coefficients of
the progression. It maps by evaluation to \(K\). We keep relations only up to a chosen
size so that, even on evaluation to the same element of \(K\), coefficients that are far
apart can still represent different vectors. The image in this vector space of the
progression has a useful lattice point bound.

There are two issues with putting a motion equation into this space. The offsets from
\(A-A\) have no size bound, and an equation in \(K\) need not lift through evaluation.
Section~\ref{sub:rotation-model-4} uses two distinct rotations with the same offsets to
solve both problems. Section~\ref{sub:rotation-model-5} counts the possible pairs of
rotation and source displacement. If a displacement has a nonzero projection away from the
long generators, that projection restricts the primes available in the denominator of the
rotation. If instead two long generators are independent, a denominator imposes two
congruences. Both estimates give a saving over \(n\) for the total number of pairs in
question. Section~\ref{sub:rotation-model-6} explains why this suffices even when
\(\omega\) is very small. Only one long direction over \(E\) can remain, giving the box in
\S\ref{sub:rotation-model-7}.

\subsection{Single rotations}\label{sub:rotation-model-2}

For a finite \(V\subset K\) of size \(m\), \(|V-V|\le m e^b,\ b\ge1\), suppose \(2(V-V)\)
contains a progression of length \(N\ge2\) and nonzero step. Then for any rotation \(u\),
\begin{equation}\label{eq:rotation-model-4}
  |V\cap(uV+t)|\le m\exp(C b-c\min(\log N,h(u))/d)
\end{equation}
with absolute constants. To prove it put \(A'=V-V,\ \eta=|V\cap(uV+t)|/m>0\).
By~\eqref{eq:addition-1} through the overlap, \(|V-uV|\le m e^{2b}/\eta\). Thus \(V\cup
uV\) has doubling bounded by \(4e^{2b}/\eta\) in the difference form. By Plünnecke--Ruzsa
and covering, \(2A'+uA'\) is covered by \(Q\le(e^b/\eta)^{O(1)}\) translates of \(A'\),
using translates of \(V\) for the disjointness argument. Indeed \(2A'+uA'+V\) is contained
in a fixed sum and difference of copies of \(V\cup uV\). Iterating the cover gives \(Q^j\)
translates of \(A'\) for \(\sum_{i=0}^{j-1}u^i(2A')\).

If \(\log N_K\operatorname{den}_K u\ge h(u)/2\), the absolute leading coefficient of the
primitive integer minimal polynomial is \(\ge e^{h(u)/(2d)}\), since it clears \(u\) to an
algebraic integer. The absolute constant coefficient is the same by reciprocity. Use \(T\)
consecutive choices from the progression in each summand, taking \(T\) the smaller of
\(N\) and that absolute constant coefficient. All \(T^j\) sums are distinct. Otherwise
subtract and divide by the step and the lowest nonzero power of \(u\) to get a vanishing
integer polynomial with absolute constant coefficient in \([1,T-1]\), contrary to Gauss's
lemma. In the other case some \(|\sigma u|\ge e^{h(u)/(2d)}\). Use
\(T=\min(N,\lfloor|\sigma u|\rfloor)\) consecutive choices. Again the sums are distinct
since the leading nonzero difference term at \(\sigma u\) dominates all lower terms with
coefficients of magnitude at most \(T-1\). Thus \(T^j\le Q^j|A'|\) and \(T\le Q\),
proving~\eqref{eq:rotation-model-4}, including the rounding loss.

The number of rotations of height \(\le q\) is at most \(\exp(O(d^2(q+1)))\), since the
integer denominator norm clears them into integral elements with every conjugate bounded
by \(e^{2q}\). Count the integer and the polynomials as in \S\ref{sub:first-doubling-2}.
At fixed ideal the count is at most \(\exp(O(d^2+d\log(2+q)))\), using unit bins for the
log moduli in \([-q,q]\) as there.

For a direct motion \(g(z)=uz+t\) use \(k_g\) on \(P\). For \(h(u)\le R^2\) we may omit
\(k_g<n e^{-R^4}\) at cost \(o(\omega n^3 R^{-100})\) comparisons of passing segments.
Indeed~\eqref{eq:rotation-model-2} on the domain gives \(R^{C_0}\omega n^2(k_g/n)^{1.9}\)
passing source pairs. Use \(\sum_t k_g=n^2\) for each rotation and the height count. For
\(h(u)\le R^{0.2}\) the same reasoning allows omission of \(k_g<n e^{-R^{0.21}}\). On the
rest of this small-height range, use the first line of~\eqref{eq:rotation-model-2} and sum
\(k_g^2\) by~\eqref{eq:incidences-1} over \(O(R^{0.21})\) dyadic ranges. Thus these
rotations together cost \(O(\omega n^3 R^{0.21})\).

Call a rotation significant if \(h(u)\le R^2\) and it occurs for some \(k_g\ge n
e^{-R^4}\). Let \(E\) be the field they generate over \(\mathbb Q\), stable under
conjugation by inversion. We call significant rotations of height \(>F_0=R^{0.2}\) middle
rotations.

\subsection{A module over \texorpdfstring{\(E\)}{E}}\label{sub:rotation-model-3}

Choose at most \(d\) significant rotations generating \(E\). There is a rational basis
\(v_j\) of monomials in them of degrees at most \(d^2\), including 1, by successive simple
extensions. Clear to integral elements \(\gamma_j\) by rational integers of log at most
\(d^2 R^2\), giving bounds \(2d^2 R^2\) for all log magnitudes. By the basis determinant,
the integer span of these elements has index in \(\mathcal O_E\) of log at most
\(O((d+2)^5(R^2+1))\), also a bound for \(\log|\operatorname{disc} E|\). In
\(E_\infty=E\otimes_{\mathbb Q}\mathbb R\), with conjugate values at conjugate embeddings,
every element is within \(e^{R^3}\) in each embedding of an element of \(\mathcal O_E\),
by rounding in this basis.

For each significant \(u\), the overlap at the defining motion and the triangle estimate
give \(|P-uP|\le n e^{O(R^4)}\). Along a product of at most \(d^2\) such rotations the
logarithmic Ruzsa distance is \(O(d^2 R^4)\). Therefore the union of the \(v_j P\)'s has
difference set of size \(\le n e^{O((d+2)^2 R^4)}\) by another triangle estimate. As
\(B\subset2(P-P)\), \eqref{eq:addition-2} with \(O(d)\) summands gives
\[
  \left|\sum_j v_j B\right|
             \le n e^{O((d+2)^4 R^4)} .
\]
Consequently there are \(\le n e^{R^7}\) different evaluations \(\alpha x\) for
\(x\in\mathcal O_E^r\) with \(\max_\sigma|\sigma x_i|\le e^{R^6}M_i\) for every \(i\).
Indeed each \(x_i\) in the rational basis \(\gamma_j\) has fixed common denominator given
by the lattice index and coefficients of absolute value at most \(e^{2R^6} M_i\) by
cofactors. After clearing this denominator and absorbing the integers in \(\gamma_j/v_j\),
the resulting integer boxes are covered by \(\exp(O(drR^6))\) translates of the boxes in
\(\sum_j v_j B\), within the stated bound.

For \(H>0\) let \(N_H\subset E^r\) be the \(E\)-span of integral relations
\[
  \alpha x=0,\qquad\max_\sigma|\sigma x_i|\le H M_i .
\]
Select \(e^{R^5}\le H\le e^{2R^5}\) with \(N_H=N_{H e^{2R^3}}\). At most \(r+1\)
successive trials are needed by dimension. Write
\[
  W_*=E^r/N_H,\qquad w_i=[e_i],\quad [x]=\sum_i x_i w_i,
              \qquad\Lambda=\sum_i\mathcal O_E w_i .
\]
Evaluation induces \(\varphi:W_*\to K\) by \(\varphi([x])=\alpha x\). In
\(W_*\otimes_{\mathbb Q}\mathbb R\) take the compact convex body
\[
  \mathcal K=\{[x]:x_i\in E_\infty,\ \max_\sigma|\sigma x_i|\le M_i\}.
\]
We have
\begin{equation}\label{eq:rotation-model-5}
  |\Lambda\cap\mathcal K|\le n e^{R^7}.
\end{equation}
Indeed an element of the intersection has an integral lift and a lift bounded by the
\(M_i\). Their difference lies in the extended \(N_H\), with an \(E_\infty\)-basis from
the defining short relations. Round the coefficients of this difference to \(\mathcal
O_E\) with the error above, and subtract the rounded combination from the integral lift.
This gives an integral lift with bounds \((1+r H e^{R^3})M_i\) on all embeddings. Two such
lifts having the same evaluation differ by a relation in \(N_{H e^{2R^3}}=N_H\), so
evaluation is injective on the intersection. The preceding evaluation count
proves~\eqref{eq:rotation-model-5}.

Call indices with \(M_i\ge e^{R^8}\) long. Let \(W_0\subset W_*\) be the \(E\)-span of
their images and let \(\psi:W_*\to W_*/W_0\) be projection. Some index has log width \(\ge
L^{0.9}\) by~\eqref{eq:rotation-model-1}, so \(W_0\ne0\), as its image has nonzero
evaluation. We need two consequences of the cutoff for short indices.

\begin{enumerate}
\item In a suitable basis all \(\psi(w_i)\) have a common integer denominator \(\le
e^{R^{10}}\), and cleared coordinates integral with conjugates bounded by \(e^{R^{10}}\).
Indeed the quotient is obtained on the short coordinates by factoring out the restrictions
of the defining relations to those coordinates. Extend a basis of these restrictions by
standard vectors and invert using determinants. The matrices have order at most \(r\) and
entries bounded by \(H e^{R^8}\) at all embeddings. Use the absolute rational norm of a
nonzero determinant to clear its inverse.
\item For \(\Lambda_0=\sum_{i\ \mathrm{long}}\mathcal O_E w_i\) there is a single integer
\(1\le D_0\le e^{R^{10}}\) with
\[
  D_0(\Lambda\cap W_0)\subseteq\Lambda_0.
\]
Indeed if \([x]\in W_0\) with \(x\) integral then its short coordinates are a combination
of the restricted relations in the preceding basis. Clear the coefficients using the same
determinant, and subtract the matching combination of \textbf{full} relations from \(D_0
x\). The long coordinates remain integral, irrespective of their sizes.
\end{enumerate}

\subsection{Lifting the motion equation}\label{sub:rotation-model-4}

For fixed offsets \(s,t\in A-A\), consider
\begin{equation}\label{eq:rotation-model-6}
  w=t+\alpha y=u(s+\alpha x)=uv,\qquad
         v,w\in U\setminus\{0\},
\end{equation}
with \(|x_i|,|y_i|\le4M_i\) integral, for all middle rotations
satisfying~\eqref{eq:rotation-model-3}. No passing or color restriction is used
in~\eqref{eq:rotation-model-6}. If just one rotation occurs, the number of possible
\(v\)'s is at most \(n\exp(O(R^{0.01})-c F_0/d)\) by~\eqref{eq:rotation-model-4} on \(U\),
since \(U\) has log doubling \(O(\kappa)\) by~\eqref{eq:addition-2} and the longest
progression in \(B\) suffices.

If two distinct rotations \(u_1,u_2\) occur, take one witness \(x^{(j)},y^{(j)}\) for
each. Set
\[
  c=\frac{y^{(1)}-y^{(2)}-u_1 x^{(1)}+u_2 x^{(2)}}{u_1-u_2},\qquad
  c'=u_1(c+x^{(1)})-y^{(1)} .
\]
Then \(s=\alpha c,\ t=\alpha c'\). There is a common integer \(1\le m_0\le e^{R^3}\)
putting \(c,c'\) in \(\mathcal O_E^r\) on multiplication, with the resulting entries
bounded by \(e^{R^3}M_i\) in coordinate \(i\) at every embedding. Indeed the rotations are
cleared by their denominator norms, and the inverse of their cleared nonzero difference by
its norm. The log cost before including integer parameters is \(O((d+2)^3(R^2+1))\). For
\textbf{every} solution of~\eqref{eq:rotation-model-6} with these offsets,
\begin{equation}\label{eq:rotation-model-7}
  [c'+y]=u[c+x]
\end{equation}
in \(W_*\). The equality holds upon evaluation, and clearing the relation, also clearing
\(u\), gives integral coefficients within the bounds defining \(N_H\).

\subsection{Two exceptional counts}\label{sub:rotation-model-5}

For a two-witness offset pair put \(z=\psi([c+x])\). We show that the number of distinct
pairs \(u,v\) in~\eqref{eq:rotation-model-6} for which
\begin{equation}\label{eq:rotation-model-8}
  z\ne0\quad\text{or}\quad\dim_E W_0\ge2
\end{equation}
is \(\le n\exp(-R^{0.18})\) for large \(R\). The estimates will still give this bound
after summing over all offsets and including the one-rotation case. We use \(c_1>0\) for
an absolute constant in the saving in~\eqref{eq:rotation-model-4}.

\textbf{Nonzero projection.} Let \(T\) count \(\psi([x])\) over the integer box of \(B\),
put \(m_1=|B|/T\), and set
\[
  Z=\{\alpha x:x\in\mathbb Z^r,\ |x_i|\le8M_i,\ \psi([x])=0\}.
\]
The number of values of \(z\) is at most \(O(1)^r T\) by covering the larger box by
translates. Also \(T\le e^{R^{10}}\) because only short indices matter. We have
\[
  m_1\le |Z|\le|Z-Z|\le O(1)^r m_1.
\]
For the lower bound use differences in a largest projection fiber of \(B\). For the upper
bound add to \(Z-Z\) representatives in \(B\) for all \(T\) values. These translates are
disjoint since equal evaluations in these enlarged boxes give equal classes by the short
relations. The enlarged box has size \(O(1)^r |B|\) by properness of the original one.
Also \(Z\) contains the longest progression.

Fix \(z\ne0\) and \(u\). Subtracting one solution from each other one, both differences
belong to \(Z\) by~\eqref{eq:rotation-model-7}, and the second is \(u\) times the first.
Thus by~\eqref{eq:rotation-model-4} and the bound on \(Z-Z\), the number of source
displacements for these data is at most
\begin{equation}\label{eq:rotation-model-9}
  m_1\exp(O(r+1)-c_1 h(u)/d).
\end{equation}
The denominator ideal of \(u\) in \(E\) is supported over a prescribed set of at most
\(R^{12}\) rational primes depending on \(z,s,t\). Indeed the two projections
in~\eqref{eq:rotation-model-7} have a common clearing integer by
\S\S\ref{sub:rotation-model-3}--\ref{sub:rotation-model-4}, independent of \(u,x,y\). The
cleared \(z\) has a nonzero integral coordinate with conjugates bounded by \(e^{R^{11}}\),
using the bounds on projected standard vectors and on the short widths. Indeed multiplying
that coordinate by \(u\) gives the corresponding coordinate of the other cleared
projection, which is integral. Hence the denominator ideal divides the principal ideal of
the chosen nonzero coordinate.

At \(p\le R^J\) the ideal orders in \(E\) are determined by those in \(K\), so have a
joint list of size \(\le e^{R^{0.1}}\). At the other prescribed primes, summing the
weights \((N_E\operatorname{den}_E u)^{-c_1/(8d)}\) once per denominator choice off the
small primes costs at most
\begin{equation}\label{eq:rotation-model-10}
  \prod_{p\ \mathrm{prescribed},\ p>R^J}
           (1-p^{-c_1/(8d)})^{-d}=1+o(1),
\end{equation}
by the choice of \(J\). Each full denominator determines the ideal of a rotation by
conjugation. At a fixed ideal in \(E\) the log count of rotations is \(O(d^2+d\log(2+R))\)
by \S\ref{sub:rotation-model-2}, since the corresponding height in \(E\) is at most the
height in \(K\). Use \(h(u)\ge\log N_E\operatorname{den}_E u\), keeping \(e^{-c_1
F_0/(2d)}\) in~\eqref{eq:rotation-model-9}. Sum over \(u\) by~\eqref{eq:rotation-model-10}
and over \(z\) by \(T m_1=|B|\). This gives the required saving since \(d=R^{o(1)}\), even
with the \(e^{O(R^{0.01})}\) overhead from~\eqref{eq:rotation-model-1} and offset choices.

\textbf{At least two long directions, zero projection.} Suppose \(\dim_E W_0\ge2,\ z=0\).
Both classes in~\eqref{eq:rotation-model-7} belong to \(W_0\) and become elements of
\(\Lambda_0\) on multiplication by \(m_0D_0\). At a prime ideal \(\mathfrak p\) in
\(\mathfrak b=\operatorname{den}_E u\), the source element \(m_0D_0[c+x]\) therefore
belongs locally to \(\mathfrak b\Lambda_0\), by~\eqref{eq:rotation-model-7}. For each
rational prime put
\[
  j_p=\max_{\mathfrak p\mid p}
       \left\lceil\frac{v_{\mathfrak p}(\mathfrak b)}
                      {e(\mathfrak p/p)}\right\rceil
\]
with ramification index \(e(\mathfrak p/p)\). Then \(\prod p^{j_p}\le N_E\mathfrak b\le
e^{R^2}\).

For \(p\nmid m_0 D_0,\ j_p>0\), use one maximizing \(\mathfrak p\). Two of the long
generators are independent modulo \(\mathfrak p\) \textbf{in the module} \(\Lambda_0\).
Indeed the localization is a free module of rank at least two over the discrete valuation
ring, as a finitely generated torsion-free module. Its generators span the residue vector
space, and one can choose a basis among them by taking a determinant that is a unit. Fix
the short coordinates giving zero projection. In the resulting affine expression in long
variables, the constant after multiplication by \(m_0D_0\) lies in \(\Lambda_0\), by
\S\ref{sub:rotation-model-3}. Fixing all other long variables, each of the two selected
integers is prescribed modulo \(p^{j_p}\) if possible, by reading its basis coordinate
modulo \(\mathfrak p^{v_{\mathfrak p}(\mathfrak b)}\). Indeed two possible integers have
difference of order at least that exponent and \(m_0D_0\) is a unit. The constraint
depends only on residues of all the long variables modulo \(p^{j_p}\). Thus its density
there is at most \(p^{-2j_p}\). The chosen generators can vary with \(p\). By the Chinese
remainder theorem and \(M_i\ge e^{R^8}\) on long variables, the number of possible source
displacements is at most
\begin{equation}\label{eq:rotation-model-11}
  n e^{O(r+R^{0.01})}
       \prod_{p\nmid m_0D_0}p^{-2j_p}.
\end{equation}
Indeed the entire displacement box has the indicated prefactor, and counting uniform
residues in the long intervals loses at most a factor \(2^r\).

Take the bounds~\eqref{eq:rotation-model-11} and~\eqref{eq:rotation-model-4} on \(U\) to
powers \(3/4,1/4\) respectively and multiply. Keep a factor \(e^{-c_1 F_0/(8d)}\). For
primes above \(p\mid m_0D_0\) outside \(p\le R^J\), use~\eqref{eq:rotation-model-10} with
the remaining \(e^{-c_1 h(u)/(8d)}\) since at most \(R^{12}\) primes are prescribed. At
\(p\le R^J\) use the list in~\eqref{eq:rotation-model-3}. On all other primes the number
of denominator choices with \(j_p=j\) is at most \((1+dj)^d\), and
\[
  \prod_{p>R^J}
      \left(1+\sum_{j\ge1}(1+dj)^d p^{-3j/2}\right)=O(1),
\]
since \((1+dj)^d\le (1+d)^{dj}\le p^{j/8}\) for large \(R\). The same fixed-ideal estimate
finishes this count. The claimed bound follows in both cases and for the one-rotation
cases of \S\ref{sub:rotation-model-4}.

\subsection{Returning to passing pairs}\label{sub:rotation-model-6}

The comparisons of passing segments in the exceptional cases just counted cost
\(o(n^3\omega R^{-100})\). To keep the factor \(\omega\), for each motion \(g\) with
middle rotation satisfying~\eqref{eq:rotation-model-3} partition its domain by
\[
  (s_p,\psi([x_p]),s_{gp},\psi([x_{gp}])) .
\]
There are at most \(e^{R^{11}}\) labels, since the projection ignores long parameters. On
a product of parts, the offset pair \(s,t\) of~\eqref{eq:rotation-model-6} is fixed. In a
two-witness case \(z\) is fixed too. Any two distinct points in such a product give a
comparison of the form~\eqref{eq:rotation-model-6} since both are in the motion's domain.
Thus the counts of \S\ref{sub:rotation-model-5} apply even if the color and passing
requirements are dropped on any of those products with the exceptional conditions.

For products with a part smaller than \(n e^{-R^{30}}\), use the last inequality
of~\eqref{eq:rotation-model-2}, bounding the count per product by
\[
  R^{C_0}\omega n^2 e^{-0.4 R^{30}} (k_g/n)^{1.5}.
\]
Sum over the label pairs, then over translations by the first moment and over the \(\le
e^{O(d^2(R^2+1))}\) rotations. This is negligible. On larger products use the second
inequality of~\eqref{eq:rotation-model-2}, bounding by \(R^{C_0}\omega\) times the full
product. The diagonal included costs at most \(n^2\) per rotation before that factor by
the first moment. For the rest, a pair \(u,v\) of a rotation and a source displacement in
\S\ref{sub:rotation-model-5} allows at most \(n^2\) independent choices of the first
source and first target points, determining both segments. The bound \(n e^{-R^{0.18}}\)
from that section suffices, proving the stated comparison cost.

Define \(\mathcal E\subseteq P^2\) to be empty if \(\dim_E W_0\ge2\). Otherwise take all
pairs \(p,q\) for which, for some two-witness offset pair \(s,t\) of
\S\ref{sub:rotation-model-4} with its fixed \(c\),
\begin{equation}\label{eq:rotation-model-12}
  s_p-s_q=s,\qquad
  \psi([x_p])-\psi([x_q])=-\psi([c]).
\end{equation}
This does not use the passing or color requirements. Among the retained passing segments
outside \(\mathcal E\), all same-color comparisons were counted in the preceding
estimates, in \S\ref{sub:rotation-model-2} or in the exceptions
to~\eqref{eq:rotation-model-3}. If there are \(M\) such segments, Cauchy--Schwarz on
colors gives
\[
  M^2\ll D(P)R^{0.04}\omega n^3 R^{0.21},\qquad
            \frac{M}{\omega n^2}\ll R^{-0.075}
\]
by \(\omega\sqrt L\ge R^{0.4}\). Thus \(\mathcal E\) contains \(\gg\omega n^2\) passing
pairs, and \(\dim_E W_0=1\). With the additional hypotheses of the proposition at most
\(O(\omega n^2 R^{-0.04})\) passing pairs are outside it.

Partition \(P\) just by \((s_p,\psi([x_p]))\). Each part is paired
in~\eqref{eq:rotation-model-12} with at most \(\exp(O(R^{0.01}))\) other parts in either
role, since \(s,t\) and the label in one role specify the label in the other. Products in
\(\mathcal E\) with a side smaller than \(n e^{-R^{0.32}}\) have total area
\(\le\exp(O(R^{0.01})-R^{0.32})\), by summing first over the opposite sides. For those
with a side smaller than \(n e^{-R^{30}}\) use the last bound
of~\eqref{eq:rotation-model-2} and the total label count \(\le e^{R^{11}}\), giving
\(o(\omega n^2/R)\) passing pairs. For all other products with a side below the first
threshold use the second bound of~\eqref{eq:rotation-model-2}, giving the same negligible
cost. Use the first bound on the remaining products of \(\mathcal E\), counting each just
once. Thus \(|\mathcal E|\gg n^2\).

With the additional hypotheses, let \(P_s\) be the union of the parts below the first
threshold. If its mass reaches that threshold in relative units, the lower bound on
\(P_s\times P\) shows that \(|P_s|=O(nR^{-0.04})\), using the passing count outside
\(\mathcal E\) and the negligible passing count inside it from such parts. A smaller mass
suffices as well. On products between the remaining parts outside \(\mathcal E\), sum the
lower bound on each product. Thus in this case \(|\mathcal E|\ge(1-O(R^{-0.04}))n^2\).

\subsection{The fractional ideal and radii}\label{sub:rotation-model-7}

Choose a long generator \(w_*\) of the line \(W_0\) with \(\gamma=\varphi(w_*)\ne0\).
Write
\[
  \Lambda\cap W_0=\mathfrak a w_*,\qquad
     \mathcal C=\{\lambda\in E_\infty:\lambda w_*\in\mathcal K\}.
\]
Here \(\mathfrak a\) is a fractional ideal. It contains 1 and is a submodule of a fixed
scalar multiple of \(\mathcal O_E\), as seen by using any \(E\)-linear coordinate nonzero
at \(w_*\). For each embedding let \(T_\sigma>0\) be the largest modulus of that component
on the compact set \(\mathcal C\), with equal radii at conjugate embeddings. Positivity
follows from the defining coordinate of \(w_*\). Componentwise multiplication by any
\(\lambda\) with all moduli at most one preserves \(\mathcal K\), by its construction.
Hence \(\mathcal C\) contains a product of intervals and disks of radii \(T_\sigma/d\), by
isolating one real coordinate or complex pair at a time and using convexity.

Take one embedding from each of the \(r_2\) complex conjugate pairs and all the real
embeddings. The covolume of \(\mathfrak a\) is \(2^{-r_2}\sqrt{|\operatorname{disc}
E|}N_E\mathfrak a\), by the basis determinant. Write \(\mathcal R\) for the indicated
product of intervals and disks. Averaging over translations modulo \(\mathfrak a\), the
mean number of lattice points in a translate of \(\frac12\mathcal R\) is its volume
divided by the covolume. In a translate attaining at least the mean, subtract one of these
lattice points from all the others and itself to get as many points in \(\mathcal R\).
Therefore~\eqref{eq:rotation-model-5} yields
\[
  \prod_\sigma T_\sigma
       \le n\exp(R^7+O(d\log(2d)))\sqrt{|\operatorname{disc} E|}N_E\mathfrak a .
\]

For \(p,q\) satisfying~\eqref{eq:rotation-model-12}, take \(x=x_p-x_q\). Then \([c+x]\)
belongs to \(W_0\), is in \(e^{2R^3}\mathcal K\) by \S\ref{sub:rotation-model-4}, and
becomes an element of \(\Lambda\) upon multiplication by \(m_0\le e^{R^3}\). Evaluating
gives \(z=(p-q)/\gamma\in E\), since \(\alpha c=s\), with \(m_0 z\in\mathfrak a\) and
\(|\sigma z|\le e^{2R^3}T_\sigma\) for every embedding. By the discriminant bound of
\S\ref{sub:rotation-model-3} and the volume estimate these are box parameters at most
\(R^{20}\). Fix \(q\) with at least the average number of first partners in \(\mathcal
E\). The two size conclusions of Proposition~\ref{thm:rotation-model} follow.
\end{proof}

\section{Two number field estimates}\label{sec:discriminant}

We use \(D_K=|\operatorname{disc}K|\) for the absolute discriminant of a number field and
\(N\) for absolute ideal norm in the indicated field. Here \(d=[K:\mathbb Q]\).

\subsection{An upper bound for reciprocal prime sums}\label{sub:discriminant-1}

\begin{lemma}[Reciprocal sum for prime ideals]\label{thm:discriminant}
For \(B\ge A\ge1\) with \(A\ge c(d+\log D_K)\) for a fixed \(c>0\),
\begin{equation}\label{eq:discriminant-1}
  \sum_{A<\log N\mathfrak p\le B}\frac1{N\mathfrak p}
                           \le \log(B/A)+O_c(1),
\end{equation}
where the sum is over prime ideals. In particular the error does not have a factor \(d\).
\end{lemma}

\begin{proof}
Indeed for \(1<s\le2\), the explicit formula for Dedekind zeta
functions~\cite[\S2.1.2]{kadiri} gives
\[
  -\frac{\zeta_K'}{\zeta_K}(s)
     \le \frac1{s-1}+\frac12\log D_K+O(d).
\]
The zero terms have nonpositive real contribution, and the gamma logarithmic derivatives
on the real compact intervals involved are bounded per embedding. Take \(s=1+1/V\) and use
positivity of the series to get
\[
  \sum_{\log N\mathfrak p\le V}
       \frac{\log N\mathfrak p}{N\mathfrak p}
                   \ll_c V\qquad(V\ge A).
\]
Now integrate the log derivative bound from \(1+1/B\) through \(1+1/A\), dropping powers
higher than one. For \(A<y=\log N\mathfrak p\le B\), replacing \(e^{-y/B}-e^{-y/A}\) by
one costs \(O_c(1)\) in reciprocal mass, by \(1-e^{-y/B}\le y/B\) and summation of the
other error on \([2^j A,2^{j+1} A]\) using the preceding bound. This
proves~\eqref{eq:discriminant-1}.
\end{proof}

\subsection{Counting rotations of prescribed size and partial ideal}\label{sub:discriminant-2}

Suppose \(K\) has an involution \(\tau\ne1\) with fixed field \(F\), of degree \(m=d/2\).
Put \(H=\log D_K\). Use the tower formula \(D_K=D_F^2 N_F\mathfrak d_{K/F}\) for the
relative discriminant, with every ramified prime of \(F\) dividing \(\mathfrak d_{K/F}\),
by Sutherland~\cite[Theorem~12.19 and Proposition~12.27]{sutherland}. Denote the number of
such ramified primes by \(\ell\).

\begin{lemma}[Rotations with prescribed orders]\label{thm:discriminant-2}
Prescribe the orders of rotations \(u\tau u=1\) over a set \(\mathcal S\) of rational
primes, and prescribe intervals of length \(b\ge1\) for \(\log|\sigma u|\) at every
embedding. Let
\[
  Q(u)=\prod_{\mathfrak p\ \mathrm{off}\ \mathcal S}
        (N\mathfrak p)^{\max(0,-v_{\mathfrak p}(u))}.
\]
For \(x\ge10d(H+d^2+1)\) the number of rotations with these prescriptions and \(x\le\log
Q(u)\le x+b\) is at most
\begin{equation}\label{eq:discriminant-2}
  \exp\left(x-\tfrac12(H-\log D_F)+
            O(db+d\log(2+H+d)+\ell)\right).
\end{equation}
The constant is absolute and the locations of the intervals and the order prescriptions
are arbitrary.
\end{lemma}

\begin{proof}
Write \(u=z/\tau z\), by \(z=1+u\) unless \(u=-1\), when we take a nonzero element of
trace zero. Over each split prime of \(F\) take the smaller order of \(z\) as the order of
a fractional ideal in \(F\). At an inert ideal take the whole order, and at a ramified one
the floor of half the order. This gives
\[
  (z)=\mathfrak b\,(\mathfrak a\mathcal O_K)\,\mathfrak c,
  \qquad N_K\mathfrak c=Q(u).
\]
Here \(\mathfrak a\) is that fractional ideal in \(F\), \(\mathfrak c\) consists of the
positive parts of the orders of \(u\) at split pairs off \(\mathcal S\), and \(\mathfrak
b\) consists of the prescribed positive split parts and the parities at ramified primes.
Thus \(\mathfrak b\) has at most \(2^\ell\) possibilities. The norm equality follows by
reciprocity. Multiplying \(z\) by an element of \(F^\times\) changes only \(\mathfrak a\).

For \(\rho:F\to\mathbb C\) put \(B_\rho=(|\sigma z||\sigma\tau z|)^{1/2}\) for either
extension \(\sigma\) of \(\rho\). Apply the convex body theorem to \(\mathfrak a^{-1}\) to
choose \(0\ne f\in\mathfrak a^{-1}\) satisfying
\[
  |\rho f| B_\rho\le
    4\left(\sqrt{D_F}\prod_\rho B_\rho/N_F\mathfrak a\right)^{1/m}.
\]
Indeed conjugate radii agree, and the product of the radii for \(f\) exceeds the required
covolume multiple by the ideal covolume formula in \S\ref{sub:rotation-model-7}. Replace
\(z\) by \(fz\) and \(\mathfrak a\) by \((f)\mathfrak a\). Now \(\mathfrak a\) is
integral, \(N_F\mathfrak a\le4^m\sqrt{D_F}\), and the new \(B_\rho\)'s satisfy
\[
  B_\rho\le4(D_F N_K\mathfrak b\,Q(u))^{1/d},
\]
using \(\prod_\rho B_\rho=N_F\mathfrak a\,(N_K\mathfrak b\,Q(u))^{1/2}\) on the original
tuple. There are at most \(\exp(\tfrac12\log D_F+O(d\log(2+H+d)))\) possible integral
\(\mathfrak a\). To count them take \(s=1+1/(H+d+1)\) and bound by
\((4^m\sqrt{D_F})^s\zeta_F(s)\), using \(\zeta_F(s)\le\zeta(s)^m\le(1+1/(s-1))^m\).

For fixed \(\mathfrak a,\mathfrak b\) divide
\[
  \log B_\rho - (x+\log N_K\mathfrak b)/d
\]
into unit intervals. These quantities are bounded above by \(\log 4+(\log D_F+b)/d\), with
nonnegative sum by the norm identity. This costs at most \(\exp(O(d\log(2+H+d+b)))\)
choices jointly. In a bin with a witness, each \(\log|\sigma z|\) is within \(1+b\) of the
witness value by \(\log|\sigma z|-\log|\sigma\tau z|=\log|\sigma u|\). The representatives
therefore belong to a box of conjugation-symmetric radii and to the lattice \(\mathfrak
A=\mathfrak b\,\mathfrak a\mathcal O_K\). The product of the radii divided by
\(N_K\mathfrak A\), denoted \(V\), lies between \(e^x\) and \(e^{x+O(db)}\), by using the
absolute values of the witness times \(e^{1+b}\).

Scale the lattice by these radii. Its covolume is \(2^{-r_2} e^{H/2}/V\), and distinct
points are separated by at least \(V^{-1/d}\) by the norm bound for elements of
\(\mathfrak A\). We bound their number in the scaled box by
\[
  V e^{-H/2+O(d\log(2d))}.
\]
Indeed if the points span a space of dimension less than \(d\), packing balls within that
space and using the containing ball of radius \(\sqrt d\) gives at most \((1+2\sqrt d
V^{1/d})^{d-1}\), sufficient by the lower bound on \(x\). Otherwise there are \(d\)
independent lattice vectors of length at most \(\sqrt d\), so the covering radius is at
most \(d\sqrt d\) by rounding. The nearest-lattice-point cells are disjoint up to null
boundaries, have volume the covolume, and for the points counted lie within a ball of
radius \((d+1)\sqrt d\). This proves the bound in full dimension too. Each representative
determines its rotation. Summation proves~\eqref{eq:discriminant-2}.
\end{proof}

\subsection{A weighted bound by multiplying rotations}\label{sub:discriminant-3}

Let \(R\to\infty,\ d=R^{o(1)},\ R^{0.8}\le H\le\exp(R^{0.01})\). Then \(\ell=o(H)\).
Indeed at most \(m H^{1/2}\) ramified primes can lie above \(p\le H^{1/2}\). The others
number at most \(2H/\log H\) by the relative discriminant. As \(\log D_F\le
H/2\),~\eqref{eq:discriminant-2} thus saves at least \(H/5\) in its log bound whenever
\(db=o(H)\).

\begin{lemma}[Weighted estimate for large discriminant]\label{thm:discriminant-3}
For any set of rotations satisfying the prescriptions of \S\ref{sub:discriminant-2} with
\(b=1\), suppose their denominator ideals off \(\mathcal S\) consist of at most \(b_0\le
R^{0.005}\) prime ideals of degree one over \textbf{distinct} rational primes, each to
exponent one. Suppose \(R\le\log Q(u)\le R^C\) for a fixed \(C\). Then
\begin{equation}\label{eq:discriminant-3}
  \sum_u 1/Q(u)\le e^{-R^{0.5}}.
\end{equation}
There is no upper bound needed on the prescribed part.
\end{lemma}

\begin{proof}
At fixed denominator off \(\mathcal S\) the full ideal is determined by reciprocity and
the prescriptions. There are at most \(e^{O(d^2)}\) possibilities at this ideal by the
unit-interval argument of \S\ref{sub:first-doubling-2}. Thus for a given rational prime
\(p\) off \(\mathcal S\) the reciprocal sum over denominators involving it is at most
\[
  p^{-1} e^{O(d^2)} d
     \left(1+\sum_{q\ \mathrm{prime},\ \log q\le R^C} d/q\right)^{b_0}
                               \le p^{-1}\exp(R^{0.01}) ,
\]
even by the harmonic sum over integers. Take \(b_0\) integral by rounding down.

Bin \(\log Q\) in intervals \([x,x+1)\) with integer \(x\ge R-1\). Suppose one bin has
mass \(>e^{-2R^{0.5}}\) in the reciprocal sum. Put
\[
  k=\left\lceil30d(H+d^2+1)/x\right\rceil ,
  \qquad\log k\le 2R^{0.01}.
\]
Select ordered products of \(k\) rotations in the bin, requiring that no rational prime
off \(\mathcal S\) with \(\log p>R^{0.65}\) occur twice among their denominators. After
excluding overlaps with up to \(kb_0\) such primes the available mass at each step is
still at least \(e^{-3R^{0.5}}\), by the preceding bound. This gives at least
\(\exp(k(x-3R^{0.5}))\) ordered choices.

The product's large denominator factors off \(\mathcal S\) determine their union without
cancellation, since each numerator is supported above the same rational primes as the
corresponding denominator. Assigning them to factors costs at most \(k^{k b_0}\). Allow
arbitrary additional lists of smaller prime ideals at cost \((1+d e^{R^{0.65}})^{k b_0}\).
Given those assignments each individual rotation has at most \(e^{O(d^2)}\) choices, as
above. Therefore the log number of \textbf{distinct} products is at least
\(kx-kR^{0.68}\).

The products have fixed orders on \(\mathcal S\), archimedean log intervals of length
\(k\), and \(\log Q\) in
\[
  [kx-kR^{0.67},\ kx+k].
\]
Here the maximal loss due to cancellations is bounded by the total log norm of the smaller
factors. The left endpoint meets the hypothesis of~\eqref{eq:discriminant-2}. Use that
bound with interval length \(k(1+R^{0.67})\), enlarging the archimedean intervals as
needed. We have \(dkR^{0.68}=o(H)\) by \(x\ge R-1\) and \(H\ge R^{0.8}\). Thus the log
number is at most \(kx-H/5\), a contradiction. Summing the allowed masses over the
polynomial number of bins proves~\eqref{eq:discriminant-3}.
\end{proof}

\section{Congruence sums up to nearly the size of the set}\label{sec:characters}

We will need control of aggregate congruence probabilities at large moduli. The following
proof uses differences on a shrunken progression to count clusters of characters. It
applies in the setting of~\eqref{eq:heights-1}. Write
\(K,d,P,n,L,\kappa,A,B,r,M_i,\beta_i\) as there and \(U=P-P\). Thus \(P\) and the
generators are integral and \(M_1=\max_i M_i\). Let \(H_*\ge L\) be an upper bound for log
absolute values of points at all embeddings. A nonzero difference in \(B-B\) then has log
absolute norm \(O(d(H_*+1))\) by \(B\subseteq2U\).

Let \(\lambda\to\infty,\ s\ge0,\ b\ge1\) with \(b\) integral. Use
\[
  Y=|B|\exp(-20r\lambda)>e^\lambda,\qquad
  \kappa+s+\log(2Lr)+(b+1)\log(2dH_*)=o(\lambda).
\]
Consider primes \(\mathfrak p\) of residue degree one over rational primes \(p\ge
e^\lambda\) unramified in \(K\), with \(\beta_1\) a unit at each such place. Allow
products \(\mathfrak b\) of at most \(b\) such ideals over distinct rational primes. Put
\(q_{\mathfrak b}=N\mathfrak b,\ r_{\mathfrak b}=|P\bmod\mathfrak b|\). For finite
nonempty sets of integral elements let \(c_{\mathfrak b}(V,W)\) be the probability that
independent uniform elements from them agree modulo \(\mathfrak b\), abbreviating
\(c_{\mathfrak b}(V,V)\) to \(c_{\mathfrak b}(V)\).

\begin{lemma}[Aggregate estimates for congruences]\label{thm:characters}
For \(V,W\subseteq P\) of mass at least \(e^{-s}\),
\begin{equation}\label{eq:characters-1}
  \sum_{q_{\mathfrak b}\le Y}
      |c_{\mathfrak b}(V,W)-1/q_{\mathfrak b}|
                                    \le e^{-\lambda/3}.
\end{equation}
The products admit a classification as good and bad, with
\begin{equation}\label{eq:characters-2}
  \begin{aligned}
   &\sum_{\mathfrak b\ \mathrm{bad},\ r_{\mathfrak b}\le Y}
                          c_{\mathfrak b}(P)\le e^{-\lambda/3},\\
   & q_{\mathfrak b}\le e^{5\kappa}r_{\mathfrak b},\qquad
       |U\cap\mathfrak b|\le n e^{8\kappa}/q_{\mathfrak b}
                                              \quad(\mathfrak b\ \mathrm{good}).
  \end{aligned}
\end{equation}
Estimate~\eqref{eq:characters-2} also holds separately for a family of single powers
\(\mathfrak p^{j(\mathfrak p)}\), one prescribed positive exponent per tested prime ideal.
Arbitrarily large finite collections suffice.
\end{lemma}

\begin{proof}
We classify the moduli using the image of a smaller progression. We handle the bad moduli by a divisor bound, and the good ones by a bound for a matrix of character correlations.
\subsection{Bad moduli}\label{sub:characters-1}

Let \(M=\lceil e^{2\lambda}\rceil\) and \(B_j,\ 1\le j\le3\), have the same generators as
\(B\) and widths \(\lfloor M_i/M^j\rfloor\). Thus \(|B_j|\ge |B|(3 M^j)^{-r}\), in
particular \(|B_3|\ge Y e^{10r\lambda}\). The longest width \(M_1\) is at least \(M^3\),
or the size bound on \(B\) would fail. Hence \(B_3\) contains \(\beta_1\), generating each
tested quotient additively. Indeed the product quotient has distinct prime orders in its
factors. At a single power the additive order of the unit \(\beta_1\) is \(p^{j(\mathfrak
p)}\) since the ramification index is one, and this is the full quotient size.

Every \(P\)-class has size at most \(n e^\kappa/r_{\mathfrak b}\), by subtracting one
representative from each class from the given class. Also
\[
  |2U\bmod\mathfrak b|\le e^{5\kappa} r_{\mathfrak b}
\]
by adding a largest \(P\)-class to representatives in \(2U\) and bounding \(|2U+P|\)
by~\eqref{eq:addition-2}. Call \(\mathfrak b\) good if \(B_2\) surjects onto the quotient,
and bad otherwise. This proves the first good bound of~\eqref{eq:characters-2}, and adding
\(r_{\mathfrak b}\) representatives from \(P\) to \(U\cap\mathfrak b\) gives the second
using \(|U+P|\le n e^{3\kappa}\).

For bad \(\mathfrak b\) the sum of \(M\) copies of \(B_3\bmod\mathfrak b\) lies in
\(B_2\bmod\mathfrak b\) and fails to fill the quotient. In the graph of addition by the
symmetric generating set \(B_3\bmod\mathfrak b\) take a shortest path from zero to a point
outside the sum. Translates of the generating set by vertices at steps \(0,3,6,\ldots\)
less than \(M\) are disjoint and lie within the sum. Thus
\begin{equation}\label{eq:characters-3}
  r_{\mathfrak b}^{-1}\le
      \frac{3e^{5\kappa}}{M|B_3\bmod\mathfrak b|}
                 \le \frac{3e^{5\kappa}}{M} c_{\mathfrak b}(B_3).
\end{equation}
For \(r_{\mathfrak b}\le Y\), the diagonal \(1/|B_3|\) is \(o(c_{\mathfrak b}(B_3))\)
uniformly since \(|B_3\bmod\mathfrak b|\le e^{5\kappa}Y\). Each nonzero difference in
\(B-B\) belongs to at most \((1+O(d(H_*+1)))^{b+1}=e^{o(\lambda)}\) tested moduli by the
norm bound and unique factorization of ideals. The same bound works in the single-power
family. Thus summing~\eqref{eq:characters-3} gives
\[
  \sum_{\mathfrak b\ \mathrm{bad},\ r_{\mathfrak b}\le Y}
         r_{\mathfrak b}^{-1}\le e^{-2\lambda+o(\lambda)}.
\]
This also holds with \(c_{\mathfrak b}(V,W)\) in place of \(1/r_{\mathfrak b}\), adjusting
\(o(\lambda)\) by the bound on the largest class and \(s\). This
proves~\eqref{eq:characters-2} and handles all bad terms of~\eqref{eq:characters-1} since
\(r_{\mathfrak b}\le q_{\mathfrak b}\).

\subsection{Clusters of characters}\label{sub:characters-2}

Here use good products \(\mathfrak b\) with \(1<q_{\mathfrak b}\le Y\). For \(C=B\) or
\(B_1\) the uniform measure on \(C\) gives each residue at most
\begin{equation}\label{eq:characters-4}
  (1+O(r/M))/q_{\mathfrak b} .
\end{equation}
Translate the fiber by representatives in \(B_2\) of all residues. These translates are
disjoint and lie in \(C+B_2\), of size at most \((1+O(1/M))^r |C|\) by the boxes, also on
sides of zero shrunken width. Here \(r/M=o(1)\).

Use the additive characters \(\mathcal X_{\mathfrak b}\) of the quotient nontrivial on
every prime component, pulled back to \(\mathcal O_K\). They have exact order
\(q_{\mathfrak b}\), and characters of different supports are distinct by the Chinese
remainder theorem. Write \(F_C(\chi)\) for the mean of \(\chi\) over \(C\). For
\(\chi\in\mathcal X_{\mathfrak a}\) fixed from this family, call \(\psi\in\mathcal
X_{\mathfrak b}\) close if
\[
  |F_B(\chi\bar\psi)|\ge e^{-\lambda/2}.
\]
We have
\begin{equation}\label{eq:characters-5}
  \sum_{\psi\ \mathrm{close}}1/q_{\mathfrak b}
                  \le e^{-\lambda+o(\lambda)}.
\end{equation}
Indeed for \(v\in B_1\) the symmetric difference of \(B\) and \(B+v\) has size
\(O(r/M)|B|\) by the overlap of parameter boxes. Hence \(|\chi(v)-\psi(v)|\le
e^{-3\lambda/2+o(\lambda)}\) for close \(\psi\). There is at most one per \(\mathfrak b\)
because \(B_1\) surjects, and a nontrivial character has some value at distance at least 1
from 1. A difference \(v-w\) from \(B_1-B_1\) divisible by such a \(\mathfrak b\)
therefore satisfies \(|\chi(v-w)-1|\le e^{-3\lambda/2+o(\lambda)}\). On independent
uniform \(v,w\) from \(B_1\), this last event has probability at most
\(e^{-\lambda+o(\lambda)}\) by~\eqref{eq:characters-4} for \(\mathfrak a\), since the
values are all \(q_{\mathfrak a}\)-th roots of unity with \(q_{\mathfrak a}\ge
e^\lambda\). On the other hand for each close character the probability of a nonzero
difference divisible by its modulus is at least \(1/q_{\mathfrak
b}-1/|B_1|\ge1/(2q_{\mathfrak b})\). Count each nonzero difference at most
\(e^{o(\lambda)}\) times by the divisor bound of \S\ref{sub:characters-1}. This
proves~\eqref{eq:characters-5}.

\subsection{The character matrix}\label{sub:characters-3}

Let \(\nu\) be the law of \(b_1-b_2+b_3-b_4\) for independent uniform elements of \(B\),
supported in \(8U\). On \(L^2(\nu)\) use the characters \(\chi/\sqrt{q_{\mathfrak a}}\)
from \S\ref{sub:characters-2}. Their Gram matrix has entries
\[
  |F_B(\chi\bar\psi)|^4/\sqrt{q_{\mathfrak a} q_{\mathfrak b}}.
\]
By the Schur bound with weights \(q_{\mathfrak a}^{-1/2}\), its norm is at most the
supremum over \(\chi\) of
\[
  \sum_{\mathfrak b}\frac1{q_{\mathfrak b}}
        \sum_{\psi\in\mathcal X_{\mathfrak b}}
                            |F_B(\chi\bar\psi)|^4.
\]
The close part is bounded by~\eqref{eq:characters-5}. On the rest remove a factor
\(e^{-\lambda}\) and use
\[
  \sum_{\psi\in\mathcal X_{\mathfrak b}}|F_B(\chi\bar\psi)|^2
             \le q_{\mathfrak b} c_{\mathfrak b}(B)\le 1+O(r/M).
\]
This follows by including all characters and using orthogonality, taking absolute values
on the coincident pairs. Also
\[
  \sum_{q_{\mathfrak b}\le Y}1/q_{\mathfrak b}
       \le (1+d)^b(1+\log Y)=e^{o(\lambda)}
\]
by counting choices per rational product and \(\log Y\le L+4\kappa\). The norm is
therefore at most \(e^{-\lambda+o(\lambda)}\).

For \(f=\sum z_\chi\chi/\sqrt{q_{\mathfrak a}}\),
\[
  \sum_{x\in V}|f(x)|^2
      \le \sum_{y\in P-8U}\mathbb E_{v\sim\nu}|f(y+v)|^2
      \le |P-8U|e^{-\lambda+o(\lambda)}\sum_\chi |z_\chi|^2 .
\]
Indeed each \(v\) in the support permits \(y=x-v\) for every \(x\in V\), and the
translation by \(y\) only changes coefficient phases. Since \(|P-8U|/|V|\le
e^{17\kappa+s}\) by Section~\ref{sec:addition}, taking the expectation over \(V\) and
dualizing gives
\[
  \sum_{\mathfrak a}\frac1{q_{\mathfrak a}}
      \sum_{\chi\in\mathcal X_{\mathfrak a}}|F_V(\chi)|^2
                          \le e^{-\lambda+o(\lambda)}.
\]
The same estimate holds on \(W\). Every subproduct of a good product is good. In the
character expansion of \(c_{\mathfrak b}(V,W)-1/q_{\mathfrak b}\) on good products,
collect the terms by exact nonempty support \(\mathfrak a\mid\mathfrak b\). In the sum of
absolute upper bounds each character product has coefficient at most \(\sum_{\mathfrak
b:\mathfrak a\mid\mathfrak b}1/q_{\mathfrak b}\le e^{o(\lambda)}/q_{\mathfrak a}\) by the
same reciprocal sum. Use Cauchy--Schwarz for the two means. Together with
\S\ref{sub:characters-1} this proves~\eqref{eq:characters-1}.
\end{proof}

\section{The first box}\label{sec:first-box}

\begin{proof}[Proof of Assertion~\ref{assertion:B}]
Assume \(D(P)=o(n/\sqrt L)\) along a sequence satisfying the field bound of
Assertion~\ref{assertion:A}. Fix \(0<\delta<0.01\) and use
\[
  a=\delta/100,\qquad R=L^a,\qquad \eta=a/10^5,\qquad
                   X=L^{1-\eta}.
\]
Apply Section~\ref{sec:heights} with \(0<\rho<\eta/10^4\), and relabel its output by
\(P,K,n,L,W,R,X\). Use \(d=[K:\mathbb Q]\le 200W^2,\ D_K=|\operatorname{disc} K|\),
\(\tau\) complex conjugation, \(U=P-P\), and~\eqref{eq:heights-1} with \(\alpha
x=\sum_i\beta_i x_i\). The field degree did not increase. The distance hypothesis persists
and \(K\) is nonreal since a collinear set determines at least \(n-1\) distances.

In particular~\eqref{eq:rotation-model-1} holds, and
\[
  H_*=\exp(2L^\rho),\qquad
         \log M_1\ge L^{1-2\rho},\qquad d=R^{o(1)} .
\]
All points, generators and offsets are integral, with log absolute values at all
embeddings \(\le H_*\). We have \(H_*\ge L\) eventually. We use repeatedly that
\(L^\rho\le R^{10^{-9}}\), \(W=O_a(\log R)\), and that every fixed power of \(W\) is
\(R^{o(1)}\). By \S\ref{sub:heights-5} the wide indices \(M_i\ge e^{R^{0.4}}\) have ratios
\(\beta_i/\beta_1\) generating \(K\).

\subsection{Preliminary restrictions}\label{sub:first-box-1}

We have \(\log D_K\le H_*^2\), by forming an integral rational basis of monomials of
degree at most \(d\) in the points as in \S\ref{sub:products-2} and bounding the
discriminant by its determinant. The points generate \(K\) by minimality. Let \(S_0\)
consist of the rational prime divisors of \(D_K\), of \(N_{K/\mathbb Q}(\beta_1)\), and of
the absolute norms in a normal closure of all nonzero elements
\[
  \sigma(\beta_i)\sigma'(\beta_1)-\sigma'(\beta_i)\sigma(\beta_1)
\]
for wide \(i\) and distinct embeddings \(\sigma,\sigma'\). Then
\begin{equation}\label{eq:first-box-1}
  |S_0|\le H_*^3.
\end{equation}
Indeed each log norm is \(O(d!(H_*+1))\) and there are \(\le d^2 r\) differences. At every
\(p\notin S_0\), reduce the embeddings modulo any prime of the normal closure over \(p\).
They are distinct residue maps, for example by the determinant of the matrix of an
integral basis since \(p\nmid D_K\). They exhaust the homomorphisms of \(\mathcal
O_K/p\mathcal O_K\) into \(\overline{\mathbb F}_p\) since this algebra is a product of
residue fields of total degree \(d\). The reductions of the wide ratios distinguish all
these maps by construction.

Use the displacement boxes
\[
  v=s+\alpha x,\qquad s\in A-A,\qquad |x_i|\le4M_i.
\]
Their total size is at most \(n\exp(O(L^\rho))\) by properness. A bound for exceptional
fractions on the boxes transfers to nonzero segments with factor \(\exp(O(L^\rho))\),
since each displacement occurs at most \(n\) times. The exclusions in this section may be
made whenever an offending representation occurs. They cost \(o(n^2 L^{-100})\) segments
altogether.

\begin{enumerate}
\item Over \(S_0\), freeze variables of width \(M_i<e^{R^{0.05}}\), including their
contribution in the constant. At each prime ideal subtract the minimum order of the
constant and the unfrozen coefficients. By local division as in \S\ref{sub:heights-1}, any
extra order requires fixing one variable modulo \(p\) given all others, or is impossible.
Exclude extra orders at \(p>e^{R^{0.025}}\) in \(S_0\), at a cost \(O(d H_*^3
e^{-R^{0.025}})\) in the boxes. Below this cutoff exclude extra orders at \(b_1=\lceil
R^{0.015}\rceil\) or more distinct rational primes. The cost is at most \(2(O(d\log
L))^{b_1}/b_1!\) by the same argument as \S\ref{sub:heights-1}. Indeed the prime product
has log at most \(b_1 R^{0.025}=o(R^{0.05})\), so the distribution of all unfrozen
variables modulo the product is bounded by twice uniform. The orders of any nonzero
displacement are \(O(d H_*)\) by the norm. Recording frozen variables, offsets, extra
primes and orders, with \(\le d\) ideals over each prime, gives a list of order vectors on
\(S_0\) of log size \(o(R^{0.09})\). For example the log count is at most
\[
  O(L^\rho+r(1+R^{0.05})+
           b_1(R^{0.025}+d\log(2+d H_*))).
\]
\item Outside \(S_0\) call a positive order a hit. For \(p\le e^R\) exclude hits at
\(\lceil R^{0.01}\rceil\) or more distinct rational primes. Use the same factorial bound
with this new number and just \(x_1\), since \(\beta_1\) is a unit at all these places and
\(R^{1.01}=o(\log M_1)\). Thus the log number of possible order lists through \(\log p\le
R\) is at most \(R^{1.03}\), through \(\log p\le R^{0.1}\) at most \(R^{0.13}\), and
through \(p\le R^J\) at most \(o(R^{0.09})\) for \(J=(d+2)^{10}\lceil\log R\rceil\) of
Section~\ref{sec:rotation-model}. Indeed with the respective log cutoffs \(Z\) we add at
most \(O(R^{0.01}(Z+d\log(2+d H_*)))\) in log count, and \(J\log R=R^{o(1)}\). Each list
can include the entire \(S_0\).
\item At \(p\notin S_0,\ \log p>R^{0.1}\), exclude hits at ideals of degree at least two
and simultaneous hits at two different ideals over \(p\). Fix the variables other than
\(x_1\). For each two distinct embeddings form the difference of their images of
\(v/\beta_1\), independent of \(x_1\). It is nonconstant in some wide variable by
\S\ref{sub:heights-5}. A zero difference therefore costs \(O(d^2 e^{-R^{0.4}})\) in total
over the other tuples. Otherwise all these differences cleared by the two denominators
have log absolute norms \(O(d! H_*)\) in the normal closure. Either prohibited type of hit
makes two residue maps vanish on \(v/\beta_1\), by the description
after~\eqref{eq:first-box-1}. Thus the rational prime divides one of these norms. There
are at most \(H_*^3\) candidates for the fixed tuple, each with at most \(d\) ideals, and
a hit fixes \(x_1\) modulo \(p\) if possible. In particular on the smaller range of primes
with \(\log p>R\), the area in \(P^2\) of nonzero segments having either prohibited type
is at most \(e^{-R^{0.4}/2}\), even before the other exclusions.
\end{enumerate}

Finally the archimedean log magnitudes of all nonzero displacements are bounded in
absolute value by \(O(d H_*)\) by integrality and the norm. Thus unit-interval bins at all
embeddings for the logs of ratios of displacements have log count \(O(d\log(2+d
H_*))=o(R^{0.01})\). For fixed fractional ideal the number of ratios is
\(\exp(o(R^{0.01}))\), by the bounded-unit count of \S\ref{sub:first-doubling-2}.

\subsection{Products and powers of primes of degree one}\label{sub:first-box-2}

Call the degree-one ideals over \(p\notin S_0,\ \log p>R^{0.1}\) eligible. Use
Section~\ref{sec:characters} with
\[
  b_*=\lceil d W^5\rceil,\quad \lambda=R^{0.07},\quad s=0,
           \qquad Y=|B|e^{-20r\lambda}.
\]
Then \(n e^{-R^{0.09}}<Y<n\), and the conditions hold since \((b_*+1)\log(2d
H_*)=o(\lambda)\) and \(\kappa\le L^\rho\). Use products of up to \(b_*\) eligible ideals
over distinct rational primes. Write \(q_{\mathfrak b}=N_K\mathfrak b,\ r_{\mathfrak
b}=|P\bmod\mathfrak b|\), \(c_{\mathfrak b}=c_{\mathfrak b}(P)\). In particular
\begin{equation}\label{eq:first-box-2}
  \sum_{q_{\mathfrak b}\le Y}|c_{\mathfrak b}-1/q_{\mathfrak b}|
              \le e^{-\lambda/3},\qquad
  |U\cap\mathfrak b|\le n e^{8\kappa}/q_{\mathfrak b}
               \quad\text{for good products}.
\end{equation}
Use also~\eqref{eq:characters-2} separately for the squares of eligible prime ideals.

Discard all segments divisible by a bad product or a bad such square with \(r_{\mathfrak
b}\le Y\). Discard also those divisible by a good eligible square with \(q_{\mathfrak
b}\le Y\). These exclusions cost \(o(n^2 L^{-100})\) in total, by~\eqref{eq:characters-2}
and for good squares by \(n^2 d e^{8\kappa}\sum_{p>e^{R^{0.1}}}p^{-2}\). Only a finite
family is needed by the norm bound on differences.

Suppose in a comparison of the remaining segments \(u\) has negative orders at all ideals
of a product, or order \(\le-2\) at the base prime ideal for a square. Thus the source
displacement is divisible by \(\mathfrak b\), and every difference of points in the domain
of the direct motion is too. If \(q_{\mathfrak b}>Y\), then \(r_{\mathfrak b}>Y
e^{-6\kappa}\), by the bad exclusion or the good bound of Section~\ref{sec:characters}.
Its largest class has size at most \(n e^\kappa/r_{\mathfrak b}\le e^{2R^{0.09}}\).
Consequently
\begin{equation}\label{eq:first-box-3}
  k_g\le e^{2R^{0.09}}\qquad(q_{\mathfrak b}>Y) .
\end{equation}
This also works for positive orders by inversion. Comparisons at such small multiplicities
number \(O(n^3 R^{0.09})\) overall by~\eqref{eq:incidences-1}.

We apply Section~\ref{sec:rotation-model} in two cases. A common final step in them will
be the following. Once a list of at most \(\exp(R^{1.1})\) possible rotations remains, its
members of height \(>R^2\) contribute \(o(\omega n^3 R^{-100})\) comparisons if
\(1/\omega\) is bounded by a fixed power of \(R\). Indeed~\eqref{eq:rotation-model-4} on
\(U\), with log doubling \(O(\kappa)\) and the longest progression of \(B\), gives
\[
  |U\cap u^{-1}U|\le n\exp(O(\kappa)-c R^2/d).
\]
For each source displacement at fixed \(u\), at most \(n^2\) pairs of first points are
possible. This proves the claim. The list of restrictions at \(p\le R^J\)
in~\eqref{eq:rotation-model-3} holds by \S\ref{sub:first-box-1}, taking differences of two
listed vectors.

\subsection{Large discriminant}\label{sub:first-box-3}

If \(\log D_K\ge R^{0.8}\), let all pairs pass, \(\omega=1\). Over eligible ideals at
\(p\le Y\), the expected number of hits in a uniform pair is \(O(d W)\)
by~\eqref{eq:first-box-2} and the reciprocal prime bound. Omit segments with more than
\(b_*\) hits there at cost \(o(n^2)\). Color all retained segments by length.

Include all comparisons with \(k_g\le e^{2R^{0.09}}\) in the allowed exceptions of
Section~\ref{sec:rotation-model}. On the others the denominator ideal of \(u\) off
\[
  \mathcal S=S_0\cup\{p:\log p\le R^{0.1}\}
\]
is a product of at most \(b_*\) eligible ideals over distinct rational primes to exponent
one. Indeed a prime above \(p>Y\) is ruled out by~\eqref{eq:first-box-3}. A discrepancy of
at least two is ruled out by~\eqref{eq:first-box-3} on squares or by the square
exclusions. For the other conditions use \S\ref{sub:first-box-1} and the hit bound. This
product is good with norm \(Q(u)\le Y\), by~\eqref{eq:first-box-3} and the bad product
exclusions, including the empty product as good.

For \(\log Q(u)\ge R\) group the ratios by orders at \(\mathcal S\) and unit intervals for
all archimedean log magnitudes. The number of groups is \(\le\exp(O(R^{0.13}))\) by
\S\ref{sub:first-box-1}. Now \(\log D_K\le H_*^2\le\exp(R^{0.01})\), \(b_*=R^{o(1)}\), and
\(\log Q(u)\le L=R^{1/a}\). Thus~\eqref{eq:discriminant-3} bounds the sum of \(1/Q(u)\)
over all these rotations by \(\exp(O(R^{0.13})-R^{0.5})\). By~\eqref{eq:first-box-2} there
are \(\le n e^{8\kappa}/Q(u)\) possible source displacements at each such \(u\).
Multiplying by \(n^2\) for first points shows these comparisons cost \(o(n^3 R^{-100})\).

All other rotations number at most \(\exp(R^{1.1})\). Off \(\mathcal S\) the denominator
has norm \(<e^R\) and determines all orders there by reciprocity. The number of these
denominators is \(\le e^{2R}\zeta(2)^d\) by the Euler product for \(\zeta_K(2)\). Use the
lists on \(\mathcal S\) and the fixed-ideal count in \S\ref{sub:first-box-1}. The final
step of \S\ref{sub:first-box-2} now gives the height requirement. Thus
Proposition~\ref{thm:rotation-model} applies in this case.

\subsection{Small discriminant and the passing rule}\label{sub:first-box-4}

Suppose \(\log D_K<R^{0.8}\). At \(p\notin S_0,\ R<\log p\le X\) use all unordered pairs
of distinct degree-one prime ideals exchanged by \(\tau\). Write \(m_p\) for their number.
Choose one ideal per pair for avoidance. A point pair passes if its displacement is not
divisible by any chosen ideal. Put
\[
  \mu=2\sum_p m_p/p,\qquad
  \Omega(V)=\prod_{\log p\le V}(1-1/p)^{m_p},\qquad \omega=\Omega(X).
\]
By~\eqref{eq:discriminant-1},
\begin{equation}\label{eq:first-box-4}
  \mu\le\log(X/R)+O(1),\qquad
  \omega=(1+o(1))e^{-\mu/2},\qquad
            \omega\sqrt L\gg\sqrt{RL/X}\ge R^{1/2}.
\end{equation}
Thus \(1/\omega\) is bounded by a fixed power of \(R\).

Uniformly over choices, in products of subsets of \(P\) each of mass \(\ge
e^{-R^{0.32}}\), the passing proportion is \(\omega+O_C(L^{-C})\) for every fixed \(C\).
Also, for \(J_0\) the number of hits among \textbf{both members} of all these pairs of
ideals, with hits here meaning agreement even on the diagonal, we have on \(P^2\)
\begin{equation}\label{eq:first-box-5}
  \mathbb E z^{J_0}= e^{-(1-z)\mu}+O_C(L^{-C})
                              \qquad(0\le z\le1),
\end{equation}
where \(0^0=1\).

To prove these estimates expand by the Bonferroni inequalities through consecutive even
and odd degrees near \(W^3\), both at most \(W^3+3\). For~\eqref{eq:first-box-5} thin each
hit independently with retention probability \(1-z\). In the product model with
independent probabilities \(1/p\) per ideal the error of truncation is smaller than any
fixed negative power of \(L\) by the factorial bound with sum \(O(W)\). Its exact value
for the avoidance probability is \(\omega\), and for the thinned tests the product differs
from \(e^{-(1-z)\mu}\) by \(O(d e^{-R})\).

For the distinct-rational-prime monomials use~\eqref{eq:characters-1} anew with
\(\lambda'=R^{0.5},\ s=R^{0.32},\ b=\lceil W^3\rceil+3\). Its \(Y'=|B|\exp(-20r\lambda')\)
exceeds \(\exp(bX)\) for large \(L\), and the other hypotheses are immediate from
\S\ref{sub:first-box-1}. Thus the total error on such terms is at most \(e^{-\lambda'/3}\)
since each ideal product occurs once per expansion. Terms repeating a rational prime in
the independent model have negligible total, for instance by summing over pairs of tests
at one prime at cost \(O(d^2 e^{-R})\), and bounding the remaining product of \(1+1/p\)
factors by \(\exp(O(W))\). In the actual finite set, nonzero displacements with a
repetition have area at most \(e^{-R^{0.4}/2}\) by \S\ref{sub:first-box-1}. Each
displacement has at most \(O(d H_*)\) hits by the norm. Hence their total contribution,
even on the indicated subsets, is
\[
  \le e^{2R^{0.32}-R^{0.4}/2}(1+O(d H_*))^{b+1}.
\]
On the diagonal use \(n^{-1} e^{2R^{0.32}}(1+d e^X)^{b+1}\), negligible by \(bX=o(L)\).
This proves both estimates. In particular~\eqref{eq:rotation-model-2} holds, using the
trivial upper bound for the last two lines by the polynomial bound on \(1/\omega\).

\subsection{Very large primes}\label{sub:first-box-5}

After the preliminary restrictions of \S\S\ref{sub:first-box-1}--\ref{sub:first-box-2} and
\textbf{before} choosing the avoided sides, mark a small set of nonzero segments as
follows. In each length class call comparisons incompatible if any orders differ over
\(p>Y\) outside \(S_0\). By~\eqref{eq:first-box-3} and the higher-degree exclusions, the
total count is \(O(n^3 R^{0.09})\). Take a reference in each class minimizing the number
of incompatible partners and mark those partners. The reference argument of
\S\ref{sub:spread-9} bounds the number marked by
\[
  O\!\left(\sqrt{D(P)n^3 R^{0.09}}\right)
                  =O(n^2 L^{-0.249}).
\]
The unmarked segments at each length agree in all these orders.

Choose each avoided side independently uniformly in its pair. The probability of passing
for an individual segment is at most \(2^{-J_0}\), since hitting both members of a pair
makes the probability zero. For a sufficiently small fixed \(\epsilon_1>0\), Hölder's
inequality and~\eqref{eq:first-box-5} bound the expected area of marked passing segments
by
\[
  O(L^{-0.249\epsilon_1/(1+\epsilon_1)})
      \left(e^{-(1-2^{-1-\epsilon_1})\mu}+O(L^{-100})\right)^{1/(1+\epsilon_1)}
                                       =o(\omega).
\]
Indeed \(\mu\le W+O(1)\) and the derivative at zero of \((1+t)/2-1+2^{-1-t}\) is \((1-\log
2)/2<0.249\). Fix a choice attaining this loss.

It remains to treat \(e^X<p\le Y,\ p\notin S_0\). For \(J_p\) the number of degree-one
prime ideals over \(p\) dividing a nonzero displacement, we show
\begin{equation}\label{eq:first-box-6}
  \sum_p\mathbb E[1_\mathrm{passing} J_p]
              \le\omega(\eta W+o(W)),
\end{equation}
taking uniform pairs on \(P^2\) and zero contribution from zero displacement on the left.
Set \(t_p=\log(Y/p)\). Where \(t_p<L^{0.1}\) drop the passing condition and
sum~\eqref{eq:first-box-2}, giving \(O(d L^{-0.9}+e^{-\lambda/3})=o(\omega)\). Here the
sum of rational prime reciprocals in the range is \(O(L^{-0.9})\) by \(\pi(u)\ll u/\log
u\) and partial summation, since \(\log Y\sim L\).

Else put \(V_p=\min(X,t_p/W^5)\), which exceeds \(R\) for large \(L\). Use only avoidance
tests with \(\log q\le V_p\), and form the even upper Bonferroni polynomial of degree
\(b\) the first even integer above \(W^3\). Delete monomials repeating a rational prime
and call the result \(U_p\). We justify using \(\sum U_p J_p\) on \textbf{all} pairs, now
including all agreements at zero displacement, as an upper bound in expectation up to
\(o(\omega)\).

When no avoided prime is hit more than once within these tests, this is the ordinary upper
polynomial for each \(p\). Otherwise the passing indicator is zero. In that case the only
issue is the negative part of \(U_p\). It vanishes when more than \(3b\) distinct primes
are hit within those tests, since the elementary symmetric sums of the counts of hits per
prime are then nondecreasing through degree \(b\). Indeed from a selection of \(j-1\)
primes one can adjoin at least \(3b-j+1\) new ones of weight at least one and each result
is counted \(j\) times. In all other cases the negative part is at most \((1+d)^{3b}\).
Using \S\ref{sub:first-box-1} for any repeated prime among all tests gives an error at
most
\[
  (1+d)^{3b}\big(O(d H_*)e^{-R^{0.4}/2}+d Y/n\big)
                                               =o(\omega),
\]
where the first term uses the norm for \(\sum_p J_p\) off the diagonal and the second uses
the trivial diagonal count.

Every monomial in this new sum involves distinct primes with product at most \(Y\), since
\(b V_p\le t_p\), and \(p\) is the largest. Thus every list of ideals occurs at most once,
and~\eqref{eq:first-box-2} gives total error at most \(e^{-\lambda/3}\) in replacing these
probabilities by reciprocal products. In that model, per ideal over \(p\) the resulting
value is
\[
  p^{-1}(\Omega(V_p)+O(L^{-10})).
\]
Indeed use the factorial tail for the truncated expansion of \(\prod_{\log q\le
V_p}(1-m_q/q)\) with sum \(O(W)\), and \(\sum m_q^2/q^2=O(d^2 e^{-R})\).

For \(V_p=X\), \eqref{eq:discriminant-1} gives total at most \(\omega(\log((\log
Y)/X)+O(1))+o(\omega)\le\omega(\eta W+O(1))+o(\omega)\). For the other \(p\),
apply~\eqref{eq:discriminant-1} there on the omitted interval of tests, obtaining
\[
  \Omega(V_p)\ll\omega\sqrt{XW^5/t_p}.
\]
On \(Z\le t_p<2Z\) in this range, the rational prime reciprocals sum to \(O(Z/L)\) by the
same elementary prime count since \(L^{0.1}\le t_p\le X W^5=o(L)\). Multiply by \(d\) and
the displayed bound and sum dyadically. This costs \(O(d\omega XW^5/L)=o(\omega)\),
proving~\eqref{eq:first-box-6}.

\subsection{Colors and the first box}\label{sub:first-box-6}

Keep the nonzero unmarked passing segments satisfying
\S\S\ref{sub:first-box-1}--\ref{sub:first-box-2} with at most \(10\eta W\) hits counted
in~\eqref{eq:first-box-6}. Their number is \(\gg\omega n^2\)
by~\eqref{eq:first-box-4}--\eqref{eq:first-box-6}, the passing estimate and Markov's
inequality. Over each prime in~\eqref{eq:first-box-6} there is at most one hit ideal by
\S\ref{sub:first-box-1}. The position of its unordered pair under \(\tau\) and its order
are fixed by the squared length \(v\tau v\), since all orders are nonnegative. Thus the
set of these hit rational primes is also fixed at that length, and there are at most two
allocations at each. Using also \S\ref{sub:first-box-5} for \(p>Y\), at most
\[
  D(P)2^{10\eta W}\le D(P)R^{0.04}
\]
colors suffice to specify the length and all orders off \(S_0\) for \(\log p>X\). At the
tested primes \(R<\log p\le X\) outside \(S_0\), one member of each exchanged degree-one
pair was avoided, so both orders are fixed by the length. Orders at fixed places are
determined by the length, and higher-degree hits were excluded.

Thus within a color all displacement ratios have zero order off \(S_0\) above \(\log
p>R\). By the lists of \S\ref{sub:first-box-1} and the fixed-ideal count there are at most
\(\exp(R^{1.1})\) possible ratios altogether. The final step of \S\ref{sub:first-box-2}
gives~\eqref{eq:rotation-model-3} with its allowed exceptions. This completes the
small-discriminant case of Proposition~\ref{thm:rotation-model}'s application.

In both cases a subset of size \(\gg_\delta n\) has the claimed box with parameter
\(R^{20}\) using the relabeled input size in its volume bound. Increasing by a constant
depending only on \(\delta\) accommodates the size of that subset itself. Since
\(R^{20}=L^{\delta/5}\), this fits \(L^\delta\) for the original size. The degree did not
increase at any stage. This proves Assertion~\ref{assertion:B}.
\end{proof}

\Needspace{18\baselineskip}\bigskip
\part{The sieve and the iteration}

\section{A sieve in a box}\label{sec:box-sieve}

We now begin Assertions~\ref{assertion:C} and~\ref{assertion:D}. In this section assume
only the box conditions of the overview, \(d\le(\log T)^3\), \(T\) sufficiently large, and
\(T^4\le L^{1/2}\). In applications \(T\) will usually be much smaller. Write \(\tau\) for
complex conjugation on \(K\), allowing \(\tau=1\). Fix the individual denominators. Put
\(\varepsilon_0=10^{-6}\).

\subsection{Packing and distribution of the whole lattice}\label{sub:box-sieve-1}

Write \(V=\prod_\sigma R_\sigma/N\mathfrak a\). For any translated product of intervals
and disks, of radii \(r_\sigma\) agreeing at conjugate embeddings, any coset of a
fractional ideal \(I\) contributes at most
\begin{equation}\label{eq:box-sieve-1}
  e^{O(d\log(2d))}\left(1+\prod_\sigma r_\sigma/NI\right)
\end{equation}
points. Indeed scale the radii to one. Every nonzero difference has maximum modulus at
least \((NI/\prod r_\sigma)^{1/d}\) by the norm. Use disjoint balls. Applying this for the
most frequent denominator gives
\[
  n e^{-O(dT+d\log(2d))}\le V\le ne^T.
\]

For an integral ideal \(\mathfrak b\) of norm \(Q\le n^{10\varepsilon_0}\), any coset of
\(\mathfrak a\mathfrak b\) contributes to the whole box of radii \(m R_\sigma\), \(1\le
m\le e^T\),
\begin{equation}\label{eq:box-sieve-2}
  \frac{\operatorname{vol}(\mathrm{box})}
       {Q\operatorname{covol}(\mathfrak a)}
               (1+O(n^{-1/(2d)}))
\end{equation}
points. To check the error, again scale to unit radii, putting \(V'=m^d V/Q\). The first
Euclidean minimum is at least \((V')^{-1/d}\), and the covolume is at most \(e^{T/2}/V'\)
by the ideal covolume formula of \S\ref{sub:rotation-model-7}. Minkowski's second theorem
for the Euclidean ball bounds the last minimum by \(e^{O(T+d\log(2d))}(V')^{-1/d}\).
Rounding in the sublattice generated by the independent vectors bounds the covering radius
by \(d\) times this quantity. The nearest-point cells therefore count the body up to a
boundary layer with relative volume \(O(n^{-1/(2d)})\), by dilating the product body by
one plus or minus the covering radius. This proves~\eqref{eq:box-sieve-2}. In particular
one condition on the label of \(m_z z\) at a fixed denominator modulo \(\mathfrak
a\mathfrak b\) costs at most \(ne^{T^2}/Q\) points. When all \(m_z\) are units at the
modulus, this bound also holds for a prescribed label of \(z\), summing over denominators
and using the margin in \(T^2\).

\subsection{Fourier norm}\label{sub:box-sieve-2}

Use additive characters on \(\mathfrak a/\mathfrak a\mathfrak b\), lifted to \(\mathfrak
a\). Local generators identify this quotient with \(\mathcal O_K/\mathfrak b\), compatibly
across primes, by the Chinese remainder theorem. For any family of at most
\(n^{8\varepsilon_0}\) distinct characters with moduli of norm at most
\(n^{4\varepsilon_0}\), and \(A\subseteq P\) on which \(m_z=m\), we have
\begin{equation}\label{eq:box-sieve-3}
  \sum_\chi\left|n^{-1}\sum_{z\in A}\chi(mz)\right|^2
                             \le e^{2T^2}|A|/n.
\end{equation}
The estimate also holds over arbitrary \(A\) using \(\chi(z)\) if the denominators are
units at all the moduli. It holds as an operator estimate with arbitrary complex
coefficients on the points, replacing \(|A|\) by the sum of their squared moduli.

Here is why \(\varepsilon_0\) can be fixed independently of degree. Let \(\nu\) be the
\(4d\)-fold convolution of the uniform law of lattice points of \(\mathfrak a\) in the
full box of radii \(m R_\sigma\). Each off-diagonal Gram entry of the characters in
\(L^2(\nu)\) is \(O(n^{-1/(2d)})^{4d}\) by~\eqref{eq:box-sieve-2} at the joint modulus.
Thus the Gram norm is at most 2 by row sums. For the image \(Z\) of the points of
denominator \(m\) under multiplication by \(m\), and \(F=\sum_\chi c_\chi\chi\),
\[
  \sum_{z\in Z}|F(z)|^2
   \le\sum_{v\in Z-\operatorname{supp}\nu}\mathbb E_{w\sim\nu}|F(v+w)|^2
   \le 2ne^{T^2}\sum_\chi|c_\chi|^2 .
\]
The first sum on the right includes \(v=z-w\) for every \(z,w\), and the number of
translations is bounded using~\eqref{eq:box-sieve-1} with radii \((4d+1)mR_\sigma\).
Duality gives~\eqref{eq:box-sieve-3} for this denominator. In the unit case multiplication
by \(m^{-1}\) preserves distinctness on the common quotient. Cauchy--Schwarz over \(m\)
proves the assertion with all denominators. We can tensor the operator estimate on two
independent variables.

\subsection{The polynomials}\label{sub:box-sieve-3}

Fix a sufficiently small absolute \(\theta>0\), specified below. Use any sublist of
degree-one prime ideals in
\[
  Y<\log p\le\theta L,\qquad Y\ge T^5.
\]
For two points \(x,y\), agreement at a coordinate is equality modulo \(\mathfrak
a\mathfrak p\), using the unit denominators. Partition the sublist into singletons and
pairs, pairing only ideals of the same norm. At a position \(i\), of norm \(p_i\) per
ideal, let \(0\le I_i\le1\) be a function of the one or two agreement indicators,
vanishing if there is no agreement. Write \(u_i\) for its mean in independent uniform
residue coordinates, so \(0\le u_i\le2/p_i\), and put
\[
  \Omega=\prod_i(1-u_i).
\]
For the sieve we bound \(\prod_i(1-I_i)\) above and below. This convention includes
fractional weights.

Split the log primes into blocks
\[
  2^{-j-1}\theta L<\log p\le2^{-j}\theta L,\qquad j\ge0,
\]
intersected with the list. By~\eqref{eq:discriminant-1} of \S\ref{sub:discriminant-1} the
sum of \(u_i\) per block is absolutely bounded. Let \(k_j=2(M+j)\) with \(M\) a large
absolute integer. In block \(j\) let \(U_j\) be the alternating elementary symmetric sum
through degree \(k_j\), beginning with 1, and \(E_j\) the elementary sum of degree
\(k_j+1\), both on the \(I_i\)'s. Bonferroni, applied if necessary to independent
Bernoulli events with the indicated numerical probabilities, gives
\[
  \mathcal L=\prod_j U_j-\sum_j E_j\prod_{l\ne j}U_l
        \ \le\ \prod_i(1-I_i)\ \le\ \mathcal U=\prod_j U_j.
\]
Indeed \(U_j\ge0\) and the error of the upper polynomial on a block is bounded by \(E_j\).
The independent coordinate means \(\lambda_{\mathcal B}\) of both polynomials \(\mathcal
B=\mathcal L,\mathcal U\) are in \([0.9\Omega,1.1\Omega]\). Each block product is bounded
below by an absolute positive constant and \(\mathbb E E_j\le C^{k_j+1}/(k_j+1)!\), whose
sum can be made arbitrarily small by choosing \(M\). Fix \(M\) this way and then choose
\(\theta<\varepsilon_0/10\) small enough that every monomial uses coordinates with product
of norms at most \(n^{\varepsilon_0}\), using \(2\theta
L\sum_j(k_j+1)2^{-j}\le\varepsilon_0\log n\).

In either polynomial, choose a nonconstant term of the Fourier expansion of \(I_i\) for
each position of a set \(S\). Sum all ways of choosing the other factors at their constant
coefficients \(u_i\). The absolute value of the resulting multiplier for the selected
terms is at most
\begin{equation}\label{eq:box-sieve-4}
  C^{|S|+1}\Omega.
\end{equation}
Indeed untouched blocks of types \(U_j,E_j\) have their independent means, with the errors
for the latter summable relative to the block products. In each touched block any
remaining partial sum or elementary sum is bounded by \(\prod(1+u_i)\ll1\). Dividing by
that block's product costs another constant and there are at most \(|S|\) choices of a
touched distinguished block in the subtraction. These bounds also apply to the same
polynomials on other events with means at most \(2/p_i\).

\subsection{Pair counts}\label{sub:box-sieve-4}

\begin{lemma}[Pairs in two subsets]\label{thm:box-sieve}
For \(A,B\subset P\) let \(a=|A|/n,\ b=|B|/n\). For either polynomial we have
\begin{equation}\label{eq:box-sieve-5}
  \left|n^{-2}\sum_{x\in A,y\in B}(\mathcal B(x,y)-\lambda_{\mathcal B})\right|
                            \ll \Omega e^{-Y/2}\sqrt{ab}.
\end{equation}
In particular the true count with product weight is between \(0.9\Omega ab\) and
\(1.1\Omega ab\), up to this additive error in the normalization by \(n^2\).
\end{lemma}

\begin{proof}
In fact each \(I_i\) is a linear combination with bounded coefficients of one or two
agreement indicators and possibly their product. A nonconstant Fourier coefficient on
\(x-y\) with \(r=1,2\) nonzero coordinates therefore has modulus \(\ll p_i^{-r}\). By
distinctness of the prime ideals the support in positions can be read from the character,
even above a single rational prime. By~\eqref{eq:box-sieve-4}, every nonconstant
coefficient in either polynomial has modulus \(\ll\Omega e^{-0.9Y}\). There are at most
\(n^{4\varepsilon_0}\) characters to consider, since ideals up to norm \(H\) number at
most \(H^2\zeta(2)^d\) by the Euler product, and each supports at most \(H\) characters.
Apply~\eqref{eq:box-sieve-3} on both endpoints and Cauchy--Schwarz. This
proves~\eqref{eq:box-sieve-5}.
\end{proof}

\begin{corollary}[One-sided avoidance]\label{thm:box-sieve-2}
Suppose now we avoid agreement on \textbf{one} side of each of any list of distinct
two-element orbits of \(\tau\) on these degree-one ideals. Write \(x\sim y\) for passing
and \(\omega=\prod(1-1/p_i)\) over the selected ideals. Then
\begin{equation}\label{eq:box-sieve-6}
  \omega\gg\min(1,\sqrt{Y/L}),\qquad
        n^{-2}\#\{x\in A,y\in B:x\sim y\}\ll \omega(ab)^{0.95}.
\end{equation}
\end{corollary}
\begin{proof}
The first estimate follows by counting both sides in~\eqref{eq:discriminant-1} of
\S\ref{sub:discriminant-1}, with a negligible error from squared reciprocals. Discarding
tests up through \(\log p=Y'\ge Y\) costs at most \(C(Y'/Y)^{1/2}\) in the product, by the
same argument. For \(ab>0\), take \(Y'=Y+10\log(1/(ab))\) and apply~\eqref{eq:box-sieve-5}
with the new lower end. This gives the second bound, since
\((Y'/Y)^{1/2}\ll(ab)^{-0.05}\). The zero cases are immediate.
\end{proof}

\subsection{Summing additional congruences}\label{sub:box-sieve-5}

\begin{lemma}[Additional congruences]\label{thm:box-sieve-3}
Let \(\mathcal C\) be any collection of distinct integral ideals \(\mathfrak b\) of norm
at most \(n^{\varepsilon_0}\) supported on the following prime ideals, allowing arbitrary
powers.

\begin{itemize}
\item All ideals above rational primes with \(\log p\le Y\).
\item Ideals of residue degree at least two, with no restriction on \(p\).
\end{itemize}

For these tests put \(I_{\mathfrak b}(x,y)=1_{\{m_xm_y(x-y)\in\mathfrak a\mathfrak b\}}\).
Then
\begin{equation}\label{eq:box-sieve-7}
  \sum_{\mathfrak b\in\mathcal C}
  \left| n^{-2}\sum_{x\in A,y\in B} I_{\mathfrak b}(x,y)
                     (\mathcal B(x,y)-\lambda_{\mathcal B})\right|
                        \ll \Omega e^{-Y/2}\sqrt{ab}.
\end{equation}
Thus nonnegative congruence counts can be compared to the ordinary counts with the factor
\(\lambda_{\mathcal B}\) and just one total error. The same holds for a signed sum of such
congruence indicators with coefficients bounded in modulus by one.
\end{lemma}

\begin{proof}
Fix both denominators and write \(x'=m_xx,\ y'=m_yy\). The indicator is the average of the
\(Q=N\mathfrak b\) additive characters \(\psi\) modulo \(\mathfrak a\mathfrak b\) applied
to \(m_y x'-m_x y'\). An additive character on the lattice occurring this way has an exact
conductor \(\mathfrak c\), the modulus formed by the least required exponents at each
prime in its Chinese remainder decomposition. Before multiplying by the integers, the
total multiplier of any particular \(\psi\), even in absolute values, is bounded by
\[
  \sum_{\mathfrak c\mid\mathfrak b\in\mathcal C}1/N\mathfrak b
   \ \le\ \frac{\exp(O(d\log(2Y)))}{N\mathfrak c}.
\]
This follows from the Euler product on the allowed primes, using the rational prime
reciprocal bound and convergence of \(\sum_p p^{-2}\).

After expanding \(\mathcal B-\lambda_{\mathcal B}\), each term has a nontrivial high
character \(\chi\) with coefficient \(\ll\Omega e^{-0.9Y}\) as before. On \(x'\) its
frequency is changed by \(m_x^{-1}\), so is still uniquely readable apart from the other
character, which is on disjoint prime ideals. Multiplication of \(\psi\) by \(m_y\) has
multiplicity at most \(e^{dT}\) since the lattice is free of rank \(d\) over \(\mathbb Z\)
and a character killed by \(m_y\) factors through its quotient by \(m_y\). Similarly on
\(y'\). Each resulting character has modulus of norm at most \(n^{2\varepsilon_0}\), and
there are at most \(n^{7\varepsilon_0}\) distinct characters of this type by the ideal
count in \S\ref{sub:box-sieve-4}. Now take absolute values after summing over each
endpoint, collect equal pairs \((\chi,\psi)\) using the conductor bound, and apply
Cauchy--Schwarz and~\eqref{eq:box-sieve-3} to the two endpoint sums. The multiplicities,
the Euler product, and the sum over denominators cost at most \(e^{O(T^2+d\log(2Y))}\),
absorbed by the spare margin in the high coefficient. This proves~\eqref{eq:box-sieve-7}.
\end{proof}

\subsection{Two edges with a common center}\label{sub:box-sieve-6}

\begin{lemma}[Two passing edges]\label{thm:box-sieve-4}
For the one-side avoidance relation of~\eqref{eq:box-sieve-6}, let \(Z\subseteq P,\ |Z|\ge
n/2\). Except for \(O(n^2 e^{-Y/3})\) ordered pairs \(x,y\in P\), at least \(c n\omega^2\)
points \(z\in Z\) satisfy \(x\sim z\) and \(y\sim z\), with \(c>0\) absolute.
\end{lemma}

\begin{proof}
Use the lower polynomial on the events \(z_i=x_i\) or \(z_i=y_i\) at the selected
coordinates. Its expectation on independent uniform residues of \(z\), with \(x,y\) fixed,
is at least \(0.9\prod_i(1-2/p_i)\gg\omega^2\). We compare this expectation times
\(|Z|/n\) with the sum over \(Z\) divided by \(n\).

Expand in the two differences \(x_i-z_i,y_i-z_i\). At one position of norm \(p\) the
Fourier coefficients of the event indicator are
\[
  c_p(a,b)=\frac{1_{a=0}+1_{b=0}}p-\frac1{p^2}.
\]
Use~\eqref{eq:box-sieve-4} with \(u_i=c_{p_i}(0,0)\), so its bound is \(\ll
C^{|S|+1}\omega^2\). In the difference of the two expectations, only terms with nontrivial
sum frequency survive. Their coefficients are multiplied by \(n^{-1}\sum_{z\in
Z}\chi(z)\), where \(\chi\) is given by the negative sum frequency. For a prescribed
nonzero sum at one position, the sum of \(|c_p(a,b)|^2\) is \(O(1/p^2)\). For sum zero
excluding the pair \((0,0)\) it is \(O(1/p^3)\).

Consequently the sum of squares of the coefficients of the difference on the two endpoint
variables is at most
\[
  C\omega^4\prod_i(1+C/p_i^3)
     \sum_{\chi\ne1}
       \left|n^{-1}\sum_{z\in Z}\chi(z)\right|^2
                   \prod_{i\in\operatorname{supp}\chi} C/p_i^2
                           \ll\omega^4 e^{-1.5Y}.
\]
Indeed the two endpoint frequencies determine all selected nonconstant terms. Positions
with zero sum frequency give the product, and all characters in the sum have moduli of
norm at most \(n^{\varepsilon_0}\), so~\eqref{eq:box-sieve-3} applies. Passing to the mean
square on the actual endpoints costs at most \(e^{4T^2}\) by the tensor operator bound of
\S\ref{sub:box-sieve-2}. The assertion follows by Markov's inequality.
\end{proof}

\section{Terminal count and the abundance of exchanged ideals}\label{sec:terminal}

\begin{proposition}[Quantitative form of Assertion~\ref{assertion:D}]\label{thm:terminal}
If \(P\) admits a box of parameter \(T\) and degree \(d\le(\log T)^3\), where \(T\) is
sufficiently large and \(T^{112}\le L^{1/2}\), then
\[
  D(P)\gg \frac{n}{T^{66}\sqrt L}.
\]
The implicit constant is absolute. This result does not use the reduction of arbitrary
point sets to boxes.
\end{proposition}

\begin{remark}
For example it gives \(D(P)\gg_C n/\sqrt L\) for every \(n\)-element subset of the
Gaussian integers in a disk of radius \(C\sqrt n\), with \(C\) fixed. Translate a point to
zero and take \(\mathfrak a=\mathbb Z[i]\), both radii \(2C\sqrt n\), denominators one and
\(T\) sufficiently large depending only on \(C\). The finitely many smaller sizes can be
absorbed into the implicit constant.
\end{remark}

\begin{proof}
We can assume \(D(P)\le n/\sqrt L\), since otherwise the proposition holds immediately.
Use the notation of Section~\ref{sec:box-sieve}. Set \(X=T^{100}\). In
\S\ref{sub:box-sieve-4} use the avoidance relation \(\sim\) with \(Y=X\) and one
arbitrarily chosen side from \textbf{every} pair of distinct degree-one ideals exchanged
by \(\tau\). Thus all these primes have \(X<\log p\le\theta L\). We refer to this as
passing, and keep this choice fixed. Write
\[
  \mu=2\sum_{\text{chosen sides}}1/p,\qquad
  \omega=\prod_{\text{chosen sides}}(1-1/p).
\]
We prove the stronger form of Assertion~\ref{assertion:D}
\begin{equation}\label{eq:terminal-1}
  D(P)\gg n\omega/T^{116}\gg n/(T^{66}\sqrt L),
\end{equation}
and the consequence
\begin{equation}\label{eq:terminal-2}
  \omega\le T^{170}/\sqrt L,\qquad
  \log L-341\log T\le\mu\le\log L+O(1).
\end{equation}

\subsection{Exclusions}\label{sub:terminal-1}

For a nonzero displacement \(v=x-y\) take orders relative to \(\mathfrak a\), meaning the
orders of the fractional ideal \((v)\mathfrak a^{-1}\). They are nonnegative for
\(p>e^T\). Except for \(O(\omega n^2 e^{-T})\) passing segments, we have simultaneously
\begin{equation}\label{eq:terminal-3}
  \begin{aligned}
      |\sigma v|&\ge R_\sigma e^{-T^3}\quad\text{for all embeddings},\\
      \sum_{\mathfrak p\mid p,\ \log p\le X}
        v_{\mathfrak p}((m_xm_y v)\mathfrak a^{-1})\log N\mathfrak p
                           &\le T^{105}.
  \end{aligned}
\end{equation}
For the first assertion partition the interval or disk at \(\sigma\) by a grid of mesh
\(R_\sigma e^{-T^3}\). Its cells have mass at most \(e^{O(dT+d\log(2d))-T^3}\) in \(P\),
by~\eqref{eq:box-sieve-1} of \S\ref{sub:box-sieve-1} applied after separating
denominators, shrinking both radii in a nonreal pair. Only boundedly many cells neighbor
any one at the distance in question. Sum~\eqref{eq:box-sieve-5} of \S\ref{sub:box-sieve-4}
over neighboring pairs. There are at most \(d e^{O(T^3)}\) terms so even the sum of the
errors is negligible.

If the second assertion fails, the integral ideal in~\eqref{eq:terminal-3} has a divisor
\(\mathfrak b\) on the indicated support of log norm between \(T^{105}\) and
\(T^{105}+dX\), by taking a partial product of prime factors. For each such divisor the
ordinary fraction of pairs meeting the congruence \(I_{\mathfrak b}=1\) of
\S\ref{sub:box-sieve-5} is at most \(e^{2T^2}/N\mathfrak b\). Indeed fix \(x,m_y\), and
apply~\eqref{eq:box-sieve-2} of \S\ref{sub:box-sieve-1} on \(m_y y\), with at most
\(e^{dT}\) labels because of multiplication by \(m_x\). On that support
\[
  \sum_{\mathfrak b} (N\mathfrak b)^{-1+1/X}
   \le\prod_{p\le e^X}(1-p^{-1+1/X})^{-d}
   \le e^{O(d\log X)}
\]
by the rational prime reciprocal bound, since \(p^{1/X}\le e\) and \(1/X<1/4\). Thus the
sum of the ordinary fractions saves \(e^{-T^5}\) against \(e^{2T^2+O(d\log X)}\).
Use~\eqref{eq:box-sieve-7} of \S\ref{sub:box-sieve-5} on the high upper polynomial to get
the asserted saving with the factor \(\omega\).

Also discard segments having positive relative order at any prime of residue degree at
least two with \(\log p>X\) and \(\log N\mathfrak p\le\theta L\). Their ordinary fraction
is \(O(e^{2T^2}d e^{-X})\) by the same single congruence estimate and \(N\mathfrak p\ge
p^2\). The total cost for passing segments is \(O(\omega n^2 e^{-X/3})\) by the same
aggregate estimate.

\subsection{Coloring lengths}\label{sub:terminal-2}

The cleared ideal in~\eqref{eq:terminal-3} has log norm at most \(L+O(dT+d)\), by the box
condition. Consequently there are at most \(2/\theta\) prime factors, counted with
multiplicity, of \textbf{log ideal norm} greater than \(\theta L\). These all have \(\log
p>X\) since \(dX<\theta L\). At fixed squared length \(v\tau v\), the sum of relative
orders on any exchanged pair is fixed, and each individual order on a fixed prime is
fixed. This follows by considering
\[
  (v\tau v)(\mathfrak a\,\tau\mathfrak a)^{-1}.
\]
The large-norm orders are nonnegative, so at fixed length the number of possible
allocations at these primes is at most \(2^{2/\theta}\), using \(h+1\le2^h\) at each
exchanged pair of sum \(h\). Color surviving passing segments by length and these
allocations. Within a color, every relative order above \(\log p>X\) is now fixed. Indeed
at smaller ideal norms in this range we have excluded all higher-degree hits, and the
chosen side at each exchanged degree-one pair has order zero.

Across all comparisons of two segments within a color, the number of distinct multipliers
\(u=v'/v\) is at most \(\exp(T^{108})\). To see this, the part of \((u)\) above \(\log
p>X\) is trivial, and the remaining part is determined by two ideals of norm at most
\(\exp(T^{105})\) and four denominators. This costs \(\exp(O(T^{105}+d))\) by the ideal
count of \S\ref{sub:box-sieve-4}. For each fixed ideal \((u)\), all \(\log|\sigma u|\) are
bounded in absolute value by \(T^3+\log 2\). Bin these logarithms at unit scale. Within
any one bin the ratios to one representative are units with all conjugates bounded by
\(e\). Their monic characteristic polynomials have integer coefficients bounded by
\((1+e)^d\), giving at most \(e^{O(d^2)}\) choices including the roots. This proves the
multiplier bound.

\subsection{The comparison count}\label{sub:terminal-3}

The remaining passing segments number \(\gg \omega n^2\) by \S\ref{sub:box-sieve-4} and
the exclusions, allowing deletion of the diagonal. By Cauchy--Schwarz within colors the
comparison count is at least \(c\omega^2 n^4/D(P)\).

For a direct motion \(g\) with multiplier on the list and \(k_g<n\exp(-T^{110})\), the
comparisons it contributes are bounded by the number of passing pairs in its domain.
By~\eqref{eq:box-sieve-6} of \S\ref{sub:box-sieve-4} this is
\[
  O\left(\omega n^2(k_g/n)^{1.9}\right)
          \ll \omega n k_g\,e^{-0.9T^{110}}.
\]
At each multiplier \(\sum_t k_g=n^2\). Hence the total of this part is \(o(\omega n^3)\).
For larger \(k_g\), drop all tests through \(\log p\le T^{112}\).
By~\eqref{eq:box-sieve-5}--\eqref{eq:box-sieve-6} and the product estimate in
\S\ref{sub:box-sieve-4} this gives at most \(C T^6\omega k_g^2\) passing pairs in the
domain, since the new error is negligible. Summing by~\eqref{eq:incidences-1} of
\S\ref{sub:incidences-1} gives \(O(\omega n^3 T^{116})\). Comparing with the lower bound
proves~\eqref{eq:terminal-1}, including its second inequality by~\eqref{eq:box-sieve-6} of
\S\ref{sub:box-sieve-4}. This implies Assertion~\ref{assertion:D} for large \(T\) whenever
\(T\le L^{\delta_0}\) with \(\delta_0\le 1/224\). If \(D(P)>n/\sqrt L\),
Assertion~\ref{assertion:D} already holds.

Since \(D(P)\le n/\sqrt L\), we have the asserted upper bound on \(\omega\) with room to
spare. Also \(\log\omega=-\mu/2+O(d e^{-X})\), and the upper bound on \(\mu\) follows
from~\eqref{eq:discriminant-1} of \S\ref{sub:discriminant-1} on both sides of the pairs.
This proves~\eqref{eq:terminal-2}.
\end{proof}

\section{Comparisons on unions of rectangles}\label{sec:rectangles}

\begin{proposition}[Comparison bound on rectangles]\label{thm:rectangles}
Assume the box hypotheses of Proposition~\ref{thm:terminal} and \(D(P)\le n/\sqrt L\). Set
\begin{equation}\label{eq:rectangles-1}
  H=T^{10},\qquad S=T^G,\qquad G=10^8,
             \qquad S\le L^{0.001}.
\end{equation}
Let \(\mathcal F\) consist of the nonzero segments in a union of at most \(\exp(T^{200})\)
disjoint rectangles \(A_i\times B_i\subseteq P^2\), with \(|\mathcal F|\ge n^2
S^{-0.02}\). Then the number of ordered equal-length comparisons within \(\mathcal F\) is
greater than \(n^3 L S^{-0.60}\). This is precisely the rectangle bound of
\S\ref{sub:local-1} for these parameters.
\end{proposition}

\begin{proof}
The parameter inequalities, and other fixed power restrictions below, are met by choosing
\(\delta_0>0\) sufficiently small. We may suppose \(K\not\subset\mathbb R\), since \(n\)
collinear points give at least \(n-1\) distances.

We use both orientations of motions from Section~\ref{sec:two-motions}. Consider the two
possible motions carrying one segment of a comparison to the other. At a prime pair hit on
just one side per segment, exactly one motion must change the allocation of orders
relative to its input. This will split the product of the two segment weights into a
weight on each motion. To sum these weights we fix one motion and sieve in its domain to
control the other weight. We then exchange the roles of the two motions. The sieve works
because each domain has its own box. The error terms require separate estimates when that
box is sparse or the domain is small.

\subsection{Weights}\label{sub:rectangles-1}

Set \(Y=T^{1000}\), and take the exchanged degree-one pairs of Section~\ref{sec:terminal}
with \(Y<\log p\le\theta L\). Denote this list by \(\mathcal P\), indexing by pairs even
when the norms agree. Put \(\mu_*=2\sum_{i\in\mathcal P}1/p_i\). By~\eqref{eq:terminal-2}
and~\eqref{eq:discriminant-1} of \S\ref{sub:discriminant-1}
\begin{equation}\label{eq:rectangles-2}
  \log L-1300\log T\le\mu_*\le\log L+O(1).
\end{equation}
For a segment \(xy\) call an index hit if at least one of the two residues agrees, and
double if both agree. These refer to the two degree-one ideals, using \(\mathfrak a\) as
in Section~\ref{sec:box-sieve}. The set of hits is determined by length, by the sum of the
relative orders. Write \(J\) for its cardinality. Use
\[
  \alpha=0.495,\qquad
  w(x,y)=2^{-J}1_{\{\text{no double},\,J\ge\alpha\mu_*\}}\,
                   1_{\{|P\cap\operatorname{line}(x,y)|\le L^{0.17}\}} .
\]
The weight is zero on the diagonal.

Write \(\rho=|\mathcal F|/n^2\ge S^{-0.02}\). Then
\begin{equation}\label{eq:rectangles-3}
  \sum_{\mathcal F} w(x,y)\gg \rho n^2 e^{-\mu_*/2}.
\end{equation}
Before the lower cutoff on \(J\) and the line condition, the weight is the product over
pairs of \(1-\tfrac12(1_X+1_Z)\), where \(X,Z\) are the two agreements at a pair. This
vanishes on the diagonal since the list is nonempty. By \S\ref{sub:box-sieve-4} the main
term is comparable to \(\rho n^2 e^{-\mu_*/2}\), using \(\sum_{i\in\mathcal P}p_i^{-2}=O(d
e^{-Y})\) and at most \(n\) diagonal pairs. For \(J<\alpha\mu_*\) the weight to subtract
is bounded by
\[
  e^{h\alpha\mu_*}\prod_{\mathcal P}
     (1-\lambda 1_X)(1-\lambda 1_Z),
      \qquad h=0.005,\quad\lambda=1-e^{-h}/2 .
\]
Apply the upper bound in \S\ref{sub:box-sieve-4}. Since \(\lambda-h\alpha>1/2\) this is
negligible in total. In both applications the errors from~\eqref{eq:box-sieve-5} sum to a
negligible fraction of the respective main bounds, even with the rectangle count.

By the Szemerédi--Trotter calculation in \S\ref{sub:spread-5}, at most \(O(n^2
L^{-0.17})\) segments are on the excluded lines. Here the upper bound on points on one
line is \(n/\sqrt L+1\). Each remaining weight before the line cutoff is at most
\(e^{-\alpha(\log 2)\mu_*}\). Thus the cost of the cutoff relative to the right side
of~\eqref{eq:rectangles-3} is
\[
  \ll \rho^{-1} L^{-0.17+1/2-\alpha\log 2}=o(1)
\]
by~\eqref{eq:rectangles-1} and~\eqref{eq:rectangles-2}. This
proves~\eqref{eq:rectangles-3}.

\subsection{Two orientations at a prime}\label{sub:rectangles-2}

For either motion \(f\) matching two distinct points, write \(f(x)=u x^\mathrm{in}+t\),
where \(x^\mathrm{in}=x\) for direct and \(x^\mathrm{in}=\tau x\) for reversing motions.
Then \(u,t\in K,\ u\tau u=1\). Use \(\mathfrak a_\mathrm{in}=\mathfrak a\) or
\(\tau\mathfrak a\), respectively. Set
\[
  \mathfrak j=(u)\mathfrak a_\mathrm{in}\mathfrak a^{-1}
                =(\tau\mathfrak b)/\mathfrak b
\]
where \(\mathfrak b\) is the denominator ideal, given by the negative part of its orders.
This expression follows from \(\mathfrak j\,\tau\mathfrak j=\mathcal O_K\). Mark an index
for \(f\) if either ideal in it divides \(\mathfrak b\), i.e. the two relative multiplier
orders there are nonzero. Put
\[
  B(f)=\#\{\text{marked indices}\},\qquad
  b(f)=\sum_{\text{marked }i}1/p_i,\qquad
  z=1/4,\qquad Z_f=z^{B(f)} .
\]

A comparison has direct and reversing motions \(g,h\). If both segments have positive
weight, their product weight is
\begin{equation}\label{eq:rectangles-4}
  Z_g Z_h.
\end{equation}
Indeed at each index the source relative orders are a pair \((a,b)\) of nonnegative
integers. The target pair is the source pair plus the orders of \(\mathfrak j_g\), or the
interchanged source pair plus the orders of \(\mathfrak j_h\). If there is no hit then
both motions are unmarked. At a hit with no doubles on either segment, both pairs are
permutations of \((j,0)\) for the same \(j>0\), so exactly one motion is marked. This also
shows that, for arbitrary comparisons with motion \(f\) in one orientation and \(f'\) in
the other, an exact single agreement on the source at an \textbf{unmarked} index for \(f\)
forces a mark for \(f'\). Hence, for any sublist of such unmarked indices,
\begin{equation}\label{eq:rectangles-5}
  Z_{f'}\ \le\
        \prod_{\text{sublist}}(1-\tfrac34 1_{\{\text{exactly one agreement}\}}).
\end{equation}
There is no cutoff on the number or type of hits for~\eqref{eq:rectangles-5}.

\subsection{The domain box}\label{sub:rectangles-3}

Write \(k=k_f\ge2\), and take \(R_{\mathrm{in},\sigma}=R_\sigma\) or
\(R_{\sigma\circ\tau}\), respectively. Define
\begin{equation}\label{eq:rectangles-6}
  \begin{aligned}
         I&=\mathfrak a_\mathrm{in}\cap u^{-1}\mathfrak a
                   =\mathfrak a_\mathrm{in}\mathfrak b,\qquad
         r_\sigma=\min(R_{\mathrm{in},\sigma},R_\sigma/|\sigma u|),\\
         A(u)&=\sum_\sigma\log^+\left(|\sigma u|R_{\mathrm{in},\sigma}/R_\sigma\right),
        \qquad
         M(u)=\prod_\sigma r_\sigma/NI
                =V\,e^{-A(u)}/N\mathfrak b,\qquad V=\prod_\sigma R_\sigma/N\mathfrak a.
  \end{aligned}
\end{equation}
Here \(\log^+x=\max(\log x,0)\). The equality of ideals follows by comparing orders. Fix
one matched point \(x_0\). The \(k\) input points \(x^\mathrm{in}-x_0^\mathrm{in}\) lie in
the box of radii \(2r_\sigma\), since their images after multiplication by \(u\) are the
target differences. Each belongs to \(I\) after multiplication by the product of the four
denominators at \(x,x_0,fx,fx_0\), at most \(e^{4T}\). In particular
\begin{equation}\label{eq:rectangles-7}
  M(u)\ge e^{-O(dT)},\qquad k\le e^{O(T^2)} M(u).
\end{equation}
The first inequality follows from the product norm on a nonzero difference and the second
by~\eqref{eq:box-sieve-1} of \S\ref{sub:box-sieve-1} summing over denominators.

Set \(s_f=\log^+(M(u)/k)\), \(T_f=10(T+s_f)\). The input points just described meet the
box conditions of the overview at parameter \(T_f\) and size \(k\), since \(2^d M(u)\le k
e^{T_f}\). At unmarked pairs the ideal \(I\) locally agrees with \(\mathfrak
a_\mathrm{in}\). Thus the source agreements on these pairs are exactly the agreements in
this box, up to interchanging the two coordinates in the reversing case. This use of the
box only concerns the label calculation and the count of points.

\subsection{Applying the sieve inside the domain}\label{sub:rectangles-4}

Write \(C_f\) for the number of comparisons in \(\mathcal F\) having motion \(f\) of the
indicated orientation, and \(D_f\) for the sum of \(Z_{f'}\) on those comparisons. Put
\[
  q_f=\left(\frac L{\log(2k)}\right)^{3/4},\qquad
  E_f=(1+s_f/T^{100})^8 e^{2b(f)} .
\]
We claim
\begin{equation}\label{eq:rectangles-8}
  D_f\ll e^{-3\mu_*/4} q_f E_f (C_f+e^{-Y/3}k^2).
\end{equation}

Use~\eqref{eq:rectangles-5} for unmarked indices with
\[
  Y_f=(T^{100}+s_f)^{10}<\log p\le\theta\log(2k).
\]
Write \(\mu_f\) for the reciprocal sum counting both sides of that list. By
\S\ref{sub:discriminant-1}, removing the lower and upper ends and all marks gives
\[
  \mu_*-\mu_f\le
      \log(Y_f/Y)+\log(L/\log(2k))+2b(f)+O(1).
\]
For the upper end use lower limit \(\max(Y,\theta\log(2k))\) on the log norms, so the
hypothesis of \S\ref{sub:discriminant-1} holds even for small \(k\). Counting the removed
ranges separately also covers overlapping ends. Consequently \(e^{-3\mu_f/4}\ll
e^{-3\mu_*/4}q_f E_f\). If \(Y_f\ge\theta\log(2k)\),~\eqref{eq:rectangles-8} follows from
\(D_f\le C_f\).

Otherwise \(T_f^8\le\log(2k)\) and \(Y_f\ge T_f^5\) for large \(T\). Apply
\S\ref{sub:box-sieve-4} at parameter \(T_f\) in the domain box. For the product
in~\eqref{eq:rectangles-5}, the independent probability of the subtracted event, including
the factor \(3/4\), is \((3/4)(2/p-2/p^2)\). Hence \(\Omega\ll e^{-3\mu_f/4}\). For each
ordered rectangle pair \(i,j\) use the subsets of the domain given by
\[
  x\in A_i,\ fx\in A_j,\qquad y\in B_i,\ fy\in B_j
\]
in the translated input coordinates. Their product sizes sum to at most \(C_f+k\), since
both ordered segments determine their rectangle indices uniquely, including on the
diagonal. The \(k\) term and the errors in~\eqref{eq:box-sieve-5} of
\S\ref{sub:box-sieve-4} after summing over at most \(e^{2T^{200}}\) pairs cost \(O(k^2
e^{-Y/3})\) inside the bound with the factor \(\Omega\), since \(\theta\log(2k)>Y\). This
proves~\eqref{eq:rectangles-8}.

\subsection{Controlling exceptional domains}\label{sub:rectangles-5}

Call \(f\) exceptional if \(s_f>T^{10}\) or \(b(f)>1\). Otherwise \(E_f\ll1\). For either
orientation, and \(a=1\) or \(a=z\), we have
\begin{equation}\label{eq:rectangles-9}
  \sum_{f\ \mathrm{exceptional},\ k_f\ge2}
      k_f^2 a^{B(f)} E_f^5
         \ll n^3 L\, e^{-(1-a)\mu_*} e^{-T^4}.
\end{equation}
We include the weight \(a^{B(f)}\) to retain its saving even when \(T\) grows arbitrarily
slowly compared with \(L\).

For a fixed multiplier \(u\), sum over translations, using \(\sum_t k_f=n^2\).
By~\eqref{eq:rectangles-7} we always have
\[
  k_f(1+s_f/T^{100})^{40}\le e^{O(T^2)}M(u),
\]
and for \(s_f>T^{10}\) we can insert \(e^{-T^{10}/2}\) on the right since
\(k_f=M(u)e^{-s_f}\). For \(b(f)>1\) use \(1\le b(f)\). Both \(B(f)\) and \(b(f)\) depend
only on \(\mathfrak b\). So by~\eqref{eq:rectangles-6} the left side
of~\eqref{eq:rectangles-9} is at most
\begin{equation}\label{eq:rectangles-10}
  n^3 e^{O(T^2)}
      \sum_u\frac{e^{-A(u)}}{N\mathfrak b}
          a^{B(f)} e^{10b(f)}(e^{-T^{10}/2}+b(f)),
\end{equation}
where \(u\) need only range over multipliers admitting two matches. In particular \(\log
N\mathfrak b\le 2L\) by~\eqref{eq:rectangles-6}--\eqref{eq:rectangles-7}.

For each \(\mathfrak b\), the ideal \((u)\) is fixed by \S\ref{sub:rectangles-2}. Also the
sum of the logarithms in~\eqref{eq:rectangles-6} before taking positive parts is zero. At
\(j\le A(u)<j+1\) every such logarithm is bounded in absolute value by \(j+1\). At most
\((2j+4)^d\) unit-width bins suffice, each with \(e^{O(d^2)}\) elements by the unit
argument in \S\ref{sub:terminal-2}. Thus \(\sum_u e^{-A(u)}\le e^{O(d^2+d\log(2d))}\) at
each \(\mathfrak b\), regardless of the radii.

The denominator ideals contain at most one member of each exchanged pair. For the upper
bound enlarge to all integral ideals supported on primes of norm \(\le e^{2L}\), counting
\textbf{each} tested ideal dividing the denominator once in \(B\), and with weight \(1/p\)
in \(b\). This agrees with the original functions on actual denominator ideals. The sum
with factors \((N\mathfrak b)^{-1}a^B e^{10b}\) is bounded by
\begin{equation}\label{eq:rectangles-11}
  \prod_{\log N\mathfrak p\le2L}
        \left(1+\frac{a_{\mathfrak p}}{N\mathfrak p-1}\right)
        \ll e^{O(T^2)} L e^{-(1-a)\mu_*},
\end{equation}
where \(a_{\mathfrak p}=a e^{10/p}\) on both sides of the tests and 1 elsewhere. Indeed
\(\sum_{\log N\mathfrak p\le2L}1/N\mathfrak p\le\log L+O(T^2)\) by
\S\ref{sub:discriminant-1} above log norm \(T^2\) and the rational prime bound below it.
The squared reciprocals sum to \(O(d)\), and the change of the first-order sum on the
tested primes is \(-(1-a)\mu_*+O(d e^{-Y})\). An extra factor \(b\) in this sum costs at
most \(C\sum_{\mathcal P}p_i^{-2}\ll d e^{-Y}\) times the product, by designating the
contributing prime ideal. Substituting these bounds in~\eqref{eq:rectangles-10}
proves~\eqref{eq:rectangles-9}.

\subsection{Summing in the two orientations}\label{sub:rectangles-6}

Let \(C_{\mathcal F}=n^3 L\eta\) be the total number of comparisons in the family.
By~\eqref{eq:incidences-1} of \S\ref{sub:incidences-1} and \S\ref{sub:two-motions-1}, for
either orientation,
\[
  \sum_{k_f\ge2} k_f^2 q_f^{5/4}\ll n^3 L.
\]
Indeed on the dyadic interval at \(2^j,\ j\ge1\), use \(O(n^3)(L/j)^{15/16}\) and sum to
\(O(L)\) intervals. Since \(C_f\le k_f^2\) and \(\sum C_f=C_{\mathcal F}\), Hölder gives
\[
  \sum_f q_f C_f\ll n^3 L\eta^{1/5}.
\]
On the exceptional set we also have \(\sum q_f k_f^2 E_f\ll n^3 L e^{-T^4/5}\) by Hölder
with~\eqref{eq:rectangles-9} at \(a=1\). Thus~\eqref{eq:rectangles-8} summed over \(f\)
proves, in either orientation of the motion \(g\),
\begin{equation}\label{eq:rectangles-12}
  \sum_{\mathcal F\ \mathrm{comparisons}} Z_g
               \ll n^3 L e^{-3\mu_*/4}(\eta^{1/5}+e^{-T^3}),
\end{equation}
by taking \(f\) in the other orientation. This also applies to the whole square \(P^2\),
then with \(\eta=O(1)\).

Next fix the orientation of \(g\) and restrict to \(k_g\ge n^{1/10}\), so \(q_g=O(1)\).
By~\eqref{eq:rectangles-4}, the sum of products of segment weights over these comparisons
is at most \(\sum_{k_g\ge n^{1/10}} Z_g D_g\). Use~\eqref{eq:rectangles-8} again. On the
nonexceptional set the main sum \(\sum Z_g C_g\) is bounded by~\eqref{eq:rectangles-12}.
For the error, \(\sum_{k_g\ge2} Z_g k_g^2\ll n^3 L e^{-3\mu_*/4}\) by the whole-square
version of~\eqref{eq:rectangles-12}, since \(k_g^2\le 2k_g(k_g-1)\). The exceptional set
costs \(O(n^3 L e^{-3\mu_*/4}e^{-T^4})\) inside these sums, even retaining \(E_g\),
by~\eqref{eq:rectangles-9} at \(a=z\). It follows that the product weight of comparisons
with at least one motion of either orientation of multiplicity \(\ge n^{1/10}\) is
\begin{equation}\label{eq:rectangles-13}
  \ll n^3 L e^{-3\mu_*/2}(\eta^{1/5}+e^{-T^3}).
\end{equation}

\subsection{Both multiplicities small}\label{sub:rectangles-7}

For the remaining comparisons with positive product weight, we bound their number before
weighting. Divide physical coordinates by \(R_\mathrm{id}\) to put the points in the unit
disk. At \(1/\sqrt n\le u\le1\), a disk of radius \(u\) contains at most
\[
  e^{O(dT+d\log(2d))}(1+n u^2)
\]
points by~\eqref{eq:box-sieve-1} of \S\ref{sub:box-sieve-1} applied with the two conjugate
physical radii reduced by \(u\), summing over denominators. This
gives~\eqref{eq:two-motions-6} of \S\ref{sub:two-motions-5} with its scale \(\sqrt n\) and
\(F=e^{T^2}+L^{100}\). Use~\eqref{eq:two-motions-7} with \(K=n^{1/10}\), \(B=L^{0.17}\).
We have \(F^{3000}\le K\le\sqrt n F^{50}\) and \(K\le n F^{200}/K\). Since \(\log F\ll
L^{0.17}\), these comparisons number \(O(n^3 L^{0.17})\). By the cutoff on \(J\) the total
product weight is
\[
  \ll n^3 L^{0.17}e^{-2\alpha(\log 2)\mu_*}
              \ll n^3 L e^{-3\mu_*/2} L^{-0.015},
\]
using~\eqref{eq:rectangles-2} and \(0.17+1.5-2\alpha\log 2<0.985\).

By Cauchy--Schwarz on length classes, the square of~\eqref{eq:rectangles-3} is bounded by
\(D(P)\) times the sum of products over comparisons. Combining
with~\eqref{eq:rectangles-13} and \(D(P)\le n/\sqrt L\) gives
\[
  \rho^2\ll\sqrt L e^{-\mu_*/2}
               (\eta^{1/5}+e^{-T^3}+L^{-0.015}).
\]
The prefactor is at most \(T^{650}\le S^{0.001}\)
by~\eqref{eq:rectangles-1}--\eqref{eq:rectangles-2}, while \(\rho^2\ge S^{-0.04}\). Hence
\(\eta>S^{-0.60}\) for large \(T\), proving the rectangle bound.
\end{proof}

\section{Degree inside a box}\label{sec:box-degree}

\begin{proposition}[Degree bound in the box]\label{thm:box-degree}
Under the assumptions of Sections~\ref{sec:terminal} and~\ref{sec:rectangles}, we have
\begin{equation}\label{eq:box-degree-1}
  d\ll\log T.
\end{equation}
\end{proposition}
\begin{proof}
We stress that this bounds the degree of the given box field. Suppose to the contrary that
\(d/\log T\to\infty\) on a sequence.

\subsection{A law with small entropy cost}\label{sub:box-degree-1}

By Section~\ref{sec:rectangles} with the whole square, at least \(n^3 L T^{-0.60G}\)
comparisons are available. Restrict to the middle range of \S\ref{sub:incidences-2} at
cost \(O(n^3 L^{0.15})\). We can also require (on both segments) \(|\sigma(x-y)|\ge
e^{-T^3}R_\sigma\) for every embedding. Indeed for each embedding consider the cells in
\S\ref{sub:terminal-1} together with their boundedly many neighbors. Each such enlarged
cell has mass \(\lambda\le\exp(-T^3+O(T^2))\), and the sum of the masses is bounded.
Within a cell the vector of segment counts by length has \(\ell^2\) norm
\(O((n\lambda)^{3/2}\sqrt L)\) by Guth--Katz. Sum by the triangle inequality to gain a
factor \(O(e^{-T^3/3})\) relative to \(n^{3/2}\sqrt L\). By Cauchy--Schwarz against the
whole length count, and summing over embeddings, the exclusions are negligible. The
uniform law on the remaining comparisons now satisfies~\eqref{eq:incidences-4} of
\S\ref{sub:incidences-2} with \(A=O(\log T)\).

\subsection{Grid entropy}\label{sub:box-degree-2}

Take the Minkowski point map, dividing each coordinate by its radius and using one complex
coordinate per ordinary conjugate pair. Group the embeddings into the three types of
orbits in \S\ref{sub:degree-1}. This gives \(r\ge d/4\) real reciprocal pairs, compact
blocks and complex reciprocal pairs in total. These actions are exact, without any changes
mixing embeddings. Our restriction on segments bounds all \(|\log|\sigma u||\) by
\(2T^3\). Thus the paired tangent has exactly the form in \S\ref{sub:degree-3}, with
determinants at least \(e^{-T^4}\). This holds for every occurring motion, with its full
set of matches.

Put \(V_1=T^{40}\). For every grid of side \(e^{-V_1}\) in these real coordinates, the
maximum mass of a point cell is at most
\[
  \exp(-d V_1+O(T^2)).
\]
Indeed~\eqref{eq:box-sieve-1} of \S\ref{sub:box-sieve-1} on each cleared denominator gives
at most \(e^{O(d\log(2d))}(1+n e^{-d V_1+O(dT+T)})\) points, with \(dV_1=o(L)\).
By~\eqref{eq:incidences-5} of \S\ref{sub:incidences-2} and data processing, the pair of
matches' first endpoints \((x,x')\) in this grid has entropy at least \(2dV_1-O(T^2+\log
T)\), using the maximum cell mass for two independent uniform points and the relative
entropy bound.

Choose \(J\in[T^{12},2T^{12}]\) a multiple of \(\log2\), and a direction label \(V_0\) as
in \S\ref{sub:degree-7} of entropy \(O(rJ)\). Use nested grids from side one with log side
decrements \(2J\), ending at the last side at least \(e^{-V_1}\). By the preceding cell
bound, allowing the last incomplete step at cost \(O(dJ)\), the sum of the conditional
deficits from \(4dJ\) as in~\eqref{eq:graphs-2} is \(O(T^2+dJ+d\log(2d))\). This subtracts
the initial entropy and the direction label cost just once by the chain rule. Dividing by
the number of steps gives \(o(1)\). By averaging a common shift as in
\S\ref{sub:degree-7}, choose a step with \(o(1)\) deficit and boundary probability at most
\(e^{-J/4}\). Rescale by the reciprocal geometric mean of the sides, giving point norms
\(\le e^{2V_1}\).

Take \(Q=T,\ V=T^{41}\le L^{0.08}\) in Section~\ref{sec:graphs}. The paired affine graphs
have no earlier-block terms and all the other hypotheses hold, including \(A+\log
V=o(r)\). Proposition~\ref{thm:graphs} gives a contradiction,
proving~\eqref{eq:box-degree-1}. In particular \(d\le(\log T)^{3/2}\) for large \(T\).
\end{proof}

\section{The difference set inside a box}\label{sec:box-differences}

\begin{proposition}[Additive growth in the box]\label{thm:box-differences}
Keep the assumptions of Section~\ref{sec:rectangles}. For every sufficiently small fixed
\(\xi>0\), after deleting \(O_\xi(n/(\log T)^{12})\) points, the remaining set \(V_1\) has
\begin{equation}\label{eq:box-differences-1}
  |V_1-V_1|\le n\exp(T^\xi).
\end{equation}
\end{proposition}
\begin{proof}
All fixed exponents below, even if very large, are chosen before requiring \(T\)
sufficiently large. Keep \(S,H,G\) from~\eqref{eq:rectangles-1}, \(X=T^{100}\), and the
passing relation of Section~\ref{sec:terminal}. Use
\[
  \gamma=\xi/(100G),\qquad \epsilon=\gamma/10.
\]
The rectangle bound of \S\ref{sub:local-1} is available by Section~\ref{sec:rectangles},
including all its other parameter conditions.

\subsection{Primes up to \texorpdfstring{\(S^A\)}{S to the power A}}\label{sub:box-differences-1}

Take \(b\) large with \(b\gamma/3>C+10\) for \(C\) of Section~\ref{sec:large-classes}, and
then \(A\) sufficiently large in that section. Partition the places over \(S^\epsilon\le
p\le S^A\) into at most \(d\) lists, each using at most one place per prime. Here \(f\log
p\le d A\log S\le\sqrt H\). Apply Proposition~\ref{thm:small-classes} to each list, with
its own sufficiently large fixed moment order \(b_1\) satisfying \(b_1\gamma/3>D+10\) for
the constant \(D\) there. Omit the union of the exceptional point sets, of mass
\(O_\xi(S^{-c_\xi})\) for some \(c_\xi>0\). This costs \(O_\xi(\omega n^2 S^{-c'_\xi})\)
passing pairs, by~\eqref{eq:box-sieve-5} of \S\ref{sub:box-sieve-4}.

Apply~\eqref{eq:small-classes-6} of \S\ref{sub:small-classes-5} also on passing pairs at
these primes, with an additional factor \(O(\omega)\) in its bound. Indeed use its
expansion over \(b_1\) primes and one coordinate each. Intersect each corresponding label
rectangle with the passing relation using~\eqref{eq:box-sieve-5} of
\S\ref{sub:box-sieve-4}. The total number of rectangles is at most
\(S^{O_{b_1}(A+1)}\exp(O_{b_1}(\sqrt H))\) per list, absorbed by the error \(e^{-X/2}\).
One may include the diagonal in the ordinary upper counts, since the single-class upper
bound of \S\ref{sub:small-classes-5} applies also to these counts.

Consequently except for \(O_\xi(\omega n^2/(\log T)^{14})\) passing pairs, on each list at
most \(S^{\gamma/3}\) good positions have an agreement with both points integral, by the
moment calculation there. Allow also the \(2b_0\) outlier positions and at most
\(S^{3\eta}\) places set aside per list as in Section~\ref{sec:small-classes}, with
\(3\eta<\epsilon\). Include all \(p<S^\epsilon\) as exceptional, giving \(O_\xi(d
S^{\gamma/3})\) exceptional positions in all. Elsewhere both normalized difference orders
are zero, so returning to the box orders uses fixed shifts. On the segments
satisfying~\eqref{eq:terminal-3} the individual box orders here have \(O(T^{106})\)
possible values, since clearing the denominators shifts any order by at most \(2dT/\log
2\). Choosing the exceptional positions among at most \(d S^A\) places and their values
therefore costs
\begin{equation}\label{eq:box-differences-2}
  O_\xi(d S^{\gamma/3}\log T)
\end{equation}
in log list size, even before fixing the length.

\subsection{Larger primes up to logarithmic size \texorpdfstring{\(X\)}{X}}\label{sub:box-differences-2}

Apply Proposition~\ref{thm:large-classes} in the box range at all places with \(S^A<p\le
e^X\). The place count and residue field sizes are bounded by \(d e^X\) and \(e^{dX}\),
both \(\le e^{H^{12}}\), and \(X=H^{10}\le S\). The subset \(U\) given by
Sections~\ref{sec:normalization} and~\ref{sec:large-classes} omits \(O(n S^{-0.0003})\)
points. Passing pairs missing it may again be discarded using~\eqref{eq:box-sieve-5} of
\S\ref{sub:box-sieve-4}. On \(U\) take the ordinary double-agreement and \(b\)-th moment
estimates at the start of Section~\ref{sec:large-orders}, using the moment in each
interval of that section.

We verify their transfer to passing pairs, with factor \(O(\omega)\). Split each interval
into the pieces below and above log prime \(T^5\), applying the moment separately.

\begin{itemize}
\item Up through \(\log p\le T^5\), the agreements are unions of rectangles by grouping
according to common residue labels. Across the choices in the moment expansion there are
at most \(\exp(O_b(d T^5))\) rectangles, also sufficient for all double agreements. Thus
use~\eqref{eq:box-sieve-5} of \S\ref{sub:box-sieve-4} as in \S\ref{sub:box-differences-1}.
\item For \(T^5<\log p\le X\), at a given place the first residue in the normalization of
Section~\ref{sec:normalization} agrees on two points exactly when their ordinary box
residues agree there, for the first coordinate. For the second coordinate use the
conjugate ideal. Indeed natural coordinates are integral after division by a local
generator of \(\mathfrak a\) or \(\tau\mathfrak a\). No natural class can contain \(U\),
by~\eqref{eq:box-sieve-2} of \S\ref{sub:box-sieve-1}, since its mass is at most
\(e^{T^2}/p\). Thus the minimum order of differences in \(U\) is zero. The same holds for
each normalized coordinate by Section~\ref{sec:normalization}, so the relative scaling is
a unit. The individual denominators are units at \(p\).
\end{itemize}

Therefore each term using \(b\) distinct rational primes corresponds to an ideal
congruence \(I_{\mathfrak b}\) of \S\ref{sub:box-sieve-5}, of norm at most \(e^{bdX}\). A
double agreement at a single place uses the product of the two corresponding distinct
ideals, or one ideal if they coincide. The same congruence is counted at most \(2^b\)
times for an unordered prime list, since a specified ideal determines the place up to
conjugation. Thus~\eqref{eq:box-sieve-7} of \S\ref{sub:box-sieve-5} on \(U^2\) applies
with the high upper polynomial and bounded multiplicity. This proves the transfer, again
allowing diagonal terms in the ordinary upper bounds.

In particular the total count of double agreements on passing pairs is \(O(\omega n^2
S^{-100}d\log T)\), and in each piece the moment is \(O_b(\omega n^2 S^C(O(d\log T))^b)\).
Here and in the preceding arguments we enlarge implicit constants to include the
negligible aggregate errors. Since there are \(O(\log S)\) intervals, omit \(O_\xi(\omega
n^2/(\log T)^{14})\) further passing pairs to have no doubles and at most \(S^{\gamma/3}\)
hit rational primes per piece, by the choice of \(b\).

For each fixed squared length the normalized hit places are known, as explained in
Section~\ref{sec:large-orders}. On our retained segments there are at most \(O(d
S^{\gamma/3}\log T)\) such places. Each gives at most two allocations of the normalized
orders. Returning to the box orders uses only fixed shifts. This costs at
most~\eqref{eq:box-differences-2} in log list size.

\subsection{Two uses of common neighbors}\label{sub:box-differences-3}

Use all exclusions of Section~\ref{sec:terminal}. Above \(\log p>X\) the number of
allocations per length is \(O(1)\), and for any fixed vector of box orders the number of
displacements is \(\exp(O(d^2+d\log T))\) by the unit-bin argument in
\S\ref{sub:terminal-2} applied to their ratios. In view of~\eqref{eq:box-differences-2},
all but \(O_\xi(\omega n^2/(\log T)^{14})\) passing pairs have displacements in a set
\(\mathcal D\) with
\[
  |\mathcal D|\le D(P)\exp(T^{\xi/10})
                             \le n\omega\exp(T^{\xi/10}).
\]
Here we used~\eqref{eq:box-sieve-6} of \S\ref{sub:box-sieve-4} with \(Y=X\) and \(D(P)\le
n/\sqrt L\). We can count a passing diagonal pair as exceptional.

All but \(O(ne^{-X})\) points have passing degree at most \(C n\omega\) for an absolute
\(C\), by~\eqref{eq:box-sieve-5} of \S\ref{sub:box-sieve-4} applied between the excessive
set and \(P\). Let \(Z\) consist of those of bounded degree in this sense. By
\S\ref{sub:box-sieve-6}, outside \(O(n^2 e^{-X/3})\) ordered pairs at least \(c
n\omega^2\) centers in \(Z\) give two passing edges. Triples with at least one discarded
edge number \(O_\xi(n^3\omega^2/(\log T)^{14})\) by the degree bound on \(Z\). Thus except
on \(O_\xi(n^2/(\log T)^{14})\) pairs, there are at least \((c/2)n\omega^2\)
representations
\[
  x-y=(x-z)-(y-z),\qquad x-z,y-z\in\mathcal D
\]
by distinct ordered pairs of elements. The set \(\mathcal D_1\) of differences this well
represented has size \(O(|\mathcal D|^2/(n\omega^2))\le n\exp(3T^{\xi/10})\).

Delete points for which more than \(n/4\) partners fail \(x-y\in\mathcal D_1\), at cost
\(O_\xi(n/(\log T)^{14})\) points. Each pair remaining has at least \(n/2\) common
partners in \(P\), giving as many distinct ordered representations of its difference by
two elements of \(\mathcal D_1\). Thus the whole difference set has size at most
\(2|\mathcal D_1|^2/n\). This proves~\eqref{eq:box-differences-1}.
\end{proof}

\section{Orders on a progression in the given box}\label{sec:box-orders}

We prepare to prove Assertion~\ref{assertion:C} using
Proposition~\ref{thm:rotation-model}. Assume the hypotheses of Assertion~\ref{assertion:C}
and put
\[
  a=10^{-4},\qquad \nu=a/10^5,\qquad 0<\xi<\nu/10^6
\]
with \(\xi\) fixed. Apply Sections~\ref{sec:rectangles}--\ref{sec:box-differences}.
Replace \(P\) by the subset given by~\eqref{eq:box-differences-1} and relabel \(n,L\).
From now through Section~\ref{sec:improvement} replace the old parameter
\(T_\mathrm{old}\) by \(T=2T_\mathrm{old}\). The box conditions still hold, including the
volume bound, and
\[
  D(P)\le n/\sqrt L,\qquad d\le(\log T)^{3/2},\qquad
      R=T^a,\quad X=T^{100},\qquad T^{120}\le L^{1/2}.
\]
Use the original box field \(K\) with the coordinates given in the box. Take minimal
denominators \(m_z\), which divide all allowed denominators since the integers carrying
\(z\) into \(\mathfrak a\) form a subgroup of \(\mathbb Z\). Use
Section~\ref{sec:terminal} afresh with this \(T\), calling its relation and product high
passing and \(\omega\), respectively. The following additional exclusions among high
passing pairs cost \(O_C(\omega n^2 T^{-C})\) for every fixed \(C\), with the same
exclusions for all \(C\).

\subsection{The long variables}\label{sub:box-orders-1}

Apply~\eqref{eq:addition-3} of \S\ref{sub:addition-1} using~\eqref{eq:box-differences-1}.
We have all the data of~\eqref{eq:rotation-model-1} in \S\ref{sub:rotation-model-1} with
the offsets \(A\subseteq P,\ U=P-P\), and
\begin{equation}\label{eq:box-orders-1}
  r+|\log(|B|/n)|+\log(2|A|)+\kappa
                              \le T^{\nu/100}.
\end{equation}
Fix one representation per point as there. Thus every displacement is given by an offset
in \(A-A\) and the map \(\alpha x=\sum_i\beta_i x_i\) on integers \(|x_i|\le4M_i\). All
such displacement parameters together number at most \(n\exp(O(T^{\nu/100}))\)
by~\eqref{eq:box-orders-1} and properness of \(B\). Counting parameter tuples with a given
property and multiplying by at most \(n\) pairs per displacement thus bounds the number of
pairs with this property in their chosen difference parameters.

Take \(I=\{i:\log M_i\ge T^{110}\}\). Each generator lies in \(2U\), so there is one
integer \(m_0\ge1\), \(\log m_0\le4rT\), with \(m_0\beta_i\in\mathfrak a\) for all
generators, by using four point denominators for each. Then
\begin{equation}\label{eq:box-orders-2}
  \Lambda=\sum_{i\in I}\mathbb Z m_0\beta_i,\qquad
                  [\mathfrak a:\Lambda]\le e^{T^{113}} .
\end{equation}
Indeed the proper progression on \(I\) has at least \(n\exp(-T^{111})\) points
by~\eqref{eq:box-orders-1}. Multiply them by \(m_0\) and rescale the Minkowski coordinates
by dividing by \(4m_0 R_\sigma\). They are in a ball of radius \(\sqrt d\) by
\(B\subseteq2U\), separated by at least \((n e^T(4m_0)^d)^{-1/d}\) by the norm. In any
subspace of dimension \(\le d-1\) this gives at most
\[
  n^{1-1/d}\exp(O(drT+d\log(2d)))
\]
points by packing, impossible. Thus the scaled lattice \(\Lambda\) has \(d\) independent
vectors of length at most \(\sqrt d\), so covering radius at most \(d\sqrt d\) by
rounding. Its nearest-lattice-point cells at the indicated points fit in a ball of radius
\((d+1)\sqrt d\), giving scaled covolume at most \(n^{-1}\exp(T^{111}+O(d\log(2d)))\). The
scaled covolume of \(\mathfrak a\) is at least \(n^{-1}\exp(-O(drT+d))\) by the box
conditions and \S\ref{sub:rotation-model-7}. This proves~\eqref{eq:box-orders-2}.

Let \(S_0\) consist of the primes with \(\log p\le X\) dividing the index
in~\eqref{eq:box-orders-2}, the discriminant, \(m_0\), or an offset denominator \(m_s,\
s\in A\). It contains all primes dividing the \(m_z\), since \(m_z\mid m_0 m_{s_z}\). We
have
\begin{equation}\label{eq:box-orders-3}
  |S_0|\le \exp(R^{0.01})
\end{equation}
by~\eqref{eq:box-orders-1}--\eqref{eq:box-orders-2}. At \(p\notin S_0,\ \log p\le X\),
reduction of the integer variables on \(I\) maps surjectively onto \(\mathfrak
a/p^2\mathfrak a\), since~\eqref{eq:box-orders-2} has index prime to \(p\) and \(m_0\) is
a unit. Hence for products of these rational primes with log product \(\le T^{105}\),
using each at most twice, any given congruences on the corresponding quotients cost at
most twice the uniform fraction on the displacement parameters, even fixing the offset and
variables off \(I\). Indeed the Chinese remainder theorem gives joint surjectivity and the
multiplicative error from the widths is bounded by \((1+O(e^{T^{105}-T^{110}}))^r\). We
use this estimate also on further quotients by prime ideals or their squares.

\subsection{Orders above \texorpdfstring{\(S_0\)}{S0}}\label{sub:box-orders-2}

Use the exclusions of \S\ref{sub:terminal-1}, so all relative orders at primes with \(\log
p\le X\) have absolute value \(O(T^{106})\). In the displacement expression freeze the
offset and all variables of width \(M_i<e^{R^{0.05}}\). At each prime ideal above \(S_0\),
take the minimum order among the constant and remaining coefficients of this affine form,
ignoring zeros. By~\eqref{eq:box-orders-2} there are nonzero remaining coefficients. An
order strictly above the minimum either is impossible or requires one residue-field
equation with a nonzero coefficient after dividing out the minimum. With the other
variables fixed, this allows at most one value modulo \(p\) of the corresponding integer
variable.

For \(p>e^{R^{0.025}}\) in \(S_0\), the ordinary fraction of pairs with any such extra
order is at most
\[
  O(d)|S_0|\exp(O(T^{\nu/100})-R^{0.025})
\]
by the widths and~\eqref{eq:box-orders-1}. For the smaller \(p\) in \(S_0\) the ordinary
fraction with extra orders at \(b=\lceil R^{0.015}\rceil\) or more distinct rational
primes is bounded by the sum of the intersection bounds
\begin{equation}\label{eq:box-orders-4}
  \exp(O(T^{\nu/100}))
              \frac{2(O(d\log T))^b}{b!}.
\end{equation}
Indeed \(b R^{0.025}=o(R^{0.05})\) so the relevant integer variables are jointly uniform
up to a factor of two modulo the product used. Each equation costs at most \(1/p\) and
there are at most \(d\) places per prime.

For transfer to high passing pairs, fix the offset and frozen variables of \textbf{each
endpoint}, determining the frozen displacement parameters. There are at most
\(\exp(O(R^{0.05}T^{\nu/100}))\) choices. Every intersection being counted within such
data is a congruence on the difference of the two vectors of remaining variables, with one
additive map and prescribed value, or is empty. The pair set is therefore a disjoint union
of products between matching label classes in a partial bijection.
In~\eqref{eq:box-sieve-5} of \S\ref{sub:box-sieve-4} the sum of \(\sqrt{ab}\) over these
matched classes is at most one by Cauchy--Schwarz. The total number of congruences
considered before the endpoint choices is at most \((1+d|S_0|)^{b+1}\). The error
\(e^{-X/2}\) absorbs both counts, and the main terms use the ordinary bounds just proved.
By~\eqref{eq:box-orders-3} and the factorial in~\eqref{eq:box-orders-4}, the resulting
exclusions cost \(O_C(\omega n^2 T^{-C})\) for every fixed \(C\).

On the remainder, the frozen data and fewer than \(b\) exceptional rational primes
together with the orders above them determine all the relative orders over \(S_0\). Indeed
at other positions use the computed minimum minus the order of \(\mathfrak a\). The full
log list size is at most
\begin{equation}\label{eq:box-orders-5}
  O\left(R^{0.05} T^{\nu/100}+b(R^{0.01}+d\log T)\right)=o(R^{0.09}).
\end{equation}

\subsection{Orders outside \texorpdfstring{\(S_0\)}{S0}}\label{sub:box-orders-3}

At all \(p\notin S_0,\ \log p\le X\) the relative orders are nonnegative. Discard segments
with positive orders at \(b'=\lceil T^{\nu/16}\rceil\) or more distinct such rational
primes. The ordinary cost is bounded by~\eqref{eq:box-orders-4} with \(b'\) in place of
\(b\), by the long variable estimate of \S\ref{sub:box-orders-1} on the product of the
selected primes, using one ideal above each. Each term is a congruence \(I_{\mathfrak b}\)
of \S\ref{sub:box-sieve-5} of norm at most \(e^{d b' X}\le e^{T^{105}}\), since the
denominators are units there. These ideals are distinct as the unordered selections vary,
so~\eqref{eq:box-sieve-7} of \S\ref{sub:box-sieve-5} with the high upper polynomial
transfers the estimate with the required errors. We have \(b'\le R^{0.005}\) for large
\(T\).

Combining with~\eqref{eq:box-orders-5}, the log sizes of the joint lists of all relative
orders on \(S_0\) and up to the following respective bounds are
\begin{equation}\label{eq:box-orders-6}
  \begin{array}{c|c}
       p\le R^J,\quad J=(d+2)^{10}\lceil\log R\rceil & o(R^{0.09})\\
       \log p\le R^{0.1} & \le R^{0.13}\\
       \log p\le R & \le R^{1.03}.
  \end{array}
\end{equation}
Indeed choose up to \(b'\) prime names and at most \(d\) values of size \(O(T^{106})\) per
prime, noting \(J=R^{o(1)}\).

At \(p\notin S_0,\ R^{0.1}<\log p\le X\), discard every positive order at a prime ideal of
degree at least two, every joint positive order at two different degree-one ideals above
the same \(p\), and every order at least two at a degree-one ideal. The uniform fraction
for each event in the parameter calculation is at most \(1/p^2\), including the square of
an ideal by surjectivity modulo \(p^2\). Thus the total ordinary fraction is \(\ll
d^2\exp(O(T^{\nu/100})-R^{0.1})\). Again the required transfer follows
from~\eqref{eq:box-sieve-7} of \S\ref{sub:box-sieve-5} using the individual ideals,
products or squares, of norm at most \(e^{2dX}\). This proves the additional exclusions.
Each surviving displacement has at most one positive order above each such \(p\),
necessarily one at an ideal of degree one.

\section{Improving the box}\label{sec:improvement}

\begin{proof}[Proof of Assertion~\ref{assertion:C}]
Continue with the relabeled set of Section~\ref{sec:box-orders}. We apply the stronger
conclusion of Proposition~\ref{thm:rotation-model}. Use the high passing condition and
retain the nonzero passing segments after the exclusions from Sections~\ref{sec:terminal}
and~\ref{sec:box-orders}. Color by length and the large-norm allocations of
\S\ref{sub:terminal-2}. This uses \(O(D(P))\) colors and there are at most
\(\exp(T^{108})\) possible displacement ratios across all comparisons within colors. We
will use an additional passing condition in the case of smaller discriminant.

\subsection{A criterion for discarding rotations}\label{sub:improvement-1}

Write \(\omega_*\) for the eventual product, which will satisfy \(\omega_*\gg\omega
T^{-50}\). If a set \(\mathcal U\) of the indicated ratios satisfies
\begin{equation}\label{eq:improvement-1}
  \sum_{u\in\mathcal U}|U\cap u^{-1}U|
                          \le n e^{-R^{0.15}},
\end{equation}
then its comparisons of high passing segments cost \(o(\omega_* n^3 R^{-100})\).

Indeed, for \(k_g\ge n\exp(-T^{110})\), at most \(O(T^6\omega k_g^2)\) passing ordered
pairs occur in the domain by \S\ref{sub:terminal-3}. For fixed multiplier \(u\), summing
\(k_g^2\) over translations costs at most \(n^2|U\cap u^{-1}U|\) by choosing the first
point match and the displacement, allowing zero. For smaller \(k_g\) the estimate in
\S\ref{sub:terminal-3} summed using the number of possible multipliers gives \(O(\omega
n^3\exp(T^{108}-0.9T^{110}))\). These two bounds prove the assertion.

In particular, once a list of \(\le\exp(R^{1.1})\) ratios has been obtained, those within
the list with \(h(u)>R^2\) satisfy~\eqref{eq:improvement-1}.
Use~\eqref{eq:rotation-model-4} of \S\ref{sub:rotation-model-2} on \(U\), since
\(\log(|U-U|/|U|)=O(T^{\nu/100})\) by Plünnecke--Ruzsa, \(2(U-U)\) contains the
progression of log length at least \(T^{110}\) from Section~\ref{sec:box-orders}, and
\(d=R^{o(1)}\). The saving in the exponent is at least \(cR^2/d\) before paying for the
list and the doubling loss. The small-prime order restriction
of~\eqref{eq:rotation-model-3} in \S\ref{sub:rotation-model-1} already holds for all our
ratios by taking differences of the first lists of~\eqref{eq:box-orders-6} in
\S\ref{sub:box-orders-3}.

\subsection{Large discriminant}\label{sub:improvement-2}

Suppose \(H_1=\log D_K\ge R^{0.8}\). Use just the high passing condition,
\(\omega_*=\omega\), and put
\[
  \mathcal S=S_0\cup\{p:\log p\le R^{0.1}\}.
\]
For a ratio \(u\) define \(Q(u)\) as in \S\ref{sub:discriminant-2} using this \(\mathcal
S\). The denominator ideal off \(\mathcal S\) consists of at most \(b'\) prime ideals of
degree one with exponent one over distinct rational primes, and \(\log Q(u)\le b' X\le
T^{105}\). Indeed above \(\log p>X\) the orders are fixed within the color, and elsewhere
off \(\mathcal S\) use \S\ref{sub:box-orders-3} on the source displacement. For every
\(v\in U\cap u^{-1}U\), at each of these denominator ideals \(v\) is divisible by the
ideal relative to \(\mathfrak a\), since \(uv\) is integral relative to \(\mathfrak a\)
there. This applies to all displacements by the denominator condition off \(S_0\). Hence
\[
  |U\cap u^{-1}U|\le n\exp(O(T^{\nu/100}))/Q(u)
\]
by the long variable estimate on the displacement parameters of \S\ref{sub:box-orders-1}.

Group the ratios by the orders on \(\mathcal S\) and by the unit-width bins of their
archimedean log moduli. The log number of groups is \(O(R^{0.13}+d\log T)\)
by~\eqref{eq:box-orders-6} of \S\ref{sub:box-orders-3} and the size bounds
in~\eqref{eq:terminal-3} of \S\ref{sub:terminal-1}. Apply~\eqref{eq:discriminant-3} of
\S\ref{sub:discriminant-3} in each group, since \(H_1\le T=R^{1/a}\), \(b'\le R^{0.005}\),
and \(\log Q\le R^{105/a}\). We get
\[
  \sum_{\log Q(u)\ge R}1/Q(u)
              \le\exp(O(R^{0.13}+d\log T)-R^{0.5}).
\]
These rotations satisfy~\eqref{eq:improvement-1}. The remaining ones number at most
\(\exp(R^{1.1})\), since there are at most \(e^{2R}\zeta(2)^d\) denominator ideals off
\(\mathcal S\) by the elementary ideal count. Each fixes all orders off \(\mathcal S\) by
reciprocity, and at fixed ideal and archimedean bin there are at most \(e^{O(d^2)}\)
choices by \S\ref{sub:terminal-2}. Thus \S\ref{sub:improvement-1} gives the required
restrictions in this case.

\subsection{Small discriminant}\label{sub:improvement-3}

Suppose \(H_1<R^{0.8}\). For \(p\notin S_0,\ R<\log p\le X\), choose one ideal per
two-element orbit of degree-one ideals under \(\tau\). Add the condition of no agreement
at any chosen ideal using the box residues. Write \(\Omega\) for the product of \(1-1/p\)
on this new list. We have
\begin{equation}\label{eq:improvement-2}
  \Omega\gg\sqrt{R/X},\qquad
  \omega_*=\omega\Omega\gg\sqrt{R/L},
\end{equation}
by~\eqref{eq:discriminant-1} of \S\ref{sub:discriminant-1} and~\eqref{eq:box-sieve-6} of
\S\ref{sub:box-sieve-4}. We show that on every product of two subsets of masses
\(a_1,a_2\ge e^{-R^{0.32}}\), the fraction passing both sieves is between absolute
positive constant multiples of \(\omega_*\).

For the new list use the ordinary upper and lower Bonferroni polynomials \(U_1,L_1\)
through successive even and odd degrees near \((\log T)^3\). On such rectangles their
averages are both
\begin{equation}\label{eq:improvement-3}
  \Omega+O_C(T^{-C})
\end{equation}
for every fixed \(C\). In the independent model this follows from the factorial bound with
sum \(O(\log T)\). We verify the approximation for the actual rectangles.

Each monomial is an agreement modulo an ideal \(\mathfrak b\) with \(\log N\mathfrak b\le
T^{105}\), on the chosen support, using every selected ideal at most once. The monomials
have distinct ideal products. Expand in characters on the box residues. The trivial
character of each monomial gives the independent term \(1/N\mathfrak b\). For any
particular nontrivial character of exact conductor \(\mathfrak c\), the total absolute
multiplier after collecting over all extensions is at most
\begin{equation}\label{eq:improvement-4}
  \frac{1}{N\mathfrak c}
          \prod_\mathrm{new\ list}(1+1/p)
           \le e^{-R+O(\log T)}.
\end{equation}
We bound the squared Fourier sums on the point representations from
\S\ref{sub:box-orders-1}. There are at most \(e^{4T^{105}}\) distinct characters by the
ideal count. On the uniform product of an offset in \(A\) and all integers
\(|x_i|\le2M_i\), distinct characters have inner product of modulus at most
\(e^{-T^{110}/2}\). Indeed their quotient is nontrivial at the joint modulus, of norm at
most \(e^{2T^{105}}\). The product of the underlying distinct rational primes has log at
most \(2((\log T)^3+3)X<T^{105}\). All point representations are locally integral relative
to \(\mathfrak a\) here since \(m_0\) and all the offset denominators are units. By
surjectivity in \S\ref{sub:box-orders-1} the quotient character is nontrivial on at least
one integer variable in \(I\), with period at most \(e^{2T^{105}}\). Averaging on that
variable, complete periods contribute zero and the leftover length is at most the period,
compared with a total length at least \(e^{T^{110}}\). It follows by row sums that the
Gram norm is at most 2. The representation space has cardinality at most
\(n\exp(O(T^{\nu/100}))\), and the selected representations are distinct. Duality
therefore gives~\eqref{eq:box-sieve-3} of \S\ref{sub:box-sieve-2} with
\(e^{O(T^{\nu/100})}\) in place of \(e^{2T^2}\) for these characters on the actual points.
With~\eqref{eq:improvement-4} and Cauchy--Schwarz the error in the rectangle mean is at
most
\[
  e^{-R+O(\log T+T^{\nu/100})}/\sqrt{a_1 a_2}.
\]
This proves~\eqref{eq:improvement-3}, including when different tested ideals lie above the
same rational prime.

Let \(\mathcal U,\mathcal L\) be the high polynomials of \S\ref{sub:box-sieve-3}. Upper
and lower bounds for the joint passing indicator are respectively
\[
  \mathcal U U_1,\qquad
  \mathcal L U_1-\mathcal U(U_1-L_1).
\]
Indeed \(U_1\ge0\) and \(U_1-L_1\ge0\). Each monomial in the new list is precisely a
congruence of \S\ref{sub:box-sieve-5} since all denominators are units there.
Thus~\eqref{eq:box-sieve-7} of \S\ref{sub:box-sieve-5} permits replacing each high
polynomial by its independent mean in the displayed expressions with total error
\(O(\omega e^{-X/2}/\sqrt{a_1a_2})\) in the rectangle average. Those high means are
between \(0.9\omega\) and \(1.1\omega\).
Now~\eqref{eq:improvement-3},~\eqref{eq:improvement-2} prove the asserted two-sided
bounds.

Keep the same colors on segments passing both sieves and satisfying the exclusions. Inside
each color the relative orders off \(S_0\) for \(\log p>R\) are fixed. For primes of the
new list this uses the known zero order at the avoided side, the fixed sum on its pair,
the fixed orders at self-conjugate ideals, and the exclusion of higher-degree hits in
\S\ref{sub:box-orders-3}. For the rest use the high colors. Hence
by~\eqref{eq:box-orders-6} of \S\ref{sub:box-orders-3} through \(\log p\le R\), and the
fixed-ideal bound in \S\ref{sub:terminal-2}, there are at most \(\exp(R^{1.1})\) possible
ratios in total. Section~\ref{sub:improvement-1} again applies.

\subsection{Application of the model}\label{sub:improvement-4}

In both cases \(\omega_*\sqrt L\ge R^{0.4}\) and \(\omega/\omega_*\ll T^{50}\), a fixed
power bound in \(R\). On rectangles with both masses at least \(e^{-R^{0.32}}\), the
two-sided passing estimate holds, using~\eqref{eq:box-sieve-5} of \S\ref{sub:box-sieve-4}
in the high-only case. For masses at least \(e^{-R^{30}}\) the upper bound
in~\eqref{eq:rotation-model-2} follows using just the high tests
and~\eqref{eq:box-sieve-5} of \S\ref{sub:box-sieve-4}, since \(R^{30}=o(X)\). The
unrestricted upper bound follows from~\eqref{eq:box-sieve-6}. These estimates all precede
the exclusions.

The exclusions cost \(o(\omega_* n^2 R^{-100})\) passing pairs, also allowing the
diagonal. We have at most \(D(P) R^{0.04}\) colors for large \(R\).
Section~\ref{sub:improvement-1} and the case arguments give the required height and order
conditions outside \(o(\omega_* n^3 R^{-100})\) comparisons.
Finally~\eqref{eq:box-orders-1} of \S\ref{sub:box-orders-1}
implies~\eqref{eq:rotation-model-1} of \S\ref{sub:rotation-model-1}. This verifies all the
hypotheses of the stronger conclusion of Proposition~\ref{thm:rotation-model}.

We obtain a box of parameter \(R^{20}\) on all but \(O(nR^{-0.03})\) points in a
conjugation-stable subfield of \(K\), using the relabeled \(n\) in the volume bound.
Increase the parameter by one to use the actual remaining size. We have
\[
  R^{20}+1=(2T_\mathrm{old})^{20a}+1\le\sqrt{T_\mathrm{old}},
  \qquad d\le(\log\sqrt{T_\mathrm{old}})^3
\]
for large \(T_\mathrm{old}\). Including the loss in Section~\ref{sec:box-differences}
gives the loss \(O(n_\mathrm{old}/(\log T_\mathrm{old})^4)\) required for
Assertion~\ref{assertion:C}.

For clarity one may take \(\delta_0=10^{-13}\) in Assertions~\ref{assertion:C}
and~\ref{assertion:D}. Indeed \(T_\mathrm{old}\le L_\mathrm{old}^{\delta_0}\) gives
\(S=T_\mathrm{old}^{10^8}\le L_\mathrm{old}^{0.00001}\) in~\eqref{eq:rectangles-1}. Thus
\(H=T_\mathrm{old}^{10}\le L_\mathrm{old}^{0.005}\) there, \(H^{10}\le S\), and
\(V=T_\mathrm{old}^{41}\le L_\mathrm{old}^{0.08}\) in Section~\ref{sec:box-degree}. After
the change in Section~\ref{sec:box-orders} we still have \(T^{120}\le L^{1/2}\), since
\(L/L_\mathrm{old}\to1\) and \(T=2T_\mathrm{old}\). Also \(R=T^{1/10000}\le L^{0.01}\). We
have used only fixed choices of the moment orders and of the exponents in the residue
estimates. There are no bounds of the form \(\log L\le T^C\) required here. The remaining
requirements are lower thresholds for \(T_\mathrm{old}\) or consequences of the preceding
inequalities.

This proves Assertion~\ref{assertion:C} and completes the proof of Theorem~\ref{thm:main}.
\end{proof}

\clearpage
\section*{AI Disclosure}

This result was entirely due to GPT-6.3 Astra, who subsequently prepared this manuscript. The author claims no credit for any of the contents of this paper, but does claim responsibility for its correctness.

\end{document}